\documentclass[11pt,letterpaper]{article}
\newcommand{\TitleText}{The Information Cost of Value Estimation and Strategy Search}
\newcommand{\LeftText}{Value estimation and strategy search}
\def\hasproofguide{1}

\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tgtermes}
\usepackage[scale=0.88]{tgheros}
\usepackage[scaled=.95]{inconsolata}
\usepackage{newtxmath}
\SetSymbolFont{operators}{normal}{OT1}{ntxtlf}{m}{n}
\SetSymbolFont{operators}{bold}{OT1}{ntxtlf}{b}{n}
\SetMathAlphabet{\mathbf}{normal}{OT1}{ntxtlf}{b}{n}
\usepackage{array,booktabs,tabularx,enumitem,xcolor,fancyhdr,titlesec,needspace}
\usepackage[unicode,pdfencoding=auto,hypertexnames=false]{hyperref}
\usepackage{bookmark}
\newcommand{\guidegroup}[1]{\par\addvspace{8pt}\noindent{\bfseries #1}\par\nobreak\vspace{1.6pt}\hrule height .45pt\nobreak\vspace{3pt}}
\newcommand{\guideentry}[2]{\noindent\hyperref[#1]{\makebox[2.65em][l]{\bfseries\ref*{#1}}#2\hfill\makebox[1.75em][r]{\pageref*{#1}}}\par}

\usepackage[labelfont=bf,labelsep=quad,skip=6pt]{caption}
\definecolor{ink}{HTML}{161B21}
\definecolor{sea}{HTML}{125568}
\definecolor{slate}{HTML}{484848}
\hypersetup{bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={\TitleText},pdfauthor={},pdfsubject={Value estimation, strategies and confidence in zero-sum games}}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\fancypagestyle{first}{\fancyhead{}\fancyfoot{}\fancyfoot[R]{\thepage}}

\titleformat{\section}{\Large\bfseries\raggedright\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\large\bfseries\raggedright\color{ink}}{\thesubsection}{.6em}{}
\renewcommand{\paragraph}[1]{\par\addvspace{5pt}\noindent{\bfseries\color{ink}#1}\enspace\ignorespaces}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/roundthm/before}{\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{3\baselineskip}}
\AddToHook{env/extension/before}{\Needspace{7\baselineskip}}
\newtheoremstyle{paper}{7pt plus 1pt minus 1pt}{7pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries\color{sea}}{.}{.55em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\val}{\operatorname{val}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Bern}{\operatorname{Bern}}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\QV}{Q_{\rm val}}
\newcommand{\QS}{Q_{\rm str}}
\newcommand{\QJ}{Q_{\rm joint}}

\setlist{leftmargin=*,topsep=.2em,itemsep=.18em,parsep=0pt}
\allowdisplaybreaks[2]
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 1pt}\setlength{\belowdisplayskip}{6pt plus 2pt minus 1pt}\setlength{\abovedisplayshortskip}{3pt plus 1pt}\setlength{\belowdisplayshortskip}{4pt plus 1pt}}

\newif\ifsignedcopy
\signedcopytrue
\newcommand{\AuthorsEnglish}{Baozhou Hu}
\newcommand{\PrintAuthors}{%
  \ifsignedcopy
    \par\smallskip\noindent{\large\AuthorsEnglish}\quad
    {\small\href{https://orcid.org/0009-0006-9831-9352}{ORCID 0009-0006-9831-9352}}\par\medskip
  \fi}

\newtheorem{extension}{Theorem}

\AddToHook{env/extension/before}{\Needspace{7\baselineskip}}
\newcommand{\readingline}[2]{\noindent\hyperref[#1]{#2\hfill\textbf{\pageref*{#1}}}\par}

\newtheorem{windowthm}{Theorem}

\AddToHook{env/windowthm/before}{\Needspace{9\baselineskip}}

\newtheorem{corelemma}{Lemma}

\AddToHook{env/corelemma/before}{\Needspace{7\baselineskip}}

\newtheorem{banditthm}{Theorem}

\newtheorem{bitcor}{Corollary}

\newtheorem{probethm}{Theorem}

\title{The Information Cost of Value Estimation and Strategy Search}
\ifsignedcopy\author{Baozhou Hu}\hypersetup{pdfauthor={Baozhou Hu}}\fi
\begin{document}
\thispagestyle{empty}
\vspace*{.27in}
\begin{center}
{\fontsize{20}{24}\selectfont\bfseries The Information Cost of Value Estimation\\and Strategy Search\par}
\PrintAuthors
\end{center}
\vspace{.13in}
\begin{center}\large\bfseries Abstract\end{center}
\noindent
How many entries of an unknown $n\times n$ zero-sum game must we read to estimate its value? How many more to return strategies? We count distinct entries in expectation on the worst input, separately for binary and rational payoffs in $[0,1]$. Estimation requires error at most $s/2$, search a strategy pair with saddle-point gap at most $s$. Each guarantee holds with probability at least $1-\delta$ on every input.

\paragraph{The cost of a best response.}
At success probability $2/3$, estimation costs $\Theta(\min\{n^2,n/s^2\})$ for $0<s<1$. For fixed $0<s<1/2$, search costs $\Theta_s(n\log\log n)$. Even disclosing the exact value, an optimal row strategy and all rows it uses leaves the full search cost for the column player alone. The same binary family works at every confidence.

\paragraph{Where confidence changes the answer.}
Put $G=\log n$ and $L=\log(1/\delta)$. At $s=n^{-1/4}$ the largest saving at constant confidence is attained up to constants. At this tolerance the saving disappears once $L$ reaches order $\sqrt n\,G$. At $s=1/\sqrt G$ and $\delta=1/n$ a factor $\sqrt G$ survives.
\begin{center}
\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Tolerance & Failure & Estimation order & Search order\\
\midrule
Fixed $0<s<1/2$ & $1/3$ & $n$ & $n\log\log n$\\
$n^{-1/4}$ & $1/3$ & $n^{3/2}$ & $n^{3/2}G$\\
$1/\sqrt G$ & $1/n$ & $nG^{3/2}$ & $nG^2$\\
\bottomrule
\end{tabular*}
\end{center}
We determine the estimation cost at every confidence for fixed power-law tolerances. A two-parameter interpolation theorem identifies the transition to logarithmic precision. In particular, along $s^2L=1$ and uniformly for $n^{-b}\le s\le 1/\sqrt G$, $0<b<1/2$ fixed, the cost is
\[
 \Theta_b\!\left(\frac n{s^2}\min\{1/s,\sqrt{G\log G}\}\right).
\]
The estimator tests whether one hidden mixture refutes its candidate on every draw.

\paragraph{How many reward bits suffice?}
In $K$-armed bandits, a deterministic opponent reads the actual payments at most $M$ times on a hidden schedule fixed before play and never sees the arms. On a public binary table it matches full-history opponents with up to $2^M$ possible sequences of reward vectors. If the total excess above the minimum reward each round is at most $r$, the minimax expected external regret has order
\[
 \min\{T,\sqrt{KTL_{r,M}}\},\qquad
 L_{r,M}=1+\log\min\{K,r\max(1,T/K),M+1\}.
\]
This holds for large $K$, all horizons $T$, $M\ge0$ and integers $1\le r\le K-2$. For $(1-\delta)$-quantiles add $\log(1/\delta)$ to $L_{r,M}$ when $0<\delta\le1/6$. At $r=K-2$ at most $\lfloor K^\eta\rfloor$ observed bits for any fixed $\eta>0$ match unrestricted adaptive opponents up to constants depending on $\eta$. Section~\ref{sec:limits} details the Lean verification.

\clearpage
\phantomsection\label{sec:guide}
\addcontentsline{toc}{section}{Reading guide and proof index}
\markboth{Contents}{}
{\setlength{\parskip}{0pt}\setlength{\parindent}{0pt}
\fontsize{10.2}{10.6}\selectfont
{\Large\bfseries Reading guide and proof index}\hfill{\sffamily Page}\par\vspace{2pt}
\guidegroup{Main paper}
\guideentry{sec:intro}{Model and task costs at constant confidence}
\guideentry{sec:context}{Why strategies cost more than estimates}
\guideentry{sec:baseline}{Two fixed comparisons give a linear estimator}
\guideentry{sec:fixed-over}{Why strategy search pays a double logarithm}
\guideentry{sec:bandit}{Theorem B and Corollary B.1 \enspace Reward bits versus full history}
\guideentry{sec:profile}{How confidence changes the cost of estimation}
\guideentry{sec:transition}{Theorem W3 \enspace Interpolation and the two verification tests}
\guideentry{sec:window-idea}{Lemma C1 \enspace A test for a hidden mixture on one query tree}
\guideentry{sec:window-proof}{Theorem W1 \enspace Verification and a matching lower bound by blocks}
\guideentry{sec:window-short}{The first-hit bound, Lemma C2 and general sample laws}
\guideentry{sec:edge}{How unread entries constrain the output}
\guideentry{sec:advice}{A hard family with a public optimum}
\guideentry{sec:engine}{Preserving weights across stages}
\guideentry{sec:screen}{Testing deviations on shared samples}
\guideentry{sec:critical}{Two restricted games at high accuracy}
\guideentry{sec:unify}{Proof of the uniform query bound}
\guideentry{sec:ratio-proof}{Where the separation is largest}
\guideentry{sec:confidence}{How precision and confidence affect query costs}
\guideentry{sec:public-confidence}{Corollary P \enspace The full cost of confidence with a public optimum}
\guideentry{sec:outlook}{Consequences and open questions}
\guideentry{sec:bandit-related}{Theorem B.2 \enspace A budget on observed payments}
\guidegroup{Technical proofs}
\guideentry{sec:reading}{The sparse prior and the general lower bounds}
\guideentry{sec:position}{Theorem W2 \enspace A single sparse prior and the lower tail}
\guideentry{sec:sim-over}{A common simulation for adaptive queries}
\guideentry{sec:blocks-over}{Partitions for the high-confidence lower bound}
\guideentry{sec:charge-over}{Sharing the information budget across scales}
\guideentry{sec:example}{Three cost ratios at the same confidence}
\guideentry{sec:vm}{Adaptive moment matching for value estimation}
\guideentry{sec:value}{Value estimation by cumulative gains}
\guideentry{sec:stairs}{The fixed-tolerance one-sided lower bound}
\guideentry{sec:limits}{Lean verification of query rates and bandit regret}
\guidegroup{Supporting arguments and applications}
\guideentry{sec:batch}{Batching the minimum-payoff comparison}
\guideentry{sec:general}{Estimating the value with fixed comparators}
\guideentry{sec:vlb}{An explicit estimation lower bound in every dimension}
\guideentry{sec:apps}{Online learning behind the high-accuracy algorithm}
\guideentry{app:endpoint}{Zero-error joint output at fixed tolerance}
\guideentry{app:forest}{Public constraints and hidden signs}
\guideentry{app:kernel}{Simulating an adaptive transcript to prove the value lower bound}
\guideentry{app:confidence-value}{Estimation at higher confidence}
\guideentry{sec:maximum-confidence}{The largest separation at a given confidence}
\guideentry{sec:matching-general}{Theorem XI \enspace The full confidence curve for power-law tolerances}
\guideentry{app:frontier}{Uniform bounds beyond fixed powers}
\guideentry{sec:frontier-upper}{From conditional information to the query budget}
\guideentry{sec:interpolation-proof}{Proof of W3 \enspace Dimension and amplification}
\guideentry{sec:critical-lower}{Proof of W2 \enspace From the triangular channel to adaptive counting}
\guideentry{sec:critical-window}{Lemma C1 \enspace One query tree and the block reduction}
\guideentry{app:public}{Proofs of B and B.2 \enspace Rare probes and prefix averages}
\vspace{5pt}\hrule height .35pt\vspace{4pt}
\hyperref[sec:refs]{\textbf{\refname}\hfill\pageref*{sec:refs}}\par}
\clearpage

\clearpage
\section{How much can estimating the value save?}\label{sec:intro}

Fix any tolerance $0<s<1/2$. Estimating one number costs $\Theta_s(n)$ reads. Returning a strategy pair with gap at most $s$ costs $\Theta_s(n\log\log n)$, even if the value and one optimal strategy are public. The difference is in the comparison. Two optimal mixtures fixed before play certify the mean payoff. A returned strategy must withstand a best response chosen after seeing it.

\paragraph{Tasks.}
A matrix $A\in[0,1]^{n\times n}$ is fixed before play. We treat binary matrices and arbitrary rational matrices separately. The row player maximizes and the column player minimizes. For $x,y\in\Delta_n$ define
\[
 l_A(x)=\min_j(x^\top A)_j,\qquad u_A(y)=\max_i(Ay)_i,\qquad
 \gap_A(x,y)=u_A(y)-l_A(x).
\]
By minimax, $v=\val(A)=\max_x l_A(x)=\min_y u_A(y)$. Estimation asks for $|\widehat v-v|\le s/2$. Search asks for a pair with $\gap_A(x,y)\le s$. Joint output requires both on the same run. While $v\in[l_A(x),u_A(y)]$, even evaluating the endpoints can require reading new entries.

\paragraph{Cost.}
Each query returns one entry exactly. A batch is a finite list of addresses, possibly empty and with repetitions, chosen using only the private tape and earlier replies. The tape has an arbitrary law independent of $A$. At each fixed history the next list, stop decision and output coordinates are measurable in the tape. Every run ends at its first stop after finitely many batches, with no uniform limit unless specified. Computation is free. Only the first read of an address counts.

Write $\QV^\delta,\QS^\delta,\QJ^\delta$ for the infima of the worst-input expected costs over algorithms that fail with probability at most $\delta$ on each input. We omit the superscript at $\delta=1/3$. Zero error means almost sure correctness on each input. A pathwise cap holds on every input and tape. All logarithms are natural unless specified.

\begin{theorem}[Success probability $2/3$]\label{thm:main}
For both input classes and all sufficiently large $n$, uniformly in $0<s<1$,
\[
 \QV\asymp \min\{n^2,n/s^2\}.
\]
Fix $0<s_0<1/2$. Uniformly for $0<s\le s_0$,
\[
 \QS\asymp_{s_0}\QJ\asymp_{s_0} n F(n,s),\qquad
 F(n,s)=s^{-2}\log\!\left(1+\min\{ns^2,s^{-2}\log n\}\right).
\]
A joint algorithm uses $O_{s_0}(nF(n,s))$ distinct queries in $O(1/s)$ batches on every run. The query lower bound holds for $y$ alone with $u_A(y)\le v+s$ on one binary family for all $0<s\le s_0$. The value, one optimal row strategy and all rows in its support are public and fixed by $n,s_0$.

For every fixed $0<s<1$, $\QV=\Theta_s(n)$ and $\QS=\omega_s(n)$. For fixed $s<1/2$, strategy and joint costs are $\Theta_s(n\log\log n)$, attainable in $O_s(1)$ batches.
\end{theorem}

\paragraph{Two benchmarks.}
At $s=n^{-1/4}$ the ratio is $\Theta(\log n)$, the largest possible order at constant confidence (Section~\ref{sec:ratio-proof}). At $s=1/\sqrt n$ even estimating one number requires $\Theta(n^2)$ reads. Both statements hold for binary inputs.
\clearpage
\subsection{Why a strategy costs more than a number}\label{sec:context}
Consider the $2\times2$ identity game. Play $(1,1)$ half the time and $(1,2)$ half the time. The average payoff is exactly the value $1/2$, yet the empirical row strategy loses $1/2$ against its best response. Repeating this play never repairs the strategy. Even an exact average can therefore leave the important deviation undetected.

\paragraph{What was known for entry queries.}
Grigoriadis and Khachiyan~\cite{GK} and Goldberg and Roth~\cite[Cor.~2.2]{GR} give the classical randomized $O(ns^{-2}\log n)$ search bound. Fearnley and Savani~\cite[Theorem~4.4 and \S8]{FS} prove a randomized quadratic lower bound at Nash accuracy $1/(6n)$ and ask for randomized lower bounds at constant accuracy. The distinction between individual and total regret matters here. In the constant-sum game $(A,1-A)$,
\[
  \bigl(u_A(y)-x^\top Ay\bigr)+\bigl(x^\top Ay-l_A(x)\bigr)=\gap_A(x,y).
\]
Thus an $\varepsilon$-Nash pair has gap at most $2\varepsilon$, and a gap of $\varepsilon$ suffices for $\varepsilon$-Nash. Theorem~\ref{thm:main} implies superlinear cost at every fixed $0<\varepsilon<1/2$ and the tight order $\Theta_\varepsilon(n\log\log n)$ for $0<\varepsilon<1/4$ in these games. The lower bounds carry over to general bimatrix games. The upper bound here uses the zero-sum structure.

\paragraph{Why unread entries matter.}
A lower bound on support size~\cite{KY} leaves open the possibility of reporting the uniform mixture without any queries. In Section~\ref{sec:edge}, successful play must put little mass on \emph{every} small set of columns. In a lightly queried row, most mass therefore falls on unread entries. A hidden bit shifts the row mean, and a complementary row penalizes a shift in either direction. Conditional on the transcript, many row pairs still admit both shifts independently. A single output must satisfy them all. The public optimum in Section~\ref{sec:advice} removes even the need to discover the value.

\paragraph{How to avoid a full union bound.}
A false alarm merely adds an action to the active set. Missing one profitable deviation can invalidate the output. Sections~\ref{sec:engine} and~\ref{sec:screen} use shared samples to control the \emph{number} of false alarms and protect the few dangerous deviations more stringently. Retaining weights across stages then bounds each action's gain from its admission onward.

\paragraph{Which observation and which output?}
With noisy payoffs, Maiti, Jamieson and Ratliff~\cite{MJR} separate near-value play from approximate equilibrium in an instance-dependent $n\times2$ setting. Here estimation returns only a scalar. Maiti, Boczar, Jamieson and Ratliff~\cite{MBJR} study all exact equilibria with entry access. First-order feedback changes the problem even more sharply. A single exact query can reveal a rational matrix in the model of Hadiji, Sachs, van Erven and Koolen~\cite[Theorem~4]{HSSK}.

\clearpage
\subsection{Why two fixed strategies suffice to estimate the value}\label{sec:baseline}
The optimal strategies need only exist. The estimator can avoid computing either of them. Let $\bar h$ be the average payoff of $T$ plays. If $\bar h<v$, an optimal row mixture would have gained at least $T(v-\bar h)$ against the observed columns. If $\bar h>v$, an optimal column mixture would have saved at least $T(\bar h-v)$ against the observed rows. Only these two comparisons enter the analysis.

\paragraph{Three entries per play.}
In the bandit algorithm of Appendix~\ref{sec:general}, let $x,y$ be the current mixtures and $u$ the uniform distribution. Draw independently
\[
 I\sim x,\qquad J\sim y,\qquad K\sim r=(x+u)/2,\qquad H\sim(y+u)/2 .
\]
Read $A_{IJ}$ for play and $A_{KJ},A_{IH}$ for exploration. Conditional on the past and on $J$, the row losses $\ell_i=1-A_{iJ}$ have the unbiased estimate $g=e_K\ell_K/r_K$. The column player estimates the losses $A_{Ij}$ in the same way.

\paragraph{Where the logarithm disappears.}
Write $z=\eta\sum_{\tau<t}g_\tau$ with $\eta=T^{-1/2}$. Play the minimizer $x$ of the Tsallis potential~\cite{TS}
\[
 \Psi(z)=\min_{p\in\Delta_n}\{p^\top z-2\textstyle\sum_i\sqrt{p_i}\}.
\]
Choose $a>-\min z_i$ so that $x_i=(z_i+a)^{-2}$ sum to one. Completing squares gives $\Psi(z)=-a-\sum_i(z_i+a)^{-1}$. Reusing $a$ gives a lower bound at $z+w e_K$. For $w=\eta g_K\ge0$ and $b=z_K+a$,
\[
 \Psi(z+w e_K)-\Psi(z)\ge w/[b(b+w)]\ge x_Kw-x_K^{3/2}w^2 .
\]
Sum over $t$ and use $\Psi(0)=-2\sqrt n$ and $\Psi(z)\le p^\top z$. For every fixed mixture $p$,

\[
 \sum_{t=1}^T (x_t-p)^\top g_t
 \le \frac{2\sqrt n}{\eta}
      +\eta\sum_{t=1}^T x_{t,K_t}^{3/2}g_{t,K_t}^2 .
\]
The expected contribution inside the last sum, conditional as above, satisfies
\[
 \sum_i x_i^{3/2}\ell_i^2/r_i\le2\sum_i\sqrt{x_i}\le2\sqrt n .
\]
To replace the estimated excess loss by the realized one, add the martingale differences $\ell_I-p^\top\ell-(x-p)^\top g$. Their conditional variances are at most $5n$ since $r_i\ge1/(2n)$. Writing $D_t$ for these differences and $d$ for cumulative excess loss, we get
\[
 \E[d_+]\le 2\sqrt n/\eta + 2\eta T\sqrt n
      +\sqrt{\E\bigl(\textstyle\sum_t D_t\bigr)^2}
 \le (4+\sqrt5)\sqrt{nT}.
\]
 Applying the two comparisons above gives $\E|\bar h-v|=O(\sqrt{n/T})$. Markov's inequality and $T=\lceil Cn/s^2\rceil$ for a large enough constant $C$ give constant success probability. Caching caps the distinct reads at $n^2$.

A best response to the final empirical mixture can depend on the entire play. The same martingale argument no longer applies if $p$ is chosen after the samples.

\paragraph{Why linear cost is necessary.}
Compare the zero matrix to the matrix with row $i$ all ones. Their values differ by one. On the same tape the runs agree until row $i$ is touched. For $s<1$ the success intervals are disjoint, so on the zero matrix row $i$ is touched with probability at least $1-2/3=1/3$. Summing over rows proves the fixed-tolerance lower bound. Sections~\ref{sec:vm} and~\ref{sec:sim-over} treat shrinking tolerances.

\clearpage
\subsection{Why search pays exactly a double logarithm}\label{sec:fixed-over}
Fix $0<s<1/2$. Finding $y$ with $u_A(y)\le v+s$ costs $\Omega_s(n\log\log n)$ reads even when $v$, one optimal row mixture and all rows in its support are public. Section~\ref{sec:advice} gives the uniform lower bound.

\paragraph{Making the optimum public.}
Choose an even integer $m$ with $u=1/m+s<1/2$ and constants $0<p<1/m<q<1$ with $q(1-u)>u$. Start with $h=n-m$ hidden rows and $\lfloor n/m\rfloor$ columns. Mark each row independently with probability $k/h$, where $k=\sqrt{\log n}$. Given the marks, draw independent bits of mean $q$ on marked rows and $p$ elsewhere.

Make $m$ copies of each column. Add $m$ public rows, one indicator per copy index, then repeat whole columns to reach size $n$. The uniform public mixture guarantees $1/m$. With high probability at most $2k$ rows are marked and at least $\sqrt n$ original columns vanish on all of them, since $(1-q)^{2k}=n^{-o(1)}$. Mix uniformly over the $m$ copies of these columns. Each public row earns $1/m$. By concentration all unmarked rows earn less with high probability. Thus with probability $1-o(1)$ we have $v=1/m$ and the public mixture is optimal.

\paragraph{What the public rows leave hidden.}
Pool output mass across copies. Set $\lambda=(1-q)/(1-p)$ and $d=\lfloor c\log\log n\rfloor$ with $c>0$ small enough that $k\lambda^d\to\infty$. Except with probability at most $(d+1)n^d e^{-hp^d}=o(1)$, every set of at most $d$ original columns has a hidden row equal to one throughout the set. Hence $u_A(y)\le u$ forces mass at most $u$ on every such set.

Fix the tape. For each terminal record of cost $\le hd/2$ on a promised input, take \emph{all} matrices matching the hidden bits read. These events are disjoint since the public data are fixed. Condition only on those bits. At least $h/2$ rows reveal at most $d$ distinct bits each. Each bit has likelihood ratio at least $\lambda$, so each such row is marked with posterior probability at least $(k/h)\lambda^d$. If the output obeys the mass bound, a marked row of this kind earns at least $q(1-u)$ in expectation from unread bits alone. Its payoff is at most one, so it exceeds $u$ with probability at least $q(1-u)-u$. Rows remain independent, giving
\[
 \Pr\{u_A(y)\le u\mid\text{bits read}\}\le\exp\!\left(-\tfrac12 k\lambda^d[q(1-u)-u]\right)=o(1).
\]
Sum over records, add the exceptional probability and average over tapes. Success on promised inputs at cost $\le hd/2$ has probability $o(1)$, so the promise holds and cost exceeds $hd/2$ with probability at least $2/3-o(1)$.

\paragraph{Two ways to count screening errors.}
Let $T=\lceil64/s\rceil$, $W=T\log(2n)$ and $K=2048\lceil W\rceil$. On play $(I,J)$ the gains for row $i$ and column $j$ are $A_{iJ}-A_{IJ}$ and $A_{IJ}-A_{Ij}$. For each action let $G_t$ sum its first $t$ stage averages over $K$ plays each. With capacity $\lfloor n/\log(2n)\rfloor$ per side, Section~\ref{sec:engine} uses $O_s(n)$ reads for $T$ stages. Weights persist across stages and never fall below one. The same potential bound then controls every interval after admission, giving gain at most $1/8$ with high probability.

Initially retain one action per side and $M=\lceil n/\log^2 n\rceil$ independent uniform draws from all $2n$ actions. Call actions with $G_t>1/4$ exceptional. Over all hypothetical prefixes the chance of missing every exception on some prefix with more than $W^8$ is at most $(T+1)n^{2TK}e^{-MW^8/(2n)}=o(1)$. Since initial actions cannot be exceptional under the interval bound, every actual prefix then has at most $W^8$ exceptions.

After stage $t$, draw $\lceil800T^2\log W\rceil$ fresh samples uniformly with replacement from all $tK$ plays. Estimate each $G_t$ by $t$ times its mean gain on this shared sample. Given the prefix, Hoeffding bounds the chance of error above $1/4$ by $2W^{-25}$ per action. By Markov's inequality at most $n/W^{19}$ such errors occur with high probability. On prefixes with at most $W^8$ exceptions, a union bound limits the chance of any such error on a current exception to $2TW^8 W^{-25}$.

Admit actions with estimates above $1/2$ for the next stage. Stop on overflow. This is rare since $M+2+n/W^{19}+TW^8=o(n/\log n)$. Every action still outside after screening has $G_t\le3/4$. The stage selecting it adds at most one and later stages at most $1/8$. Thus $G_T<2$ for all actions. The empirical strategies have gap at most $4/T$ and the mean payoff estimates $v$ within $2/T$. Each sample costs at most $2n$ reads, giving $O_s(n\log\log n)$ in all. Section~\ref{sec:screen} treats varying $s$.

\clearpage
\subsection{How much can an opponent learn from a reward bit?}\label{sec:bandit}
A best response is chosen after play. Can an opponent make this comparison hard without seeing the learner's actions? In a $K$-armed bandit the benchmark is the best fixed arm on the realized sequence. Before each private draw $I_t$, a deterministic opponent chooses $g_t\in[0,1]^K$. The learner sees only its own arms and rewards $Y_t=g_t(I_t)$. Write
\[
 R_T=\max_i\sum_{t=1}^T g_t(i)-\sum_{t=1}^T Y_t,\qquad
 q_\delta(R)=\inf\{z:\Pr(R>z)\le\delta\}.
\]
Fix an integer $1\le r\le K-2$ and compare two classes.
\begin{description}[leftmargin=1.5em,labelwidth=1.35em]
\item[Reward bits $\mathcal A_r$.] Use only $Y_1,\ldots,Y_{t-1}$ and choose from the public table
\[
 \mathcal V_{K,r}=\{\mathbf1\}\cup\{\mathbf1_S:S\subseteq[K-2],\ |S|\le r\}.
\]
\item[Full history $\mathcal H_r$.] The rule sees all past arms and payments. Its real rewards satisfy
\[
                   \sum_i\bigl(g_t(i)-\min_j g_t(j)\bigr)\le r.
\]
\end{description}
\begin{banditthm}[Regret under a per-round budget]\label{thm:bandit}
For all sufficiently large $K$, all such $r$, integers $T\ge1$ and $0<\delta\le1/6$, put
\[
 B(u)=\min\{T,\sqrt{KTu}\},\quad
 L_r=1+\log\min\{K,r\max(1,T/K)\},\quad d=\log(1/\delta).
\]
For every class $\mathcal A_r\subseteq\mathcal C\subseteq\mathcal H_r$, the minimax mean and $(1-\delta)$-quantile are respectively
\[
 \Theta(B(L_r))\qquad\text{and}\qquad \Theta(B(L_r+d)).
\]
Restricting play to fixed sequences replaces $L_r$ by $1$. At $r=K-2$ the upper class can drop the budget. All constants are absolute.
\end{banditthm}
Take the worst hidden rule for each learner, then the infimum over learners. Both sides may know $T$ and the target confidence.
\begin{bitcor}[How few observations suffice]\label{cor:bits}
On the $K$-vector table $\mathcal V_{K,1}$, revealing past arms changes neither order. On $\mathcal V_{K,K-2}$ the bit opponent matches unrestricted full history. In both cases, for any fixed $\eta>0$, it suffices to read the payments at $\le\lfloor K^\eta\rfloor$ dates fixed in advance and hidden with the rule. The constants may then depend on $\eta$.
\end{bitcor}
The endpoint comparisons follow by inclusion. For at most $M$ hidden dates, replace $L_r$ by $\min\{L_r,1+\log(1+M)\}$ (Theorem~\ref{thm:probe}). The larger table has $1+2^{K-2}$ rows. At $T=\lceil K\log K\rceil$ with all reward bits available, the mean orders are
\[
 \underbrace{K\sqrt{\log K}}_{\text{fixed}}\quad\ll\quad
 \underbrace{K\sqrt{\log K\log\log K}}_{\mathcal A_1,\ \mathcal H_1}\quad\ll\quad
 \underbrace{K\log K}_{\mathcal A_{K-2},\ \text{unrestricted}} .
\]
At $\delta=1/K$ all three quantiles are linear. The last increase in the mean comes from relaxing the payment budget alone.

\paragraph{Where the information enters.}
With visible arms, the checkpoint construction of~\cite[Thm.~11]{Dewa} already yields the mean lower bound (Section~\ref{pub:prior}). We separate ordinary payments from rare singleton probes. One successful probe retires its arm. To control $2^M$ possible sequences, the learner competes with a group on each prefix. Only the realized shortlist matters for the suffix. See Theorem~\ref{thm:probe}.

\clearpage
\subsection{How confidence changes the cost of estimation}\label{sec:profile}

Take $G=\log n$ and $s=1/\sqrt G$. At error probability $1/3$, estimating the value costs order $nG$ by Theorem~\ref{thm:main}. To reach error $1/n$, taking the median of $\Theta(G)$ independent estimates gives a budget of order $nG^2$. At that price we could already return strategies. How much can we save by verifying a candidate instead?

\begin{windowthm}[Critical window]\label{thm:window}
Fix $\lambda,d>0$. For $s=\lambda/\sqrt G$ and $\delta=n^{-d}$, on each input class,
\[
 \QV^\delta\asymp_{\lambda,d} nG^{3/2},\qquad
 \QS^\delta\asymp_{\lambda,d}\QJ^\delta\asymp_{\lambda,d} nG^2,\qquad
 \frac{\QS^\delta}{\QV^\delta}\asymp_{\lambda,d}\frac{\QJ^\delta}{\QV^\delta}\asymp_{\lambda,d}\sqrt G .
\]
The constants and dimension threshold are uniform on compact rectangles in $(0,\infty)^2$.
\end{windowthm}

\paragraph{What verification saves.}
If the candidate exceeds $v+s/2$, one optimal column mixture holds \emph{every row} below the candidate by more than $s/2$. Lemma~\ref{lem:core-test} detects this obstruction without finding the mixture. Reversing the players checks the other direction. Even if the candidate strategies are poor, a wrong estimate has little chance of passing both tests.

Section~\ref{sec:window-proof} proves the matching lower bound for estimation and for the test itself on the same binary construction. Theorem~\ref{thm:window-lower} separately gives a lower tail under a public prior. At $\lambda=d=1$ it yields $\liminf_n\QV^{1/n}/(nG^{3/2})\ge8\sqrt6/9$.

\paragraph{The full cost of search.}
Fix $0<s_0<1/2$. Take $0<s\le s_0$, $0\le\delta\le1/3$ and write $L=\log(1/\delta)$, with $L=\infty$ at zero error. Below, $\asymp$ allows constant factors depending only on the subscripts. The bounds hold separately on both classes for all sufficiently large $n$. In units of $n/s^2$, Theorems~\ref{thm:zero} and~\ref{thm:jointconf} give
\[
 \frac{s^2}{n}\QS^\delta\asymp_{s_0}\frac{s^2}{n}\QJ^\delta
   \asymp_{s_0}\min\{\log(1+ns^2),\ \log(1+G/s^2)+L\}.
\]
The first term alone gives the normalized cost of zero-error estimation. When $ns^4\le G$, zero-error certificates are already optimal for search up to constants. Even with the value and one optimal strategy public, search incurs the entire minimum on a single binary family (\hyperref[cor:public-confidence]{Corollary~P}).

\paragraph{Estimation at fixed powers (Theorem~\ref{thm:matching-general}).}
Fix $0<a<1/2$ and take $s=n^{-a}$. Normalized search costs order $G$ at every confidence. For estimation set $P=s^2L$. Uniformly in $\delta$,
\[
 \frac{s^2}{n}\QV^\delta\asymp_a
 \begin{cases}
 1 & P<1/(G\log G),\\[1pt]
 \sqrt{GP\log(\mathrm eG/P)} & 1/(G\log G)\le P\le G,\\[1pt]
 G & P>G .
 \end{cases}
\]
At $P=1$ the middle line gives $\sqrt{G\log G}$ up to constants. Yet at $s=1/\sqrt G$ and $\delta=1/n$ we again have $P=1$, and Theorem~\ref{thm:window} gives just $\sqrt G$. Where does the extra factor disappear?

\paragraph{Largest saving (Appendix~\ref{sec:maximum-confidence}).}
If we may choose $s$ after fixing the confidence, then
\[
 \sup_{0<s\le s_0}\frac{\QS^\delta}{\QV^\delta}
 \asymp_{s_0}1+\log(1+n/L),\qquad n/\infty=0 .
\]
The same holds for joint output. At $L=n/\log n$ the largest ratio has order $\log\log n$. At $L=\Omega(n)$ every tolerance gives comparable costs.
\clearpage
\subsection{Where the two estimation laws meet}\label{sec:transition}

Keep $s^2L=1$ as $s$ decreases from $1/\sqrt G$ to $n^{-b}$ for fixed $0<b<1/2$. In units of $n/s^2$ the cost grows like $1/s$ down to $s=(G\log G)^{-1/2}$. Beyond that point it stays of order $\sqrt{G\log G}$.

\setcounter{windowthm}{2}
\begin{windowthm}[Interpolation]\label{thm:interpolation}
Fix $0<b<1/2$ and $C,p_0>0$. Write $P=s^2L$. On each input class, for all sufficiently large $n$, uniformly for $n^{-b}\le s\le C/\sqrt G$, $0<\delta\le1/3$ and $P\ge p_0$,
\[
 Z=\min\{G,\sqrt{GP}\},\qquad
 \frac{s^2}{n}\QV^\delta\asymp_{b,C,p_0}
       \min\!\left\{sL,\;Z\sqrt{\log(\mathrm eG/Z)}\right\}.
\]
In particular, uniformly for $n^{-b}\le s\le 1/\sqrt G$,
\[
 \frac{s^2}{n}\QV^{\exp(-1/s^2)}
 \asymp_b \min\{1/s,\sqrt{G\log G}\}.
\]
\end{windowthm}
\setcounter{windowthm}{1}

At $s=\lambda/\sqrt G$ and $L=dG$, the first term recovers the estimation rate in Theorem~\ref{thm:window}. The condition $P\ge p_0$ matters. Beyond special cases such as the fixed powers in Section~\ref{sec:profile}, we have no uniform formula for general $P\to0$.

\paragraph{Why there are two terms.}
For $L\le G\log G$, Lemma~\ref{lem:frontier-clipped} at $\lambda=L/4$ forces $\Omega(nL/s)$ queries. To match this, set $u=s^{-2}$ and embed the verification problem below as a random block in dimension $N$ with $\log N\asymp_C u$. Simulate the other blocks for free and reject on exceeding the target block's budget. Section~\ref{crit:blocks} and Lemma~\ref{lem:interpolation-short} turn the test of Lemma~\ref{lem:core-test} at that dimension into one costing $O_C(nu^{3/2})$, with false acceptance at most $\mathrm e^{-u}/4$ and false rejection at most $1/24$. A majority of $O_{p_0}(L/u)$ independent tests lowers false acceptance to $\delta/4$ or less while preserving the rejection bound. The cost is $O_{C,p_0}(nL/s)$.

For $L>G\log G$, Theorem~\ref{thm:frontier-match}(ii) with $k=2$ gives the second term. Section~\ref{sec:interpolation-proof} compares the two expressions in both ranges. Neither proof uses the prior of Theorem~\ref{thm:window-lower}.

\paragraph{What must a verifier detect?}
Suppose a cheap run proposes row and column strategies $x,y$ and a value $v_0$ for $A$. To rule out overestimation, ask whether $x$ earns more than a threshold just below $v_0$ against every column. To rule out underestimation, ask the same question in the game of value $1-v$ obtained by exchanging players and complementing payoffs. In each game sample a row $I$ from $\mu$ and read coordinates of $M_{I,\cdot}-t$.
\[
 \begin{array}{@{}lccc@{}}
  \text{Error to detect} & M & \mu & t \\ \hline
  v_0>v+s/2 & A & x & v_0-0.46s\\
  v_0<v-s/2 & \ind\ind^\top-A^\top & y & 1-v_0-0.46s
 \end{array}
\]
On joint success at tolerance $s/8$, every coordinate has mean at least $s/4$ on both sides. If either error occurs, the corresponding threshold exceeds $\val(M)$. One optimal column strategy then makes the weighted sum nonpositive \emph{on every sample}, whatever $\mu$ is. An accurate value paired with poor strategies may satisfy neither promise. Either decision is safe in that case, since we return only the value and can retry on rejection.

\paragraph{Why predicting the missing entries is delicate.}
Consider two equally likely inputs. One always produces $Z=(0,1)$ with witness $p=(1,0)$, the other $Z=(1,0)$ with $p=(0,1)$. Before any observation, the best mean-square prediction is $K=(1/2,1/2)$. On \emph{both} inputs,
\[
             p^\top Z=0,\qquad p^\top K=1/2 .
\]
The hidden weights can correlate with the prediction errors. A small second moment for the true payoff alone gives no such guarantee for the predicted payoff. The proof must control the latter for the very observations that the test chooses to make.

\clearpage
\subsection{Testing for a hidden mixture on one query tree}\label{sec:window-idea}

\begin{corelemma}[One-sided test with a hidden mixture]\label{lem:core-test}
Fix $0<c\le C$ and $b\ge3$, with $c/\sqrt G\le a\le C/\sqrt G$. An unknown member of a known finite family of finitely supported laws on $[-1,1]^n$ supplies independent samples of $Z$. Each read reveals one coordinate of a new or previously queried sample. Distinguish
\[
 \begin{array}{@{}ll}
 \text{positive} & \E Z_j\ge a\quad\text{for every }j,\\
 \text{negative} & \exists\,p\in\Delta_n\quad p^\top Z\le0\quad\text{almost surely}.
 \end{array}
\]
For all sufficiently large $n$, one randomized tree errs with probability at most $n^{-b}$ on each promised law. Its cap of $O_{b,c,C}(nG/a)$ reads holds even off promise, where either answer is allowed. The constants and threshold are uniform in the family. The tree runs on public observations and its own coins alone.
\end{corelemma}

\paragraph{Where a factor $1/a$ can be saved.}
Testing the means separately costs order $nG/a^2$. On a negative input, $-1\le p^\top Z\le0$ gives $\E(p^\top Z)^2\le-\E p^\top Z=:\gamma$. How can we exploit this when $p$ is hidden? Fix one witness per negative law. Group by $\gamma$ in $[0,a],(a,2a],\ldots$. A bin ending at $a'$ gets public training (\S\ref{crit:I-s2}) and at most $J_*=\lceil AnG/a'\rceil$ validation steps for $O(J_*)$ reads. By~\eqref{crit:I:1} a sparse proxy $q$ preserves the mean to $a/100$ with $\E(q^\top Z)^2\le\gamma+a/200$.

\paragraph{A common public path.}
Fix a prior on all positives and the negatives retained after training in this bin. Sum the smaller class mass at each public leaf to get the Bayes error $\Omega$. Suppose $\Omega\ge n^{-b-6}$. Draw one leaf for both sides from these normalized minima, keeping each side's hidden variables conditional on that leaf. The public paths agree, at relative entropy cost at most $\log(1/\Omega)=O_b(G)$ per side.

The tree uses $\pi=\E_-[q\mid h]$ at history $h$ under this \emph{tilted} negative law. Its reads affect the tilt. Fix descendants first. The map from a trial $\pi$ to its induced posterior mean is continuous since taking no further reads keeps overlap positive at mixed nodes. Brouwer's theorem gives~\eqref{crit:I:2}.

\paragraph{From sparse to full reads.}
Before tilting, fresh draws give $\E\pi^\top Z\ge a$ on positives and $\E q^\top Z\le-\gamma+a/100$ on negatives. Sparse reads estimate the first payoff publicly. Full reads give the second to the analysis. To connect them at density $\rho_\ell=2^{-\ell-1}$, read all $i$ with $\pi_i\ge1/(n\rho_\ell)$ and sample positions uniformly. Let $K_\ell$ predict $Z$ from these reads (\S\ref{crit:I-s5}). Define
\[
 r_\ell=\pi^\top Z+(q-\pi)^\top K_\ell,\qquad K_{-1}=Z,\quad r_{-1}=q^\top Z .
\]
Changing one density at a time~\eqref{crit:VII:2} changes both predictor and measure. Adjacent predictors agree on mandatory coordinates. Lemma~\ref{lem:core-drift} bounds posterior movement on the others, keeping the total cost of predictor changes at $o(nG)$.

\paragraph{Changing measure.}
A partial read at $\ell$ costs $O(n\rho_\ell)$ with probability $1/R_\ell$ for $R_\ell=32n\rho_\ell^{15/16}$. On the tilted negative side, weight these visits by $R_\ell$ to form $T_\ell$. For $P$, take all active visits and redraw the sample and pattern given history and input under the original law. With $Pf=\int f\,dP$, put $M=P1$ and $Y=Ma+P\gamma$. Equations~\eqref{crit:I:3} and~\eqref{crit:VII:1} give
\[
 H^2(T_\ell,P)=\sum(\sqrt{T_\ell}-\sqrt P)^2\lesssim nG\rho_\ell^{15/16},
 \qquad P r_\ell^2\lesssim \rho_\ell^{-1/2}(Y+nG).
\]
The second uses signed cancellation after a first hit (Section~\ref{sec:window-short}). For $H=H(T_\ell,P)$ and $|r_\ell|\le3$, $|(T_\ell-P)r_\ell|\le2H\sqrt{Pr_\ell^2}+3H^2$ leaves a summable $\rho_\ell^{7/32}$. Under the tilt $O(J_*+nG)$ expected reads suffice, so a large cap gives $M\ge J_*/2$. Summing via $P$ (\S\ref{crit:VII-s4}) gives, with $C_0$ independent of $A$,
\[
 AnG/4\le Ma'/2\le Y,\qquad 0.99Y\le C_0\sqrt{nG(Y+nG)}+o(nG).
\]
Dividing by $Y$ gives a contradiction for large $A$, then large $n$. Finite minimax removes the prior. Require all bins to accept. Costs sum since $\sum_{a'}1/a'\le2/a$. See Appendix~\ref{sec:critical-window}.

\clearpage
\subsection{The critical rates and why the test is optimal}\label{sec:window-proof}

\paragraph{Proof of Theorem~\ref{thm:window}.}\label{crit:VII-s5}
For $s=\lambda/\sqrt G$, $\delta=n^{-d}$, Section~\ref{sec:profile} gives order $nG^2$ for search and joint output. Theorem~\ref{thm:screen} with $\alpha=1/4$ at tolerance $s/8\ge n^{-1/4}$ gives $(x,y,v_0)$ for $O_\lambda(nG\log G)$ reads. With probability at least $2/3$, the gap is at most $s/8$ and $|v_0-v|\le s/16$, so $l_A(x)\ge v_0-3s/16$ and $u_A(y)\le v_0+3s/16$. Both tests in Section~\ref{sec:transition} then have margin at least $(0.46-3/16)s>s/4$.

Pass immediately if $t<0$ and reject if $t>1$. Otherwise round entries of $A$ down as read to a grid of mesh $1/J<s/32$ and form $M'$ from this rounded matrix. Set
\[
 Y=(M'-t-s/32)/2,\qquad Z=Y_{I,\cdot},\quad I\sim\mu .
\]
Entrywise, $(M-t-s/16)/2\le Y\le(M-t)/2$ and $|Y|\le1$. Thus every negative witness survives, and positive means remain at least $s/16$. Draw $I$ independently per sample and reuse it within that sample. Each coordinate costs at most one query. Given the candidate, the grid gives a known finite family. A finite candidate tape (Appendix~\ref{sec:external}) and rational replies allow only countably many candidates, so these choices are measurable.

Apply Lemma~\ref{lem:core-test} with $a=s/16$ and $b=\max\{3,d+1\}$, using fresh randomness. Each side costs $O_{\lambda,d}(nG^{3/2})$ even off promise. Its error on promise is at most $n^{-b}\le\min\{1/24,\delta/4\}$. A wrong value must pass a negative test or face immediate rejection. Thus an attempt accepts a wrong value with probability at most $\delta/4$ and rejects with probability at most $1/3+2/24<1/2$.

Use independent attempts of cost at most $B_0=O_{\lambda,d}(nG^{3/2})$ each. Return the first value passing both tests, or zero after $r$ rejections with $2^{-r}<\delta/2$. We reach attempt $j$ with probability at most $2^{1-j}$. Hence
\[
 \Pr\{\text{error}\}\le 2(\delta/4)+2^{-r}\le\delta,\qquad
 \E[\text{reads}]\le 2B_0=O_{\lambda,d}(nG^{3/2}) .
\]

\paragraph{One matrix forces the matching cost.}
Put $\sigma=\min\{1,d\}$, $h=\lfloor\sigma G/4\rfloor$, $k=2\lfloor1/(16s)\rfloor$ and $w=kh$. Use disjoint sets $A,B$ of $w$ columns each, copying the first column of $A$ elsewhere. Partition $B$ into blocks of size $2h$. Take every $h$-subset $S$ lying in a single block. There are $R\le(k/2)4^h=o(n^\sigma)$ such sets.

On $A\cup B$ include $\ind_B$. For each $S$ split $A\cup S$ into $k+1$ pieces of size $h$. Add $\ind_{D\cup(B\setminus S)}$ for each piece $D$. These rows use $o(n)$ slots. Fill the rest with copies of $\ind_A$. Every row has $w$ ones on $A\cup B$, so uniform play there and equal mixing of $\ind_A,\ind_B$ certify value $1/2$.

Change one copy to $\ind_{A\cup S}$. Give it weight $k/(2k+1)$ and each of the $k+1$ rows for $S$ weight $1/(2k+1)$. On $A\cup S$ the changed row and exactly one piece pay. On $B\setminus S$ all $k+1$ pieces pay. The two acceptable estimate intervals are disjoint since every column pays
\[
 \frac{k+1}{2k+1}=\frac12+\frac{1}{4k+2}>\frac12+s .
\]

Fix one copy. With probability at least $1-(R+1)\delta=1-o(1)$ a common tape works on the original matrix and every change to this copy. Reading at most $w/2$ entries in its $B$ columns leaves $h$ unread in some block. Changing those entries preserves the entire transcript, a contradiction. The good tapes may differ by row. Summing expectations on the \emph{same original input} gives $\QV^\delta\ge(1-o(1))nw/2=\Omega_{\lambda,d}(nG^{3/2})$. All estimates are uniform on compact positive rectangles by taking parameter extrema. \hfill$\square$

\paragraph{Optimality of the test.}
Set $s=a,d=1$. For each matrix $M$ draw a fresh uniform column $J$ of $A\cup B$ per sample and set $Z_i=1/2+a-M_{iJ}$. Baseline means equal $a$. After a change the row mixture above witnesses negativity. Put the draws on the tape and simulate each read with one query. Since $n^{-b}\le1/n$, the row count forces $\Omega(nG/a)$ reads on the positive law.

\clearpage
\subsection{Why a first hit suffices, and how sharp the test is}\label{sec:window-short}\label{crit:VII-s6}

\paragraph{The prediction that matters.}
Return to Section~\ref{sec:window-idea}. Put $\rho=\rho_\ell$ and $A_*=Y+nG$. The corrected payoff is $q^\top K_\ell+\pi^\top(Z-K_\ell)$. Uniform sampling controls the second term outside the mandatory set (\S\ref{crit:VII-s1}). For the first we need $P(q^\top K_\ell)^2\lesssim \rho^{-1/2}A_*$. The example of Section~\ref{sec:transition} shows why a bound for $Z$ alone is insufficient.

\paragraph{What can be learned once?}
Only the analysis sees the successive prefixes of $q$, which specify large weights first. A full read can identify a new coordinate with $q_i>0$. Fitting again may identify another. Retain both. Given the public history and the initial truncations, one record of entropy $o(G)$ recovers all these addresses on the entire path~\eqref{crit:IV:4}. The tree never sees this record.

\paragraph{What can be charged once?}
Work on the mass shared by full and partial reads~\eqref{crit:V:1}. Group the fine levels of the witness into $O(1/\eta)$ segments for $\eta=\sqrt\rho$. In a segment of length at least two ending at $e$, fit weights $v_j$ from training and the prefix at level $j$. A hit occurs when $|v_j^\top Z|\ge\sqrt{2^{-j}/\eta}$. One fitted sequence controls both the squared payoff at the first hit $\tau$ and the weighted length of later reports~\eqref{crit:II:3}, \eqref{crit:III:3}. Let $M_\tau$ be the change in conditional mean from the common predictor to the one at the hit. The weights $\widehat q_j$ equal $v_j$ at interior levels and posterior means at endpoints. Keep the sign of every update until the segment ends.
\[
 \sum_{j=\tau}^e(\widehat q_j-\widehat q_{j-1})^\top M_\tau
       =(\widehat q_e-\widehat q_{\tau-1})^\top M_\tau.
\]
Multiply by the change across the segment in the conditional expectation of the predicted witness payoff, and integrate (Lemma~\ref{lem:core-stop}). This change and $M_\tau$ are known at the endpoint, so $\widehat q_e$ can be replaced by $q$. This leaves just $(q-\widehat q_{\tau-1})^\top M_\tau$ in~\eqref{crit:VI:2}. We also merge repeated endpoints in the other sum before squaring (\S\ref{crit:VI-s3}). Lemma~\ref{lem:core-chain} bounds the information in all later prefixes relative to the first hit without paying again for its index. Each segment endpoint costs $O(A_*)$. Comparing later prefixes to the first hit once per stage adds $O(\eta nG/\rho)$ by~\eqref{crit:V:9} and~\eqref{crit:VI:5}. In~\eqref{crit:VI:9} the sum is
\[
 O(A_*/\eta)+O(\eta nG/\rho)=O(\rho^{-1/2}A_*) .
\]
\paragraph{How much slack is there?}
Section~\ref{crit:VI-s5} transfers this estimate to $P$. A second moment $O(\rho^{-\alpha}A_*)$ for $r_\ell$ leaves the factor $\rho^{15/32-\alpha/2}$ in Section~\ref{sec:window-idea}. Any $\alpha<15/16$ suffices. The paper uses $1/2$ and the formal comparison permits $3/4$ (\S\ref{sec:formal-critical}).

\begin{corelemma}[Covering unread columns]\label{lem:core-cover}
For fixed $\lambda,d>0$, $s=\lambda/\sqrt G$ and $\delta=n^{-d}$, on either input class,
\[
 \liminf_{n\to\infty}\frac{\QV^\delta}{nG^{3/2}}\ge\frac{\min\{1,d\}}{4\lambda}.
\]
\end{corelemma}
\noindent\label{sec:test-tight}Allowing the changed columns of Section~\ref{sec:window-proof} to cross block boundaries gives this improvement. For the worst finite family, the minimum cap in Lemma~\ref{lem:core-test} is at least $(1/4-o(1))nG/a$. Section~\ref{crit:cover-proof} proves both statements.

\paragraph{Arbitrary Borel laws.}
Round observed coordinates down to a grid of mesh $2/\lceil8/a\rceil$ starting at $-1$. Positive means stay above $a/2$ and negative witnesses survive. On this finite alphabet take finite total variation nets of radius $n^{-b-6}$ within each promise class at margin $a/2$. Apply Lemma~\ref{lem:core-test} to their union at $a/2,b+1$, stopping on unlisted replies. Its cap is eventually below $n^2$. On first use of each sample, couple it maximally and independently to a draw from a fixed net law in the same class within that radius. With a common tape, transcripts agree unless a pair differs. Error is at most $n^{-b-1}+n^2n^{-b-6}\le n^{-b}$.

\clearpage

\Needspace{13\baselineskip}
\section{A lower bound for the column player}\label{sec:edge}

We first prove the strategy lower bound in Theorem~\ref{thm:main}
at small tolerances. A single hidden bit determines each row's type.
The proof exploits the mass a column strategy puts on \emph{unread} entries.

Fix the transcript and the output $y$. Write $Q_i$ for the columns
read in row $i$. If the two possible means of the unread entries
differ by $8s$, the conditional expected payoffs differ by
$8s(1-y(Q_i))$. With high probability over our random matrix,
every successful strategy must keep all row payoffs in a prescribed
interval of width $4s$. At low cost many rows still admit
both means and have $y(Q_i)<1/2$. For each of these rows at least one
mean puts the expected payoff outside the interval.

\begin{theorem}\label{thm:edge}
For all sufficiently large $n$, uniformly over $0<s\le 1/200$, any
algorithm that returns a column strategy satisfying
$\max_i(Ay)_i\le\val(A)+s$ with probability at least $2/3$ on every binary
input has worst-input expected query cost
\[
 \Omega\!\left(\frac{n}{s^2}\log(1+D_s)\right),\qquad D_s=\min\left\{ns^2,s^{-2}\log n\right\}.
\]
The bound holds for any number of rounds.
\end{theorem}

\Needspace{8\baselineskip}
\subsection{How complementary rows constrain the payoff}
Write $t=ns^2$. We first treat $t\ge T_0$ for a sufficiently large
absolute constant $T_0$. All $o(1)$ bounds in this case are uniform
over $0<s\le1/200$ with $t\ge T_0$. Set
\[
 m=\lfloor n/4\rfloor,\quad p=1/2,\quad q=p+8s,\quad
 d=\lfloor 2^{-18}s^{-2}\log(1+D_s)\rfloor .
\]
\[
 k=2^{-16}s^{-2}
 \begin{cases}1 & s\le n^{-1/10},\\ \log n & s> n^{-1/10},\end{cases}
 \qquad \pi=k/m.
\]
In an $m\times n$ matrix $B$, mark each row independently with probability
$\pi$. Given the marks, draw the bits independently, with mean $q$
in marked rows and $p$ in unmarked rows. Stack $B$ and $1-B$, then
duplicate rows in any fixed order to obtain the $n\times n$ game $A$.
Querying either member of a pair at column $j$ reveals the same underlying
bit. Thus the number $C_B$ of distinct bits read in $B$ is at most the
query cost on $A$.

The parameter $k$ is the expected number of marked rows, and $d$ will
be the threshold for the number of reads in a row. We have $p+12s\le3/4$,
$k\to\infty$ uniformly, and $\pi<1/2$ for large $n$. When
$s\le n^{-1/10}$ we have $\log k\ge(\log n)/5-O(1)$ and $D_s\le n^{4/5}$.
When $s>n^{-1/10}$ we have $D_s\le2^{16}k$.

\begin{lemma}\label{lem:edge-value}
With probability $1-o(1)$, $p\le\val(A)\le p+s$, with equality
$\val(A)=p$ when $s\le n^{-1/10}$. Whenever the value lies in this
interval, every column strategy $y$ with $\max_i(Ay)_i\le\val(A)+s$ satisfies
\begin{equation}\label{eq:edge-fits}
  |(By)_i-p|\le 2s\qquad(1\le i\le m).
\end{equation}
\end{lemma}
\begin{proof}
The row player can guarantee $p$ by mixing any complementary pair equally.
If $\val(A)\le p+s$, a successful $y$ holds both $(By)_i$ and $1-(By)_i$
to at most $p+2s$, giving \eqref{eq:edge-fits}.

For the upper bound on the value, let $h$ count the marked rows.
Its mean is $k$ and its variance is at most $k$, so
$\Pr(h>2k)\le1/k=o(1)$. Fix any mark set with $h\le2k$.

\paragraph{Exact balance for $s\le n^{-1/10}$.}
A column mixture pays $p$ on every row exactly when the convex hull
of the columns of $B$ centered at $p$ contains the origin. First
estimate the probability that the hull misses the origin under the law
in which all bits are fair. Reveal each centered column up to sign.
Relative to fixed representatives, the signs are independent and uniform.
If the hull misses the origin, strict separation gives a linear functional
whose signs on the representatives agree with all the sampled signs.

There are at most $\sum_{j=0}^m\binom nj$ such strict sign patterns.
Indeed, each representative defines a hyperplane in the space of linear
functionals. Adding the last hyperplane splits at most as many regions
as the earlier hyperplanes induce on it. Induction from dimension zero
or zero hyperplanes gives the bound even in degenerate arrangements.
The probability of missing the origin is therefore at most
$2^{-n}\sum_{j=0}^m\binom nj\le \exp(-n/8)$.

Under the fair law the likelihood ratio of the marked model has second moment
\[
 (1+256s^2)^{nh}\le \exp(512\cdot 2^{-16} n).
\]
By Cauchy--Schwarz the probability of missing the origin remains
exponentially small under the marked model.

\paragraph{Approximate balance for $s>n^{-1/10}$.}
Here the extra factor $\log n$ in $k$ makes the preceding
second-moment argument too costly. To offset the bias, we weight each
column by a smoothly truncated likelihood ratio. Let $X$ denote one
column and $U$ the likelihood ratio of the fair law to its actual law.
Under the actual law,
\[
 \E U^2=(1+64s^2/[q(1-q)])^h\le V,\qquad
 V=(1+342s^2)^h\le n^{1/10}.
\]
Set $\lambda=s/(8V)$ and $w=U/(1+2\lambda U)$. For any row and either
sign, put $g=\pm(X_i-p)-s$. Then $|g|\le1$ and $\E[Ug]=-s$.
For $x\ge0$ and $z=xg/(1+2x)$, we have
$e^z\le1/(1-z)\le1+xg+4x^2$. The first inequality follows from
$1-z\le e^{-z}$ and the second by clearing the positive denominator.
Taking $x=\lambda U$ yields
\[
 \E\exp(\lambda w g)\le1-\lambda s+4\lambda^2V
                    \le\exp(-\lambda s/2).
\]
On any fixed block of $b$ columns, normalize the positive weights to
sum to one. For a fixed row and sign, the corresponding payoff exceeds
$p+s$ exactly when $\sum_j w_jg_j>0$ on this block. Independence and
Markov's inequality bound the probability by $\exp(-bs^2/(16V))$.
Taking a union bound over both signs and all rows gives
$2m\exp(-bs^2/(16V))$. For $b=n$ this is $o(1)$, proving the value
bound. We will also use the estimate for smaller blocks in
Section~\ref{sec:advice}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{How much probability can a small set of columns carry?}
To bound $y(Q_i)$ even when $Q_i$ depends on the observations,
we prove a statement for all small sets of columns at once.
We will use the following observation twice. A nonconstant weighted
sum of independent bits with means in $[1/2,3/4]$ lies strictly above
its mean with probability at least $1/24$, and strictly below it with
probability at least $1/24$. To see this, center the sum and call the
result $Z$. Each bit has variance at least $3/16$ and fourth centered
moment at most its variance, so expanding the fourth power gives
$\E Z^4\le 6(\E Z^2)^2$. By H\"older's inequality,
$\E|Z|\ge\sqrt{\E Z^2/6}$. The positive and negative parts of $Z$
each have expectation $\E|Z|/2$. Apply Cauchy--Schwarz to each part.

\begin{lemma}\label{lem:edge-spread}
With probability $1-o(1)$, every $y\in\Delta_n$ satisfying \eqref{eq:edge-fits}
obeys $y(S)<1/2$ whenever $|S|\le d$.
\end{lemma}
\begin{proof}
We can detect a violation by checking finitely many empirical distributions. Here we use $\eta=1/(576t^{1/4})$ and
$\ell=\lceil4608t^{1/4}/s^2\rceil$. Suppose $y$ satisfies
\eqref{eq:edge-fits} and $y(S)\ge1/2$ for some $|S|\le d$. Draw
$\ell$ independent columns from $y$, and let $y'$ be their empirical
distribution. Call row $i$ exceptional if $(By')_i>p+3s$.
By Chebyshev's inequality, the probability that $y'(S)<1/3$ is at most
$36/\ell\le1/4$, and the expected fraction of exceptional rows is at
most $1/(\ell s^2)\le\eta/8$. By Markov's inequality some $y'$ has
$y'(S)\ge1/3$ and fewer than $m\eta/2$ exceptional rows.

Now fix a candidate $y'$ before drawing $B$. Among sets of at most
$d$ columns carrying mass at least $1/3$, choose one using only $y'$.
For an unmarked row, temporarily raise the means on this set from $p$
to $p+12s$. The expected payoff becomes at least $p+4s$, so the row is
exceptional with probability at least $1/24$ under the modified law.
Under the original law the likelihood ratio has second moment at most
$(1+576s^2)^d$. By Cauchy--Schwarz the original probability of an
exception is at least
\[
 \frac{24^{-2}}{(1+576s^2)^d}\ge\eta,
 \qquad 576ds^2\le576\cdot2^{-18}\log(1+t)\le(\log t)/4 .
\]
In a marked row the mean is already $q>p+3s$, so the probability is
at least $1/24$. By row independence and a Chernoff bound, the
probability of fewer than $m\eta/2$ exceptional rows is at most
$\exp(-m\eta/8)$.

Counting ordered samples would cost $\ell\log n$ in the exponent,
too much when $t$ stays bounded. The empirical distribution depends
only on the multiset of samples. Since $\ell=\lceil4608nt^{-3/4}\rceil$,
the logarithm of the number $\binom{n+\ell-1}{\ell}$ of multisets is
$O(nt^{-3/4}\log t)$. Its ratio to $m\eta$ is $O(t^{-1/2}\log t)$,
at most $1/16$ for all $t\ge T_0$ if we choose $T_0$ large enough.
As $t\le n$, the union bound is at most $\exp(-m\eta/16)\le1/n$
for large $n$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{What an adaptive query record reveals about the marks}
\begin{proof}[Proof of Theorem~\ref{thm:edge}]
Fix the private tape and expose the answers in each batch in a fixed
order. Every attainable history restricts exactly the bits it reveals.
Indeed, any completion of those bits induces the same queries and
stopping decisions up to that point. The posterior thus factors over
rows, and given a row's type its unread bits retain their independent
law. Write $Q_i$ for the positions read in row $i$ of $B$ and
$\rho_i$ for the posterior probability that the row is marked.

\paragraph{Many rows still admit both types.}
Set $b=1+342s^2$ and $u=k^{3/4}/m$. Our goal is to find many rows with
at most $d$ reads and posterior in $[u,1/2]$. This lower endpoint
suffices because $mu=k^{3/4}\to\infty$.

If a fresh read changes a posterior from $\rho$ to $\rho'$, then
\[
 \E[\rho']=\rho,\qquad
 \E[1/\rho']=\frac{1+(1-\rho)^2(q-p)^2/[q(1-q)]}{\rho}
 \le b/\rho ,
\]
where both expectations condition on the current history.
Indeed, if an outcome has predictive probability $f$ and probability
$g$ given a mark, Bayes' rule gives $\rho'=\rho g/f$. Summing
$f^2/(\rho g)$ over the two outcomes gives the second identity.
For the potential
\[
 H_i=2\rho_i+\ind_{\{|Q_i|\le d\}}\,u b^{d-|Q_i|}/\rho_i
\]
the first term detects a large posterior. The second detects a small
posterior while the row has at most $d$ reads. Its factor
$b^{d-|Q_i|}$ compensates for the possible growth of $1/\rho_i$ at
each fresh read. After read $d+1$ this term vanishes. Repeated reads
and reads in other rows leave $H_i$ unchanged, so its conditional
expectation never increases.

The binary input space is finite, hence the stopping time is bounded
on this tape. Iterating to termination gives
\[
 \E H_i\le2\pi+k^{-1/4}b^d\le2\pi+k^{-1/8}
\]
since $\log(1+D_s)\le5\log k$ for large $n$. By Markov's inequality
the probability of $\sum_i H_i\ge m/4$ is at most
$8\pi+4k^{-1/8}\le1/100+o(1)$. Here we use $t\ge T_0$ when
$s\le n^{-1/10}$ and $\pi=o(1)$ otherwise.

Outside this event, if $C_B\le md/4$, then
$\sum_i(H_i+|Q_i|/d)<m/2$. At least $m/2$ rows have summand below
one. Each has $|Q_i|\le d$ and $u\le\rho_i\le1/2$.

\paragraph{The cost of meeting all the constraints.}
The terminal transcript fixes $y$. Suppose $y(S)<1/2$ for every
$|S|\le d$. In each of the rows just identified, the two possible
types give conditional means of $(By)_i$ that differ by
$(q-p)(1-y(Q_i))>4s$. At least one mean lies outside $[p-2s,p+2s]$.
That type has posterior probability at least $u$. Given this type,
the unread contribution is nonconstant, so the two-sided estimate
above gives probability at least $1/24$ of violating \eqref{eq:edge-fits}.
By conditional independence the probability of meeting all the
constraints is at most $(1-u/24)^{m/2}\le\exp(-mu/48)=o(1)$.

We conditioned only on the tape and transcript. This distinction matters.
The mass condition can be checked on $y$ alone, whereas conditioning
on the conclusion of Lemma~\ref{lem:edge-spread} could couple the rows. If $y(S)\ge1/2$ for some $|S|\le d$, then \eqref{eq:edge-fits} can hold
only on the exceptional event of Lemma~\ref{lem:edge-spread}. Thus
for every fixed tape and every output rule,
\[
 \Pr\bigl(\text{all rows fit},\ C_B\le md/4\bigr)\le1/100+o(1).
\]
Here a fit means that \eqref{eq:edge-fits} holds. By Lemma~\ref{lem:edge-value}, success implies that all rows fit
except on an event of probability $o(1)$. Averaging over tapes and
using the per-input success guarantee gives
$\Pr(C_B>md/4)\ge2/3-1/100-o(1)>1/2$. Some input therefore costs
at least $md/8$ in expectation.

For $t\ge T_0$ we have $D_s\ge T_0$ for large $n$, so the floor in $d$
loses at most a factor of two for sufficiently large $T_0$. For
$t<T_0$, any successful algorithm also works at the larger tolerance
$s'=\sqrt{T_0/n}\le n^{-1/10}$. The bound there is $\Omega(n^2)$,
which suffices since $\log(1+D_s)\le\log(1+t)\le t$.
\end{proof}

\subsection{When the value and an optimal row strategy are public}\label{sec:advice}

Ben Daniel~\cite[Theorems B.1 and B.4]{BD} studies adaptive tournament queries and input-independent candidate strategies. Here the learner is given an optimal strategy for one player and all of the rows it uses.

Could the exact value reveal the hidden row types? We make the value
and one optimal row strategy independent of those types.

This section proves the constant-confidence bound on one fixed family. Section~\ref{sec:public-confidence} uses a hidden row to extend it to every confidence level.

\paragraph{The public promise.}
Fix $0<s_0<1/2$ and let $K=2H$ be the least positive even integer
with $1/K+s_0<1/2$. For $n\ge K$, partition the columns into $K$
public classes by their indices modulo $K$. We promise that the first
$K$ rows are the class indicators and that $\val(A)=1/K$.
Their uniform mixture pays $1/K$ against every column. The value
promise makes this mixture optimal.

Fix this family of binary games before choosing $s$. Uniformly for
$0<s\le s_0$, any algorithm that returns $y$ with
$\max_i(Ay)_i\le1/K+s$ with probability at least $2/3$ on each
promised game has worst-input expected cost $\Omega_{s_0}(nF(n,s))$.
To prove this, we place the same hidden matrix in every class.
Pooling the output across classes recovers a strategy for that
matrix, regardless of how the output splits its mass among classes.

\paragraph{Removing the slack in the value bound.}
Set $N=\lfloor n/(4K)\rfloor$. For $s\le1/(1600H)$, take the paired
rows of Section~\ref{sec:edge} before padding, at size $N$ and tolerance
\[
 a=\max\{8Hs,\sqrt{T_0/N}\}\le1/200.
\]
The last inequality holds for sufficiently large $n$. Lemma~\ref{lem:edge-value}
bounds the value by $1/2+a$ with high probability. To keep the public
value exactly $1/K$, we need a matrix $M$ that, with high probability,
admits a column mixture holding every row to $1/2$. We must also
recover a strategy satisfying \eqref{eq:edge-fits} at tolerance $a$
from any mixture that holds every row of $M$ to $1/2+a/8$.

We first choose sets of columns $G_1,\ldots,G_r$ and a slack $e$.
If $a\le N^{-1/10}$, set $r=1$, $G_1=\varnothing$ and $e=0$.
Otherwise take $e=a$, set $r=\lfloor1/(2a)\rfloor$ and partition the
columns as evenly as possible among the $r$ sets. Then $2a\le1/r\le3a$.
With probability $1-o(1)$ there is a mixture $z$ that holds each
paired row to $1/2+e$ and satisfies $z(G_g)\ge2e$ for every $g$.
For $e=0$ this is Lemma~\ref{lem:edge-value}. For $e=a$, apply the
block estimate in its proof to each group and mix the resulting
strategies equally, so $z(G_g)=1/r$. Each group has $\Omega(N^{9/10})$
columns. Given any mark set with $h\le2k$, the magnitude of the
exponent in the estimate is
$\Omega(N^{9/10}a^2/N^{1/10})=\Omega(N^{4/5}a^2)$, at least of order
$N^{3/5}$. A union bound over all rows and groups suffices.

A dummy column paying zero on all paired rows would remove the
slack but would also let the algorithm ignore the hidden entries.
To limit its mass, make two copies of the original columns, add one
common dummy and include a guard row for each copy and each group. This row pays one on
the dummy and on the columns of that copy outside the group, and zero
elsewhere. This completes $M$.

Put mass $2e/(1+2e)$ on the dummy and split the rest equally between
the two copies of $z$. Each paired row receives at most
$(1/2+e)/(1+2e)=1/2$. Since each guard omits a group of mass at
least $2e$ under $z$, it receives at most
$[2e+(1-2e)/2]/(1+2e)=1/2$.

\paragraph{Recovering a strategy on the paired rows.}
Suppose a mixture on $M$ holds all rows to $1/2+a/8$ and puts mass
$t$ on the dummy. In either copy, the fraction of its guards omitting
a given column of that copy is zero if $e=0$, and $1/r\le3a$ otherwise.
Averaging over all $2r$ guards gives
\[
 t+(1-t)(1-3a)/2\le1/2+a/8,\qquad t\le13a/4.
\]
Delete the dummy, merge the two copies and normalize. Since $a\le1/200$,
each paired row now receives at most
$(1/2+a/8)/(1-13a/4)\le1/2+2a$. Applying the same bound to its
complement gives the other inequality in \eqref{eq:edge-fits}.

\paragraph{Embedding the matrix in the public game.}
Place a copy of the columns of $M$ in each public class and pair the
classes. For each pair and each row of $M$, add a row that agrees with
this row of $M$ on both classes and is zero elsewhere. If some mixture holds
every row of $M$ to $1/2$, split it equally across the classes. Each added row receives at
most $(2/K)(1/2)=1/K$, and each indicator row receives exactly $1/K$.
This proves the promised value whenever the mixture exists.

Conversely, pool the probabilities of corresponding columns across all
classes in a successful output. For each row of $M$, sum its $H$ payoff
constraints in the public game. Each class enters the sum exactly once,
so the payoff against the pooled mixture is at most
$H(1/K+s)=1/2+Hs\le1/2+a/8$. We can therefore recover a strategy on
the paired rows without further queries. The construction fits because
$2N+1\le\lfloor n/K\rfloor$ and $K+H(2\lfloor N/4\rfloor+2r)\le n$
for large $n$.

\paragraph{Larger tolerances.}
For $1/(1600H)<s\le s_0$, use the lower bound construction of
Section~\ref{sec:stairs} at tolerance $s_0$ with $L=1$. Choose
$p,\varepsilon>0$ with $p+\varepsilon=1/K$. The remaining parameters
exist since $u=1/K+s_0<1/2$. Repeat the same $N\times N$ matrix
horizontally across all $K$ classes, using just $N$ additional rows.
With probability $1-o(1)$ the hidden matrix has value at most $1/K$.
Splitting a witnessing mixture equally across classes then establishes
the promise. Pooling a successful output across classes holds each
hidden row to $1/K+s\le u$, precisely the condition tested in that proof.

\paragraph{Applying the query bounds without conditioning on the promise.}
In both constructions, duplicate rows and columns to reach size $n$.
Duplicate columns within their classes to obtain the prescribed class
sizes, and merge their masses before decoding. Each address depends
on at most one bit of the hidden matrix.

Although the promise holds with probability $1-o(1)$, conditioning on
it could destroy independence across the underlying rows. Instead fix a private tape
and simulate the algorithm on the original input distribution. Stop
if the history has no promised completion, and in any case run no longer
than the maximum stopping time on the finite promised family for this tape.
Neither change affects a promised input.

For small tolerances take $C=md/16$ at $(N,a)$. Otherwise take
$C=Nd_2/16$ with $d_2$ from Section~\ref{sec:stairs} at $(N,s_0)$.
Stop before reading more than $C$ distinct underlying bits. On any
premature stop or invalid decoding return a fixed strategy. Record the
underlying bits read, even if the answer shown to the algorithm hides
their values. Each such transcript fixes precisely the recorded bits.
The two cutoffs lie below the respective limits $md/4$ and $Nd_2/4$.
For each fixed tape, the probability of satisfying \eqref{eq:edge-fits}
in the first construction is at most $1/100+o(1)$ by the end of the
proof of Theorem~\ref{thm:edge}. In the second, the
\hyperlink{stairs-transcript}{fixed-tape bound} in Section~\ref{sec:stairs}
gives probability $o(1)$ of holding every hidden row to $u$.
Both estimates apply to arbitrary output rules.

Let $Q$ bound the original expected cost on every promised input.
If the input satisfies the promise, the original algorithm succeeds and
its cost is at most $C$, then the simulation reaches its output and
the decoded strategy passes. By the success guarantee and Markov's
inequality, this joint event has probability at least
$(2/3)(1-o(1))-Q/C$. To upper-bound it, apply the fixed-tape estimate
and integrate only the indicator of this original event. This requires
no measurability assumption on the simulation outside the promised family. Comparing
the bounds gives $Q=\Omega(C)$.

Finally, $N=\Theta_{s_0}(n)$. When $a=8Hs$, rescaling $n$ and $s$ by
constant factors preserves the order of $F$, so $md=\Theta_{s_0}(nF(n,s))$.
When $a=\sqrt{T_0/N}$, we have $md=\Theta(N^2)$ and $F(n,s)\le n$.
For the larger tolerances, $d_2$ and $F(n,s)$ are both
$\Theta_{s_0}(\log\log n)$. Thus $C=\Omega_{s_0}(nF(n,s))$ throughout.

\Needspace{10\baselineskip}
\section{Controlling deviations as the action sets grow}\label{sec:engine}

We turn to the upper bounds. The algorithm saves queries by playing on small sets of actions and expanding them as needed. Suppose that halfway through play we find a row that would have paid much more against the columns played so far. We add the row. How much can the row player still gain by switching to it?

The time of admission depends on the previous plays. To handle this dependence we control the gain on \emph{every interval after admission}. Two features of the weight update make this possible. We carry the weights across stage boundaries and keep each weight at least one. Section~\ref{sec:screen} will control the gain accumulated before admission.

For $n^{-1/2}<s<1$ set
\[
 T=\lceil64/s\rceil,\quad W=T\log(2n),\quad b=\lceil W\rceil,\quad
 K=2048b,\quad \eta=\frac{1}{32T}.
\]
We play up to $T$ stages of $K$ steps each. A \emph{label} specifies a player and one of that player's actions. Each player starts with a nonempty set of at most $N$ retained labels. During a stage only the actions retained at its start are available. Admissions are permanent. After each stage a screening rule may add labels or stop. We record the stage even if the proposals would put either side over capacity, in which case we stop with a default output. The rule can use the retained sets, past plays and their payoffs, its own queries and an independent finite random tape. We count its queries and batches separately and assume a batch cap per stage. Appendix~\ref{sec:external} specifies what information is available to the rule.

\paragraph{What the gains certify.}
Write $(I_z,J_z)$ for the pair played at step $z$ of stage $t$, and $x_t,y_t$ for the empirical distributions of its rows and columns. Our benchmark $h_t=K^{-1}\sum_{z=1}^K A_{I_zJ_z}$ is the payoff averaged over the actual pairs. It may differ from $x_t^\top A y_t$. For each player, the gain from using a fixed action throughout the stage is
\[
 g_{it}=(Ay_t)_i-h_t\quad\text{for row } i,\qquad
 g_{jt}=h_t-(x_t^\top A)_j\quad\text{for column } j.
\]
These gains are defined even for actions whose payoffs we never read. For a full run put $\bar x=T^{-1}\sum_t x_t$ and define $\bar y,\bar h$ analogously. If $\sum_t g_{it}\le D_r$ for every row and $\sum_t g_{jt}\le D_c$ for every column, then
\[
 \bar h-\frac{D_c}{T}\le\min_j(\bar x^\top A)_j
 \le\val(A)\le\max_i(A\bar y)_i\le\bar h+\frac{D_r}{T}.
\]
The interval has width at most $(D_r+D_c)/T$. When $D_r,D_c=O(1)$, both the gap and the error of $\bar h$ are $O(1/T)$.

\begin{lemma}\label{lem:engine}
A single procedure, chosen before the screening rule, generates the
plays and their payoffs. Excluding screening, it uses $O(T)$ batches
and $O(NTK)+o(nT^2)$ queries on every path. For every screening
rule and every input, with probability $1-o(1)$ each completed stage
passes the certificate in the proof. On the same event the following
bounds hold for every completed prefix, including any stage that
triggers a stop or exceeds capacity.
\begin{enumerate}
\item For either side and every interval $[r,t]$, each label retained
at the start of stage $r$ satisfies
\[
                 \sum_{u=r}^t g_{iu}\le 1/8.
\]
\item Fix $1/10\le\alpha<1/2$, put $\nu=(1/2-\alpha)/2$ and suppose
$s\ge n^{-\alpha}$. Start with $\lceil n^{1-\nu}\rceil$ independent
uniform row--column pairs, merging duplicates on each side, and take
$N=\lfloor n/\log(2n)\rfloor$. Across both sides at most $n^{1-\nu}$
labels have gain sum above $1/4$ on \emph{some} interval.
The query cost excluding screening is $O(nT^2)$.
\end{enumerate}
The probability bounds are uniform in the indicated ranges for fixed
$\alpha$.
\end{lemma}

\begin{proof}
Fix an integer $J\ge1$ and round the payoffs down to $B=\lfloor JA\rfloor/J$ entrywise. Superscripts indicate which matrix defines a gain or benchmark. We use $J=K$ here and $J=T$ in Section~\ref{sec:screen}.

\paragraph{An interval bound from one update.}
Initialize all $2n$ weights to one. In an ideal step each player independently draws a retained action in proportion to its weight. For a played pair $(a,c)$ the step gains on $B$ are $G_i=B_{ic}-B_{ac}$ for a row and $G_j=B_{ac}-B_{aj}$ for a column. For each retained label update
\[
                   w_i\gets\max\{1,w_i(1+\eta G_i)\}.
\]
Leave all other weights unchanged. Write $w(t)$ for the weights after stage $t$. Since $\log(1+\eta G_i)\ge\eta G_i-2\eta^2$ and the floor can only increase the weight, summing over the $K$ steps gives
\[
 g^B_{it}\le D_i(t)-D_i(t-1),\qquad
 D_i(t)=\frac{32T}{K}\log w_i(t)+\frac{t}{16T}.
\]
This inequality holds for every label retained at the start of the stage, regardless of how the pairs were drawn.

Set $L(w)=n^{-4}\sum_i w_i$, summing over both sides. A stage passes its certificate if the pairs use retained actions, the reported $h_t^B$ is correct, the displayed inequalities hold, and the final weights are at least one with $L(w(t))<1$. At the end of each such stage all weights lie in $[1,n^4)$, so
\[
 0\le D_i(t)+t/K\le\frac{128T\log n+T}{K}+\frac1{16}\le\frac18 .
\]
In particular, if label $i$ is present at stage $r$, it remains present and
\[
 \sum_{u=r}^{t}g_{iu}
 \le\sum_{u=r}^{t}g^B_{iu}+(t-r+1)/J
 \le D_i(t)-D_i(r-1)+(t-r+1)/J.
\]
Indeed, both payoffs in each difference are rounded down by at most $1/J$. With $J=K$, use $D_i(r-1)\ge0$ and $t-r+1\le t$ to obtain part 1 on $A$. For any $J$, the same interval bound holds directly on $B$.

\paragraph{Keeping the weights small.}
In an ideal step, condition on the opposing action. Each player's expected payoff equals the weighted average payoff of that player's retained actions. Before applying the floor, the expected change in that player's total weight is therefore zero. The floor adds at most one per label. Track $L$ until it reaches or exceeds one, and set the tracked quantity to one from then on. Its conditional expected increase per step is at most $2n/n^4$. If we sampled directly from the evolving weights, each step could require a new batch of queries. We now show how to simulate a whole block of steps in two batches at a small additional cost in expected weight.

\paragraph{Two batches per block.}
Divide the stage into $2048$ blocks of $b$ steps. In a block starting at weights $w^0$, the logarithm of each weight changes by at most $G=5\eta b/4$ in absolute value, since $\eta\le1/16$. For each step independently propose $d=\lceil n^{1/5}\rceil$ pairs from the product distribution at $w^0$. At that step test them in order, using independent coins and the \emph{current} weights. Accept the first pair $(i,j)$ to pass, with test probability
\[
 \frac{w_iw_j}{w_i^0 w_j^0 e^{2G}}\in[e^{-4G},1].
\]
If none passes, play a fixed retained pair.

The first batch reads the rectangle spanned by all proposed and fallback rows and columns in the block. To test a candidate, we need its payoffs against the opposing actions played earlier in the block. All these entries lie in the rectangle, so we can perform the tests in sequence without further queries. The second batch reads every played row against all retained columns and every played column against all retained rows. This gives all paired payoffs and lets us update every retained weight exactly for the next block.

Fix the matrix. In the analysis, reveal each candidate list only at its step. This is legitimate because earlier decisions use only the part of the rectangle determined by the lists revealed so far. The proposal mass times the test probability is proportional to $w_iw_j$, so conditional on some test passing the chosen pair has the ideal law. For large $n$, $4G\le(3/16)\log n$, so the fallback probability is at most
\[
 (1-e^{-4G})^d\le\exp(-n^{1/80}).
\]
Since the tracked quantity lies in $[0,1]$, this probability bounds the additional expected increase per step. Charge $L(w(t))$ on a passing stage and one otherwise. This charge is bounded by the tracked quantity at the end of the stage, so its conditional expectation is at most $L(w(t-1))+3K/n^2$.

\paragraph{Adaptive choices and cost.}
Appendix~\ref{sec:external} implements each stage with a finite random tape at an additional expected charge of at most $1/n$. The bound holds for every starting state. Use fresh randomness at each stage, keep the charge at one after the first failure and freeze it when play stops. Iterating the conditional bound shows that the probability of any failed certificate is at most
\[
          2n/n^4+T(3K/n^2+1/n)=o(1).
\]
If the weights violate the bound, we finish that stage's screening and return a default output. We allow an extra batch of $K$ reads per stage to provide the original paired payoffs. Counting both kinds of batches gives $O(T)$ rounds and at most
\[
 T\bigl[2048\{b(d+2)\}^2+(2N+1)K+K\bigr]=O(NTK)+o(nT^2)
\]
reads. Indeed, the cost of the rectangles divided by $nT^2$ is $O(Tn^{-3/5}\log^2(2n))=o(1)$ since $T\le65\sqrt n$. The choice of $N$ in part 2 gives $O(nT^2)$.

\paragraph{How many labels can gain more than $1/4$ on some interval?}
Fix $A$. For each hypothetical prefix of played pairs, collect the labels whose cumulative gain on $A$ exceeds $1/4$ on at least one interval in the prefix. If the set has more than $H_0=n^{1-\nu}$ members, one side contains more than $H_0/2$, so a uniform pair hits the set with probability at least $H_0/(2n)$. There are at most $(T+1)n^{2TK}$ prefixes. The probability that the initial pairs miss even one such large set is at most
\[
 (T+1)\exp\!\left(2TK\log n-\lceil H_0\rceil H_0/(2n)\right)=o(1),
\]
since $TK\log n=O(n^{2\alpha}\log^2(2n))$ and $2\alpha<1-2\nu$. Thus the initial sample hits every large set simultaneously, even though the actual prefix depends on that sample. On the event in part 1, no initial label belongs to the set for the actual prefix. That set therefore has at most $H_0$ members. The initial draws fit the cap for large $n$.
\end{proof}

\paragraph{Retaining every action.}
With $N=n$ we may retain every action from the outset. Part 1 gives $D_r=D_c=1/8$, so $\bar x,\bar y,\bar h$ solve the joint task in $O(1/s)$ batches and $O(ns^{-2}\log(2n))$ queries. We use this for $n^{-1/2}<s<n^{-\alpha}$. For $s\le n^{-1/2}$ we can read the matrix in one batch and solve exactly. The same convention handles bounded dimensions after enlarging constants. Caching limits the query count to $n^2$ throughout.

\Needspace{10\baselineskip}
\section{Screening all actions on shared samples}\label{sec:screen}

Retaining every action makes each stage expensive. We now keep only
a small set and test all actions against the same random sample of
plays. Recall that $T=\lceil64/s\rceil$ and $W=T\log(2n)$.

\begin{theorem}\label{thm:screen}
Fix $0<\alpha<1/2$. For $n^{-\alpha}\le s<1$, the joint task can be
solved with $O_\alpha(n s^{-2}\log W)$ queries in $O(1/s)$ batches.
For $n^{-1/2}<s<n^{-\alpha}$ the corresponding bounds are
$O(nT^2\log(2n))$ and $O(T)$. The costs hold on every path, and on
each fixed input the success probability is $1-o(1)$.
\end{theorem}

Why does $\log W$ suffice where a union bound over the $2n$ actions would cost $\log n$? An unnecessary admission uses space, so we only need to bound the \emph{number} of false admissions. Missing even one action with a large gain can invalidate the answer. The key is that only a small set of actions can accumulate such gains. The set depends on play, and the algorithm never needs to identify it.

\begin{proof}
Retaining all actions as in Section~\ref{sec:engine} handles $n^{-1/2}<s<n^{-\alpha}$. For $n^{-\alpha}\le s<1$ let $\nu=(1/2-\alpha)/2$ and set
\[
 N=\lfloor n/\log(2n)\rfloor,\qquad
 H_*=\min\{W^8,n^{1-\nu}\},\qquad
 M=\lceil n/\log^2 n\rceil .
\]
Retain the first label on each side and $M$ independent uniform draws from all $2n$ labels, merging duplicates. Denote the resulting set by $U_0$. This uses no queries. Set $J=T$ directly in the construction of Section~\ref{sec:engine}, so $B=\lfloor TA\rfloor/T$. Play and screening use this same grid. We use the interval bound $1/8$ on $B$ and return to $A$ only at the output.

\paragraph{One list of samples for both players.}
After each stage, draw a list of $m=\lceil256T\log W\rceil$ positions independently and uniformly with replacement from its $K$ plays. For every row, average its payoffs against the columns at those positions and subtract the exact stage benchmark. For every column, subtract the average of its entries in the corresponding rows from the same benchmark. These estimates $\widehat g_i$ of the stage gains $g_i$ use one batch of at most $2nm$ reads.

Each label starts with a score $r_i=0$. At the end of the stage update
\[
                       r_i'=(r_i+\widehat g_i)_+.
\]
The first time $r_i'>1$, propose the label for admission starting next stage and freeze its score. Count the proposal even if the label is already retained. Check capacity after all proposals, including at the final stage. Let $P$ be the set of labels proposed so far.

To separate sampling error from actual gains, define two quantities used only in the analysis. Start $u_i,z_i$ at zero and update
\[
                  u_i'=(u_i+g_i)_+,\qquad z_i'=z_i+g_i.
\]
Freeze $u_i$ at the same time as $r_i$ and keep updating $z_i$. Until it freezes, $u_i$ is the largest gain on any suffix of the current prefix, including the empty suffix. Resetting negative sums to zero lets the screen detect a profitable interval even after a long stretch of losses. The quantity $z_i$ measures the gain over the entire prefix.

\paragraph{Few actions can have large gains.}
For each hypothetical prefix of played pairs, call a label exceptional if its gain exceeds $1/4$ on some interval of stages. As in Lemma~\ref{lem:engine}, the probability that the initial draws miss the exceptional set of any prefix with more than $H_*$ exceptional labels is at most
\[
 (T+1)\exp\!\left(2TK\log n-MH_* /(2n)\right)\le1/n
\]
for large $n$. Indeed, $TK\log n=O(W^2)$ and both $W^8/\log^2 n$ and $n^{1-\nu}/\log^2 n$ dominate $W^2$ since $1-\nu>2\alpha$. Call the complementary event coverage. On coverage, every prefix of successful stages has at most $H_*$ exceptional labels. Otherwise an initial label would violate the interval bound $1/8$ on $B$. In particular, the exceptional set contains every label with $u_i>1/4$, even if frozen, and every label with $z_i>1$.

\paragraph{Counting false admissions and ruling out missed gains.}
Set $\lambda=32\log W$ and $\gamma=\lambda^2/(8m)$. For a single label drop the subscript and define
\[
 U=e^{\lambda(r-u)},\qquad
 V=\ind_{\{z>2,\ r\le1\}}e^{\lambda(z-r-2)} .
\]
A large $U$ means that sampling may have caused an unnecessary admission. A large $V$ means that an action has gained substantially without being proposed. Condition on the input and the history up to the end of a successful stage, just before drawing the list. Each sampled payoff lies in $[0,1]$, so Hoeffding's lemma gives $\E e^{\pm\lambda(\widehat g-g)}\le e^\gamma$. We claim
\[
 \E U'\le e^\gamma(U+1),\qquad
 \E V'\le e^\gamma(V+\ind_{\{z>1\}}).
\]
For $U$, either the score resets to zero, giving $U'\le1$, or $r'-u'\le r-u+\widehat g-g$ before freezing. For $V'>0$ we must have $z>1$ because $g\le1$. Also $z'-r'\le z-r+g-\widehat g$. When $1<z\le2$, the old exponential factor is at most one because $r\ge0$. When $z>2$, it is already included in $V$ for any label still awaiting a proposal. After freezing, $U$ stays fixed and $V$ vanishes.

Every label incurs the extra term in the first bound. By coverage, at most $H_*$ labels incur it in the second bound on a prefix of successful stages. We therefore normalize the first sum by $n$ and the second by the much smaller $H_*$. At the end of stage $t$ put
\[
 \Phi_t=\frac{e^{-t\gamma}}{W^4}
 \left(\frac1n\sum_i U_i+
       \frac1{H_*}\sum_i V_i\right).
\]
Initially $\Phi_0=2/W^4$. Summing the conditional bounds cancels the factor $e^\gamma$ and gives expected increase at most $(2n/n+H_*/H_*)/W^4=3/W^4$. Only linearity of expectation is needed across labels, so the same list works for all of them.

For the analysis, freeze $\Phi$ at its initial value if coverage fails, and at its preceding value if a stage fails its certificate. Otherwise update it before checking for overflow, and freeze it as soon as it reaches one or play ends. The conditional bound applies whenever we update. Thus the probability of ever reaching one is at most $(2+3T)/W^4$. Adding the coverage and stage failure probabilities gives
\[
 \frac1n+\frac{2n}{n^4}+\frac2{W^4}
 +T\left(\frac{3K}{n^2}+\frac1n+\frac3{W^4}\right)=o(1).
\]
In particular, we have never conditioned a fresh sample on the success of future stages.

\paragraph{From the two sums to the output.}
Outside these bad events, $\Phi_t<1$ and $t\gamma\le(\log W)/2$. At every completed prefix we therefore have
\[
             \sum_i U_i<nW^5,\qquad
             \sum_i V_i<H_*W^5\le W^{13}.
\]
Each proposed label with $u_i\le1/4$ has $r_i>1$ and hence contributes more than $W^{24}$ to the first sum. There are at most $n/W^{19}\le n/W^2$ such labels and at most $H_*$ other proposals. Consequently $|U_0|+|P|\le M+2+n/W^2+H_*=o(N)$. This holds even at a putative first overflow, ruling it out.

If a label has $z_i>4$ before its first proposal, it contributes more than $W^{32}$ to the second sum. This contradicts $\sum_i V_i<W^{13}$. Thus each action gains at most four through the stage before its proposal, and at most one in the stage of the proposal. From the next stage on, the interval bound adds at most $1/8$. If the label is never proposed, the bound of four holds throughout.

For each action $i$ of either player we have proved $\sum_{t=1}^T g^B_{it}\le6$. Thus switching to any fixed action improves that player's average payoff by at most $6/T$. Output $\bar x,\bar y,\bar h^B$. On $B$ the gap is at most $12/T$ and the value error at most $6/T$. Rounding changes each expected payoff and the game value by at most $1/T$, so the respective bounds on $A$ are $14/T\le s$ and $7/T\le s/2$. More generally, with grid spacing $1/J\le s/4$ the bounds are $12/T+2/J\le s$ and $6/T+1/J\le s/2$.

The stages cost $O(nT^2)$ queries and the screen costs at most $2nmT=O(nT^2\log W)$. Both use $O(T)$ batches on every path.
\end{proof}

\paragraph{Screening a subset of actions.}
In the range $n^{-\alpha}\le s<1$, the same analysis allows another rule to add actions or stop after each screening batch. Let $\mathcal D$ be the labels to screen and start with any $S_0$ of size at most $2\lceil n^{1-\nu}\rceil$. Either set may be empty or depend on earlier observations. Form $U_0$ by augmenting $S_0$ with the first label on each side and the $M$ fresh draws above. We count the second rule's queries separately. Appendix~\ref{sec:external} gives the protocol and proof.

\begin{lemma}\label{lem:designated}
The distribution over stage plans can be fixed before the choice of $\mathcal D,S_0$ and the second rule. With the augmented initialization $U_0$, the
designated screen adds one batch per stage and at most
$257|\mathcal D|T^2\log W$ queries in total. For every such
second rule and every input, with probability $1-o(1)$ every completed
prefix has the following properties. Each designated label has total gain
less than $8$ on $A$. If $P$ is the set of distinct labels proposed by
this screen so far, including at overflow, then
\[
                    |U_0|+|P|\le32N/\log n=o(N).
\]
\end{lemma}

\Needspace{10\baselineskip}
\section{Two restricted games at high accuracy}\label{sec:critical}

At $s=\sqrt{\log n/n}$ the usual query bound $ns^{-2}\log n$ reaches
$n^2$. Can we still avoid reading most of the matrix? We show that
$O(n^2\log\log n/\log n)$ queries suffice for the joint task.
We read entire rows and columns and solve two games, each restricting
just one player to the observed actions. The difference between their values bounds the gap of the resulting strategies.

\begin{theorem}\label{thm:critical}
For every $n\ge 1$ and $0<s<1$, put $R_s=s^{-2}\log(1+ns^2)$.
On rational matrices with entries in $[0,1]$, an algorithm solves the
joint task with probability at least $3/4$ on each input. It uses
$O(nR_s)$ entry queries in $O(R_s)$ rounds on every path.
\end{theorem}

\paragraph{Two bounds on the value.}
Round the input $A_0$ down entrywise to $A=\lfloor JA_0\rfloor/J$
for a positive integer $J$. We do this as we read the entries.
Suppose we have read rows $I_1,\ldots,I_T$ and columns $J_1,\ldots,J_T$.
Restricting just the row player to these rows gives a lower bound
$v_R$ on $\val(A)$. Restricting just the column player to these
columns gives an upper bound $v_C$. By minimax,
\[
 v_R=\min_{y\in\Delta_n}\max_t A_{I_t\cdot}y,\qquad
 v_C=\max_{x\in\Delta_n}\min_t x^\top A_{\cdot J_t}.
\]
The dual solutions give a mixture of the observed rows that secures
$v_R$ against every column and a mixture of the observed columns that
holds every row to at most $v_C$. We add the weights of repeated actions.
Since $A\le A_0\le A+1/J$ entrywise, these strategies certify the interval
$[v_R-1/J,v_C+1/J]$ on the input. The symmetric enlargement keeps the
midpoint unchanged. When $v_C-v_R+2/J\le s$, the gap is at most $s$
and the midpoint estimates the value within $s/2$.

\paragraph{How to choose the rows and columns.}
In each round two learners independently draw a row and a column
given the past. They receive reward vectors from $A$ and $\mathbf1-A$,
respectively, so their conditional expected rewards sum to one. The row learner compares its play to the best \emph{minimum}
payoff of a fixed mixture against the observed columns, namely $v_C$.
The column learner's benchmark against the observed rows is $1-v_R$.
Their benchmarks sum to $1+v_C-v_R$. Their combined
expected shortfall per round is therefore $\E(v_C-v_R)$. This identity
lets us use the minimum payoff as a benchmark. Competing with this
weaker benchmark saves queries by replacing $\log n$ with
$\log(\mathrm e n/T)$ in the online bound.
Appendix~\ref{sec:batch} shows how to read several rows and columns
in one batch.

\Needspace{12\baselineskip}
\subsection{Competing with the best minimum payoff}
\begin{lemma}\label{lem:critical-online}
For $1\le T\le n$, there is a deterministic rule
$x_t=x_t(v_1,\ldots,v_{t-1})\in\Delta_n$ such that for every sequence
$v_1,\ldots,v_T\in[0,1]^n$,
\begin{equation}\label{eq:critical-online}
 \sum_{t=1}^T x_t^\top v_t
 \ \ge\ T\max_{x\in\Delta_n}\min_{1\le t\le T}x^\top v_t
      -1000\sqrt{T\log(\mathrm e n/T)} .
\end{equation}
We also bound the loss from resampling a vector when the comparator
is chosen in hindsight. This bound holds for any filtration on a
finite probability space. Let $v_t\in[0,1]^n$ be adapted to $\mathcal F_t$. Let $P_t$ be
any version of the conditional law given $\mathcal F_{t-1}$ supported
on the finite range of $v_t$. Suppose we choose a random distribution
$x\in\Delta_n$ and a level $w\in[0,1]$ in hindsight so that
$x^\top v_t\ge w$ for all $t$ on every path. Then
\begin{equation}\label{eq:kernel}
 \E\sum_t\int(w-x^\top v)_+\,dP_t(v)\le962\sqrt{T\log(\mathrm e n/T)} .
\end{equation}
Inside each integral we hold $x,w$ fixed at their values on that path.
Neither need be known before step $t$.
\end{lemma}
\begin{proof}
Write $L=\log(\mathrm e n/T)$ and $H=\sqrt{L/T}$. If $H\ge1$, both
bounds follow from the unit range of the rewards. Assume $H<1$.

\paragraph{From online play to a fresh draw.}
First restrict the entries to multiples of $1/T$. Consider a finite
game in which the learner specifies a pure action at every vector
prefix and the adversary chooses a sequence. The payoff is the
learner's total reward minus $T$ times the best minimum payoff.
By minimax it suffices, for each distribution on sequences, to find a
response with expected payoff at least $-962\sqrt{TL}$. Minimax then
gives a single mixture of pure rules that works on every sequence.
Averaging their actions at each prefix gives deterministic distributions
$x_t$ with the same rewards in expectation, since only the vectors
determine which prefixes occur.

Fix a distribution on sequences. Let $P_t$ be the law of $v_t$ given
the preceding vectors and put $\mu_t=\int v\,dP_t(v)$. On each sequence
choose a maximizer $x$ in \eqref{eq:critical-online} with fixed tie
breaking, and put $w=\min_t x^\top v_t$. Respond at each prefix with
the posterior mean $x_t=\E[x\mid v_1,\ldots,v_{t-1}]$. Sampling an
action in advance at every prefix realizes this response as a mixture
of pure rules. By conditioning twice,
$\E[x_t^\top v_t]=\E[x_t^\top\mu_t]=\E[x^\top\mu_t]$.
On each path,
\begin{equation}\label{eq:critical-deficit}
 Tw-\sum_t x^\top\mu_t
 \ \le\ \sum_t\int (w-x^\top v)_+\,dP_t(v).
\end{equation}
Thus \eqref{eq:kernel} suffices. The mixture $x$ earns at least $w$
on every observed vector, yet its payoff can fall below $w$ on a
fresh draw from $P_t$. How large can the total expected deficit be? We first bound the discrepancy for a finite family of
pairs simultaneously. We can then approximate $x,w$ after seeing the
whole path.

\paragraph{Counting shortfalls at one scale.}
We now allow the general filtration and real vectors of the lemma.
On each positive-probability atom of the past, $P_t$ is the law of
$v_t$ under the normalized restriction to that atom. Choices on null
atoms do not affect the expectation.

For each integer $j\ge0$ with $h_j=2^jH\le1$, write $h=h_j$ and
$r=\lceil8(j+1)/h^2\rceil$. Consider all empirical distributions $y$
of $r$ actions and all multiples $z$ of $h/8$ in $[0,1]$.
For each fixed pair let
\[
 I_t=\ind\{y^\top v_t<z-h/2\},\qquad
 p_t=P_t\{v:y^\top v<z-h/2\}.
\]
We compare the observed count $\sum_t I_t$ with $\sum_t p_t$.
For $a=1-\exp(-1)$,
$\E[\exp(a p_t-I_t)\mid\mathcal F_{t-1}]
=\exp(a p_t)(1-a p_t)\le1$.
Let $D_j$ be the maximum of $a\sum_t p_t-\sum_t I_t$ over the pairs.
Iterating the conditional bound gives
$\E\exp(a\sum_t p_t-\sum_t I_t)\le1$ for each pair.
Hence $\E\exp(D_j)$ is at most the number of
pairs. Only the multiplicities of the actions determine $y$, so
Jensen's inequality gives
\begin{equation}\label{eq:critical-count}
 \E D_j\le\log\!\left(\binom{n+r-1}{r}\frac9h\right)
 \le 40(j+1)^2 L/h^2 .
\end{equation}
Counting multisets here gives the dependence on $n/T$.
Their log count is at most $r\log(\mathrm e(1+n/r))$, with
$r\le9(j+1)/h^2$. Since $nh^2=(n/T)L4^j$,
$\log(\mathrm e(1+n/r))\le\log(\mathrm e(1+nh^2))\le4(j+1)L$.
Also $\log(9/h)\le3/h^2$.

Fix the path and any feasible $x,w$. Round $w$ down to a grid point
$z$ and form $y$ by drawing $r$ actions independently from $x$.
This sampling is only for the proof. On the observed vectors,
$x^\top v_t\ge w$, so Hoeffding's inequality gives
$\E_y I_t\le\exp(-rh^2/2)$. On any vector with $x^\top v\le w-h$,
the mean of $y^\top v$ lies at least $3h/8$ below $z-h/2$, giving
\[
 \Pr_y\{y^\top v<z-h/2\}\ge 1-\exp(-rh^2/4).
\]
Average $a\sum_t p_t\le D_j+\sum_t I_t$ over $y$. Since
$rh^2\ge8(j+1)$ and $a(1-\exp(-2))>1/2$, we obtain
\begin{equation}\label{eq:critical-tail}
 \sum_t P_t\{v:x^\top v\le w-h_j\}
 \le 2D_j+2T\exp(-4(j+1)).
\end{equation}
The same $D_j$ works for every rounded pair, even when $x,w$ depend
on future observations.

\paragraph{Summing over scales.}
For $u\in[0,1]$ we have
$u\le H+\sum_j h_j\ind\{u\ge h_j\}$. Apply this to
$u=(w-x^\top v)_+$ and integrate. By \eqref{eq:critical-tail} and
\eqref{eq:critical-count}, the left side of \eqref{eq:kernel} is at most
\[
 TH+80\frac{L}{H}\sum_{j\ge0}(j+1)^2 2^{-j}
    +2TH\sum_{j\ge0}2^j\exp(-4(j+1))\le 962TH .
\]
Here $L/H=TH$ and the first series sums to $12$. This proves
\eqref{eq:kernel}. For the filtration generated by the vectors,
taking expectations in \eqref{eq:critical-deficit} now proves the
required bound for the response to each distribution on grid sequences.

\paragraph{Computing the rule with rational probabilities.}
We can implement the minimax rule by a linear program.
For each time $t$ and each of the $M=(T+1)^{nT}$ grid sequences $V$,
introduce a distribution $p_{t,V}$. Require $p_{t,V}=p_{t,W}$
when $V,W$ agree before $t$. For each $V$ impose
\[
 \sum_t p_{t,V}^{\top}v_t\ \ge\
 T\max_{x\in\Delta_n}\min_t x^\top v_t-b .
\]
At fixed $b$ there are $nTM$ scalar variables and $O(nTM^2)$ linear
constraints, including the simplex conditions. The grid bound implies
feasibility at $b=963\sqrt{TL}$. To avoid evaluating the logarithm,
minimize $b$ over $[-T,T]$ instead. The upper endpoint is always
feasible. Each benchmark is the value of a rational linear program
in $n+1$ variables, so the master program has rational data and a
rational optimal vertex. Listing the $nTM$ variables alone takes exponential space. Thus the explicit table here gives no polynomial running time guarantee. This count leaves open other ways to attain the same query bound.

For arbitrary vectors, round each entry down to a multiple of $1/T$
before looking up the next action. Actual rewards dominate rounded
rewards, and rounding decreases the benchmark by at most $1/T$.
The total loss is at most $963\sqrt{TL}+1\le964\sqrt{TL}$, proving
\eqref{eq:critical-online}.
\end{proof}

\Needspace{8\baselineskip}
\subsection{One row and one column per round}\label{sec:one-step}
\begin{proof}[Proof of Theorem~\ref{thm:critical}]
Set $T=\lceil10^{11}R_s\rceil$. Concavity of the logarithm gives
$R_s\ge\log(1+n)\ge1/2$, so $T\le(10^{11}+2)R_s$.
If $T\ge n$, read all $n^2$ entries in one batch and solve the game
exactly.

Suppose $T<n$. Choose an integer $J>4/s$ for rounding the input.
Run one copy of Lemma~\ref{lem:critical-online} for each player.
At round $t$ the two learners choose $x_t,y_t$, each from its own
past reward vectors. Conditional on the past, draw $I_t\sim x_t$
and $J_t\sim y_t$ independently. Read row $I_t$ and column $J_t$
in one batch. The learners receive, respectively,
\[
 v_t^{\rm r}=A_{\cdot J_t},\qquad
 v_t^{\rm c}=\mathbf1-A_{I_t\cdot}^{\top}.
\]
Only the learners' table lookups use the $1/T$ grid.
We retain the rows and columns on the $1/J$ grid both for the analysis
and for solving the two restricted games. The rational tables are
finite, so a finite private tape can store independent draws for both
players at every prefix. Return the two dual strategies and the
midpoint of the certified interval.

Write $L=\log(\mathrm e n/T)$. On each path the benchmarks are $v_C$
and $1-v_R$. Adding the two instances of \eqref{eq:critical-online} gives
\[
 \sum_{t=1}^T \bigl(x_t^\top v_t^{\rm r}+y_t^\top v_t^{\rm c}\bigr)
 \ge T(1+v_C-v_R)-2000\sqrt{TL}.
\]
For a fixed input and conditional on the past, the two terms in each
summand have means $x_t^\top A y_t$ and $1-x_t^\top A y_t$.
The left side therefore has expectation $T$, and
\[
 0\le\E(v_C-v_R)\le2000\sqrt{L/T}.
\]
Put $x=ns^2$. We have $x>1$, since otherwise
$\log(1+x)\ge x/2$ would give $T\ge n$.
Hence $Ts^2\ge10^{11}\log(1+x)>1$, so $n/T\le x$ and
$L\le3\log(1+x)$. By Markov's inequality,
\[
 \Pr\{v_C-v_R>s/2\}
 \le4000\sqrt{L/(Ts^2)}\le4000\sqrt{3/10^{11}}<1/4 .
\]
On the complementary event the certified interval for the input has
width at most $s/2+2/J<s$, so both outputs meet their guarantees.
Caching limits the cost on every path to $\min\{n^2,2nT\}$ distinct
entries in at most $T$ batches.
\end{proof}

\Needspace{8\baselineskip}
\section{Proof of the separation and the uniform query bound}\label{sec:unify}
We can now prove Theorem~\ref{thm:main}. The two terms in the strategy bound $F(n,s)$ coincide at $s=(\log n/n)^{1/4}$. We switch from the restricted games to screening at the slightly smaller tolerance $n^{-1/4}$. This choice simplifies the batch analysis and costs at most a constant factor in queries.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Lower bounds for strategies.}
Every pair of gap at most $s$ satisfies $\max_i(Ay)_i\le v+s$, since
$\min_j(x^\top A)_j\le v$. Thus a lower bound for this column task
applies to both $\QS$ and $\QJ$. For $0<s\le s_0<1/2$,
Section~\ref{sec:advice} gives $\Omega_{s_0}(nF(n,s))$ even with the
public information. Its two constructions use the bounds for a fixed
random tape in Sections~\ref{sec:edge} and~\ref{sec:stairs}.
For fixed $1/2\le s<1$, Theorem~\ref{thm:stairs} gives
$\Omega_s(n\log^{(L+1)}n)$ with $L=\lfloor1/(1-s)\rfloor$.
Since $L$ is fixed, this is superlinear.

\paragraph{Bounding queries and batches together.}
Write $U=\log(1+ns^2)$ and $V=\log(1+s^{-2}\log n)$, so
$F(n,s)=s^{-2}\min\{U,V\}$. 
For $s\le n^{-1/4}$ we have $U\le V$ for large $n$. Theorem~\ref{thm:critical} alone gives the $O(ns^{-2}U)$ query bound.
To obtain the batch count as well, use Theorem~\ref{thm:batch} with
$\beta=1/4$. It keeps the query bound and uses $O(s^{-2/3}\log n)=O(1/s)$ batches,
since $s^{1/3}\log n\le n^{-1/12}\log n$.
For $s\ge n^{-1/4}$ we have
\[
 U\ge\tfrac12\log n,\qquad V\le\tfrac12\log n+\log\log n+O(1).
\]
Hence $\min\{U,V\}=\Theta(V)$. As $W=\lceil64/s\rceil\log(2n)$,
we have $V=\Theta(\log W)$. Theorem~\ref{thm:screen} with
$\alpha=1/4$ now gives both required caps. More generally, screening
suffices whenever $s\ge n^{-\alpha}$ for fixed $0<\alpha<1/2$,
as $U\ge(1-2\alpha)\log n$ and $V\le 2\alpha\log n+\log\log n+O(1)$.

\paragraph{The five regimes in Table~\ref{tab:regimes}.}
For fixed $0<s<1/2$ and for $s=1/\log n$, the screening bound applies with
$V=\Theta(\log\log n)$. At $s=n^{-\alpha}$ both logarithms have order
$\Theta_\alpha(\log n)$, and Theorem~\ref{thm:batch} with $\beta=\alpha$
gives the stated batch count. At $s=\sqrt{\log n/n}$, use $\beta=1/4$
and $U=\log(1+\log n)$. For fixed $C>0$ and $0<s\le C/\sqrt n$,
$U=\Theta_C(ns^2)$ and a single full read attains the quadratic bound.

\paragraph{Estimating the value.}
Proposition~\ref{prop:general} gives the upper bound. For $s>n^{-0.499}$,
Theorem~\ref{thm:vm} with exponent $0.499$ gives $\Omega(n/s^2)$.
For $s\le n^{-0.499}$, Appendix~\ref{app:forest} separates two binary
input laws in value. Appendix~\ref{app:kernel} bounds their transcript
distance for each adaptive policy. Section~\ref{sec:new-range} chooses
the dimensions to give $\Omega(\min\{n^2,n/s^2\})$.
The fixed split keeps all constants independent of $n$ and $s$.

In particular, for fixed $B>0$, $s\le 2B/\sqrt n$ and $0\le\delta\le1/3$, monotonicity and full inspection give $\QV^\delta=\Theta_B(n^2)$.
\end{proof}

\paragraph{When the ratio diverges.}
Fix $0<s_0<1/2$. For $0<s\le s_0$, divide the strategy and joint costs by the estimation cost to obtain
\[
 \frac{\QS}{\QV}\asymp_{s_0}\frac{\QJ}{\QV}
 \asymp_{s_0}\frac{\min\{U,V\}}{\min\{1,ns^2\}},
 \qquad U=\log(1+ns^2),\quad V=\log(1+s^{-2}\log n).
\]
Both ratios diverge exactly when $ns^2\to\infty$. In that case $U$ and $V$ both diverge. Otherwise $ns^2$ stays bounded along a subsequence, on which $U/\min\{1,ns^2\}$ also stays bounded.
For example, at $s=\exp(-\sqrt{\log n})$, the term $V$ is smaller and both ratios have order $\sqrt{\log n}$.

\Needspace{18\baselineskip}
\subsection{The largest possible separation}\label{sec:ratio-proof}\label{sec:ceiling}
\phantomsection\label{cor:maximum}
\paragraph{Corollary.}
On binary games and on rational games,
\[
 \sup_{0<s<1}\frac{\QS}{\QV}=\Theta(\log n),\qquad
 \sup_{0<s<1}\frac{\QJ}{\QV}=\Theta(\log n).
\]
Both ratios attain this order at $s=n^{-1/4}$.

\begin{proof}
By Theorems~\ref{thm:critical} and~\ref{thm:main}, writing $x=ns^2$, we have uniformly for $0<s<1$
\[
 \frac{\QS}{\QV}\le\frac{\QJ}{\QV}
 \le C\frac{\log(1+x)}{\min\{1,x\}}\le C(1+\log(1+n)).
\]
For $x\le1$ use $\log(1+x)\le x$. For $x>1$ use $x\le n$. At $s=n^{-1/4}$ Theorem~\ref{thm:main} gives $\QS=\Theta(n^{3/2}\log n)$ and $\QV=\Theta(n^{3/2})$.
\end{proof}

\Needspace{8\baselineskip}
\phantomsection\label{sec:ratio-band}
\paragraph{Which tolerances attain the maximum order?}
There are absolute constants $c,C>0$ with the following property.
For each fixed $0<\beta\le1/4$ and all sufficiently large $n$
depending on $\beta$, both input classes satisfy
\[
 n^{-1/2+\beta}\le s\le n^{-\beta}
 \quad\Longrightarrow\quad
 c\beta\log n\le \frac{Q_t}{\QV}\le C\log n
 \quad(t\in\{\mathrm{str},\mathrm{joint}\}).
\]
The interval is nonempty because $\beta\le1/4$. Throughout it,
$s\le1/4$ and $\log(1+\min\{ns^2,s^{-2}\log n\})\ge 2\beta\log n$.
Apply Theorem~\ref{thm:main} at $s_0=1/4$ to the numerator and
Proposition~\ref{prop:general} to the denominator. The upper bound
holds for every precision by the comparison above.

\paragraph{How confidence changes the ratio below $1/2$.}
For binary or unrestricted rational games, keep $U,V$ as above and write $L_\delta=\log(1/\delta)$, with $L_0=+\infty$. For $0<s\le s_0<1/2$ and $0\le\delta\le1/3$, Theorems~\ref{thm:zero} and~\ref{thm:jointconf} show how the two parameters interact. The strategy and joint costs at failure probability $\delta$ are each
\[
               \Theta_{s_0}\!\left(\frac n{s^2}\min\{U,V+L_\delta\}\right).
\]
At zero error all three tasks cost $\Theta_{s_0}(nU/s^2)$ in expectation.

For fixed $0<s<1/2$ both $\QS^\delta/\QV^\delta$ and $\QJ^\delta/\QV^\delta$ are bounded when $L_\delta=\Omega(\log\log n)$, and only then. At $\delta=1/\log n$ all three costs are $\Theta_s(n\log\log n)$, below the $\Theta_s(n\log n)$ needed at zero error. Section~\ref{sec:conf-value} gives the full curve for $s=n^{-a}$ with fixed $0<a<1/2$ (Theorem~\ref{thm:matching-general}). A characterization for arbitrary tolerance sequences remains open.

\Needspace{10\baselineskip}
\section{Precision and confidence}\label{sec:confidence}

We now vary the failure probability with the tolerance restricted to $0<s\le s_0<1/2$. The two input classes in this section are binary games and games with arbitrary rational payoffs in $[0,1]$. The constants below may depend on a fixed $s_0<1/2$. These estimates do not cover the transition as the tolerance approaches $1/2$.

At $s=n^{-1/4}$, finding strategies costs $\Theta(n^{3/2}\log n)$ queries both at failure probability $1/3$ and at zero error. The cost of estimation rises from $\Theta(n^{3/2})$ to $\Theta(n^{3/2}\log n)$. We first show how to verify a pair of strategies, then explain why making a scalar estimate equally reliable can cost less.

For task $\tau$, consider algorithms that halt on every run and fail with probability at most $\delta$ on each input. As in Section~\ref{sec:intro}, each algorithm pays the worst-input \emph{expected} number of distinct reads. We denote the infimum over these algorithms by $Q_\tau^\delta$ and allow any number of batches. Write
\[
 U=\log(1+ns^2),\qquad V=\log(1+s^{-2}\log n),\qquad
 L_\delta=\log(1/\delta)\ \ (\delta>0),\quad L_0=+\infty .
\]

\begin{extension}[Zero error]\label{thm:zero}
Fix $0<s_0<1/2$. On either input class, for all sufficiently large $n$,
uniformly over $0<s\le s_0$,
\[
 Q_\tau^0=\Theta_{s_0}\!\left(\frac n{s^2}U\right)
 \qquad(\tau\in\{\mathrm{val},\mathrm{str},\mathrm{joint}\}).
\]
A joint algorithm attains this expected cost bound and is correct on every tape.
\end{extension}

\begin{extension}[Precision and confidence]\label{thm:jointconf}
Fix $0<s_0<1/2$. On either input class, for all sufficiently large $n$,
uniformly over $0<s\le s_0$ and $0\le\delta\le1/3$,
\[
 Q_\tau^\delta=\Theta_{s_0}\!\left(\frac n{s^2}\min\{U,V+L_\delta\}\right)
 \qquad(\tau\in\{\mathrm{str},\mathrm{joint}\}).
\]
\end{extension}

If $ns^4\le\log n$, raising the success probability from $2/3$ to one changes the strategy cost by at most a constant factor. When $U>V$ and $\delta>0$, a single check of a candidate pair gives the confidence term in the upper bound. For the lower bound we change the bias of one hidden row and adjust its copies and complements accordingly.

\paragraph{The cost of verification.}
For $\delta>0$, the classical algorithm analyzed by van Apeldoorn and Gily\'en~\cite[Lemma~3]{vAG} uses $O(ns^{-2}\log(n/\delta))$ queries. At fixed $s$, allocating this budget to all actions introduces a $\log n$ term even for constant confidence. Our procedure first narrows each list to $\lceil n/\log n\rceil$ plausible best responses. Only the survivors need estimates accurate simultaneously with high probability. This gives the $\log\log n+L_\delta$ dependence at fixed $s$ until the certificate bound takes over. We also control the number of batches on every path at fixed $s$. The lower bound must account for the information revealed by exact queries even when $s$ varies with $n$.

\subsection{Upper bounds from certificates and verification}

\paragraph{A certificate for zero error.}
Run Theorem~\ref{thm:critical} on the rational input. A full read
solves the game exactly. Otherwise the observed rows and columns
determine the two restricted values in Section~\ref{sec:one-step}.
With its rounding parameter $J>4/s$, accept precisely when
\[
                         v_C-v_R+2/J\le s .
\]
On acceptance, the dual strategies certify the two ends of an interval of width at most $s$ containing the value. Return those strategies together with the midpoint.
The proof of Theorem~\ref{thm:critical} bounds the probability of
acceptance from below by $3/4$ on every input. Make at most
$\lceil\log_4 n\rceil$ independent attempts, stopping at the first
acceptance. If all attempts fail, read the full matrix. The expected
number of attempts is at most $4/3$. The probability of having to read
the full matrix at the end is at most $1/n$, so this step costs at
most $n^2/n=n$ in expectation. The \hyperref[sec:path-cap]{bound for a hard cap}
explains why one cannot simply exclude expensive runs. Each attempt costs $O(ns^{-2}U)$,
where $s^{-2}U\ge\log(1+n)$ by concavity. This proves the upper
bound of Theorem~\ref{thm:zero} and covers Theorem~\ref{thm:jointconf}
whenever $\delta=0$ or $U\le V$.

\Needspace{7\baselineskip}
\phantomsection\label{lem:verify}
\paragraph{Two-batch verification.}
For $n\ge3$, consider one or two lists of $n$ actions. For each action we can draw
independent payoff samples at one query each, with all requests in a
batch chosen in advance. In each list the payoffs lie in an interval
of length one. For $0<h\le1$ and $0<\rho\le1/3$, two batches suffice
to estimate the maximum mean in each list to error $h$ and to return
an action within $2h$ of that maximum. The guarantees hold simultaneously
with probability at least $1-\rho$, conditional on any prior history,
using fresh samples. A minimum is handled by negating payoffs.
The query cost on every path is
\[
               O\!\left(nh^{-2}(\log\log n+\log(1/\rho))\right).
\]

For each list, take $\lceil2h^{-2}\log(16\log n/\rho)\rceil$ samples
per action. Keep the $k=\lceil n/\log n\rceil$ largest empirical means,
breaking ties in a fixed order. By Hoeffding's inequality the probability
of error greater than $h/2$ for a fixed best action is at most
$\rho/(8\log n)$. The expected number of such errors among all actions
is at most $n\rho/(8\log n)$, so the probability of at least $k$ is
at most $\rho/8$. Outside these events the best action survives or
some survivor with error at most $h/2$ ranks ahead of it. Thus at least
one survivor has mean within $h$ of the optimum.

Take $\lceil2h^{-2}\log(16n/\rho)\rceil$ fresh samples per survivor.
With failure probability at most $\rho/8$, all second estimates have
error at most $h/2$. If the true maximum is $M$, the largest second
estimate lies in $[M-3h/2,M+h/2]$. Add $h/2$ to this estimate and
return its maximizing action, whose mean is at least $M-2h$.
A union bound covers both lists. Running them in parallel gives the
claimed cost since only $k$ actions per list reach the second batch.

\paragraph{A screened candidate.}
Suppose $\delta>0$ and $U>V$. Verifying a promising pair once can cost less than repeating the entire search. Here $s>n^{-1/4}$, so
$s/4\ge n^{-1/3}$ for all sufficiently large $n$. Run
Theorem~\ref{thm:screen} at tolerance $s/4$ with $\alpha=1/3$.
Here $T=\lceil256/s\rceil=O(n^{1/4})$, $W=T\log(2n)$ and
$K=2048\lceil W\rceil$. The cost is $O(ns^{-2}V)$ since $\log W=O(V)$.
To control the expected cost of rejection, we need a uniform bound on the probability that the pair has gap greater than $s/4$. The proof of Theorem~\ref{thm:screen} bounds this probability by
\[
 \frac1n+\frac2{n^3}+\frac2{W^4}
 +T\left(\frac{3K}{n^2}+\frac1n+\frac3{W^4}\right)
 =O(1/\log n).
\]
Indeed $TK/n^2=O(n^{-3/2}\log n)$ and $T/W^4\le(\log n)^{-4}$.
Use a fixed pair if the run produces no candidate.

\paragraph{When to accept.}
For the candidate $(x,y)$, verify $\max_i(Ay)_i$ and
$\min_j(x^\top A)_j$ by sampling the opposing mixture with replacement.
Set $h=s/8$ and $\rho=\min\{\delta,1/\log n\}$. If the estimated gap is at most $s/2$, return the pair and the midpoint of the two estimates. Otherwise run the zero-error algorithm with fresh randomness.

When both estimates are accurate, any accepted pair has true gap at most $3s/4$. The value lies between the true endpoints, so the midpoint error is at most $3s/8+h=s/2$. Thus only a verification error can cause failure. Conversely, accurate verification accepts every pair of gap at most $s/4$.

The rejection probability is therefore at most $O(1/\log n)+\rho$. Since $U=O(\log n)$, the fallback contributes only $O(ns^{-2})$ in expectation. Verification costs $O(ns^{-2}(\log\log n+L_\delta))$. Taking the smaller of this procedure's bound and the zero-error bound proves the upper bound in Theorem~\ref{thm:jointconf}. For fixed $s$, use the always-correct algorithm of Appendix~\ref{app:single-log} whenever zero error is required. Its expected cost is $O_s(n\log n)$, and the entire procedure uses $O_s(1)$ batches on every path.

\subsection{Fixed tolerances and the cost ratio}

Fix $0<s<1/2$. The confidence term dominates the $\log\log n$ term in the strategy cost when $L_\delta/\log\log n\to\infty$. We first prove the fixed-tolerance lower bounds, which will also cover variable tolerances bounded away from zero. On both input
classes, uniformly for $0\le\delta\le1/3$ and
$t\in\{\mathrm{str},\mathrm{joint}\}$,
\phantomsection\label{sec:confidence-ratio}
\[
 \frac{Q_t^\delta}{Q_{\mathrm{val}}^\delta}
 =\Theta_s\!\left(1+\frac{\log\log n}{1+L_\delta}\right).
\]
The fraction inside the parentheses is zero at $\delta=0$. The ratio
follows by dividing the bounds
\[
 \begin{aligned}
   Q_{\mathrm{val}}^\delta
   &=\Theta_s\!\left(n\min\{\log n,1+L_\delta\}\right),\\
   Q_t^\delta
   &=\Theta_s\!\left(n\min\{\log n,\log\log n+L_\delta\}\right).
 \end{aligned}
\]
Once $1+L_\delta\ge\log n$, both costs have order $n\log n$. For fixed $a>0$,
all three costs are $\Theta_{s,a}(n\log\log n)$ at $\delta=(\log n)^{-a}$
and $\Theta_{s,a}(n\log n)$ at $\delta=n^{-a}$. Both lower bounds allow full
adaptivity on binary inputs. The strategy and joint upper bounds use
$O_s(1)$ batches on every path.

\paragraph{Estimation.}
For $\delta>0$, take the median of $O(1+L_\delta)$ independent runs of
Proposition~\ref{prop:general}. The always-correct joint algorithm of
Appendix~\ref{app:single-log} gives the $O_s(n\log n)$ alternative, including
at $\delta=0$.

For the lower bound, we modify a single column while preserving its entries on a hidden subset of row types.
Take $m=\lfloor\log_2 n\rfloor$ row types and
$k=\lfloor(1-2s)m/4\rfloor\ge1$ for sufficiently large $n$.
For every $k$-subset of the $m$ types, include a column with zeros on that subset and ones elsewhere. Since $\binom{m}{k}\le n$, we can pad by duplicating rows
and columns. A uniform mixture over types secures $1-k/m>1/2+s$.

Choose one column uniformly. Of the $m-k$ types on which it pays one,
choose a uniformly random $k$-subset $S$. Set every entry of the column outside $S$ to zero. Make both choices independently of the tape. A different column
is zero exactly on $S$. Mixing it equally with the modified column holds
every row to $1/2$. The values differ by more than $s$, so no estimate lies within $s/2$ of both.

Write $Q$ for the original expected cost. By Markov's inequality,
with probability at least $1/2$ over tape and column, the run succeeds
and reads at most $6Q/n$ distinct entries in that column. If $6Q/n>k/2$, then $Q=\Omega_s(n\log n)$. Otherwise fix
such a tape and column. The probability of retaining all $r\le6Q/n$
distinct types observed to pay one there is
\[
 \prod_{j=0}^{r-1}\frac{k-j}{m-k-j}\ \ge\
 \left(\frac{k}{2m}\right)^{6Q/n}.
\]
On this event induction through stopping gives the same answers and
estimate, which fails on the modified input. Averaging yields
$\delta\ge\tfrac12(k/(2m))^{6Q/n}$. This excludes $\delta=0$ in this
branch and gives $Q=\Omega_s(nL_\delta)$ otherwise.

\paragraph{Strategy lower bound by changing one row.}
Put $p=(1-2s)/16$ and $d=\lfloor\log n/(2\log(1/p))\rfloor$.
Choose $\lfloor n/2\rfloor$ rows of mean at most $2p$ such that every
set of $d$ columns has ones in a common row. Independent
Bernoulli entries of mean $p$ suffice. Hoeffding's inequality controls
all row means, and the probability of missing any set is at most
$n^d\exp(-\lfloor n/2\rfloor p^d)=o(1)$. Set the remaining rows to zero.
Since $\min_j(x^\top A)_j\le2p$ by averaging, a successful $y$ assigns
mass at most $2p+s$ to any $d$ columns.

Replace any invalid strategy output by a fixed pair. Let $Q$ be the expected cost here. Choose a zero row $i$ uniformly,
independently of the tape. With probability at least $1/3$, the run
succeeds, $x_i\le p$ and at most $12Q/n$ entries of row $i$ are read.
Indeed, the last two conditions fail with probabilities at most $2/(np)$
and $1/6$ by averaging, also when $Q=0$. If $12Q/n>d$, then
$Q=\Omega_s(n\log n)$.

Otherwise replace row $i$ by independent Bernoulli entries of mean
$1-p$. Fix a tape and index in the preceding event. With probability at least $p^{12Q/n}$ all previously read entries in this row remain zero. On this event the run is unchanged by induction over batches. The unread
entries remain independent and carry $y$-mass at least $1-2p-s$. By Markov's inequality, with
conditional probability at least $1/2$, at most $2p$ of this mass falls
on zeros. The new row earns at least $1-4p-s$. The minimum column payoff
against $x$ is at most $2p+x_i\le3p$. Thus the gap is
at least $1-7p-s>s$. Averaging over the modified input and independent
tape gives $\delta\ge p^{12Q/n}/6$. Combining this inequality with
Theorem~\ref{thm:main} proves the strategy and joint lower bounds. In detail, $\delta\ge p^{12Q/n}/6$ gives $Q=\Omega_s(nL_\delta)$ for $L_\delta\ge2\log 6$ and excludes $\delta=0$ in this branch. The constant-confidence bound supplies the $n\log\log n$ term throughout.

\subsection{Zero error forces many reads in a single game}\label{sec:public-mass}

A zero-error algorithm must answer correctly on every completion of its transcript for almost every tape on binary inputs. We exhibit a single matrix on which this forces many reads. For the remaining lower bounds take $s\le1/200$ and $t=ns^2\ge T_0$
for a sufficiently large absolute constant $T_0$. Let $P$ be the law
of an $m\times n$ array $B$ of independent fair bits. As in
Section~\ref{sec:edge}, stack $B$ and $1-B$ and duplicate rows in a
fixed layout to obtain $A$. Put
\[
         m=\lfloor n/4\rfloor,\qquad
         d=\lfloor2^{-18}s^{-2}U\rfloor .
\]
Choose $T_0$ large enough that the quantity inside the floor defining
$d$ is at least two. The convex hull argument in the proof of
Lemma~\ref{lem:edge-value} gives
$P\{\val(A)\ne1/2\}\le 2^{-n}\sum_{j=0}^m\binom nj\le e^{-n/8}$.

\paragraph{A stronger bound on the mass of small sets.}
With probability $1-o(1)$ under $P$, uniformly in this range, every
$y\in\Delta_n$ satisfies
\[
 \max_i(Ay)_i\le1/2+2s
 \quad\Longrightarrow\quad
 y(S)<2/5\quad\text{for every }S\subseteq[n]\text{ with }|S|\le d .
\]
Here $d$ uses the full logarithm $U$, even when $V<U$.
We give the changes to the proof of Lemma~\ref{lem:edge-spread}.

Put $\eta=(576t^{1/4})^{-1}$ and $\ell=\lceil4608t^{1/4}/s^2\rceil$.
Given a violation by $y,S$, draw $\ell$ times independently from $y$ to
form $y'$. By Chebyshev's inequality the probability that $y'(S)<1/3$
is at most $225/\ell$. Call a row of $B$ exceptional if
$(By')_i>1/2+3s$. The expected number of exceptions is at most
$m/(\ell s^2)\le m\eta/8$. Thus some empirical $y'$ has $y'(S)\ge1/3$
and fewer than $m\eta/2$ exceptions, by Markov's inequality.

Conversely, for each empirical $y'$ with a set of size at most $d$
and mass at least $1/3$, fix such a set using $y'$ alone. In one row
raise the bit means on that set to $1/2+12s$. The new mean payoff is
at least $1/2+4s$. By the fourth-moment bound preceding
Lemma~\ref{lem:edge-spread}, the row is exceptional with probability
at least $1/24$ under this change. Cauchy--Schwarz applied to the
likelihood ratio gives an exception probability under $P$ of at least
\[
       24^{-2}(1+576s^2)^{-d}\ge\eta,
       \qquad 576ds^2\le576\cdot2^{-18}\log(1+t)\le(\log t)/4 .
\]
By row independence and Chernoff's bound, fewer than $m\eta/2$
exceptions have probability at most $e^{-m\eta/8}$. The logarithm of
the number of empirical mixtures is at most
$\log\binom{n+\ell-1}{\ell}=O(nt^{-3/4}\log t)\le m\eta/16$
on increasing $T_0$. The union bound is $e^{-m\eta/16}=o(1)$ since
$t\le n$. This proves the claim.

\begin{proof}[Lower bound for Theorem~\ref{thm:zero}]
Fix one $A$ of value $1/2$ satisfying the mass bound. For a zero-error
algorithm, almost every tape is correct on \emph{all} binary matrices
of this size, by a finite intersection. Fix such a tape and run it on
$A$. If a row $i$ was read only in columns $S$, set every unread
entry of that row to one. Change just this row of $A$, even if it has
copies. The resulting binary matrix $A'\ge A$ gives the same transcript
through stopping, by induction over batches.

\paragraph{Value.}
If $|S|\le d$, the common estimate forces $\val(A')\le1/2+s$.
An optimal column strategy $y'$ for $A'$ therefore satisfies
$\max_j(Ay')_j\le1/2+s$. Hence $y'(S)<2/5$, which implies
$(A'y')_i>3/5>1/2+s$, a contradiction. Every row requires more
than $d$ reads.

\paragraph{Strategies.}
If the run reads at most $nd/4$ entries, at most $n/4$ rows have more
than $d$ reads and fewer than $n/2$ have $x_i>2/n$. Choose a row
outside both sets. Success on $A$ gives $\max_j(Ay)_j\le1/2+s$,
so again $(A'y)_i>3/5$. But
\[
        \min_j(x^\top A')_j\le\min_j(x^\top A)_j+x_i\le1/2+2/n .
\]
The same pair fails on $A'$ for large $n$. Thus each task costs
$\Omega(nd)=\Omega(ns^{-2}U)$ in expectation on this fixed input.

For $t<T_0$ use monotonicity at $s'=\sqrt{T_0/n}\le\min\{s_0,1/200\}$
for large $n$. The resulting $\Omega(n^2)$ suffices since $U\le t$.
For $1/200<s\le s_0$, monotonicity and the fixed-tolerance lower
bounds at $s_0$ give $\Omega_{s_0}(n\log n)$, as required.
\end{proof}

\subsection{The price of confidence on a hidden row}\label{sec:public-tilt}

With positive failure probability the algorithm may err on some completions. We therefore compare two laws on the same binary matrices and quantify the information needed to tell them apart. The mass bound above will identify a set of transcripts of substantial probability on which changing one row's law shifts its conditional expected payoff.

\begin{proof}[Lower bound for Theorem~\ref{thm:jointconf}]
It suffices to prove the strategy bound on binary inputs. First take
$s\le1/200$ and $t\ge T_0$ as above. Under $P$ draw an independent
uniform index $I\in[m]$. Under a second law $P'$, again draw $I$ uniformly. Conditional on $I$, the bits are independent with mean
$1/2+8s$ in row $I$ of $B$ and $1/2$ elsewhere. Form $A$ by the same
layout under both laws. The algorithm does not observe $I$.
For fixed $I$ the full likelihood ratio has second moment
$(1+256s^2)^n$ under $P$. Hence
\[
 P'\{\val(A)\ne1/2\}\le e^{-n/16+128ns^2}\le e^{-n/20}.
\]
We work under the original laws throughout. Conditioning on the value or the mass bound could destroy independence of the unread bits.

\paragraph{Information in the observed bits.}
Fix an algorithm of worst-input expected cost $Q$. Replace any invalid
output by a fixed pair. Expose each batch in order and record only
first observations of bits of $B$, counting all copies and complements
of a bit together. Let $S_i$ be the set of columns thus observed in
row $i$ of $B$. For analysis let $H$ consist of $I$, the private tape
and the ordered list of revealed positions and bits. This record
determines the output.

For a fixed tape and index, replay shows that a reachable record fixes
exactly the bits listed. Every completion yields the same record.
Thus the unread bits retain their independent laws given $H$.
More explicitly, relative to the common law of the tape and index
times counting measure on lists, each record density is its reachability
indicator times the product of the probabilities of the listed bits.
The indicator is the same in both experiments and is measurable by
replay over finite histories. This description permits arbitrary tape
laws.

Pad the list after stopping with null steps up to $mn$. The next
position is determined before its bit is exposed. Only new bits of
row $I$ contribute to the log likelihood ratio. Taking conditional
expectations and using independence of $I$ and the run under $P$ gives
\[
 \KL(P_H\Vert P'_H)
 =-\tfrac12\log(1-256s^2)\,\E_P|S_I|
 \le 130s^2 Q/m .
\]
Indeed $\sum_i|S_i|$ never exceeds the number of distinct entries read
and $-\log(1-u)\le u/(1-u)$ for $0\le u<1$.

\paragraph{A test based on the record.}
If $Q>md/12$, the lower bound already holds with $U$. Otherwise
$P\{|S_I|>d\}\le1/12$. On success with $\val(A)=1/2$, the output
satisfies $\max_i(Ay)_i\le1/2+s$. The mass bound therefore gives
\[
 E=\{y(S_I)<2/5\},\qquad P_H(E)\ge2/3-1/12-o(1)\ge1/2 .
\]
Let $\mu_0,\mu_1$ be the conditional means of $(By)_I$ given $H$
under $P,P'$, respectively. On $E$,
$\mu_1-\mu_0=8s(1-y(S_I))>24s/5$. Define
\[
 D=E\cap\{\mu_0\ge1/2-s\},\qquad \xi=\delta+e^{-n/20}.
\]
Under either law the probability that $(By)_I$ falls outside
$[1/2-s,1/2+s]$ is at most $\xi$. Indeed, when the value is $1/2$,
either row $I$ or its complement witnesses failure in that event.

On $E\setminus D$, the fair completion is symmetric about
$\mu_0<1/2-s$, so the conditional probability of falling outside the
interval under $P$ is at least $1/2$. On $D$ we have $\mu_1>1/2+s$.
The unread mass exceeds $3/5$, so the sum is nonconstant and the
fourth-moment bound gives conditional probability at least $1/24$
of exceeding $\mu_1$ under $P'$. Consequently
\[
             P_H(D)\ge1/2-2\xi,\qquad P'_H(D)\le24\xi .
\]
For $\xi\le1/8$, apply the log-sum inequality to $D$ and its complement
and bound binary entropy by $\log 2$. This gives
\[
 \KL(P_H\Vert P'_H)\ge\tfrac14\log(1/(24\xi))-\log 2 .
\]
For $\xi>1/8$ the right side is negative, so the inequality still holds.

\paragraph{Combining the bounds.}
Since $\xi\le2\exp(-\min\{L_\delta,n/20\})$, in the branch $Q\le md/12$
we obtain
\[
       \min\{L_\delta,n/20\}
       \le 4\KL(P_H\Vert P'_H)+\log48+4\log2
       =O(1+s^2Q/n).
\]
Theorem~\ref{thm:main} also gives $s^2Q/n=\Omega_{s_0}(\min\{U,V\})$,
which absorbs the additive constant since $t\ge T_0$. Using $U\le n$
and
\[
 \min\{U,V+L_\delta\}\le\min\{U,V\}+\min\{U,L_\delta\}
\]
proves the claim in this branch as well. For $t<T_0$,
Theorem~\ref{thm:main} already gives $\Omega(n^2)$. For
$1/200<s\le s_0$, use the fixed-tolerance strategy bound at $s_0$
and monotonicity, since $s^{-2}=O(1)$, $U=\Theta(\log n)$ and
$V=\Theta(\log\log n)$ uniformly there.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The full confidence cost of the column strategy alone}\label{sec:public-confidence}

\phantomsection\label{cor:public-confidence}
\noindent{\bfseries\color{sea}Corollary P (Public value and optimal row strategy).}
Fix $0<s_0<1/2$. Use the binary family $\mathcal P_{n,s_0}$ of Section~\ref{sec:advice}, with
$K=2H$ the least positive even integer satisfying $1/K+s_0<1/2$.
The first $K$ rows indicate the column classes modulo $K$, and the value
is $1/K$. Their uniform mixture is a public optimal row strategy.
Let $Q_{\rm pub}^\delta$ be the infimum of the worst-input expected
number of distinct queries for returning $y\in\Delta_n$ with
$\max_i(Ay)_i\le1/K+s$ with probability at least $1-\delta$ on each
promised input. For all sufficiently large $n$, uniformly in $0<s\le s_0$
and $0\le\delta\le1/3$,
\[
 Q_{\rm pub}^\delta\asymp_{s_0}\frac n{s^2}\min\{U,V+L_\delta\}.
\]
The public information depends only on $n,s_0$. In particular, the entire
confidence cost persists even when the algorithm knows every entry on
the support of the given strategy.

\begin{proof}
Keep the column output of Theorem~\ref{thm:jointconf} for the upper bound.
For the lower bound let $Q$ bound the expected cost on each promised input.
By Theorem~\ref{thm:main} and Section~\ref{sec:advice},
\[
              s^2 Q/n=\Omega_{s_0}(\min\{U,V\}).
\]
We will force the additional term $\min\{U,L_\delta\}$.

\paragraph{Simulating outside the promise.}
After each batch, stop with a fixed legal output if no promised matrix
agrees with the replies so far. Also replace any invalid output by this
one. These changes preserve the guarantee. For each tape, an infinite
run would give nested nonempty subsets of the finite promised family.
A matrix in their intersection would realize that run, contradicting
termination. The check uses only the finite query history and is measurable. This
extension costs at most $n^2$ distinct reads on any input. We can now
use independent bits without conditioning their law on the promise.

Put $N=\lfloor n/(4K)\rfloor$. Give each class one column per label in
$[N]$ and fill it with duplicates. Pool the output by label into
$z\in\Delta_N$. In both constructions below pad the rows with copies of
the indicators. Each query reveals at most one new underlying bit, even
when a bit has many copies or complements.

\paragraph{Small tolerances.}
Let $a=Hs\le1/200$. For $Na^2<T_0$ the constant-confidence bound already
gives $\Omega_{s_0}(n^2)$, so assume $Na^2\ge T_0$ as in
Section~\ref{sec:public-mass}. Pair the classes. For a binary $m\times N$
array $B$, $m=\lfloor N/4\rfloor$, put two rows for each class pair and
each $i\in[m]$. On that pair use $B_i$ and $1-B_i$, and elsewhere use
zeros. This uses $K+2Hm\le n$ rows. If a mixture gives every row of $B$
exactly $1/2$, split it equally across classes to witness the promise.
Conversely, summing the $H$ constraints for each row and then for its
complement shows that success implies
\[
        B_i z,\ 1-B_i z\le H(1/K+s)=1/2+a\qquad(i\in[m]).
\]

Use the two laws of Section~\ref{sec:public-tilt} at $(N,a)$. Under $P$
all bits are independent and fair and $I$ is an independent uniform row.
Under $P'$ only row $I$ changes, to independent bits of mean $1/2+8a$.
The convex hull and likelihood-ratio estimates there bound the probability
of violating the promise by $e^{-N/8}$ and $e^{-N/16+128Na^2}\le e^{-N/20}$,
respectively. Thus under either law $|B_I z-1/2|>a$ has probability at most
$\xi=\delta+e^{-N/20}$.

Let $\mathcal H$ record $I$, the tape and the ordered first observations
of underlying bits. Write $S_i$ for the labels read in row $i$. Replaying
the simulation fixes exactly those bits. By the chain rule in
Section~\ref{sec:public-tilt}, with $Q'=Q+n^2e^{-N/8}$,
\[
 \KL(P_{\mathcal H}\Vert P'_{\mathcal H})
 =-\tfrac12\log(1-256a^2)\,\E_P|S_I|
 \le 130a^2 Q'/m .
\]
Put $d=\lfloor2^{-18}a^{-2}\log(1+Na^2)\rfloor$. If $Q'>md/12$,
we are done since $md\asymp_{s_0}nU/s^2$ and $Q'=Q+o(1)$.
Otherwise $P\{|S_I|>d\}\le1/12$. The simultaneous mass bound of
Section~\ref{sec:public-mass} gives $P(E)\ge2/3-1/12-o(1)\ge1/2$
for $E=\{z(S_I)<2/5\}$.

For clarity, on $E$ the two conditional means of $B_I z$ given $\mathcal H$
differ by $8a(1-z(S_I))>24a/5$. Let $D$ be the part of $E$ on which
the fair mean is at least $1/2-a$. Symmetry on $E\setminus D$ and the
fourth-moment bound on $D$ give $P(D)\ge1/2-2\xi$ and $P'(D)\le24\xi$,
as in Section~\ref{sec:public-tilt}. The same binary log-sum bound gives
\[
 \min\{L_\delta,N/20\}\le
 4\KL(P_{\mathcal H}\Vert P'_{\mathcal H})+\log48+4\log2
 =O_{s_0}(1+s^2 Q/n).
\]
Here $U\le N/20$ for large $n$, and the constant-confidence bound absorbs
the additive constant since $Na^2\ge T_0$.

\paragraph{Tolerances bounded away from zero.}
Suppose $1/(200H)<s\le s_0$. Set $u=1/K+s_0<1/2$, $p=1/(4K)$ and
$d=\lfloor\log N/(2\log(4K))\rfloor$. Repeat one $N\times N$ table
horizontally across the classes. Fix its first $\lfloor N/2\rfloor$
rows so that each has mean at most $1/(2K)$ and every $d$ labels are
all ones in some row. Independent Bernoulli$(p)$ bits suffice by Hoeffding's
inequality for the row means and the bound
$N^d\exp(-\lfloor N/2\rfloor p^d)=o(1)$ for a missed set.
The remaining $r=\lceil N/2\rceil$ rows are zero. Uniform mass on the
labels split equally across classes witnesses the promise. Success
forces $z(S)\le u$ for every $|S|\le d$.

Choose a row uniformly from the last $r$ rows independently of the tape.
By averaging, with probability at least $2/3-1/6=1/2$ the run succeeds
and reads at most $6Q/r$ labels in that row. This also holds when $Q=0$,
since then no labels are read almost surely.
If $6Q/r>d$, we have $\Omega_{s_0}(n\log n)$.
Otherwise replace the chosen row by independent Bernoulli$(q)$ bits
$X_j$ with fixed $u/(1-u)<q<1$, independently of the tape.
Except with probability $e^{-cN}$ for some $c=c(s_0)>0$, the uniform
mixture on its zero labels split equally across classes witnesses the
promise. Indeed, for each fixed row $b$ the sum
$\sum_j(b_j-1/K)\mathbf 1_{\{X_j=0\}}$ has mean at most $-N(1-q)/(2K)$.
Hoeffding's inequality and a union bound make all these sums strictly
negative, which also ensures that the zero set is nonempty.

Fix a tape and index in the successful low-cost event. With probability
at least $(1-q)^{6Q/r}$ all previously read labels in the row remain zero.
Then the run is unchanged and the unread bits are still independent.
The row's conditional mean payoff is at least $q(1-u)>u$.
Since payoffs are at most one, it exceeds $u$ with probability at least
$q(1-u)-u$. Averaging gives
\[
 \delta+e^{-cN}\ge\tfrac12\bigl(q(1-u)-u\bigr)(1-q)^{6Q/r}.
\]
Thus $\min\{L_\delta,cN\}=O_{s_0}(1+Q/n)$, including at $\delta=0$.
Here $s^{-2}=O_{s_0}(1)$ and the constant-confidence bound gives
$Q=\Omega_{s_0}(n\log\log n)$. In both ranges the claim follows from
$\min\{U,V+L_\delta\}\le\min\{U,V\}+\min\{U,L_\delta\}$.
\end{proof}

\subsection{How confidence affects the cost of estimation}\label{sec:conf-value}
For $0<s\le s_0<1/2$ and $0\le\delta\le1/3$, we can repeat a constant-confidence estimator and take the median, or use the zero-error algorithm of Theorem~\ref{thm:zero}. The better of these bounds is $O_{s_0}(ns^{-2}\min\{L_\delta,U\})$. It can exceed the optimum by a logarithmic factor.

\paragraph{When higher confidence preserves the query bound.}
The multiscale test of Theorem~\ref{thm:plateau} gives a third option. Combining the three yields
\[
 \QV^\delta=O_{s_0}\!\left(\frac n{s^2}
 \min\left\{U,L_\delta,1+\frac{\log n}{\log(\mathrm e/s)}+sL_\delta\right\}\right).
\]
For fixed $0<b<1/2$ and $0<\eta<1$, Theorem~\ref{thm:plateau} goes further. When $s\le n^{-b}$ the cost stays at $\Theta_{b,\eta}(\min\{n^2,n/s^2\})$ up to $L_\delta=s^{-2+\eta}$. For $s\le n^{-1/2}$ a full read suffices. For $n^{-1/2}<s\le n^{-b}$ the algorithm samples parts of a column at several scales. It pays for the entire column only when a preliminary test calls for it or when it selects an ordinary full-column observation.

Theorem~\ref{thm:confval-low} hides a single exceptional row. Repetition or certification attains the optimal order when $L_\delta\le s^2\log n$ or $L_\delta\ge U/s^2$, including zero error. Both proofs appear in Appendix~\ref{app:confidence-value}.

\paragraph{An exact criterion for separation.}
Suppose $L_\delta=\Theta(\log n)$. On either input class, for any sequence of tolerances in the stated range,
\[
 \frac{\QS^\delta}{\QV^\delta}\longrightarrow\infty
 \quad\Longleftrightarrow\quad s\longrightarrow0
       \quad\wedge\quad ns^2\longrightarrow\infty .
\]
The same holds with $\QJ^\delta$ in the numerator. Indeed, by Theorem~\ref{thm:jointconf} either numerator has order $nU/s^2$. If $ns^2$ stays bounded along a subsequence, even constant-confidence estimation has that order there. If $s$ stays bounded away from zero along a subsequence, all three terms in the lower bound of Theorem~\ref{thm:confval-low} are of order $\log n$ there. Conversely, if both limits on the right hold, then $1=o(U)$ and $\log n=O(U+\log(1/s))$. Hence $\log n/\log(\mathrm e/s)=o(U)$ and $sL_\delta=o(U)$.

For example, at $s=1/\sqrt{\log n}$ the two tasks at two confidence levels give four distinct orders. Writing $A\ll B$ for $A=o(B)$, we have
\[
 \QV^{1/3}\ll\QS^{1/3}\ll\QV^{1/n}\ll\QS^{1/n}\asymp\QV^0 .
\]
In units of $nG$, the four orders are $1$, $\log G$, $\sqrt G$ and $G$. Theorem~\ref{thm:window} determines the third. In particular, search at constant confidence costs strictly less than estimating the value at failure probability $1/n$.

\paragraph{The full curve at a power-law tolerance.}
Fix $0<a<1/2$ and take $s=n^{-a}$. Write $G=\log n$ and $P_*=s^2L_\delta$. Theorems~\ref{thm:mid-newlow} and~\ref{thm:matching-general} determine the cost of estimation from constant confidence to zero error. On either input class, uniformly over $0\le\delta\le1/3$,
\[
 \frac{s^2}{n}\QV^\delta \asymp_a
 \begin{cases}
  1 & P_*<1/(G\log G),\\
  \sqrt{GP_*\log(\mathrm eG/P_*)} & 1/(G\log G)\le P_*\le G,\\
  G & P_*>G.
 \end{cases}
\]
The two breakpoints have different meanings. Estimation costs $\Theta(n/s^2)$ exactly when $P_*=O(1/(G\log G))$. Its cost matches the zero-error order exactly when $P_*=\Omega(G)$. Appendix~\ref{sec:confidence-window} extends the latter criterion to any tolerance sequence with $\log(1+ns^2)\to\infty$, replacing $G$ by $\log(1+ns^2)$.

Let $L_\delta=n^c$ for fixed $c>0$ and measure costs in units of $n/s^2$. The strategy cost is $\Theta_a(G)$ throughout. Estimation costs $\Theta_a(1)$ when $c<2a$ and $\Theta_a(G)$ when $c>2a$. At the critical confidence exponent $c=2a$ we have $L_\delta=s^{-2}$ and $P_*=1$. Estimation then costs $\Theta_a(\sqrt{G\log G})$, a factor of $\Theta_a(\sqrt{G/\log G})$ below the zero-error cost.

The lower bound partitions the same columns in several ways. If the algorithm reads too few entries, one partition has enough untouched blocks to raise the value without changing any answer. For the upper bound, the difficulty is to keep the entropy estimate from charging for the same strategy at every payoff scale. Lemma~\ref{lem:renew-condbridge} charges the scale with $d$ sampled labels according to the mass on coordinates of weight near $1/d$. Summed over scales, these charges use only a constant amount of mass. This saves one logarithmic factor in the entropy estimate. At $P_*=1$ the factor in the query upper bound drops from $\sqrt G\log G$ in Appendix~\ref{sec:pilot} to $\sqrt{G\log G}$.

\paragraph{Matching bounds under a promise.}
At critical confidence, how much could an estimator save if it knew that simple near-optimal strategies existed? Keep $s=n^{-a}$ and $L_\delta=s^{-2}$. Fix $M>0$. Suppose each player has an $s/128$-optimal strategy $p$ satisfying
\[
 \|p\|_2^2\le M s^2\sqrt G
 \quad\text{or}\quad
 |\operatorname{supp}(p)|\le \frac{M s^{-2}}{G\log G}.
\]
The conditions may differ between players, and the estimator receives neither strategy. Appendix~\ref{sec:witness-window} proves a worst-case expected cost of $\Theta_{a,M}(ns^{-2}\sqrt G)$ on this class. The lower bound holds even for binary games where both players have exact optimal strategies satisfying the first condition. Thus removing the promise raises the cost by a factor of $\Theta_{a,M}(\sqrt{\log G})$.

\paragraph{The largest separation at any confidence.}
Fix $0<s_0<1/2$ and let $L=L_\delta$, with $n/\infty=0$. On either input class, uniformly for $0\le\delta\le1/3$, the worst-input expected query costs satisfy
\[
 \Gamma(n,L)=\sup_{0<s\le s_0}\frac{\QS^\delta}{\QV^\delta}
 \asymp_{s_0} 1+\log(1+n/L).
\]
The same estimate holds with $\QJ^\delta$ in the numerator. Thus $\Gamma(n,L)$ diverges exactly when $L=o(n)$. It has order $\log n$ exactly when $L\le n^{1-\kappa}$ for some fixed $0<\kappa<1$ and all sufficiently large $n$. The lower bound in Appendix~\ref{sec:maximum-confidence} chooses the tolerance as a function of the confidence.

\Needspace{15\baselineskip}
\section{Consequences and open questions}\label{sec:outlook}

\paragraph{What does public information buy?}
On the family of \hyperref[cor:public-confidence]{Corollary~P}, the value and an optimal row strategy cost zero queries. The column strategy alone still costs the full search rate on arbitrary binary matrices. Thus all the confidence cost in Theorem~\ref{thm:jointconf} can come from protecting against unseen pure responses.

\paragraph{How far does the confidence curve extend?}
Write $G=\log n$. For fixed $0<b<1/2$ and $K>0$, the curve of Theorem~\ref{thm:matching-general} holds throughout
\[
 n^{-b}\le s\le \frac K{G\log G},\qquad 0\le\delta\le1/3,
\]
with common constants and a common dimension threshold. Theorem~\ref{thm:frontier-match} also covers a second range at high confidence. For example, we obtain the entire curve at $s=1/G^2$, although no fixed positive $a$ gives $s=n^{-a}$ for all large $n$.

\paragraph{What remains between the matching ranges?}
Theorem~\ref{thm:interpolation} locates the transition on $s^2L=1$ at $s\asymp(G\log G)^{-1/2}$. When $s^2L$ tends to zero, how far can one lower the upper envelope in Theorem~\ref{thm:frontier} outside the ranges of Theorem~\ref{thm:frontier-match}? At $s=1/\sqrt G$ and $\delta=1/n$, does $\QV^{1/n}/(nG^{3/2})$ converge? The lower limit is at least $8\sqrt6/9$ by Theorem~\ref{thm:window-lower}. Optimality is open.

\paragraph{Query costs and running time.}
Computation is free here. For rational inputs and parameters of bounded bit width, the companion paper~\cite{Companion} gives a uniform multitape machine attaining the expected query rate of Theorem~\ref{thm:jointconf} in polynomial bit time on every random tape. It need not preserve the separate batch bounds studied here. Producing joint output can be too costly if only a number is requested. Realizing the full query advantage in the intermediate regime of Theorem~\ref{thm:matching-general} in polynomial bit time remains a separate question.
 The same question applies to the critical window in Theorem~\ref{thm:window}.

\clearpage
\subsection{How many payments must the opponent observe?}\label{sec:bandit-related}

A public table specifies what the opponent can pay. It does not disclose which payments the rule uses as feedback. In $\mathcal A_{r,M}\subseteq\mathcal A_r$ the rule fixes a hidden set of at most $M$ dates before play. Its choice at round $t$ depends only on $t$ and the bits paid at earlier dates in this set. In $\mathcal H_r(N)$ allow full history but at most $N$ distinct \emph{complete sequences} of reward vectors over all action paths of length $T$. At $r=K-2$ drop the payment constraint in the latter class. Budget bounds are known.

\begin{probethm}[Observation and sequence budgets]\label{thm:probe}
Under the hypotheses of Theorem~\ref{thm:bandit}, for any integer $M\ge0$, put
\[
 D_{r,M}=\min\{K,r\max(1,T/K),M+1\},\qquad L_{r,M}=1+\log D_{r,M}.
\]
For every $\mathcal A_{r,M}\subseteq\mathcal C\subseteq\mathcal H_r(2^M)$ the minimax mean and $(1-\delta)$-quantile have respective orders
\[
 \Theta(B(L_{r,M})),\qquad \Theta(B(L_{r,M}+d)).
\]
For each learner one rule in $\mathcal A_{r,M}$ forces $\E R_T\ge z$ and $\Pr(R_T\ge3z)>1/6$ with $z=B(L_{r,M})/4096$. For each $\delta$ a possibly different rule forces $q_\delta(R_T)\ge B(L_{r,M}+d)/8192$.
\end{probethm}

Each observed string determines a sequence. The same bounds hold if the next observation date is chosen from earlier observed bits. For $\mathcal H_r(N)$ with any $N\ge1$, round $\log_2 N$ down for the lower bound and up for the upper bound. Equivalently, replace $L_{r,M}$ by
\[
 L^{\rm seq}_{r,N}=1+\log\min\{K,r\max(1,T/K),1+\log N\}.
\]
The cap applies to the paths of each rule separately. Consider $T=\lceil K\log K\rceil$ and $r=K-2$. Allowing $K$ complete sequences gives mean order $K\sqrt{\log K\log\log K}$. Allowing $K$ possible \emph{winners} places no restriction and gives $K\log K$. For the latter parameter see~\cite[Thm.~7]{Dewa}.

\paragraph{Why few observations suffice.}
Pay active good arms often. On rare dates offer a bonus to one arm and retire it if the bit is one. Adding a good arm changes the likelihood only on pulls of that arm. With $m=\lfloor D_{r,M}^{1/4}\rfloor$ good arms the expected probe count is $256m^2$ in the large-$m$ construction. Charging for every probe lets us fix one legal rule even though realized regret can be negative (Section~\ref{pub:probe}).

\paragraph{Why exponentially many sequences cost so little.}
Take $m=2+\lceil\log N\rceil$. At the last grid point where the eventual winner is outside the best $m$ arms so far, we can compare to their average. Only one loss estimate is nonzero per round, so averaging improves the exponential rate by a factor $m$, enough to pay for all $N$ sequences. Afterwards we need just $m$ comparisons per grid point. For $G=m^8$ intervals the two logarithmic costs, in units of $1/\gamma$ from the proof, are
\[
 \underbrace{\frac{\log(N(G+1))}{m}}_{\text{prefix average}}+
 \underbrace{\log(m(G+1))}_{\text{individual suffixes}}=O(1+\log m).
\]
A separate comparison for arms far behind in estimated loss keeps the intervening interval affordable (Lemma~\ref{lem:leaf-upper}).

\paragraph{The cost of hiding the dates.}
With $M=\lfloor K^\eta\rfloor$ for fixed $\eta>0$, $L_{r,M}\ge\min(1,\eta)L_r$, proving Corollary~\ref{cor:bits}. At $T=\lceil K\log K\rceil$, $r=K-2$ and $0<\eta<1$, hidden dates give mean order $K\log K$. Announcing them before play reduces it to $K\sqrt{\log K}$ (Section~\ref{pub:calendar}).

\clearpage\def\proofpart{1}
\section{The sparse prior and the general lower bounds}\label{sec:reading}
\subsection{One sparse prior throughout the critical window}\label{sec:position}
Lemma~\ref{lem:core-cover} assumes an error bound on every input. Can a public input distribution force order $H_n=nG^{3/2}$ reads even under an \emph{average} error guarantee? We give such a distribution with log support $o(H_n)$.

Let $T$ count distinct queries and $e_D(\lambda)$ be the probability, over $A\sim D$ and the private tape, of failing to estimate $\val(A)$ to within $\lambda/(2\sqrt G)$. Allow nontermination, counting it as failure and taking $T$ to be the supremum of the costs of live prefixes. For each input the success and low-cost events must be measurable. Write
\[
 \beta=2\sqrt{2/3},\qquad q_*=\frac{4\beta}{3}=\frac{8\sqrt6}{9},
 \qquad a(q)=\frac q{4\beta},\qquad
 R(q)=\frac{q^2}{4(1-a(q))(1+a(q))^2}.
\]

\begin{windowthm}[A lower tail under one prior]\label{thm:window-lower}
For each $h\colon\mathbb N\to\mathbb N$ tending to infinity with $h(n)\le\log G$ eventually, there are public distributions $B_n,L_n$ on binary $n\times n$ games satisfying, for all sufficiently large $n$,
\[
 \log|\operatorname{supp} B_n\cup\operatorname{supp} L_n|
          \le 30nG^{5/4}h\log G,\qquad
 |\val(A)-1/2|\le G^{-2}\quad(A\in\operatorname{supp} B_n).
\]
For every fixed $0<q<2\beta$ and $\lambda>0$, uniformly over all adaptive randomized algorithms,
\begin{equation}\tag{W2a}\label{lowwin:pair}
 \Pr_{B_n}\{T\le qH_n\}\le
 \exp(-n^{1-o(1)})+e_{B_n}(\lambda)
   +n^{\lambda^2 R(q)+o(1)}e_{L_n}(\lambda).
\end{equation}
In particular, the same $P_n=(1-G^{-1})B_n+G^{-1}L_n$ satisfies
\begin{equation}\tag{W2b}\label{lowwin:single}
 \Pr_{P_n}\{T\le qH_n\}\le
 G^{-1}+\exp(-n^{1-o(1)})+
 n^{\lambda^2R(q)+o(1)}e_{P_n}(\lambda).
\end{equation}
The laws are chosen before $q,\lambda$ and the algorithm. The $o(1)$ terms and the threshold in $n$ may depend on $q,\lambda$ and are uniform in the algorithm.
\end{windowthm}

\paragraph{From a tail to a constant.}
If $e_{P_n}(\lambda)\le n^{-d+o(1)}$ and $\lambda^2R(q)<d$, then $T>qH_n$ with probability $1-o(1)$. At $\lambda=d=1$ we have $R(q_*)=1$. Taking the lower limit first and then increasing $q$ to $q_*$ gives the following bound without a tail estimate at equality.
\[
 \liminf_{n\to\infty}\frac{\QV^{1/n}}{nG^{3/2}}\ge\frac{8\sqrt6}{9}
 \qquad(s=1/\sqrt G).
\]

\paragraph{Why the prior is hard.}
Under $B_n$, the constant answer $1/2$ is accurate. Under $L_n$, the prior selects a hidden table and a direction. It leaves the table untouched if the polarity does not match. The closer the output is to the top of the permitted interval, the smaller the downward change needed to invalidate it. The two directions have a fixed total reading threshold. For many tables one direction is therefore underexplored. A triangular channel compensates for fluctuations across columns. A likelihood comparison then bounds the probability of missing the change in terms of the error under $L_n$.

\paragraph{Where the exponent comes from.}
At reading fraction $a=a(q)$ the limiting cost of compensation is $F(a)=2\sqrt a/(1+a)$. The two directions are hardest to cover together at an even split. The resulting exponent is
\[
 \lambda^2\beta^2F(a)^2\,\frac{a}{1-a}=\lambda^2R(q).
\]
For any fixed slack in the exponent, a typical cheap transcript with a plausible output admits changes in many locations. Their number cancels the price of hiding the location in the prior.

Appendix~\ref{sec:critical-lower} proves Theorem~\ref{thm:window-lower}. Section~\ref{sec:formal-critical} matches the two window theorems to their Lean statements. The query model places no bound on computation time.

\clearpage
\subsection{A quadratic lower bound for estimating one number}\label{sec:sim-over}
At $s=1/\sqrt n$, could a few trial reads identify the informative columns and let the algorithm concentrate its queries there? Appendix~\ref{app:forest} hides signals on $m$ leaves. A parent $(a,a')$ gives child $\tau$ the symbol $r+u\tau+a\tau^2+a'\tau^3$ with fresh uniform field elements $r,u$. Each child alone is uniform under either root law. Yet public consistency checks together with the leaf signals separate the two value ranges by $\Omega(1/\sqrt m)$ with high probability.

Each of $N=mt$ signal columns independently carries a hidden mark $M_j$ with probability $2K\log(t)/t$. Conditional on the marks, the signs are independent with means $\lambda b_i M_j/\sqrt m$. Fix the tape, background parameters and $D\le m^{1/50}$ target rows. Write $P_b$ for the adaptive transcript law at target parameters $b$. For $t_0\le t\le m^{1/100}$ and a sufficiently small cap $pNm$ on distinct reads, \eqref{eq:copy-kernel} simulates the entire transcript, including revisits, by one kernel independent of $b$.
\[
 \sup_{b\in[-1,1]^D}
 \big\|P_b-\mathcal K\,\mathcal N(b,(\beta\log t)^{-1}I_D)\big\|_{\rm TV}
 \le e^{-m^{1/10}} .
\]
This uniformity lets us take signed differences before applying the kernel. Equal marginals cancel terms with just one changed child. Iteration to depth $d$ leaves products of $J=2^d$ leaf differences. Independent Gaussian coordinates multiply their $L^1$ norms, so each root contributes at most $C_*^J(\xi^J+2^{J+1}e^{-m^{1/10}})$ when each Gaussian leaf difference has norm at most $\xi$. Appendix~\ref{app:kernel} makes $C_*\xi<1/2$. Since $J\to\infty$, $J=m^{o(1)}$ and there are $O(J)$ roots, the transcript distance vanishes.

For $s\le n^{-0.499}$, Section~\ref{sec:new-range} takes $N\asymp n$ and $m\asymp\min\{n,s^{-2}\}$ with gap at least $2s$. At expected cost at most $pNm/24$, truncation loses at most $1/24$ in success probability. A midpoint test would still succeed with probability at least $5/8-o(1)$ under each law, a contradiction.

\subsection{Why the lower bound needs several column partitions}\label{sec:blocks-over}
Fix $s=n^{-a}$, $0<a<1/2$, and $1/(G\log G)\le P=s^2L\le G$ as in Section~\ref{sec:profile}. Put
\[
 R=G/P,\qquad Y=\sqrt{R\log(\mathrm eR)},\qquad X=PY .
\]
The low game has value $1/2$ and $\Theta(n)$ disjoint complementary row pairs. Set both rows of one pair to one on $h$ of $M=hm$ blocks of width $d$. With a single partition, inspecting one column per block in both rows detects every change.

Take $m=2\lceil8Y\rceil$, $d=\lfloor\log m\rfloor$ and $h=\lfloor c_aL/d\rfloor$ for small $c_a>0$. Split every group of $2d$ columns at the same $d$ positions, giving at most $m^2$ partitions of $N=Md$ columns. Any list of at most $N/32$ inspected columns meets at least half the groups in $u\le d/4$ positions each. A uniform split misses those positions in its first block with probability at least $4^{-u}\ge m^{-1/2}$. Thus some partition leaves at least $M/(4\sqrt m)\ge h$ whole blocks untouched.

For changed blocks $A$, put mass $t=4ms$ equally on the pair. The remaining mass goes to public rows with centered payoff vector
\[
 z=\frac{t}{2(1-t)}(\mathbf1/m-\mathbf1_A),\qquad
 (1-t)z+t\mathbf1_A/2=2s\mathbf1 .
\]
Section~\ref{sec:mid-newlow} realizes $z$ using $\|z\|_2^2=O(hm^2s^2)=O(c_aG)$. Meanwhile $\log(1+m^2\binom Mh)\le L/2$. For each fixed pair a union bound gives simultaneous accuracy on the low game and all its changes with probability at least $1-e^{-L/2}$. On these tapes the pair requires more than $N/32$ reads on the low game, since an unseen change raises the value by at least $2s$. Summing expectations on that same input gives the lower bound of order $nN\asymp_a nLm\asymp_a nX/s^2$. The block width restores the factor $\log m$ lost in the count $h$.

\clearpage
\subsection{One information budget across payoff scales}\label{sec:charge-over}
The same $Y$ sets the cutoff $b=sY$ in the upper bound. For a sampled column $C$, latent strategy $p$ and target payoff $v$, write $\theta=v-p^\top C$. To control $\E\min\{\theta^2,b^2\}$, halve the threshold $u$ from $b$ down to $s$. Put $J=\log(\mathrm eY)$ and round $AJ/u^2$ up to a power of two $d$ for a large constant $A$. Estimating the payoff from $d$ row labels drawn from $p$ costs at most $dG$ in entropy. After weighting by $u^2$, charging this much at every threshold gives $O(GJ^2)$. The budget allows only $O(GJ)$.

For dyadic $m\ge1$, let $w_m$ be the mass of coordinates of $p$ in $(1/(2m),1/m]$. Successive $d$'s quadruple, so for each $p$,
\[
 \alpha_d(p)=\max_m w_m\,2^{-|\log_2(m/d)|/2},\qquad
 \sum_d\alpha_d(p)\le\sum_m w_m\sum_{j\in\mathbb Z}2^{-|j|/2}=3+2\sqrt2 .
\]
Lemma~\ref{lem:renew-condbridge} first records the heavy coordinates, then extends the list and finally appends the $d$ draws. Comparing successive descriptions on additional random subsets reduces the main charge at scale $d$ to $O(GJ\,\E\alpha_d(p))$. All expectations use the same initial law of $p$. The pointwise sum therefore saves a factor $J$ even as the posterior changes.

The policy mixes single reads with partial and full column observations. One extra row label of conditional entropy at most $G$ controls movement of the posterior mean. At observation fraction $t_l=2^{-l}$ the squared Hellinger bound in \eqref{eq:newlevel-h} decays as $t_l^{15/16}$ while the moment bound grows as $t_l^{-6/7}$. Cauchy--Schwarz leaves the summable factor $t_l^{9/224}$. Keeping the negative term in $\theta=2\theta_+-|\theta|$ absorbs the residual costs from small deviations and both tails.

By \eqref{eq:renew-scale}, $GJ\le XY=b^2L$ and $bL=X/s$. Thus Section~\ref{sec:matching-general} tests a gap $g$ in $O(nX/(sg))$ reads. Geometrically decreasing gaps ending at order $s$ cost $O(nX/s^2)$ in total. A polynomial-time implementation of the policy remains open.

\subsection{Certificates for high-confidence search}\label{sec:ideas}
Reading entire rows and columns gives two restricted games. Restricting only the rows gives a lower bound $v_R$, and restricting only the columns gives an upper bound $v_C$. Lemma~\ref{lem:critical-online} controls the expected width by comparing with the worst payoff of a fixed mixture over the observed vectors~\cite[Eq.~(1) and Proposition~4]{BGM}. The optimal cumulative shortfall for $1\le T\le n$ is $\Theta(\min\{T,\sqrt{T\log(\mathrm e n/T)}\})$ (Proposition~\ref{prop:maxlower}). Each attempt certifies width at most $s$ after rounding with probability at least $3/4$. Scanning after $\lceil\log_4 n\rceil$ failures adds at most $n$ expected reads, yielding the zero-error bound in Theorem~\ref{thm:zero}.

When $U>V$ and $\delta>0$, screen a candidate at tolerance $s/4$ for $O(ns^{-2}V)$ reads. The \hyperref[lem:verify]{two-batch test} uses $O(ns^{-2}(\log\log n+L))$ fresh samples to estimate both best responses within $s/8$ with failure probability at most $\min\{\delta,1/\log n\}$. An estimated gap above $s/2$ triggers the zero-error solver. Rejection has probability $O(1/\log n)$, so the fallback adds only $O(n/s^2)$ expected reads. Comparing this procedure with direct certification gives the minimum in Theorem~\ref{thm:jointconf}.

\subsection{One failure probability, three separations}\label{sec:example}
Take $\delta=\exp(-\sqrt n)$. Up to constant factors the following costs hold for any fixed $s_0$ at least $1/4$.

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Tolerance & Value & Strategies & Cost ratio\\
\midrule
$1/4$ & $n\log n$ & $n\log n$ & $1$\\
$n^{-1/4}$ & $n^{3/2}\sqrt{\log n\,\log\log n}$ & $n^{3/2}\log n$ & $\sqrt{\log n/\log\log n}$\\
$n^{-1/3}$ & $n^{5/3}$ & $n^{5/3}\log n$ & $\log n$\\
\bottomrule
\end{tabular*}
\end{center}

\clearpage
\subsection{The largest separation and the longest run}\label{sec:path-cap}
To maximize the cost ratio over tolerances, we only need a uniform upper bound and one tolerance attaining its order. Put $x=ns^2$ and $U=\log(1+x)$. Constant-confidence estimation and zero-error search bound the ratio by $O_{s_0}(1+U)$, enough when $L\le G$ or $x\le n/L$. Otherwise Theorem~\ref{thm:confval-low} gives a constant bound for $L\ge U/s^2$. For smaller $L$ its hidden-row bound gives $O_{s_0}(1+\sqrt{nU/(Lx)})$, at most $O_{s_0}(1+\sqrt{\log(1+n/L)})$ since $U/x$ decreases.

Section~\ref{sec:maximum-confidence} attains order $1+\log(1+n/L)$ with $s=n^{-3/8}$ for $L\le\sqrt n$ and $s=n^{-1/2}$ for bounded $n/L$. In between, take $s^2=(n/L)^{1/4}/n$. A shorter code for the large strategy weights keeps estimation at $O(n/s^2)$ even when $n/L$ grows arbitrarily slowly.

\paragraph{Expected cost and a pathwise cap.}
At fixed $0<s<1/2$, zero-error estimation costs $\Theta_s(n\log n)$ in expectation. If a zero-error estimator reads at most $B$ distinct entries on every input and tape, even on binary games, then for every $0<s<1$,
\[
 B\ge n\lceil(1-s)n\rceil .
\]
\begin{proof}
Fix a tape on which all $2^{n^2}$ binary inputs are answered correctly. Such tapes form a set of probability one. Following the column adversary of Fearnley and Savani~\cite[Section~3]{FS}, let $k=\lceil(1-s)n\rceil$. In each column answer zero at the first $k-1$ distinct positions, then one, caching all answers. Process batches in a fixed order. This run halts, as any infinite run could be completed to a fixed input on which it never stops.

If fewer than $nk$ entries were read, filling all unread positions with zeros creates a zero column, hence value zero. Filling them with ones instead lets the uniform row mixture guarantee at least $1-(k-1)/n>s$. The transcripts coincide, but the acceptable estimates are disjoint.
\end{proof}
The same argument works for $\delta<2^{-n^2}$ by a union bound. The expensive input may depend on the tape, which explains why the argument does not transfer to expected cost.

\subsection{Accuracy ranges and their boundaries}\label{sec:tools-over}
At constant confidence the branches of $F(n,s)$ meet at $s=(G/n)^{1/4}$. Switching algorithms at $n^{-1/4}$ instead costs at most a constant factor. Section~\ref{sec:unify} derives Table~\ref{tab:regimes} using the improved batch bound of Theorem~\ref{thm:batch}.

\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{type=table}
\centering
\renewcommand{\arraystretch}{1.32}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Tolerance} & \textbf{Value} & \textbf{Strategies or joint} & \textbf{Batches}\\
\midrule
Fixed $0<s<1/2$ & $\Theta_s(n)$ & $\Theta_s(n\log\log n)$ & $O_s(1)$\\
$s=1/\log n$ & $\Theta(n\log^2 n)$ & $\Theta(n\log^2 n\log\log n)$ & $O(\log n)$\\
$s=n^{-\alpha}$ & $\Theta_\alpha(n^{1+2\alpha})$ & $\Theta_\alpha(n^{1+2\alpha}\log n)$ & $O_\alpha(n^{2\alpha/3}\log n)$\\
\addlinespace[2pt]\midrule
$s=\sqrt{\log n/n}$ & $\Theta(n^2/\log n)$ & $\Theta(n^2\log\log n/\log n)$ & $O(n^{1/3}\log^{2/3} n)$\\
$0<s\le C/\sqrt n$ & $\Theta_C(n^2)$ & $\Theta_C(n^2)$ & $1$\\
\bottomrule
\end{tabular*}
\caption{Constant-confidence costs at five tolerances, for fixed $0<\alpha<1/2$ and $C>0$. The batch counts suffice for the joint query bound.}\label{tab:regimes}
\end{minipage}\par

For fixed $0<b<1/2$ and $k\ge1$, Theorem~\ref{thm:frontier-match} extends the estimation curve in Section~\ref{sec:profile} to $n^{-b}\le s\le s_0$ whenever
\[
 sG\log G\le k\qquad\text{or}\qquad G(1+\log(1/s^2))\le kL .
\]
At $s=G^{-2}$ the first condition holds at every confidence. At $s=G^{-1/2}$ and $\delta=1/n$ both fail. Here Theorem~\ref{thm:window} gives a search-to-estimation ratio of order $\sqrt G$.

The same simulation determines the cost of detecting an anomalous row with hidden column marks (Section~\ref{sec:sim-tool}). The multiscale argument gives a sharp bound on the extra information in a second, larger sample of features (Section~\ref{sec:mask-tool}).

\section{A sharp estimation lower bound from matching moments}\label{sec:vm}
We prove the estimation lower bound in Theorem~\ref{thm:main} in two parts.
Here $s$ exceeds $n^{-1/2}$ by at least a fixed polynomial factor.
Appendices~\ref{app:forest} and~\ref{app:kernel} cover the remaining range.

A hidden set of columns depresses the expected payoff of every row
under one law. Under the other law, some rows escape this penalty.
To find such a row, an algorithm might sample it briefly, use other
rows to locate the hidden columns, then revisit the first row on
precisely those columns.

We match the first $L$ moments of two priors on the bias of a row~\cite{WY}.
Switching priors in just that row leaves the probability of every
record with at most $L$ reads there unchanged. For longer records,
we bound the terms of degree above $L$ in the likelihood of the
\emph{entire} record. A potential tracks how much the algorithm
learns about the hidden columns across all visits.

\begin{theorem}\label{thm:vm}
Fix $0<\alpha<1/2$. Uniformly for $n^{-\alpha}\le s<1$, estimating
the value to error $s/2$ with probability at least $2/3$ on every binary
$n\times n$ game requires worst-input expected cost
$\Omega_\alpha(n/s^2)$, with no restriction on the number of rounds.
\end{theorem}

\begin{proof}
Put $\delta=(1-2\alpha)/2$, $t_*=\cosh(\delta/41)$ and
$B=8(t_*+1)/(t_*-1)$. For $s>1/(16B)$ a linear lower bound suffices.
Compare the zero matrix with a matrix obtained by changing a uniformly
random row to all ones. Their values are zero and one, so their intervals
of acceptable estimates are disjoint. Couple the runs on the same random
tape. With probability at least $1/3$ both succeed and hence the algorithm
must read the hidden row. On the zero matrix the expected number of rows
read is therefore at least $n/3$.

Assume henceforth that $n^{-\alpha}\le s\le 1/(16B)$. All estimates
hold uniformly in this range for sufficiently large $n$ depending on
$\alpha$.

\paragraph{Matching the row moments.}
Let $L=\lceil40\log n\rceil$. We seek two laws $P_-,P_+$ on $[-Bs,0]$
that agree through degree $L$. We require $P_-$ to be supported on
$[-Bs,-8s]$ and $P_+$ to put mass at least $n^{-\delta}$ at zero.
Map $[-1,1]$ onto $[-Bs,-8s]$ by the increasing affine map. It sends
$t_j=\cos(j\pi/L)$ to nodes $c_j$ for $0\le j\le L$ and sends
$t_*=(B+8)/(B-8)>1$ to zero. Lagrange interpolation gives, for
$\deg f\le L$,
\[
 f(0)=\sum_{j=0}^L\lambda_j f(c_j),\qquad
 \lambda_j=\prod_{h\ne j}\frac{t_*-t_h}{t_j-t_h}.
\]
Since the $t_j$ decrease, $\lambda_j$ has sign $(-1)^j$.
The Chebyshev polynomial $T_L(\cos u)=\cos(Lu)$ takes these very
values at the $t_j$. Interpolating it and using $L\le41\log n$ gives
\[
 \sum_j|\lambda_j|=T_L(t_*)=\cosh(L\delta/41)
 \le \exp(L\delta/41)\le n^\delta .
\]
The signed measure $\sum_j\lambda_j\delta_{c_j}-\delta_0$ integrates
every such $f$ to zero. Its positive and negative parts have common
mass $(1+\sum_j|\lambda_j|)/2\le n^\delta$. Normalizing them gives
$P_-$ and $P_+$, respectively, with the required properties.

\paragraph{Separating the values.}
Let $k=100s^{-2}\log n=o(n)$ and $\theta=k/n$. Mark columns independently with probability $\theta$. Independently of the marks, draw the row
biases $b_i$ independently from $P_-$ under the weak law and from
$P_+$ under the strong law. Given the biases and marks, draw independent
signs $X_{ij}$ of mean $b_i$ in marked columns and zero elsewhere.
Set $A_{ij}=(1+X_{ij})/2$ and write $v=\val(A)$.

Under the weak law, mixing uniformly over marked columns gives every
row conditional expected payoff at most $1/2-4s$. Under the strong law,
mixing uniformly over rows with $b_i=0$ gives conditional expected payoff
$1/2$ against every column. In either case the number $M$ of selected
actions is binomial with parameters $n,\rho$, where $\rho=\theta$ in
the first case and $\rho\ge n^{-\delta}$ in the second.
Given the biases and marks, Hoeffding's inequality and a union bound
over the $n$ opposing actions give $v\le1/2-3s$ and $v\ge1/2-s$,
respectively, with failure probability at most $n e^{-Ms^2/8}$.
This bound covers $M=0$, which we count as failure. Averaging gives
\[
 n(1-\rho+\rho e^{-s^2/8})^n\le n e^{-n\rho s^2/16}\le n^{-2},
\]
since $n\rho s^2\ge48\log n$ for large $n$ in both cases. For the
strong law this uses $1-\delta-2\alpha=\delta>0$.

\paragraph{What the queries reveal about the marks.}
Fix the random tape and cap the number of distinct reads at
$q=\lfloor\gamma n/s^2\rfloor$, where $\gamma=10^{-9}/B^4$. Write
$r=2Bs\le1/8$. For the record comparison we allow any fixed biases
in $[-r,r]$, including the endpoints $\pm r$. We only need the value
bounds for the two original laws.

On a fixed tape the latest stopping time over the finitely many binary
inputs is finite. Order the new reads in each batch, use cached answers
to restore the original reply order and truncate just before the
$(q+1)$st distinct read. Pad shorter runs with empty steps, retaining
their outputs. A feasible prefix now fixes precisely the signs it
records. Indeed, these signs determine all subsequent choices up to
the end of the prefix. With the biases fixed, the likelihood of a prefix
therefore factors by column, so the marks remain conditionally independent.

A fresh read in row $a$ changes only the posterior mark probability $w$
of the column read. For the observed sign $X$ and the previous history
$\mathcal F$, Bayes' rule gives
\[
 w'=\frac{w(1+b_a X)}{1+w b_a X},\qquad
 \E[w'\mid\mathcal F]=w,\qquad |w'-w|\le 2r w .
\]
Let $w_j$ denote the current posteriors. To control their total squared
displacement from $\theta$ even for adaptive choices, put
\[
 \phi(w)=\frac{(w-\theta)^2}{w+\theta}
        =w-3\theta+\frac{4\theta^2}{w+\theta},\qquad
 V=\prod_j(1+\phi(w_j)).
\]
Initially $V=1$. The jump bound and $w'+\theta\ge\theta$ give
\begin{equation}\label{eq:vm-drift}
 \phi(w')-\phi(w)-\phi'(w)(w'-w)
 =\frac{4\theta^2(w'-w)^2}{(w+\theta)^2(w'+\theta)}
 \le16r^2\theta .
\end{equation}
The linear term has conditional mean zero. Only one factor of $V$
changes, and its old value is at least one. Thus
$\E[V'\mid\mathcal F]\le(1+16r^2\theta)V$.
Since $w+\theta\le2$ and $0\le\phi(w)\le1$, we have
$(w-\theta)^2\le2\phi(w)\le4\log(1+\phi(w))$. At termination,
\begin{equation}\label{eq:vm-posterior}
 \sum_j(w_j-\theta)^2\le4\log V,\qquad
 \E V\le \exp(16r^2q\theta).
\end{equation}
The terminal posteriors need not be independent.

\paragraph{Varying one bias on a fixed record.}
Fix all biases except $b_i$. Let $\mathbb P_b$ denote the record law
when $b_i=b$. For a feasible terminal record $\tau$, let $Q_a$ be the
columns read in row $a$ and put
\[
 R_j=\prod_{\substack{a\ne i\\j\in Q_a}}(1+b_a X_{aj}),\qquad
 u_j=\frac{\theta R_j}{1-\theta+\theta R_j}.
\]
Thus $u_j$ is the posterior mark probability under $\mathbb P_0$.
For $j\in Q_i$, after removing the common fair-sign factors, the column
likelihood changes from $1-\theta+\theta R_j$ to
$1-\theta+\theta R_j(1+bX_{ij})$. All signs have positive probability,
so
\begin{equation}\label{eq:vm-ratio}
 F_\tau(b)=\frac{\mathbb P_b(\tau)}{\mathbb P_0(\tau)}
   =\prod_{j\in Q_i}(1+bX_{ij}a_j),\qquad a_j=u_j .
\end{equation}
Here $R_j$ includes reads in other rows \emph{after} the read of
$(i,j)$. We keep the entire path fixed and factor out row $i$ last.
Rerunning the algorithm without row $i$ could change the path.

\paragraph{Bounding the likelihood on a circle.}
If $|Q_i|\le L$, the two priors integrate \eqref{eq:vm-ratio}
identically. For larger $|Q_i|$ we bound the terms above degree $L$
using the maximum modulus on $|z|=r$.
Set $A_\tau=\sum_{j\in Q_i}a_j^2$ and choose $\sigma\in\{-1,1\}$ so that
$\sigma\sum_{j\in Q_i}X_{ij}a_j\ge0$. The linear term in
$\log|F_\tau(z)|$ is largest at $\sigma r$. Applying
$\log|1+v|\le\operatorname{Re}v+|v|^2$ on the circle and
$\log(1+v)\ge v-v^2$ at this real endpoint, with $|v|\le r\le1/8$,
gives
\[
 \max_{|z|=r}|F_\tau(z)|\le
 (F_\tau(r)+F_\tau(-r))\exp(2r^2 A_\tau).
\]
The exponential factor is necessary. For example, take $s=1/(16B)$,
so $r=1/8$. In each of $256$ columns first read the same $O(\log n)$
other rows with auxiliary bias $r$. Each positive sign multiplies
the posterior odds by $1+r$. On an all-positive prefix we can thus
reach a common $a_j=a\ge1/2$ within the cap. Reading row $i$ in those
columns and observing equally many signs of each kind gives
$F_\tau(z)=(1-a^2z^2)^{128}$. Then
$|F_\tau(\mathrm i r)|/F_\tau(r)\ge\exp(256a^2r^2)\ge\mathrm e>2$.

\paragraph{Averaging at the two real endpoints.}
At either endpoint, incorporating row $i$ last gives
$|w_j-u_j|\le2r u_j$ by the posterior update. Thus $u_j\le2w_j$ and
\eqref{eq:vm-posterior} implies
\[
 A_\tau\le 8\sum_j(w_j-\theta)^2+8n\theta^2
 \le 32\log V+R,\qquad R=8n\theta^2 .
\]
Evaluate $V$ under the corresponding endpoint law and write $\E_b$ for
expectation under $\mathbb P_b$. Since $64r^2\le1$, concavity gives
\begin{equation}\label{eq:vm-endpoint}
 \E_{\pm r}\exp(2r^2 A_\tau)
 \le e^{2r^2R}(\E_{\pm r} V)^{64r^2}
 \le\exp(2r^2 R+1024r^4q\theta)\le n .
\end{equation}
Indeed $2r^2R=O_B(n^{2\alpha-1}\log^2 n)=o(1)$ and
$1024r^4q\theta\le0.00164\log n$. Each factor $F_\tau(\pm r)$ changes
the law from $\mathbb P_0$ to $\mathbb P_{\pm r}$. Summing the two
bounds gives $\E_0\max_{|z|=r}|F_\tau(z)|\le2n$.

Both priors are supported on $|b|\le r/2$. Cauchy's coefficient bound
and $\sum_{\ell>L}2^{-\ell}=2^{-L}$ bound the remainder there by
$2^{-L}\max_{|z|=r}|F_\tau(z)|$. The terms through degree $L$ cancel
when we subtract the two integrals. Summing against $\mathbb P_0(\tau)$
bounds the $\ell_1$ distance between the two record mixtures by
$4n\,2^{-L}$, uniformly in the other biases. Average over those biases
and replace the row priors one at a time. On every fixed tape, every
function $|f|\le1$ of the capped record satisfies
\[
 |\E_- f-\E_+ f|\le\varepsilon,\qquad \varepsilon=4n^2 2^{-L}\le4/n^3 .
\]
Taking indicators bounds the total variation distance by $\varepsilon$.

\paragraph{From a query cap to expected cost.}
Let $C$ count distinct reads in the original run, $H$ denote success
and $Q$ be the worst-input expected query cost. On the capped record
let $f$ indicate an estimate of at least $1/2-2s$, with $f=0$ at
truncation. The original score $G=\ind_H-2C/(q+1)$ satisfies
\[
 G\le1-f+\ind_{\{v>1/2-3s\}},\qquad
 G\le f+\ind_{\{v<1/2-s\}}.
\]
Indeed $G\le-1$ on truncation. Otherwise, on the respective value event,
an accurate estimate lies on the correct side of the threshold.
Average the first inequality under the weak law and the second under
the strong law. If the respective value events fail with probability
at most $\eta$, the two expected scores on any fixed tape sum to at
most $1+\varepsilon+2\eta$. Averaging the original scores over the tape gives
\[
 2\left(\frac23-\frac{2Q}{q+1}\right)\le 1+\varepsilon+2\eta.
\]
Here $\eta=n^{-2}$. For $\varepsilon,\eta\le1/100$ this gives
$Q\ge(q+1)/20$. We used the unconditional record laws throughout.
Since only the original scores are integrated over the tape, no
measurability assumption on the auxiliary tree or its horizon is needed.
\end{proof}

\Needspace{10\baselineskip}
\section{Estimating the value from cumulative gains}\label{sec:value}

At the tolerances of Theorem~\ref{thm:vm}, how many rounds suffice
to attain the optimal query cost? To estimate the value we only need
to bound each player's gains averaged under one fixed optimal strategy.
The algorithm need not know either strategy. The algorithm can afford
occasional mistakes on individual labels.

At each stage a small pilot sample estimates each label's gain. We
review a label when its cumulative estimate crosses a threshold. The
review intervals for a given label are disjoint, a fact that controls
both the cost of review and the accumulation of sampling errors.

\begin{theorem}\label{thm:pilot}
Fix $0<\alpha<1/2$ and $0<\rho<1$. For all sufficiently large $n$
and every $n^{-\alpha}\le s<1$, take $T,W$ as in
Section~\ref{sec:engine} and put $H=\lceil\log W\rceil$.
For every real $1\le g\le H$ there is an estimator that, on each game
with rational payoffs in $[0,1]$, estimates the value to within $s/2$
with probability at least $1-\rho$. On every run the query and round
bounds are, respectively,
\[
 O_{\alpha,\rho}(ns^{-2}g),\qquad
 O\!\left(s^{-1}(1+\log^* W-\log^* g)\right),
\]
where $\log^* u$ counts the iterations of the natural logarithm needed
to reduce $u$ to at most one. The constants are uniform in $s,g$.
\end{theorem}

\begin{proof}
Use the initialization and cap in part~2 of Lemma~\ref{lem:engine}
with exponent $\max\{\alpha,1/10\}$. Write $\nu,N$ for the resulting
parameters. The two players screen their labels independently given
the play so far. Choose $C\ge\max\{256,256/\rho\}$, put $m=\lceil CT\rceil$
and define the review levels by
\[
 a_0=g,\qquad a_{j+1}=\min\{H,\lceil\exp(a_j)\rceil\},
 \qquad J=\min\{j:a_j=H\}.
\]
Each stage uses one batch for a preliminary estimate and at most $J+1$
for reviews, with all labels at the same level tested in parallel.
Every step before the last increases $\log^* a_j$ by at least one.
Since $H\le W$, we have $J\le 1+\log^* W-\log^* g$, including the case
$g=H$ when $J=0$.

\paragraph{When to review a label.}
At the end of stage $t$, for each row $i$ outside the retained set,
sample $m$ columns independently from $y_t$. The pilot estimate
$\widehat g_{it}$ is the average payoff minus $h_t$. For a column,
sample from $x_t$ and subtract the average payoff from $h_t$.
Each label starts with a running sum of zero. Add its pilot estimates
until the sum exceeds one, then review the interval $I$ from the last
reset (or the start of play) through the current stage. Rejection resets
the sum to zero. Acceptance adds the label to the retained set for all
subsequent stages.

Write $\ell=|I|$ and $G_I=\sum_{t\in I}g_{it}$. At level $j$ take
$\lceil C\ell^2a_j\rceil$ fresh independent samples. Each sample
chooses a stage uniformly from $I$ and an opposing action from that
stage's empirical distribution. For a row, estimate $G_I$ by multiplying
the sample mean payoff by $\ell$ and subtracting $\sum_{t\in I}h_t$.
Reverse the subtraction for a column. Accept the label if the estimate
exceeds $1/2$ at every level, stopping at the first failure.
All draws select stages or positions among the $K$ plays of a stage.
For every possible label, interval and level, we can draw the required
indices in advance and reveal them only when needed. The private tape
is thus finite even for real $g$.

Fix the input and condition on the history when the pilot triggers a review. This fixes
$I$, the play on $I$ and $G_I$, even though the algorithm need not know $G_I$. If $G_I\le1/4$, passing level $j$
requires an upward error in the gain estimate of at least $1/4$.
If $G_I>3/4$, failing requires a downward error of at least $1/4$.
In either case Hoeffding's inequality bounds the conditional error
probability, given that the review reaches the level, by $e^{-Ca_j/8}$.
In the first case, acceptance requires passing the last level and hence
has probability at most $e^{-CH/8}\le W^{-12}$. In the second case,
the rejection probability is at most
\[
             \beta=\sum_{j=0}^J e^{-Ca_j/8}
                 \le \frac{e^{-C/8}}{1-e^{-C/8}},
\]
where $a_j\ge j+1$. Both bounds hold after any history of earlier reviews.

\paragraph{Query cost and overflow.}
First impose only the cap $N$ on each retained set. Check it after
processing all reviews at the end of a stage. For an interval with
$G_I\le1/4$, reaching level $j+1$ requires passing level $j$. Thus the
conditional expected cost of the review is
\[
 O_C\!\left(\ell^2
       \left(g+\sum_{j<J}a_{j+1}e^{-Ca_j/8}\right)\right)
             =O_C(\ell^2g)
\]
since $a_{j+1}\le2e^{a_j}$ and $a_j\ge j+1$. For each label,
$\sum_I |I|^2\le(\sum_I |I|)^2\le T^2$ on every path. Summing the
conditional bounds over triggers gives $O_C(nT^2g)$ expected queries
for these reviews. There are at most $2nT$ triggers, so such reviews
admit at most $2nTW^{-12}$ labels in expectation. Since $N=\lfloor n/\log(2n)\rfloor$ and $W=T\log(2n)$, the ratio of this bound to $N$ is $O(W^{-11})=o(1)$ uniformly in $s$. The pilots use
at most $2nTm$ queries.

By Lemma~\ref{lem:engine}, with probability $1-o(1)$ at most
$n^{1-\nu}$ distinct labels across the two sides have any review
interval with $G_I>1/4$. The bound includes the stage that causes
overflow, if any. For each such label, even conducting every review
through the last level costs only $O_C(T^2H)$ queries. Indeed,
$\sum_{j=0}^J a_j=O(H)$ by geometric growth before the final step.
These labels therefore cost $o(nT^2)$ in total since $H=O(\log(2n))$.
Together with the initial sample they occupy $o(N)$ places. Markov's
inequality for the remaining admissions bounds the probability of
overflow by $o(1)$.

Now stop with a default output before any batch that would bring the
total cost above a sufficiently large multiple of $nT^2g$. The query
bound for the simulation and Markov's inequality for reviews with
$G_I\le1/4$ bound the additional failure probability by $\rho/4+o(1)$.
We analyze accuracy in the process without this query cutoff.

\paragraph{Error on intervals selected by the pilot.}
Fix a label $i$. Partition its pilot observations at the review times,
including any nonempty unfinished interval at the end. Write
$E_I=\sum_{t\in I}(\widehat g_{it}-g_{it})$. We claim that
\[
                        \E\sum_I E_I^2\le\frac{T}{4m}.
\]
Track the sum of the squared errors on completed intervals plus the
square of the running error on the current interval. Conditional on
the history just before a pilot, its error has mean zero and variance
at most $1/(4m)$. Thus the cross term has mean zero and the conditional
expected increase in the total is at most $1/(4m)$. Closing an interval
moves its square to the completed sum and leaves the total unchanged,
even though the current observation determines whether to close it.
After admission or termination keep the total fixed. Summing over the
$T$ stages proves the claim.

Let $F_1$ count triggers with $G_I\le3/4$ and $F_2$ count rejections
with $G_I>3/4$. Each trigger counted by $F_1$ has $E_I>1/4$, so
$\E F_1\le16\E\sum_I E_I^2\le4/C$. At most one review can end in
acceptance. Thus there are at most $1+F_2$ reviews with $G_I>3/4$.
Summing their conditional rejection probabilities gives
$\E F_2\le\beta(1+\E F_2)$, whence $\E F_2\le1/C$.

The running estimate is at most one before the last increment on each
interval, and that increment is at most one. Consequently
\[
 G_I\le 2+|E_I|\le 9/4+E_I^2.
\]
All but possibly the last interval end in rejection, so the number of
intervals is at most $1+F_1+F_2$. On a completed run satisfying the
interval bound, the gain after admission
is at most $1/8$. Adding this to the interval bounds gives a total
gain of at most
\[
      19/8+Z_i,\qquad
      Z_i=\tfrac94(F_1+F_2)+\sum_I E_I^2,\qquad
      \E Z_i\le12/C.
\]
Take $Z_i=0$ for a label retained from the start. The expectation
bound holds for the stopped process, without conditioning on successful
simulation.

\paragraph{Comparison with optimal play.}
Fix optimal strategies $x^*,y^*$ of the input game. Markov's inequality
applied to the combined row and column errors gives
\[
 \Pr\!\left(\sum_i x_i^*Z_i^{\rm r}
                +\sum_j y_j^* Z_j^{\rm c}>1\right)\le24/C.
\]
Outside this event each weighted error is at most one. Hence, on
successful completion with the interval bound,
\[
 \val(A)-\bar h\le (x^*)^\top A\bar y-\bar h\le\frac{27}{8T},
 \qquad
 \bar h-\val(A)\le\bar h-\bar x^\top A y^*\le\frac{27}{8T}.
\]
Since $T\ge64/s$, returning $z=\bar h$ gives error at most $s/2$.
Including simulation failure, overflow and the query cutoff, the failure
probability is at most $24/C+\rho/4+o(1)<\rho$ for large $n$.
The batch count is $O(T(1+J))$. For bounded $n$ we can read the entire
matrix.
\end{proof}

Two parts of the review schedule have Lean counterparts in the
historical archive. In \texttt{M5Tuning}, for a scale $B$, the initial
parameter is $Bg$ and the cap is $BH$, with $g$ real.
In \texttt{Q5Review}, once the parameter reaches at least half the cap,
the next test uses the cap and ends the review. The proof above gives
the full query, round and error guarantees for the schedule in this section.

\section{A one-sided lower bound for fixed tolerances}\label{sec:stairs}
We use disjoint sets of columns to prove the superlinear bound in Theorem~\ref{thm:main} for every fixed $0<s<1$. Section~\ref{sec:advice} uses the case $s=s_0<1/2$ in its public-information construction.
\begin{theorem}\label{thm:stairs}
Fix $0<s<1$, write $L=\lfloor1/(1-s)\rfloor$ and set $\ell_j=\log^{(j)}n$, the $j$-fold iterated logarithm of $n$. Any algorithm that returns a column strategy $y$ with $u_A(y)\le\val(A)+s$ with probability at least $2/3$ on every binary $n\times n$ game requires $\Omega_s(n\log^{(L+1)}n)$ queries in worst-case expectation.
\end{theorem}
\subsection{A lower bound from disjoint sets of columns}
A row with many unread entries could have high payoffs on all of them.
To rule out this possibility the output $y$ must often put substantial
mass on columns where the algorithm has seen a zero in that row. We
show that a low query budget forces this requirement on disjoint
sets of columns whose total mass would exceed the payoff bound.

Put $m=L+1$. Since $m(1-s)>1$, we can fix $p,\varepsilon>0$,
$p<q<1$ and $a>0$ such that
\[
 u=p+\varepsilon+s,\qquad (m-1)a>u,\qquad q(1-a)>u.
\]
Choose $p,\varepsilon$ small enough that $u<(m-1)/m$, then
$u/(m-1)<a<1-u$, and finally $q$ sufficiently close to one.

Let $k=\sqrt{\log n}$ and $\pi=k/n$. Mark each row independently with
probability $\pi$. Given the marks, draw the entries independently
from $\Bern(q)$ in marked rows and $\Bern(p)$ elsewhere. This single
draw fixes the entire input. Write $\lambda=(1-q)/(1-p)$ and set
\[
 d_j=\lfloor c\ell_j\rfloor\quad(2\le j\le m),\qquad
 c\big(2\log(1/p)+\log(1/\lambda)\big)<1/4,\qquad c>0.
\]
For large $n$, $\sum_{h=j}^m d_h\le 2d_j$ for each such $j$.

\paragraph{Two properties of the input.}
With probability $1-o(1)$, both of the following hold.

First, $\val(A)\le p+\varepsilon$. With high probability at most $2k$
rows are marked. Given any such marks, each column independently
vanishes on all marked rows with probability at least
$(1-q)^{2k}=n^{-o(1)}$. Thus with high probability at least $\sqrt n$
columns qualify. Their selection leaves the unmarked entries independent
with mean $p$. By Hoeffding's inequality and a union bound, the uniform
mixture over these columns gives every unmarked row payoff at most
$p+\varepsilon$ with high probability.

Second, for each $2\le j\le m$, every set of at most $2d_j$ columns
has at least $np^{2d_j}/2$ rows of ones on that set. For a fixed set,
rows qualify independently with probability at least $p^{2d_j}$.
The Chernoff failure bound $\exp(-np^{2d_j}/8)$ suffices for a union
bound over at most $m(2d_2+1)n^{2d_2}$ choices.

When both properties hold, a successful column strategy has $u_A(y)\le\val(A)+s\le u$. For each $S$ below, a row of ones on $S$ earns at least $y(S)$ because all other payoffs are nonnegative. Thus
\[
 \max_i(Ay)_i\le u,\qquad y(S)\le u\quad\text{for all } |S|\le2d_2.
\]

\paragraph{A test on the transcript.}
Replace any invalid output by a fixed element of $\Delta_n$.
This preserves all successes and the query cost, so $y\in\Delta_n$ on
every path. Fix a private tape and a terminal transcript of cost at most $nd_m/4$.
Let $Q_i$ be the columns queried in row $i$ and $Z_i\subseteq Q_i$
the columns where the answer was zero. Start with $S=\varnothing$.
At levels $j=m,m-1,\ldots,2$, call a row eligible if
\[
 |Q_i|\le d_j,\qquad Z_i\cap S=\varnothing .
\]
Take the first eligible row with $y(Z_i)\ge a$ and add $Z_i$ to $S$. If no such row exists, stop the test. This is a test of a completed transcript. It makes no further queries. Each addition increases $y(S)$ by at
least $a$. Completing all levels would give $y(S)\ge(m-1)a>u$ with
$|S|\le2d_2$. Thus on inputs with the two properties, the test must
stop whenever $\max_i(Ay)_i\le u$.

At the first level at least $3n/4$ rows are eligible by the cost bound.
At each later level $j$ we have $|S|\le2d_{j+1}$. Every row of ones
on $S$ satisfies $Z_i\cap S=\varnothing$, and at most $nd_m/(4d_j)$
rows have more than $d_j$ distinct queries. The second property applies
even to this adaptively chosen $S$. The number of eligible rows is at least
\[
 \tfrac12 n p^{2d_{j+1}}-nd_m/(4d_j)
 \ \ge\ \tfrac14 n p^{2d_{j+1}}\ \ge\ \tfrac14 n p^{2d_2}.
\]
Here we used $p^{2d_{j+1}}\ge\ell_j^{-2c\log(1/p)}$ and
$d_m/d_j=O(\ell_{j+1}/\ell_j)$.

\paragraph{The posterior at a stop.}
Consider any transcript on which the test stops with at least
$np^{2d_2}/4$ eligible rows. Condition only on the tape and transcript.
They determine $y$, the stopping level and the eligible rows.
Any matrix agreeing on the queried entries produces exactly this
transcript, since the tape fixes the next batch at each history.
The rows therefore remain independent. Conditioning in addition on the
two input properties could destroy this independence.

For an eligible row the likelihood ratio $R$ of the observations under
the marked and unmarked laws is at least $\lambda^{d_2}$. Each zero
contributes a factor $\lambda$ and each one a factor $q/p>1$.
The posterior marking probability $\pi R/(1-\pi+\pi R)$ is increasing
in $R$ and hence at least $\pi\lambda^{d_2}$. Given a mark, the observed
ones and the unread entries of mean $q$ give expected payoff at least
$q(1-y(Z_i))>q(1-a)$. Since a payoff lies in $[0,1]$, its probability
of exceeding $u$ is at least its expectation minus $u$, hence at least
$q(1-a)-u>0$. By independence, the probability that all eligible
rows earn at most $u$ is at most
\[
 \exp\!\left(-\tfrac14 [q(1-a)-u]\,k p^{2d_2}\lambda^{d_2}\right)=o(1).
\]
Indeed $d_2\le c\log\log n$ gives $k p^{2d_2}\lambda^{d_2}\ge(\log n)^{1/4}$ by the choice of $c$.
This bound is uniform over the stopped transcripts under consideration.

\paragraph{\hypertarget{stairs-transcript}{A bound for each fixed tape.}}
Average over these transcripts and add the probability that either input
property fails. For any deterministic query rule with output $y\in\Delta_n$,
\[
 \Pr\bigl(\max_i(Ay)_i\le u,\ \text{cost}\le nd_m/4\bigr)=o(1).
\]
This estimate requires no success guarantee. On the value event
$\max_i(Ay)_i\le\val(A)+s$ implies the payoff bound above.
Averaging over tapes and using success probability
at least $2/3$ on every input gives
$\Pr(\text{cost}>nd_m/4)\ge2/3-o(1)$. Some input therefore requires
$\Omega_s(nd_m)$ queries in expectation. This proves the theorem.
\hfill$\square$

\Needspace{10\baselineskip}
\section{Scope of formal verification}\label{sec:limits}
Theorems~\ref{thm:window} and~\ref{thm:window-lower} are covered in Section~\ref{sec:formal-critical}. Section~\ref{sec:checked} gives the exact correspondence for interpolation (Theorem~\ref{thm:interpolation}) and the regret bounds across per-round budgets (Theorem~\ref{thm:bandit}).
\paragraph{Estimation and confidence.}
The verification package contains selected query-tree proofs for Theorems~\ref{thm:mid-newlow} and~\ref{thm:matching-general}. Some constructions and numerical constants differ from the arguments here. The package is not a line-by-line formalization of every lemma used in the paper.

\begin{center}\small\captionsetup{type=table}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.14\linewidth}>{\raggedright\arraybackslash}p{0.32\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
\textbf{Paper claim} & \textbf{Checked coverage} & \textbf{Remaining paper-level part}\\
\midrule
VIII/I.6 & Selected potential and mask inequalities & Commitment class, two commitments and matching binary lower bound\\
IX/I.7 & \texttt{IX\_upper\_from\_XI}, a weaker implication from XI & Independent three-measure proof and the $A_b/B_b$ truncation bridge\\
I.10 & Coarse mask, union, pattern and scalar coefficient bounds & Sharp $(2/t-1)\gamma$ coefficient, equality cases and sequential optimality\\
\bottomrule
\end{tabular}
\caption{Scope of the formal checks for selected intermediate results.}\label{tab:formal-coverage}
\end{center}

\paragraph{The value lower bound at high accuracy.}
Starting from a binary query tree, \texttt{JPaper.eq15} proves the simulation bound \eqref{eq:copy-kernel}. A single measurable kernel works for every target mean. The supremum of the event discrepancy is at most $e^{-m^{1/10}}/2$, allowing repeated reads and early stopping.

The main Lean statement for Appendices~\ref{app:forest} and~\ref{app:kernel} is \texttt{JActualSize.square\_endpoint}.
Fix $u>0$. There exist $b_u>0$ and $n_u$ such that for all $n\ge n_u$ and $0<s\le u n^{-50/101}$ the following holds. Any estimator that achieves error at most $s/2$ with probability at least $2/3$ on every binary $n\times n$ game must read more than $b_u\min\{n^2,n/s^2\}$ distinct entries in expectation on some game. The proof constructs the public layout, bounds the two probabilities of missing the prescribed value ranges, compares the adaptive transcripts and pads the game to a square. Setting $s=w/\sqrt n$, \texttt{JActualSize.critical\_window} gives the same bound in the form $b_u n^2/\max\{1,w^2\}$ uniformly for $0<w\le u n^{1/202}$. In particular, $w=1$ requires quadratic cost.

\paragraph{From batches to trees.}
For a lower bound it suffices to restrict the algorithm to binary inputs. Fix the private tape, order each batch before reading its answers and stop on impossible branches. The algorithm halts on each of finitely many binary matrices, so the resulting tree is finite. It preserves the output and the set of distinct addresses read. For each input, both are measurable in the tape by the countable partition into finite histories and the measurability assumptions of Section~\ref{sec:intro}. This argument connects the paper model to the tree lower bounds. The Lean statement for Appendix~\ref{app:kernel} concerns expected cost at constant confidence in the specified accuracy range. The stronger result for a hard cap in Section~\ref{sec:new-range} is a paper proof.

\paragraph{The confidence curve in Theorems~\ref{thm:mid-newlow} and~\ref{thm:matching-general}.}
Fix $0<a<1/2$ and set $s=n^{-a}$. For Appendix~\ref{sec:mid-newlow}, \texttt{KXConcrete.window} constructs deterministic column partitions, balanced public rows and a binary square game. The proof includes the value gap and the expected query lower bound. The bound extends to rational payoffs.

For Appendix~\ref{sec:matching-general}, \texttt{KZLedger.ledger} derives both one-sided estimates and the single-entry comparison from the same fitted policy tree. It also bounds the cost of completing observations. The proof of \texttt{KXPaper.center} uses this bound to control the expected number of active steps. The table lists some intermediate results in Appendix~\ref{app:confidence-value}, including posterior estimates used in Section~\ref{sec:pilot}.
\begin{center}\fontsize{9.7}{11.3}\selectfont
\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Location} & \textbf{Step checked} & \textbf{Lean module}\\
\midrule
\ref{sec:mid-newlow} & Expected cost from coverage and a value gap & \texttt{KPartition}\\
\ref{sec:mid-newlow} & Value gap from balance and convex hull conditions & \texttt{KPartitionGap}\\
\ref{sec:pilot}, \ref{sec:matching-general} & Truncated potential for posterior means & \texttt{KMeanPotential}\\
\eqref{eq:condbridge-chain} & Change of reference and conditional entropy budget & \texttt{KMaskInfo}\\
\eqref{eq:condbridge-mask} & Union of independent masks and monotonicity & \texttt{KMaskUnion}\\
\eqref{eq:condbridge-mask} & Average gain for a monotone information function & \texttt{KMaskIntegral}\\
\eqref{eq:condbridge-bins} & Total mass across scales under one initial law & \texttt{KScaleMass}\\
\eqref{eq:condbridge-bins} & Counts and residual energy at both cutoffs & \texttt{KBinCosts}\\
\eqref{eq:condbridge-tail} & Conditional mean tails from exponential moments & \texttt{KPosteriorMGF}\\
\eqref{eq:condbridge-transfer} & Event comparison under joint and product laws & \texttt{KMaskTransfer}\\
\eqref{eq:condbridge-transfer} & Rounded sampling rates and the sum over scales & \texttt{KScaleCharge}\\
\eqref{eq:renew-largetail} & Tail comparison from auxiliary experiments & \texttt{KTailLink}\\
\eqref{eq:renew-largetail} & Integrating tails with rounded sample sizes & \texttt{KTailIntegral}\\
\eqref{eq:renew-largetail} & Projected tails and errors between adjacent levels & \texttt{KAbsorb}\\
\bottomrule
\end{tabular*}
\end{center}

For example, \texttt{KScaleMass} gives $\sum_d\E\alpha_d\le3+2\sqrt2$ under one initial law. \texttt{KScaleCharge} handles rounded rates. The formal proof applies these estimates to the actual process, including the coding and sampling bounds.

For exact real payoffs in $[0,1]$, \texttt{KZFinal.all} gives an explicit upper bound. The same constants and dimension threshold in \texttt{KXPlateau.theorem\_XI} work for binary, rational and real payoffs and every $0\le\delta\le1/3$, including zero error.

The upper bound uses finitely many fair bits. Each bit string selects a deterministic tree, which the algorithm can run in batches of one query. All decisions at a fixed history are measurable on this finite tape space. For each input the guarantees concern the expected number of distinct reads and the probability of failure. They impose no bound on local computation.

The declaration \texttt{KXValue.complexity\_XI} proves that the feasible expected cost bounds form a nonempty set and bounds its infimum from both sides. The lower bound allows any private tape with measurable output and visited set on each input. The upper bound supplies an admissible finite tape in that same class.

\paragraph{Strategy and joint guarantees.}
The supplement \texttt{PaperBridge} gives the rates in Theorems~\ref{thm:zero} and~\ref{thm:jointconf} as \texttt{theorem\_I\_value}, \texttt{theorem\_I\_search} and \texttt{theorem\_II}. The zero-error value bound specializes the high-confidence part of \texttt{Zone}. For search and joint output, \texttt{theorem\_XII\_matched} uses independent row marks and a weighted score for its high-confidence lower bound. It verifies the same rate statements by a construction different from the one in Section~\ref{sec:confidence}. The query theorem allows real parameters. Section~\ref{sec:outlook} discusses the machine guarantee for encoded parameters.
For the strategy and joint bounds in Theorem~\ref{thm:main}, the Lean model uses a measurable private tape,
the first stop decision and the expected number of distinct reads.
For joint estimation and play, both outputs must succeed on the same transcript. Lower bounds hold
for every feasible budget. The formal query upper bound uses
\texttt{Thin.full\_range}. Section~\ref{sec:unify} also gives a separate
argument for the batch count.

\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Claim} & \textbf{Location} & \textbf{Lean module}\\
\midrule
Strategy bound & Theorem~\ref{thm:main} & \texttt{M5TheoremOne}\\
Spread and fitting & Section~\ref{sec:edge} & \texttt{J5Edge}\\
Public history & Lemma~\ref{lem:designated} & \texttt{PaperExternalPublic}\\
Direct upper bound & Theorem~\ref{thm:critical} & \texttt{RatioTheorem8}, \texttt{Rational8}\\
Adaptive value bound & Theorem~\ref{thm:vm} & \texttt{V2Theorem}\\
Batching & Theorem~\ref{thm:batch} & \texttt{Q5Sixteen}\\
Weighted transcripts & Appendix~\ref{sec:centered} & \texttt{HybFinal}, \texttt{ChargeMain}\\
Uniform value lower bound & Theorem~\ref{thm:centered} & \texttt{Printed20}\\
Maximum ratio and interval & Section~\ref{sec:ratio-proof} & \texttt{Printed20}, \texttt{RatioBand}\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Limits of the checks.}
Theorem~\ref{thm:critical} admits a rational law on the finite tape.
The proof preserves every success event at threshold $3/4$ by a
rational-linear projection. It gives no bit complexity bound.
For $ns^2>\sqrt n$, the new proof of Theorem~\ref{thm:centered} uses
Theorem~\ref{thm:vm} at exponent $1/4$.

The applications in Sections~\ref{sec:sim-tool} and~\ref{sec:mask-tool} are paper proofs.

\paragraph{Theorem numbers.} We keep the Roman numerals of the verification package. Appendix~\ref{app:confidence-value} starts with Theorem V. Theorems X and XI identify the lower bound from multiple partitions and the matching confidence curve, respectively.

\paragraph{Varying tolerance.}
For Appendix~\ref{app:frontier}, the relevant declarations in \texttt{TMaskWindow} are \texttt{global\_bounds}, \texttt{compact}, \texttt{confident} and \texttt{inverse\_\allowbreak{}sqrt\_\allowbreak{}bounds}. The predicate \texttt{Sharp} bounds every admissible budget from below and supplies an attainable upper budget, thereby bounding the infimum. The checks cover the envelope and two matching subranges. 
The envelope at $s=G^{-1/2}$, $\delta=1/n$ has a weaker upper bound than Theorem~\ref{thm:window}.

\paragraph{Limits of the correspondence.}
A formal result at the claimed order may use a different procedure or different numerical constants. In particular, the proofs of the intermediate bounds in Appendix~\ref{app:confidence-value} and of the sharpness example in its last subsection should be read as mathematical arguments in their own right. We do not claim a separate Lean theorem for each of Theorems~VIII and~IX, or for every intermediate estimate in the derivation of Theorem~XI. In the direct finite-grid argument the grid error and the budget must be checked together in the text. The quoted kernel result on expected cost also leaves the stronger pathwise refinement to the paper proof. The archive records which versions of earlier modules supply each checked statement.

\clearpage
\subsection{The two critical-window theorems in Lean}\label{sec:formal-critical}

The declaration \texttt{Critical.WindowFifteen.joint} proves Theorem~\ref{thm:window}, its uniform version on compact positive rectangles, and Theorem~\ref{thm:window-lower} with the stated sparse support. The two uniformity claims have different quantifiers. In the first, a rectangle fixes the rate constants. In the second, a single pair of input laws works for every fixed choice of the cost and accuracy parameters.

\paragraph{Feasible budgets.}
Write $H_n=nG^{3/2}$ and let $\mathcal F_t$ be the budgets satisfying \texttt{XII.Bounds.confidence} at $s=\lambda/\sqrt G$, $\delta=n^{-d}$. A budget bounds the expected number of distinct addresses on each input, allowing repetitions, empty batches and stopping based on past answers. For $0<a\le\lambda\le b$, $0<u\le d\le v$, \texttt{WindowThirteen.uniform} gives common positive constants and a common dimension threshold on both input classes, with
\[
 \begin{array}{ll}
 \mathcal F_{\rm val}\subseteq[cH_n,\infty), & CH_n\in\mathcal F_{\rm val},\\
 \mathcal F_t\subseteq[k nG^2,\infty), & K nG^2\in\mathcal F_t
       \quad(t=\text{search or joint}).
 \end{array}
\]
Both ratios $\inf\mathcal F_t/\inf\mathcal F_{\rm val}$ lie in $[(k/C)\sqrt G,(K/c)\sqrt G]$. The lower bounds come from $(b,u)$ and the upper bounds from $(a,v)$. Relaxing the requirements preserves measurability by partitioning first by stopping time and then by the countable set of histories.

\paragraph{One tree for the value upper bound.}
The fit of Section~\ref{crit:III} serves both first hits and integer reports. Section~\ref{crit:IV-s3} recovers permanent addresses, including discoveries on refitting. In \texttt{AddressTwelveResult}, one code $B$ for the entire path satisfies $c_0 H(B\mid O)\le26W$ and $c_0 H(\mathrm{labels}(B)\mid O)\le35W$ for any side observation $O$, with full-read weight $c_0$ and total energy $W$. After repeated endpoints are combined, \texttt{Joint.Cost} bounds the normalized position charge by $O(Wt^{16})$ for $t=\rho_\ell^{1/32}$. The exponent threshold in Section~\ref{sec:window-short} separates the two comparisons. The formal proof in \texttt{Energy.geometric\_gap} allows a second moment of order $W/t^{24}$, yielding the summable factor $t^3$. Equation~\eqref{crit:VII:1} uses $A_*/t^{16}$ with $A_*=Y+nG$ and gives $t^7$. The finite test feeds the block reduction of Section~\ref{crit:blocks} in \texttt{VupThirteenFinal}. For the value lower bound, \texttt{VloThirteenFinal} gives $dH_n/(2^{29}\lambda)$ by clipped partitions. Lemma~\ref{lem:core-cover} and the blocks of Section~\ref{sec:window-proof} give separate paper proofs of the order.

\paragraph{One prior for every algorithm.}
In \texttt{WindowFifteen.public\_prior}, $h$ fixes $B_n,L_n$ with log support at most $30nG^{5/4}h\log G$ and baseline deviation at most $G^{-2}$. For each $0<q<2\beta$ and $\lambda>0$, the vanishing errors in~\eqref{lowwin:pair} and~\eqref{lowwin:single} are chosen before the algorithm. Both bounds count nontermination as failure and charge all live prefixes, assuming measurable success and low-cost events. In \texttt{Clip.sequential} one choice of cutoffs controls all prefix entropy increments and the final squared loss. The error constant outside the rectangle is fixed before these cutoffs. Dictionary coverage and likelihood comparison use the same sparse tables. The declaration \texttt{WindowThirteen.sparse\_of\_local} passes from each finite family of tests to the common prior.

\paragraph{Endpoints and extensions.}
In \texttt{Critical.WindowSixteen}, \texttt{sparse\_boundary} uses that same mixture for the average-cost bounds, even with nontermination. Taking $h=\lfloor\log G\rfloor$, \texttt{boundary} proves~\eqref{lowwin:closed} by approaching $q$ from below. At $\lambda=d=1$, \texttt{critical} gives the lower bound $8\sqrt6/9$ on the limit inferior. Optimality is open. The Borel extension and the uniform law on distinct games in Section~\ref{lowwin:uniform} are separate paper proofs.
\clearpage
\subsection{What the interpolation and bandit proofs verify}\label{sec:checked}
\paragraph{Interpolation (Theorem~\ref{thm:interpolation}).}
\texttt{WindowSeventeen.interpolation} fixes $b,C,p_0$ before choosing the two rate constants and a common dimension threshold. These work across input classes, tolerances and failure probabilities. \texttt{XII.Translate.Sharp} bounds every feasible budget from below, exhibits a feasible upper budget and bounds the infimum on both sides. The code uses
\[
 \texttt{KXCurve.profile}(G,s,\delta)=
 \max\{1,Z\sqrt{\log(\mathrm e G/\max\{1,Z\})}\}\quad(\delta>0).
\]
Both safeguards disappear for large $n$ in the theorem, since $Z\ge\sqrt{Gp_0}$ and $Z\le G$.

\texttt{ProfileSeventeen.bounds} absorbs the upper envelope's extra term using $\log x\le x-1$. The other budget comes from \texttt{Vup.inter\_upper}. It composes independent votes in the block test before retrying candidates. For $u=s^{-2}$ the repetition count in \texttt{Vup.repetitions} is
\[
 r=2\left\lceil\max\{2,(L+\log4)/u-1/2\}\right\rceil+1
 \ \le\ (2+13/p_0)L/u.
\]
This is the smallest odd integer specified in Section~\ref{sec:interpolation-proof}. \texttt{diagonal} sets $\delta=\exp(-1/s^2)$ and proves the minimum of the two rates with constants uniform in $s$. \texttt{intermediate} specializes to $s=(G\sqrt{\log G})^{-1/2}$, including the factor $(\log G)^{3/4}$ in the unnormalized cost.

The short split in Appendix~\ref{sec:interpolation-proof} avoids the full envelope in the smaller-$L$ case. The Lean proof uses the envelope and combines the two available upper budgets by taking their minimum. The quantifiers and rate are the same.

\paragraph{Central range (Lemma~\ref{lem:frontier-central}).}
The statement is \texttt{TMaskWindow.joint}. The entropy sum, conditional moment bound and active steps in Lemmas~\ref{lem:frontier-billing}--\ref{lem:frontier-active} correspond to \texttt{TMaskBilling.sum\_grid}, \texttt{TMaskMoment.bound} and \texttt{KXTreeActive.active}. The final comparison uses \texttt{KXQuery.adaptive} and the fair-bit implementation uses \texttt{KXTape.lift\_count}.

\paragraph{Regret (Theorem~\ref{thm:bandit} and Theorem~\ref{thm:probe}).}\label{sec:bits-lean}
In \texttt{Critical.Band20}, the theorem \texttt{minimax\_all\_classes} bounds $\inf_P\sup_a$ of the expected realized regret and of its quantile. It takes one dimension threshold before $T,r$, the choice of fixed or adaptive rules, the intermediate class and $\delta$. Learner tapes are arbitrary, with measurability at each history. A finite tape suffices for the upper bound.

In \texttt{Critical.Band21}, \texttt{Scheduled} fixes at most $M$ dates before comparing any two equal-length histories. Agreement on the observed bits forces the same next row. \texttt{SeqCap} bounds the number of entire vector sequences for each fixed rule over all paths.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declarations\\
\midrule
Observation model & \texttt{PrSmall, AdSmall, SeqClass}\\
Probe experiment & \texttt{finite\_lower, extract\_adv}\\
Common witness and power budgets & \texttt{scheduled\_lower, scheduled\_power\_bits}\\
Prefix and suffix in~\eqref{eq:leaf-grid} & \texttt{prefixPeak\_mgf, suffixPeak\_mgf}\\
One interval and the path bound & \texttt{localPeak\_mgf, mxPath\_final}\\
Lemma~\ref{lem:leaf-upper} & \texttt{Match.sharp\_tree, Match.few\_sequences}\\
Sequence and observation rates & \texttt{Match.sharp\_rates, Match.observation\_between}\\
Adaptive dates and thresholds & \texttt{Match.adaptive\_rates, two\_thresholds}\\
Announced dates (Proposition~\ref{prop:dates}) & \texttt{Dates.announced\_dates}\\
\bottomrule
\end{tabular}
\end{center}
For Theorem~\ref{thm:probe} the verified lower multipliers are $1/65536$ and $1/131072$, with upper multiplier $280001$. Section~\ref{pub:fixed} gives stronger lower constants. The formal sequence lower bound uses $\lfloor\log N\rfloor$ observations, sufficient up to absolute factors. Section~\ref{pub:prior} is a paper argument.

\Needspace{14\baselineskip}\appendix
\renewcommand{\sectionmark}[1]{\markboth{Appendix \thesection}{}}
\Needspace{10\baselineskip}
\section{Batching the minimum-payoff comparison}\label{sec:batch}

Batching trades adaptivity for parallelism. Noisy computation~\cite{GS} and limited adaptivity~\cite{AA} give other settings for this tradeoff. Here the aim is to preserve the optimal query count while reducing the number of batches.

\begin{theorem}\label{thm:batch}
Fix $\beta>0$. There is a constant $C_\beta$ such that for all $n\ge2$
and $0<s\le n^{-\beta}$ there is one algorithm that solves the joint
task on both input classes with probability at least $3/4$ on each input.
On every execution it uses at most
\[
 C_\beta nR_s\quad\text{queries and}\quad
 C_\beta\min\{s^{-2/3}\log n,1/s\}\quad\text{batches},
 \qquad R_s=s^{-2}\log(1+ns^2).
\]
\end{theorem}

One query suffices for $n=1$, where the logarithmic batch bound would vanish.

The distribution in Section~\ref{sec:critical} can change after each
observation. How can we query a whole block of actions in advance?
At the start of a block we draw two candidates per player for
each step, using the current posterior means from the proof of
Lemma~\ref{lem:critical-online}. To sample from the updated distribution
we usually select a candidate. Occasionally we draw a fresh action
to correct the distribution and defer its payoff observations to the
end of the block. The two branches together give the desired law.

Two estimates control the cost of this delay. The probability of
a correction is at most five times the relative entropy of the updated
distribution with respect to the initial distribution of the block.
When bounding the cumulative change in the posterior during delays,
we need only sum over \emph{steps requiring correction}. Both estimates
use the same bound on entropy. For each player the expected entropy
drops across all blocks sum to at most $\log n$.

\paragraph{A bound for finite parameters.}
Fix positive integers $T,B,K,J$ with $T\le n$. Write
$L=\log(\mathrm e n/T)$ and take $U\ge\sqrt{TL}$. Suppose
\[
 3B\le T,\qquad 20B^2\log n\le KT,\qquad
 BK\log^2 n\le U^2,\qquad 2^{15}U/T+2/J\le s .
\]
Let $m=32\lceil T/B\rceil$. There is a finite mixture of query trees
with dyadic weights that solves the joint task with probability at
least $3/4$ on every rational matrix with entries in $[0,1]$.
Each tree uses $2m$ batches and reads at most $\min\{n^2,6nBm\}$
distinct entries. The same conclusion holds for $B=K=1$ whenever the
displayed hypotheses hold.

Here $B$ caps the length of a block and $K$ caps the number of steps
with corrections in it. Larger $K$ keeps the number of blocks small,
while smaller $K$ limits the loss from delayed observations. Combining
the two constraints on $K$ gives $20B^3\log^3 n\le TU^2$. We will take
$U$ of order $Ts$, which explains the exponent $2/3$ in the batch bound.

\begin{proof}[Proof of the finite bound]
Round each entry down to a multiple of $1/J$ on its first read.
Write $A$ for the rounded matrix and fix any prior $\mu$ on the finite
set of such matrices. At step $t$ of a $T$-step play the players draw
actions $I_t,J_t$, giving reward vectors
$v_t^{\rm r}=A_{\cdot J_t}$ and $v_t^{\rm c}=\mathbf1-A_{I_t\cdot}^{\top}$.
For either player define
\[
 w=\max_{x\in\Delta_n}\min_t x^\top v_t,\qquad
 X\in\arg\max_{x\in\Delta_n}\min_t x^\top v_t
\]
with a fixed rule for breaking ties. We seek a protocol in which each
player samples from $z_t=\E[X\mid\mathcal F_{t-1}]$, the posterior mean
of its own hindsight comparator. The draws will be independent given
$A$ and the public history $\mathcal F_{t-1}$ specified below.

\paragraph{Sampling from two proposals.}
Our rule selects a proposal and then corrects for the residual mass,
as in multi-draft sampling \cite[Theorems 1 and 3]{Khisti}. We give
the details because we need both continuity of the joint law of the
action and its flag and a bound on the correction probability.
For a distribution $p$ at the start of a block and a current target
$z$, clip each change $z_i-p_i$ at $\pm p_i/4$. Set
\[
 d_i=\max\{-p_i/4,\min\{p_i/4,z_i-p_i\}\},\quad
 a_i=d_i/p_i\ (0/0=0),\quad q_i=p_i+d_i-p_i\sum_j d_j .
\]
Given independent proposals $i,j$ from $p$, select the first with
probability $(1+a_i-a_j)/2$ and the second otherwise. By symmetry the
probability of selecting label $i$ is $p_i(1+a_i-\sum_j p_ja_j)=q_i$.
Accept a selected $i$ with $q_i>0$ with probability $\min(1,z_i/q_i)$
and mark it ordinary. On rejection, draw a replacement from the
normalized positive part of $z-q$ and mark it delayed. If the positive
part vanishes, rejection has probability zero.

At label $i$ the ordinary and delayed outcomes have masses
$\min(q_i,z_i)$ and $(z_i-q_i)_+$. These sum to $z_i$ and are continuous
in $p,z$ even at zero coordinates. The delay probability satisfies
\[
 r=\tfrac12\|z-q\|_1
 \le\sum_i|z_i-p_i-d_i|\le5\KL(z\|p).
\]
For the first inequality use $|\sum_i d_i|\le\sum_i|z_i-p_i-d_i|$.
For the second, take $x=z_i$, $y=p_i$ and bound the summand by
\[
 (|x-y|-y/4)_+\le5(\sqrt x-\sqrt y)^2
 \le5\bigl(x\log(x/y)-x+y\bigr).
\]
For $y>0$ write $t=\sqrt{x/y}$. Where the positive part is nonzero,
the first inequality follows from $(2t-5/2)^2\ge0$ on the upper tail
and $6(t-5/6)^2+1/12\ge0$ on the lower tail. The second follows from
$\log u\le u-1$ at $u=\sqrt{y/x}$, with the usual limiting conventions
at zero. In particular the last parenthesis is $y$ when $x=0$ and
infinite when $x>0=y$. Summing proves the claim. Cauchy--Schwarz
applied to $|z_i-p_i|=|\sqrt{z_i}-\sqrt{p_i}|(\sqrt{z_i}+\sqrt{p_i})$
also gives $\|z-p\|_1^2\le4\KL(z\|p)$.

\paragraph{The two batches of a block.}
At the first step $t$ of a block each player sets $p=z_t$ and draws
an independent proposal pair from $p$ for each of the next $B$ steps.
Read all proposed rows and columns in one batch. At each step use the
corresponding pair and the current target to sample as above. Record
the played labels and their flags in the public history. For each
ordinary action also record its entire row or column.

End the block after $B$ steps, at the horizon, or as soon as $K$ steps
in this block have had a delay on at least one side, whichever occurs
first. In a second batch reveal all delayed rows and columns and discard
the unused proposals. If the block ends at step $t$, these revelations
belong to $\mathcal F_t$. Thus a played row supplies $v_t^{\rm c}$,
and a played column supplies $v_t^{\rm r}$, immediately or at block end.

The policy sees only the public history. It never sees unused proposals,
the cache or the query log. This convention applies even when a requested
entry is already in the cache or lies at the intersection of two lines.
On a consistent history, given the labels and flags, the revealed lines and the set of grid
matrices consistent with them determine each other. The filtration $\mathcal F_t$ records only this public history and excludes extra entries read in the first batch.

\paragraph{Existence of the posterior policies.}
The target distribution depends on the comparator, which in turn
depends on future play under that very distribution. To resolve this dependence, let $\xi$ specify two targets at
every public history preceding a step. These tables form a finite
product of simplices. For a public prefix $h$ let $C(h)$ be the set of
grid matrices consistent with its revealed lines. Write $\Pr_\xi(h\mid A)$ for the probability of reaching $h$ when running the protocol on the fixed input $A$, even if $\mu(A)=0$. Then
\[
 \Pr_\xi(h\mid A)=\ind\{A\in C(h)\}\,c_\xi(h).
\]
Here $c_\xi(h)$ is the product of the probabilities of the recorded
labels and flags. In each factor, $p$ comes from the table at the
start of the corresponding block and $z$ from the current history.
Conditional on the matrix and the public past, the remaining proposals
still have their original independent laws, since earlier steps never
use them. Thus each factor is independent of the matrix and continuous
in $\xi$. The revealed lines account for the indicator.

At each reached $h$ the matrix posterior is therefore $\mu$ restricted
to $C(h)$ and normalized. Whenever $\mu(C(h))>0$, use that same law
even if $c_\xi(h)=0$. Simulate the continuation under $\xi$ and return
the two expected comparators at $h$. The past actions, the matrix and
the continuation determine both comparators. If $\mu(C(h))=0$, return
two uniform distributions, since no policy reaches $h$ under this prior.
This defines a continuous map on the policy tables. Its coordinates
are finite sums of products of continuous probabilities with denominators
independent of $\xi$. A Brouwer fixed point gives the desired posterior
means at every reached history. The final algorithm need not compute it.

\paragraph{Counting delays.}
Analyze the full $T$ steps before truncating the protocol. For either
player let $Z_u=\E[X\mid\mathcal F_u]$, so $Z_{t-1}=z_t$. On paths of
positive probability a zero coordinate of this martingale stays zero,
so the divergences below are finite. Write $P_b,Q_b$ for its values
at the start and end of block $b$, both bounded stopping times. Append
empty blocks at time $T$ to make $T$ blocks in all. Conditioning on
the start of a block gives its expected divergence as the expected
drop in Shannon entropy $\mathcal H$. Hence
\[
 \sum_b\E\KL(Q_b\|P_b)
 =\sum_b\E[\mathcal H(P_b)-\mathcal H(Q_b)]\le\log n .
\]
For a block starting after step $a$ and ending at step $d$, put
$W_j=Z_{(a+j)\wedge d}$ for $0\le j\le B$. By bounded optional
sampling this is a martingale from $P_b$ to $Q_b$. Conditional Jensen
gives $\E\KL(W_j\|P_b)\le\E\KL(Q_b\|P_b)$. Every posterior used
before a step in this block occurs among $W_0,\ldots,W_{B-1}$.
By nonnegativity, the expected sum of their divergences from $P_b$
is at most $B\E\KL(Q_b\|P_b)$. Summing over blocks and applying
the delay bound gives at most $5B\log n$ expected delays per player. Each nonfinal nonempty block
lasts $B$ steps or accounts for at least $K$ delays across the two
players. Thus the expected number of nonempty blocks is at most
\[
 1+T/B+10B\log n/K
 \le1+T/B+T/(2B)\le2T/B .
\]

\paragraph{Immediately observed rewards.}
Fix one player and let $O_t$ indicate that its opponent played an
ordinary action, so $O_t v_t$ is $\mathcal F_t$-measurable. Define
\[
 M_t(S)=\Pr(O_t=1,\ v_t\in S\mid\mathcal F_{t-1}),\qquad
 p_t=\E[O_t\mid\mathcal F_{t-1}],\qquad \mu_t=\int v\,dM_t(v).
\]
The measure $M_t$ has mass $p_t$. The martingale differences
$O_t-p_t$ are orthogonal and bounded by one in absolute value, giving
$\E|\sum_t(O_t-p_t)|\le\sqrt T$. It follows that
\[
 \begin{aligned}
 \E\sum_t O_t(w-z_t^\top v_t)
 &\le\sqrt T+\E\sum_t(p_t w-X^\top\mu_t)\\
 &\le\sqrt T+\E\sum_t\int(w-X^\top v)_+\,dM_t(v)
 \le\sqrt T+962\sqrt{TL}.
 \end{aligned}
\]
In the first line use $|w|\le1$ to bound $w\sum_t(O_t-p_t)$ before
taking expectations. Also $\E z_t^\top\mu_t=\E X^\top\mu_t$ because
$\mu_t$ is predictable. For the last inequality apply \eqref{eq:kernel}
to $v'_t=O_t v_t+(1-O_t)\mathbf1$. This vector is adapted and satisfies
$X^\top v'_t\ge w$. Its conditional law adds mass $1-p_t$ at $\mathbf1$
to $M_t$, which leaves the integral unchanged.

\paragraph{Delayed rewards.}
Let $\mathcal I_b$ be the set of steps in block $b$. At its end $d$,
each vector $\ind\{t\in\mathcal I_b\}(1-O_t)v_t$ is $\mathcal F_d$-measurable.
Using $w\le X^\top v_t$ and replacing $X$ by its conditional mean
$Q_b$ at that time gives
\[
 \E\sum_t (1-O_t)(w-z_t^\top v_t)
 \le \E\sum_b\sum_{t\in\mathcal I_b}(1-O_t)(Q_b-z_t)^\top v_t .
\]
Conditioning at step $t$ itself could lose a correlation between $X$
and the hidden reward. For example, let $v_t=(1/4,Y)$ for a hidden
$Y$ equally likely to be $0$ or $1/2$, and let all other vectors be
$(3/4,3/4)$. The comparator chooses the better coordinate. Its mean
is uniform both before and immediately after step $t$, yet its expected
gain over uniform play is $1/8$. Substituting that mean would give zero.

\paragraph{Posterior changes on delayed steps.}
In the stopped martingale $W_j$ above, let $D_j$ indicate an opponent
delay at step $a+j+1$ for $0\le j<B$, setting $D_j=0$ on padding.
The flag becomes measurable at time $(a+j+1)\wedge d$. Conditioning
one step earlier would ignore the effect of observing the flag.
For $i\in\{0,j\}$, condition at the time the flag becomes known to get
\[
 \E[D_j\KL(Q_b\|W_i)]
 =\E[D_j\KL(Q_b\|W_{j+1})]+\E[D_j\KL(W_{j+1}\|W_i)] .
\]
Indeed, the difference of the first two divergences is linear in $Q_b$
for fixed $W_i,W_{j+1}$. Its conditional expectation replaces $Q_b$
by $W_{j+1}$. Subtract the identity for $i=0$ from that for $i=j$
and use nonnegativity and $D_j\le1$ to obtain
\[
 \E[D_j\KL(Q_b\|W_j)]
 \le \E[D_j\KL(Q_b\|P_b)]+\E\KL(W_{j+1}\|W_j).
\]
On every path $\sum_j D_j\le K$, so summing the first term on the
right costs at most $K\E\KL(Q_b\|P_b)$. The second terms sum to
$\E\KL(Q_b\|P_b)$ by telescoping the expected entropy drops.
Summing over blocks and applying the squared distance bound gives
\[
 \E\sum_{b,j}D_{b,j}\|Q_b-W_{b,j}\|_1^2\le4(K+1)\log n .
\]
Since $\|v_t\|_\infty\le1$, Cauchy--Schwarz and the opponent's
expected delay count bound the expected shortfall on delayed steps by
\[
 \sqrt{(5B\log n)\,4(K+1)\log n}\le\sqrt{40}\,U\le7U .
\]

\paragraph{From play to a certificate.}
Since $U\ge\sqrt{TL}\ge\sqrt T$, each player's expected total shortfall
$\E\sum_t(w-z_t^\top v_t)$ is at most $970U$. Given the matrix and
public past, the two terms $(z_t^{\rm r})^\top v_t^{\rm r}$ and
$(z_t^{\rm c})^\top v_t^{\rm c}$ have conditional means
$(z_t^{\rm r})^\top A z_t^{\rm c}$ and $1-(z_t^{\rm r})^\top A z_t^{\rm c}$.
This uses only the marginal action laws. Taking $v_C=w^{\rm r}$
and $v_R=1-w^{\rm c}$ and adding the shortfalls gives
$\E(v_C-v_R)\le1940 U/T$. On every completed play, the dual strategies
of Section~\ref{sec:one-step} certify $[v_R,v_C]$ on the grid matrix
using only the played rows and columns.

\paragraph{Deterministic trees and truncation.}
Fix the policy table. A finite random tape can supply all draws in
advance. Independently sample a proposal pair for each time, player
and possible history at the start of the block. Given this pair,
sample the rule's outcome independently for each possible current
history. Fix any tape of positive probability.

At the start of each block keep any grid matrix consistent with the
public history. After the first batch choose one that also agrees with
the proposed lines. Simulate the block on this completion with the
fixed tape. Inductively, the played labels and flags agree with those
on the actual grid input. Every ordinary line was proposed, and a
delayed action reveals no new payoffs until the block ends. The second
batch can therefore request all played lines in the block. Update the
completion with the answers. The true grid input is always an admissible
completion. The two batches read at most $4nB$ and $2nB$ entries,
respectively, even with padding to fixed list lengths.

Let $N$ count the nonempty blocks before truncation. Stop after at most
$m$ blocks and allow a default output if play is incomplete. Pad unused
batches. Declare failure unless the tree returns a valid grid certificate
of width at most $2^{15}U/T$. On every path,
\[
 \ind\{\text{failure}\}\le
 \frac{T(v_C-v_R)}{2^{15}U}+\frac{N}{32T/B}.
\]
Indeed, if each term on the right is at most one, then $N\le32T/B\le m$
and the completed certificate meets the width bound. Otherwise the
inequality follows from nonnegativity.

\paragraph{Removing the prior.}
For each deterministic tree obeying the caps, record one success bit
per grid matrix. Validity requires that the row strategy secure the
lower endpoint against every column and that the column strategy secure
the upper endpoint against every row. There are finitely many bit patterns.
For each prior, the width and block estimates give expected failure
at most $1940/2^{15}+1/16<1/8$, so some fixed tape attains this bound
on average under the prior. Its tree respects the caps even outside
the support of the prior.

Finite minimax on the bit patterns gives one mixture with failure at
most $1/8$ on every grid matrix. Choose one tree per pattern. For $d$
patterns take $2^k>16d$, round the weights down to multiples of $2^{-k}$
and give the remainder to one pattern. This increases failure by at
most $d/2^k<1/16$ on any input, leaving success above $3/4$.

Within each batch query only distinct addresses missing from the cache.
Feed the rounded answers to the tree, including cache hits. Induction
over batches gives the same output as on the grid matrix. On success,
expanding the interval by $1/J$ at each end certifies the original
matrix with width at most $s$ and preserves the midpoint. Over all
$2m$ batches, including padding, we pay once per distinct address,
hence at most $\min\{n^2,6nBm\}$ times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:batch}]
Put $T=\lceil10^{11}R_s\rceil$ and $\ell=\log n$. Concavity gives
$R_s\ge\log(1+n)$, so $T\le(10^{11}+2)R_s$. If $T\ge n$, reading the
entire matrix in one batch meets both bounds.

Suppose $T<n$. Set $L=\log(\mathrm e n/T)$, $x=ns^2$ and
$y=\log(1+x)$. We have $x>1$, since otherwise $\log(1+x)\ge x/2$
would give $T\ge n$. Thus $10^{11}y\le Ts^2\le(10^{11}+2)y$.
In particular $n/T\le x$, so $L\le3y$. Conversely,
$1+x\le2(n/T)(10^{11}+2)y$. Taking logarithms and using
$\log y\le y/2$ gives $y\le100L$. With $U=\sqrt{TL}$ and an integer
$J>4/s$ we obtain $2^{15}U/T+2/J\le s$.

For sufficiently large $n$ depending only on $\beta$, the assumption
$s\le n^{-\beta}$ gives $s^{1/3}\ell\le1$ and we have $\ell\ge1$.
Set $r=s^{2/3}$ and choose
\[
 B=\left\lfloor\frac{Tr}{10^5\ell}\right\rfloor,\qquad
 K=\left\lceil\frac{20B^2\ell}{T}\right\rceil .
\]
Because $Tr^3=Ts^2\ge5\cdot10^{10}$ and $r\ell\le1$, the quantity
inside the floor is at least two. Thus $3B\le T$,
$T/B\le2\cdot10^5\ell/r$ and $20B^2\ell\le KT$.
Using $Ts^2\le100(10^{11}+2)L$ gives the remaining condition,
\[
 BK\ell^2
 \le \frac{20(B\ell)^3}{T}+B\ell^2
 \le \frac{20T^2s^2}{10^{15}}+\frac{T}{10^5}
 \le TL .
\]
The finite bound now yields $O(nT)=O(nR_s)$ queries and
$O(T/B)=O(s^{-2/3}\log n)$ batches. Since $s^{1/3}\ell\le1$,
the latter is also $O(1/s)$. In the finitely many smaller dimensions,
increase $C_\beta$ to cover one full read.
\end{proof}

\paragraph{Finite search for rational accuracy.}
For rational $s$ we can choose all parameters by rational interval
arithmetic. Use the following open intervals, choosing $T$ first and
$B,K$ only if batching is needed.
\[
 10^{11}R_s<T<(10^{11}+2)R_s,\quad
 \frac{Tr}{2\cdot10^5\ell}<B<\frac{Tr}{10^5\ell},\quad
 \frac{20B^2\ell}{T}<K<\frac{20B^2\ell}{T}+2.
\]
If $T\ge n$, read the full matrix. Otherwise test $\ell>1$ and
$s^{1/3}\ell<1$ for batching, and in parallel test $\ell<2$ or
$s^{1/3}\ell>1/2$ for a full read. Refine the intervals until one
branch is certified. The overlap ensures termination, and a full read
on this second test affects only bounded dimensions.

Each required interval has length greater than one. These choices at
most double the additive $T/10^5$ term in the bound on $BK\ell^2$.
A rational $\sqrt{TL}<U<2\sqrt{TL}$ still gives $2^{15}U/T<s/2$.
For each restricted grid game choose the lexicographically first
optimal vertex. These choices give a finite set of possible outputs.
Add a default output and enumerate the capped trees with outputs in
this set. Rational arithmetic decides the success bits. A linear
program finds a mixture, which we round as above. This search gives
no efficient running-time bound.

\Needspace{10\baselineskip}
\section{Estimating the value with fixed comparators}\label{sec:general}

We prove the estimation upper bound of Theorem~\ref{thm:main}.
When the average payoff falls below the value, a fixed optimal row
strategy gains at least the shortfall against the same columns.
An optimal column strategy gives the reverse bound. We use Tsallis
regularization~\cite{TS} to control these two gains. Bounding the
saddle-point gap would also require a comparison against best responses
chosen after seeing the empirical strategies.

\begin{proposition}\label{prop:general}
For every $n\ge1$ and $0<s<1$, one algorithm with a finite random tape
estimates $\val(A)$ to error $s/2$ with probability at least $2/3$ on every
$A\in[0,1]^{n\times n}$. It uses at most $T=\lceil 10^6 n/s^2\rceil$ batches and
at most $3000003\min\{n^2,n/s^2\}$ distinct queries on every run.
\end{proposition}

\begin{proof}
We first allow exact sampling and later round only the sampling probabilities. Set $\eta=T^{-1/2}$. Each player
starts with $z=0$ and chooses a mixed strategy by the rule
\[
 x(z)=\arg\min_{p\in\Delta_n}\{R(p)+p^\top z\},
 \qquad R(p)=-2\sum_i\sqrt{p_i}.
\]
Write $x,y$ for the current strategies and $u$ for the uniform
distribution. At each step draw four independent actions according to
\[
 I\sim x,\qquad J\sim y,\qquad K\sim r=(x+u)/2,\qquad L\sim (y+u)/2.
\]
The players use $(I,J)$ for play and $K,L$ for exploration.
Query $A_{IJ},A_{KJ},A_{IL}$ in one batch, reusing cached entries.
The row player faces losses $\ell_i=1-A_{iJ}$ and updates
$z\gets z+\eta g$ with $g=e_K\ell_K/r_K$. The column player faces
losses $A_{Ij}$ and uses $g=2e_L A_{IL}/(y_L+1/n)$ in the same update.
Return the average of the $T$ payoffs $A_{IJ}$.

\paragraph{Regret for the estimated losses.}
Write $\Phi(z)$ for the minimum in the strategy rule.
For any $a>-\min_i z_i$, completing the square gives
\[
 R(p)+p^\top z=-a-\sum_i\frac1{z_i+a}
      +\sum_i\frac{((z_i+a)\sqrt{p_i}-1)^2}{z_i+a}.
\]
Choose the unique $a$ for which $\sum_i(z_i+a)^{-2}=1$, as the sum
decreases continuously from infinity to zero. Then $x_i(z)=(z_i+a)^{-2}$
makes every square vanish, so the first two terms give $\Phi(z)$.
For $v\ge0$, using the same $a$ at $z+v e_K$ gives a lower bound.
With $b=z_K+a$,
\[
 \Phi(z+v e_K)-\Phi(z)\ge\frac{v}{b(b+v)}
 \ge x_K(z)v-x_K(z)^{3/2}v^2 .
\]
Set $v=\eta g_K$ and sum over the updates. Since $\Phi(0)=-2\sqrt n$
and $\Phi(z)\le R(p)+p^\top z\le p^\top z$, telescoping gives, for
every fixed $p\in\Delta_n$,
\[
 \sum_{t=1}^T (x_t-p)^\top g_t
 \le \frac{2\sqrt n}{\eta}+\eta\sum_{t=1}^T x_{t,K_t}^{3/2}g_{t,K_t}^2 .
\]

\paragraph{From estimated to realized losses.}
Condition on the past and on the current column $J$. The estimator
satisfies $\E g=\ell$. The bound $r_i\ge x_i/2$ gives
\[
 \E[x_K^{3/2}g_K^2]=\sum_i x_i^{3/2}\ell_i^2/r_i
 \le 2\sum_i\sqrt{x_i}\le2\sqrt n.
\]
The realized excess loss over $p$ differs from its estimate by
$D=\ell_I-p^\top\ell-(x-p)^\top g$. This difference has conditional
mean zero. Since $I,K$ are independent and $r_i\ge 1/(2n)$,
\[
 \Var(D)\le 1+\sum_i (x_i-p_i)^2\ell_i^2/r_i
 \le 1+2n\|x-p\|_2^2\le 5n.
\]
Conditioning on $I$ gives the corresponding bounds for the column player.

Fix an optimal strategy $p$ for each player, used only in the analysis.
For each player, in row notation, put
\[
 U=2\sqrt n+\eta^2\sum_t x_{t,K_t}^{3/2}g_{t,K_t}^2,\qquad
 M=\eta\sum_tD_t,\qquad S=U\sqrt n+M^2+n ,
\]
where the sums run over any prefix of play. The cumulative excess loss
$d=\sum_t(\ell_{t,I_t}-p^\top\ell_t)$ satisfies $\eta d\le U+M$
by the regret bound. Thus $\eta d\sqrt n\le S$, since
$M\sqrt n\le M^2+n$.

Given the past, $U\sqrt n$ and $M^2$ have expected increments at most
$2\eta^2 n$ and $5\eta^2 n$, respectively, since the cross term in
$M^2$ has mean zero. This gives the looser bound $12\eta^2 n$ for $S$.
The two potentials sum to $6n$ initially and have final expected sum at most
$6n+24T\eta^2 n=30n$.

Let $\bar h$ be the average payoff. The optimal row strategy guarantees
at least $\val(A)$ against every $J_t$, so the row player's $d$ is at
least $T(\val(A)-\bar h)$. Likewise the column player's $d$ is at least
$T(\bar h-\val(A))$. If $|\bar h-\val(A)|>s/2$, the two nonnegative
potentials therefore sum to more than $\eta(Ts/2)\sqrt n\ge500n$.
Markov's inequality bounds the failure probability by $30/500<1/4$.

\paragraph{A finite random tape.}
Set $b=\lceil\log_2(12Tn^4+1)\rceil$ and $N=2^b$. At each step round the joint probabilities of the
four draws down to multiples of $1/N$. Assign the remaining units
of $1/N$ to distinct outcomes in a fixed order. This changes the
conditional law by at most $n^4/N$ in total variation. Retain the
original denominators in both updates, so identical draws give
identical states. Coupling the two laws maximally at each common
history bounds the probability of any discrepancy by $Tn^4/N<1/12$.
The rounded algorithm thus fails with probability at most
$1/4+1/12=1/3$. A tape of $Tb$ independent fair bits suffices, with each block of $b$ bits giving a uniform draw from $[N]$. Local computations, including solving the normalization equation and rounding the joint probabilities, still use exact arithmetic.
Caching limits the number of distinct queries to $\min\{n^2,3T\}$,
which gives the stated bound.
\end{proof}

\Needspace{14\baselineskip}
\section{An explicit estimation lower bound in every dimension}\label{sec:vlb}

Theorem~\ref{thm:main} gives the sharp asymptotic rate. Here we give
a direct argument with an explicit constant valid even at small $n$.
A row with average payoff $1-1/n$ can earn zero against a single column.
We construct auxiliary rows that convert a large signed sum in any one
candidate row into a payoff guarantee against every column. The same
sum determines the advantage of an adaptive test for detecting that row.

\begin{theorem}\label{thm:vlb}
For $n\ge1$ and $0<s<1$, suppose an estimator achieves error at most $s/2$ with probability at least $2/3$ on every binary $n\times n$ input. Its worst-input expected number $Q$ of distinct queries satisfies
\[
 Q\ge 10^{-23}nD,\qquad D=\min\left\{n,\ s^{-2},\ \frac{\sqrt{\log(2+ns)}}{s}\right\}.
\]
The number of rounds is unrestricted.
\end{theorem}

In particular, $s\le C/n$ gives a quadratic lower bound
$\Omega_C(n^2)$ for every fixed $C>0$. For $s\ge n^{-\alpha}$ with
fixed $0<\alpha<1/2$, Theorem~\ref{thm:vm} already gives the sharp order.
At $s=1/\sqrt n$, the quadratic lower bound requires the stronger
argument in Appendices~\ref{app:forest} and~\ref{app:kernel}.

\Needspace{8\baselineskip}
\subsection{An exceptional row and an adaptive test}
\begin{proof}[Proof of Theorem~\ref{thm:vlb}]
We first prove $Q\ge nr/18$ for $r=\min\{n,\lceil 1/s\rceil-1\}$.
Independently in each row, place one zero uniformly among the first
$r$ entries and set all other entries to one. The uniform strategy on
these $r$ columns holds the payoff to $1-1/r$. Changing the zero in
any one row to a one raises the value to $1$. Since $1/r>s$, no
estimate can succeed on both inputs.

Fix the random tape, a target row, and all entries outside it.
Let $A_a$ have its target zero in column $a\in[r]$, and let $B$ have
an all-ones target row. Write $w$ for the success indicator and set
$b_a=w(A_a)+w(B)-1$. Let $c_{ab}$ indicate whether the algorithm
queries column $b$ in the target row on input $A_a$.

If $c_{ab}=c_{ba}=0$, the runs on $A_a$ and $A_b$ agree. At the first
batch with different answers, the common query list would have to
contain $a$ or $b$ in the target row, contradicting the hypothesis.
The common transcript omits both positions, even when $a=b$, so it
also occurs on $B$. The disjoint accuracy intervals give
$(b_a)_+(b_b)_+\le c_{ab}+c_{ba}$. Summing over ordered pairs
and completing the square gives
\[
 2\sum_{a,b}c_{ab}\ \ge\ \left(\sum_a (b_a)_+\right)^2
 \ \ge\ (2r/3)\sum_a b_a-r^2/9.
\]
Divide by $r$, average over the other rows, and sum over target rows.
The left side now counts twice the expected number of distinct reads
in the first $r$ columns on the original random input. Averaging over
tapes and using $\E b_a\ge1/3$ gives $2Q\ge nr/9$. If $sD<10^6$,
then $D\le10^6\min\{n,1/s\}\le 2\cdot10^6r$, which proves the theorem
in this range.

\paragraph{Block sizes.}
Assume henceforth that $x=sD\ge10^6$. By definition,
$x\le ns$, $xs\le1$, and $x^2\le\log(2+ns)$.
We use $m=\lfloor n/4\rfloor$ candidate rows and
$k=\lfloor x^2/10^{10}\rfloor$ blocks of columns.
Then $m\ge n/8$, $k\ge100$, and $10^5\sqrt k\le x\le10^6\sqrt k$.
Let $W=2^h$ be the largest power of two at most $1/(8192s\sqrt k)$.
This upper bound is at least one since $s\sqrt k\le xs/10^5$.
Rounding down loses at most a factor of two, so
\[
 8192skW\le\sqrt k\le16384skW,\qquad D\le10^{11}kW,\qquad 2kW\le n.
\]
The last two inequalities follow by comparing $\sqrt k$ with $x=sD$.
To bound the number of auxiliary rows, note that
$4k\le\log(2+ns)$ gives $2^{4k}\le2+ns$ and hence $8\cdot2^{2k}\le ns$.
Using $sW\le1$ and $k\le2^k$ yields $4\cdot2^k(W+k)\le n$.

\Needspace{7\baselineskip}
\paragraph{Exact cancellation.}
Index the columns of a ternary matrix by
$(g,j)\in\mathbb Z/k\mathbb Z\times J$, where $J=\{0,1\}^h$.
Each candidate has one hidden position $t_g\in J$ with sign
$y_g\in\{-1,1\}$ per block. Its entries and row sum are
\[
 X(g,j)=y_g\ind_{\{j=t_g\}},\qquad S=\sum_g y_g.
\]

The following auxiliary rows are common to all inputs. For $q\in J$,
let $\chi_q(j)=\prod_{i:q_i=1}(2j_i-1)$. Factoring over coordinates
gives $\sum_j\chi_q(j)=0$ for $q\ne0$ and
$\sum_q\chi_q(t)\chi_q(j)=W\ind_{\{t=j\}}$.
For $a\in\{-1,1\}^k$, $q\in J$, and $\ell\in\mathbb Z/k\mathbb Z$,
define the Walsh rows and cyclic shift rows by
\[
 U_{a,q}(g,j)=\ind_{\{q\ne0\}}a_g\chi_q(j),\qquad
 V_{a,\ell}(g,j)=(a_{g+\ell}-a_g)/2.
\]
Each of these $2^k(W+k)$ rows has sum zero. For a given candidate,
choose $a(q)_g=-y_g\chi_q(t_g)$. The Walsh identity and the sum over
cyclic shifts give, at column $(g,j)$,
\[
 \sum_q U_{a(q),q}=y_g-WX,\qquad
 2\sum_\ell V_{y,\ell}=S-ky_g.
\]
The first sum cancels the variation within each block of $WX$.
The second cancels the differences between blocks after scaling by $k$.
In vector form, $kW X+k\sum_q U_{a(q),q}+2\sum_\ell V_{y,\ell}=S\ind$.
The coefficients sum to $2kW+2k$, counting the zero rows. Normalizing
gives a mixed strategy with constant payoff $S/(2kW+2k)$.

To obtain a binary game, replace $-1,0,1$ by the all-zero, identity,
and all-one $2\times2$ matrices, respectively. In the block for $u$,
either player can split mass equally between the two copies to give
expected payoff $(1+u)/2$ against either opposing copy. The game has
$2(m+2^k(W+k))\le n$ rows and $2kW\le n$ columns. Duplicate fixed rows
and columns to reach $n\times n$.

If every candidate has $S\le0$, the uniform strategy on the original
columns, split equally between copies, gives value at most $1/2$.
If some candidate has $S\ge\sqrt k/512$, the corresponding row
mixture, split in the same way, guarantees
$1/2+S/(4kW+4k)\ge1/2+2s$ by $8192skW\le\sqrt k$.

\Needspace{7\baselineskip}
\paragraph{Two input distributions.}
Under the reference law $P$ for a single candidate, all positions and
signs are independent and uniform. Write $S_\pm=(\pm S)_+$ and
$M=\E_P S_+=\E_P S_-$. Independence gives $\E_P S^2=k$ and
$\E_P S^4=3k^2-2k$. Splitting at $|S|=2\sqrt k$ gives
$kS^2\le2k^{3/2}|S|+S^4/4$. Taking expectations and using
$\E_P|S|=2M$ yields $M\ge\sqrt k/16$.

Define $P_\pm$ by weighting $P$ by the positive and negative parts of
$S$, respectively. For any test $f$ we then have
\[
 \frac{dP_\pm}{dP}=\frac{S_\pm}{M},\qquad
 M(\E_+ f-\E_- f)=\E_P[Sf].
\]
Under $P_-$ we have $S\le0$, whereas
$P_+\{S<\sqrt k/512\}\le\sqrt k/(512M)\le1/32$.
The \emph{weak} distribution draws all $m$ candidates independently
from $P_-$. The \emph{strong} distribution replaces one uniformly
chosen candidate with an independent draw from $P_+$. The value is
always at most $1/2$ in the weak case and is at least $1/2+2s$ with
probability at least $31/32$ in the strong case.

\Needspace{7\baselineskip}
\paragraph{Testing a single row.}
Fix one candidate as the target, fix all other candidates, and consider
a finite adaptive binary query tree with output $|f|\le1$.
Charge the target once for each distinct binary address read in any
of its row copies, including padding. Different addresses can encode
the same $X(g,j)$ and still count separately. Repeated reads of an
address use the cache. At each node let $b$ count charges from that
node onward. Set $L=kW/10^7$ and $\eta=\sqrt k/128$. We will show
that at the root
\[
 \E_+ f-\E_- f\le 1/16+(2/L)\E_- b.
\]

Under $P$, record the ternary entry $X(g,j)$ at every charged read
for the analysis. The tree sees only the corresponding bit. Conditional
on this enlarged history, blocks remain independent since each reply
restricts only the block selected by the preceding history.
A nonzero ternary entry reveals both the position and the sign. In an
unresolved block, the position remains uniform over the $v$
unprobed locations and the sign is still independent and fair.
Let $\mu$ be the sum of the revealed signs, counting each block once.
This is the conditional mean of $S$. Let $F$ be the sum of $1-v/W$
over all unresolved blocks.

We track $\mu^2+F$. A probe at an untried location in an unresolved
block hits with probability $1/v$. A hit increases $\mu^2$ by one in
expectation and removes the block's contribution to $F$. A miss
reduces $v$ by one. The conditional expected increase in the potential is
\[
 \frac1v+\frac{v-1}{v}\left(1-\frac{v-1}{W}\right)
     -\left(1-\frac vW\right)=\frac{2-1/v}{W}\le\frac2W.
\]
For $v=1$ the probe always hits. A probe whose ternary answer is
already known leaves the potential unchanged. Thus $F$ offsets the
increased chance of a hit as the search narrows.

\paragraph{Charging the cost under $P_-$.}
To control trees that concentrate many reads on a single row, introduce
a real parameter $l\in[0,L]$ for the remaining allowance in the analysis.
At every node, conditional on the enlarged history, we claim that
\[
 \E\!\left[\eta Sf-\frac{2\eta}{L}S_-(L-l+b)\right]
 \le \frac{\eta^2}4+\mu^2+F+\frac{2l}{W}.
\]
The factor $S_-$ converts the expected charge under $P$ into a cost
under $P_-$ at the root.

We prove the claim by backward induction. At a leaf, $f$ is constant
and the left side is at most $\eta|\mu|\le\eta^2/4+\mu^2$.
An uncharged read has a fixed answer, so the child bound applies
unchanged. At a charged node with $l\ge1$, condition on the ternary
reply and apply the child bound with parameter $l-1$. If $b'$ counts
charges in the child, then $b=1+b'$ and $L-(l-1)+b'=L-l+b$.
Averaging over the reply, the decrease of $2/W$ in the last term
covers the expected increase in the potential.

If $l<1$ at a charged node, then $b\ge1$ and $L-l+b\ge L$. By
$|f|\le1$, the integrand is at most $\eta(|S|-2S_-)=\eta S$
pointwise. The leaf bound applies regardless of further reads.

At the root take $l=L$ and $\mu=F=0$. The right side is
$\eta^2/4+2L/W=k(2^{-16}+2\cdot10^{-7})\le k\,2^{-15}\le\eta M/16$ by $M\ge\sqrt k/16$. Divide by $\eta M$ and substitute
the two densities to obtain the single-row bound.

\Needspace{7\baselineskip}
\paragraph{From tests to expected cost.}
Let $N=\lfloor mL/64\rfloor$. In any tree of depth at most $N$,
the charges $b_i$ to the candidates satisfy $\sum_i b_i\le N$
on every path. For target $i$, average the single-row bound over the
other candidates drawn independently from $P_-$. Then average over $i$.
Writing $\E_0,\E_1$ for expectations under the weak and strong
distributions, respectively, we obtain
\[
 \E_1 f-\E_0 f\le \frac1{16}+\frac{2}{mL}\E_0\sum_i b_i
 \le\frac1{16}+\frac{2N}{mL}\le\frac18.
\]

Fix the estimator's random tape. The stopping time has a finite
maximum on this tape because there are finitely many binary inputs.
Process each batch in a fixed order, answering repeat queries from
the cache. Cut off the simulation just before the $(N+1)$st distinct
read. This gives a tree of depth at most $N$. Let $f=0$ on cutoff
and otherwise set $f=\ind_{\{\widehat v\ge1/2+s\}}$, where
$\widehat v$ is the estimate.

Let $H$ and $C$ denote success and cost in the original run, and let
$v$ be the value. Put $p=2/(N+1)$ and $G=\ind_H-pC$.
On cutoff, $C\ge N+1$ and hence $G\le-1$. Without cutoff, a successful
estimate gives $f=0$ if $v\le1/2$ and $f=1$ if $v\ge1/2+2s$. Thus
\[
 G\le1-f+\ind_{\{v>1/2\}},\qquad
 G\le f+\ind_{\{v<1/2+2s\}}.
\]
Average the first inequality under the weak distribution and the
second under the strong distribution. For this fixed tape, the sum
is bounded by $1+(\E_1 f-\E_0 f)+1/32\le1+1/8+1/32$. We can now
integrate over tapes using only the measurable scores of the original
estimator. The success guarantee and the definition of $Q$ give
\[
 2(2/3-pQ)\le 1+1/8+1/32,\qquad pQ\ge1/20.
\]
Consequently $Q\ge(N+1)/40>mL/2560\ge mkW/10^{11}$.
Since $n\le8m$ and $D\le10^{11}kW$, this proves $Q\ge10^{-23}nD$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Exact cancellation with random balanced rows}
Theorem~\ref{thm:vlb} uses only the deterministic rows above.
Lemma~\ref{lem:vlb-hull} gives a probabilistic alternative. With probability
at least $1-10^{-3}$, a linear number of random rows of fixed Hamming weight
suffices to realize a constant payoff vector by mixing.

\begin{lemma}\label{lem:vlb-hull}
Fix integers $m\ge4$ and $t\in[m/3,2m/3]$. Let $Z$ be a uniform binary vector
of length $m$ with exactly $t$ entries equal to $1$. Take $C=10^{12}$.
For $M\ge Cm$, the convex hull of $M$ independent samples contains
$(t/m)\mathbf 1$ with probability at least $1-10^{-3}$.
\end{lemma}
\begin{proof}
We first bound the expected positive part of each projection
parallel to the hyperplane of vectors with coordinate sum $t$. Fix $w$ with
$\sum_j w_j=0$ and $\|w\|_2=1$. Put $X=w^\top Z$, and let $X_{ij}$
be the same inner product after swapping coordinates $i,j$ of $Z$.
For $\delta_{ij}=X-X_{ij}=(w_i-w_j)(Z_i-Z_j)$, summing over ordered
pairs gives $\sum_{ij}\delta_{ij}=2mX$ and
\[
 2m/3\le\sum_{ij}\delta_{ij}^2\le2m.
\]
The upper bound follows by dropping $(Z_i-Z_j)^2$. For the lower
bound, expand the sum as $2\sum_i w_i^2\sum_j(Z_i-Z_j)^2+4X^2$
and use $\min(t,m-t)\ge m/3$. Swapping $i,j$ preserves the law of
$Z$ and negates $\delta_{ij}$, so
\[
 4m\E[Xf(X)]=\E\sum_{ij}\delta_{ij}(f(X)-f(X_{ij})).
\]
Taking $f(x)=1,x,x^3$ in turn gives $\E X=0$, $\E X^2\ge1/6$, and
$\E X^4\le2\E X^2$. For the last bound, use
$(x-y)(x^3-y^3)\le2(x-y)^2(x^2+y^2)$. By swap symmetry the right
side of the identity is then at most
$4\E[X^2\sum_{ij}\delta_{ij}^2]\le8m\E X^2$.
Since $x^2\le2|x|+x^4/4$, we obtain
$\E(X)_+=\E|X|/2\ge\E X^2/8\ge1/48=:c_0$.

For each sample tuple whose convex hull
omits $(t/m)\mathbf 1$, strictly separate the target from that hull
within the affine space of vectors with coordinate sum $t$. The normal
can be chosen to be a unit vector $w$ of coordinate sum zero. Its inner
product with the target vanishes, so we may orient it to have negative
inner product with every sample. Let $V$ be the finite set consisting
of one such normal for each failing tuple, together with zero.

Write $f_w(z)=(w^\top z)_+$. Let $Y_i$ be the samples and
$\epsilon_i$ be independent uniform signs, independent of the $Y_i$.
Symmetrization and contraction give
\[
 \E\sup_{w\in V}\left(\E f_w(Z)-M^{-1}\sum_i f_w(Y_i)\right)
 \le \frac2M\E\sup_{w\in V}\sum_i\epsilon_i f_w(Y_i)
 \le \frac2M\E\left\|\sum_i\epsilon_i Y_i\right\|_2
 \le 2\sqrt{t/M}.
\]
For the first inequality, replace the population mean by the expected
mean of an independent sample. Move the supremum inside that expectation,
randomly swap each pair of samples independently, and bound the supremum
of the difference by the sum of the two suprema.

For the second inequality, condition on the samples and all signs
except $\epsilon_i$. Write $A_w$ for the sum of the terms other than
the $i$th. Averaging over the two signs gives half the supremum over
$w,v\in V$ of $A_w+A_v+f_w(Y_i)-f_v(Y_i)$. The last difference is at
most $|(w-v)^\top Y_i|$. By exchanging $w,v$ inside the supremum,
we may drop the absolute value. This replaces the positive part in
the $i$th term by the linear projection. Repeat for every sign and
use $\|w\|_2\le1$. Finally, the expected squared norm of the signed
sum is $Mt$ since $\|Y_i\|_2^2=t$.

The supremum on the left is nonnegative because $0\in V$. Whenever
the hull misses the target, its chosen normal gives empirical mean
zero and population mean at least $c_0$. Markov's inequality bounds the
failure probability by $2\sqrt{t/M}/c_0\le96\cdot10^{-6}<10^{-3}$.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Weighted records and the limits of moment matching}\label{sec:centered}

What happens to the argument of Theorem~\ref{thm:vm} as $s$ approaches
$n^{-1/2}$? Centering the column multipliers yields a lower bound
uniform in $s$. At fixed large $x=ns^2$, however, one batch of
$O_x(n^2/\log n)$ reads already distinguishes the two laws below.
This explains the need for a different construction in
Appendices~\ref{app:forest} and~\ref{app:kernel}.

If $H_j$ indicates a mark of probability $\theta$, put
$T_j=(H_j-\theta)/(1-\theta)$. Given $b_i,T_j$, the sign $X_{ij}$ has
mean $b_iT_j$ and the bit $A_{ij}$ has mean $(1+b_iT_j)/2$.
The first observation in a fresh column now has mean $1/2$ even with
the row bias fixed. An algorithm can still use other rows to locate
promising columns and revisit earlier rows there.

\paragraph{Where this argument loses a logarithm.}
For $x$ between a large constant and $\sqrt n$, take $D=\log(2+x)$,
$L=\lceil40\log n\rceil$ and $\theta=\Theta(D/x)$. We match $L$ moments
with biases of magnitude at most $r=\Theta(sL/D)$ by allowing the
weak prior a small positive tail. We must show both that exceptional
rows seldom raise the value and that the algorithm cannot concentrate
too many queries on them.

For the set $S$ of distinct entries read, let $h=\sum_{(i,j)\in S}b_i^2$.
We weight each read by its actual squared bias in the posterior bound of
Section~\ref{sec:vm}. On paths with charge at most $H$ outside the row
being replaced, the exponent in the averaged likelihood bound is
$O(r^2\theta(H+nr^2))$. The extra $nr^2$ allows all reads of that row
at either real endpoint. Since $nr^2=o(H)$ for the choice below,
we can keep this exponent below $\log n$ with a budget
\[
 H\asymp\frac{\log n}{r^2\theta}\asymp\frac{nD}{\log n}.
\]
Ordinary rows contribute $O(s^2)$ per read, allowing order $H/s^2$
queries. To bound the contribution of an exceptional row $i$, we stop
when the other rows alone exhaust a fixed fraction of $H$. The same
stopping rule then applies to every choice of $b_i$, so we can compare
two biases through their midpoint.

\paragraph{Why we weight the records.}
A hard cutoff on $h$ would change the stopping rule when we change
one row. Instead we multiply each terminal test by $(1-h/H)_+^4$.
On a fixed record with $m$ reads in the row being changed, $h=h_0+mz^2$
as a function of its bias $z$. If $h_0\ge H$ the record contributes
zero. Otherwise dropping the positive part produces a polynomial with
error at most $(nr^2/H)^4$ on $[-r,r]$. This permits moment matching,
and the total error over $n$ replacements is
$O(\log^{12}n/n)$. We remove the weight only under the two original laws.

\begin{theorem}\label{thm:centered}
For all sufficiently large $n$, uniformly over $0<s<1$ on binary inputs, without a round limit,
\[
 \QV=\Omega\!\left(\min\{n^2,n/s^2\}
              \frac{\log(2+ns^2)}{\log n}\right).
\]
\end{theorem}
\begin{proof}
Put $x=ns^2$ and $D=\log(2+x)$. We first treat $X_0\le x\le\sqrt n$,
where $X_0=\exp(10^6)+10^{16}$. Set $k=10^6D/s^2$, $\theta=k/n$ and
$L=\lceil40\log n\rceil$.

\paragraph{Two sets of interpolation nodes.}
We need $P_+$ to place mass at least $\theta$ at zero and $P_-$ to
place very little mass above $-8s$. Outer nodes give the required
degree of interpolation. Inner nodes near $-8s$ reduce the weights
on the outer nodes enough to control both tails.

In units of $s$, use the parameters
\[
 d=\lceil D/1000\rceil,\qquad \nu=\frac{D}{1000L},\qquad
 C=e^{8000},\qquad B=\frac{e^{12000}L}{2D}.
\]
Put $u=4\log n/D$, $K=100e^{12000}$ and $r=Kus$. Here
$10^6\le D\le L$, $r\ge 2Bs$ and $r=o(1)$ uniformly in $x$.
For the Chebyshev nodes $c_{m,j}=\cos(j\pi/m)$, $0\le j\le m$,
write $\lambda_{m,j}(z)$ for the Lagrange weights at $z>1$.
They have signs $(-1)^j=T_m(c_{m,j})$. Interpolating $T_m$ therefore
gives $\sum_j|\lambda_{m,j}(\cosh t)|=\cosh(mt)\le e^{mt}$ for $t>0$.

Take inner nodes $a_i=8(c_{d,i}-\cosh 2)/(\cosh 2-1)$ in $[-16,-8]$.
The affine change of variable gives $\sum_i|\ell_i(0)|\le e^{2d}$ for
their Lagrange basis polynomials $\ell_i$. For the outer nodes,
interpolate in the squared coordinate. For $q=(j,\pm)$ put
\[
 u_q=\pm C\sqrt{\frac{\cosh \nu-c_{L,j}}{\cosh \nu-1}},
 \qquad w_q=\tfrac12\lambda_{L,j}(\cosh \nu).
\]
Since $\cosh \nu-1\ge \nu^2/2$ and $\nu\le1$, we have
$C\le|u_q|\le10C/\nu\le B$. Also $\sum_q|w_q|\le e^{D/1000}$.
The identity $\sum_q w_q f(u_q)=f(0)$ holds through degree $2L+1$.
Odd terms cancel in pairs, and the even part has degree at most $L$
in the Chebyshev coordinate.

Let $\mathcal U$ be the union of the node sets and put
$A(y)=\prod_i(1-y/a_i)$. Assign the weights
\[
 \omega(u_q)=\frac{w_q}{A(u_q)},\qquad
 \omega(a_i)=\ell_i(0)-\sum_q\omega(u_q)\ell_i(u_q).
\]
To verify this formula, subtract the inner interpolant
$\sum_i f(a_i)\ell_i$ from any $f$ of degree at most $2L+d+2$.
The difference vanishes at the $d+1$ inner nodes, so dividing by $A$
leaves a polynomial of degree at most $2L+1$. Applying the outer formula
to that quotient and using $A(0)=1$ gives
$\sum_{u\in\mathcal U}\omega(u)f(u)=f(0)$.

Each factor of $A(u_q)$ satisfies $|1-u_q/a_i|\ge |u_q|/32\ge1$.
Using $\ell_i(u_q)/A(u_q)=\ell_i(0)/(1-u_q/a_i)$, we obtain
\[
 \begin{aligned}
  1+\sum_i|\omega(a_i)|&\le1+(1+e^{D/1000})e^{2d}\le e^{D/10},\\
  \sum_q|\omega(u_q)|\,|u_q|^{12}
    &\le e^{D/1000}32^{d+1}C^{12-(d+1)}\le e^{-6D}.
 \end{aligned}
\]
The last step in each line uses $|d-D/1000|\le1$ and $D\ge10^6$.
Normalize the positive and negative parts of
$\sum_u\omega(u)\delta_{su}-\delta_0$ by their common mass
$Z=(1+\sum_u|\omega(u)|)/2$ to obtain $P_-$ and $P_+$, respectively.
They are supported on $[-r/2,r/2]$ and agree through degree $L$.
Since $1\le Z\le e^{D/10}$,
\[
 P_+(\{0\})=1/Z\ge e^{-D/10}\ge\theta,\qquad
 \max_{\sigma\in\{-,+\}}\E_{P_\sigma}
 \left[(|b|/s)^{12}\ind_{\{|b|>16s\}}\right]\le e^{-6D}\le x^{-4}.
\]
The same tail bound holds for powers $2$ and $4$. In particular both
priors satisfy $\E b^2\le10^4s^2$. Under $P_-$, only positive outer
nodes give $b>-8s$, so $\E_{P_-}(b+8s)_+^2\le4s^2x^{-4}$.

\paragraph{Ruling out a column mixture by sampling it.}
Select each row independently with probability $\rho\ge\theta$.
Suppose that given the selection and all latent parameters, the entries
of the selected rows are independent bits with means in $[p,3/4]$,
where $p\ge1/2$. Write $M$ for the number of selected rows. We bound
the probability that some column mixture holds every row to at most
$p-s$.

Given the matrix and such a mixture, draw $a=\lceil96/s^2\rceil$
independent columns from it. Each row's empirical payoff has variance
at most $1/(4a)$, so it reaches $p$ with probability at most
$1/(as^2)\le1/96$. By averaging, some multiset of $a$ columns has
at most $M/96$ selected rows reaching $p$. This holds also for $M=0$.

Now fix a multiset before drawing the bits, giving each column weight
equal to its multiplicity divided by $a$. Conditional on the selection
and parameters, let $I$ indicate that a given selected row reaches $p$.
The two-sided bound preceding Lemma~\ref{lem:edge-spread} gives
$\E I\ge1/24$ since the weighted mean is at least $p$. Hence
$\E e^{1/96-I}\le\exp(1/96-(1-e^{-1})/24)\le e^{-1/128}$.
By row independence and Markov's inequality, the probability that at
most $M/96$ rows reach $p$ is at most $e^{-M/128}$. Averaging gives
\[
 \E e^{-M/128}=(1-\rho+\rho e^{-1/128})^n
 \le e^{-n\rho/256}\le e^{-k/256}.
\]
The number of multisets has logarithm at most
$\log\binom{n+a-1}{a}\le a\log(\mathrm e(1+n/a))\le194D/s^2$.
Since $k/256=(10^6/256)D/s^2$, a union bound gives failure probability
at most $\exp(194D/s^2-k/256)\le\exp(-k/512)/100$.

\paragraph{Separating the values despite the positive tail.}
Draw the biases $b_i$ independently from the chosen prior and the
marks $H_j$ independently with probability $\theta$, independently
of the biases. Given these variables, draw independent signs $X_{ij}$
of mean $b_i(H_j-\theta)/(1-\theta)$ and set $A_{ij}=(1+X_{ij})/2$.
All conditional bit means lie in $[1/4,3/4]$ for large $n$.
Under $P_+$, each row has $b_i=0$ with probability at least $\theta$.
On those rows the bit means are $1/2$, so the multiset bound gives
$\Pr_+(v<1/2-s)\le1/100$.

Under $P_-$, write $P$ for the joint law of biases, marks and bits.
First change the sign mean on marked columns to $\min\{b_i,-8s\}$,
leaving everything else unchanged. Call this law $P^\circ$.
In the transposed complement, marked columns become rows with bit means
at least $1/2+4s$. Its value is $1-v$. The same bound with $p=1/2+4s$
therefore gives $P^\circ(E)\le\exp(-k/512)/100$ for $E=\{v>1/2-3s\}$.

To transfer this estimate to $P$, recall that the relative entropy of
bits of means $p,q\in[1/4,3/4]$ is at most $(p-q)^2/(q(1-q))$.
Only marked entries change, each by $(b_i+8s)_+/2$ in bit mean.
Conditional independence and the common latent law give
\[
 D_{\rm KL}(P\Vert P^\circ)
 \le 2nk\,\E_{P_-}(b+8s)_+^2\le 8k x^{-3}.
\]
For $t=k/512$, apply Jensen's inequality under $P$ to the logarithm
of $e^{t\ind_E}\,dP^\circ/dP$. This gives
\[
 D_{\rm KL}(P\Vert P^\circ)
 \ge tP(E)-\log\E_{P^\circ} e^{t\ind_E}
 \ge tP(E)-e^tP^\circ(E).
\]
Thus $tP(E)\le8kx^{-3}+1/100$ and $P(E)\le1/100$. We use the original
laws throughout the comparison of query records.

\paragraph{Charging each read its squared bias.}
Fix the random tape, order fresh reads within each batch as in
Section~\ref{sec:vm} and cap them at $q=\lfloor R\rfloor$, where
\[
 H=\frac{n}{10^{12}K^2u},\qquad T=\frac H4,\qquad R=\frac{H}{10^{20}s^2}.
\]
At a prefix $\tau$, let $Q_i$ be the columns already read in row $i$ and put
\[
 N_i=|Q_i|,\qquad h=\sum_i N_i b_i^2,\qquad h_{-i}=h-N_i b_i^2.
\]
The algorithm sees neither the biases nor the charge $h$. Still, $N_i$
can depend on $b_i$ through the replies. To justify the weight
$g(h)=(1-h/H)_+^4$ it suffices to control $\E\min\{h,T\}$, since
$1-g(h)\le(4/H)\min\{h,T\}$. Our choice of $H$ gives
\[
 r^2\theta H=4\cdot10^{-6}\log n,\qquad
 \delta:=\frac{nr^2}{H}=10^{12}K^4\frac{xu^3}{n}
 =O\!\left(\frac{\log^3 n}{\sqrt n}\right).
\]
In particular $\delta\le1$ and $n\delta^4=o(1)$ uniformly.

Fix all biases in $[-r,r]$, allowing auxiliary values. As before, the
likelihood of a fixed path factors by columns. Write $w_j$ for the
posterior probability that column $j$ is marked. A fresh sign $X$ in
row $a$ of that column changes $w=w_j$ according to
\[
 w'=\frac{w(1+b_aX)}{1+b_aX(w-\theta)/(1-\theta)},\qquad
 |w'-w|=\frac{w(1-w)|b_a|}{(1-\theta)|1+b_aX(w-\theta)/(1-\theta)|}
 \le 2|b_a|w .
\]
Here $\theta\le1/4$ and $r\le1/8$. Substituting $b_a^2$ for $r^2$ in
\eqref{eq:vm-drift} gives, for the potential $V$ of Section~\ref{sec:vm},
\[
 \E[V'\mid\mathcal F]\le(1+16\theta b_a^2)V,\qquad
 \E[V e^{-16\theta h}]\le 1 .
\]
Indeed the first inequality makes $Ve^{-16\theta h}$ a nonnegative
supermartingale starting at one. The second holds at every bounded
stopping time.

\paragraph{Comparing biases on the same tree.}
Fix $i$ and $b_{-i}$. Allow a stopping rule that uses these data and
the observed prefix but has no direct access to $b_i$ or the marks.
For every choice $b_i=b$, the same sign arrays lead to any given leaf
$\tau$. Write $\pi_b(\tau)$ for its probability and $w_j^0$ for the
posterior at that leaf with $b_i=0$. Incorporating row $i$ last gives
\[
 F_\tau(b):=\frac{\pi_b(\tau)}{\pi_0(\tau)}
 =\prod_{j\in Q_i}(1+b a_j),\qquad
 a_j=X_{ij}\frac{w_j^0-\theta}{1-\theta},\qquad
 A_i=\sum_{j\in Q_i}a_j^2.
\]
Indeed the marked and unmarked factors are $1+bX_{ij}$ and
$1-bX_{ij}\theta/(1-\theta)$. Mixing them with probabilities $w_j^0$
and $1-w_j^0$ accounts even for later reads of column $j$ in other rows.
The update bound $|w_j-w_j^0|\le2r w_j^0$ gives
$(1-2r)|w_j^0-\theta|\le |w_j-\theta|+2r\theta$. Thus by
\eqref{eq:vm-posterior},
\[
 A_i\le8\sum_j(w_j-\theta)^2+32r^2n\theta^2
 \le32\log V+32r^2n\theta^2 .
\]

\paragraph{The midpoint inequality.}
To bound how often an algorithm revisits a row with an exceptional bias,
we compare any fixed leaf statistic $0\le W\le1$ under biases $b,c$
in $[-r,r]$. Writing $\E_b$ for expectation under $\pi_b$ and
$m=(b+c)/2$, we claim
\[
 \E_b W\le 2\E_c W+4(b-c)^2\E_m A_i .
\]
Put $Z=(b-c)^2 A_i$. On each leaf,
\[
 \pi_b\pi_c=\pi_m^2\prod_{j\in Q_i}
 \left(1-\frac{(b-c)^2 a_j^2}{4(1+m a_j)^2}\right)
 \ge \pi_m^2(1-Z),
\]
since $|a_j|\le1$ and $r\le1/8$. Hence
$\sqrt{\pi_b\pi_c}\ge \pi_m(1-Z)$, which also holds when $Z>1$.
It follows that
\[
 \Delta=\pi_b+\pi_c-2\pi_m+2Z\pi_m
 \ge(\sqrt{\pi_b}-\sqrt{\pi_c})^2,\qquad
 \pi_b\le2\pi_c+2\Delta.
\]
Multiply the last inequality by $W$ and sum over leaves. Each law has
mass one, so the error is at most
$2\sum_\tau\Delta=4(b-c)^2\E_m A_i$, as claimed.

\paragraph{Stopping separately for each row.}
For row $i$, stop at the first prefix with $h_{-i}>T$, including the
crossing read, or at the end if the threshold is never crossed.
Let $N_i^*$ count reads in row $i$ by this time. On each path,
\[
 \sum_i N_i^*\le q,\qquad \min\{h,T\}\le\sum_i b_i^2 N_i^*,
\]
where $h$ denotes the final charge. All stops are prefixes of the same
run, and each read counts only in its own row. Also $h_{-i}\le h$ at
every step, so every stop includes the first read that takes $h$ above
$T$, or the whole run if no such read occurs.

Omitting row $i$ from the stopping criterion keeps the tree fixed as
$b_i$ varies. At the stop, $h\le T+(n+1)r^2$ for every $b_i\in[-r,r]$,
allowing for one read of overshoot and the entire row $i$.
Applying Jensen's inequality to the discounted potential gives
$\E_m\log V\le16\theta\E_m h$. Consequently
\[
 \E_m A_i\le B_*:=512\theta\bigl(T+(n+1)r^2\bigr)+32r^2n\theta^2
 \le 2000H .
\]

Take either prior $P_\sigma$ and keep $b_{-i}$ fixed. Put
$W_b=\E_b N_i^*$ and $\bar W=\E_{b\sim P_\sigma}W_b$. Apply the midpoint
inequality to $N_i^*/n$ and average over $c\sim P_\sigma$. Since
$(b-c)^2\le2(b^2+c^2)$ and $\E c^2\le10^4s^2$,
\[
 W_b\le2\bar W+8n B_*(b^2+10^4s^2).
\]
Use this estimate only on the tail $|b|>16s$. Elsewhere
$b^2W_b\le256s^2W_b$. The second and fourth tail moments give
\[
 \E_{b\sim P_\sigma} b^2 W_b
 \le 258s^2\bar W+8n B_*(1+10^4)s^4 x^{-4}.
\]
Average over the remaining biases and sum over $i$. Using
$\sum_i N_i^*\le q$, $n^2s^4=x^2$, $x\ge10^{16}$ and
$q\le H/(10^{20}s^2)$, we obtain
\[
 \E_\sigma\min\{h,T\}\le 258s^2q+160016000H/x^2\le H/1000+H/1000\le H/200 .
\]
It follows that $\E_\sigma[1-g(h)]\le1/50$ under each original law.

\paragraph{Replacing the priors in a weighted test.}
Return to the full tree with only the cap $q$. For a fixed terminal
test $0\le f\le1$, we compare the expectations of $f g(h)$ by replacing
one row prior at a time. Fix all other biases. On a leaf, write
$h_0=h_{-i}$. If $h_0\ge H$ both contributions vanish. Otherwise
replace $g(h_0+N_i b^2)$ by the polynomial
\[
 P_\tau(b)=\left(1-\frac{h_0+N_i b^2}{H}\right)^4 .
\]
For real $|b|\le r$ an error arises only if $h_0+N_i b^2>H$, and is
then at most $(N_i b^2/H)^4\le\delta^4$. On $|z|=r$ we have
$|P_\tau(z)|\le(1+\delta)^4\le16$. By the endpoint comparison of
Section~\ref{sec:vm},
\[
 \max_{|z|=r}|F_\tau(z)P_\tau(z)|
 \le16\bigl(F_\tau(r)+F_\tau(-r)\bigr)e^{2r^2 A_i}.
\]
At either real endpoint the charge is $h_r=h_0+N_i r^2$. On the
contributing leaves $h_r\le H+nr^2$. Use the bound on $A_i$ to write
$e^{2r^2 A_i}\le e^{64r^4n\theta^2}V^{64r^2}$. Factoring out the
discount and using concavity for $64r^2\le1$ gives
\[
 \begin{aligned}
 \E_{\pm r}\!\left[\ind_{\{h_0<H\}}e^{2r^2 A_i}\right]
 &\le e^{G}\bigl(\E_{\pm r}[Ve^{-16\theta h_r}]\bigr)^{64r^2}
 \le e^{G},\\
 G&=64r^4n\theta^2+1024r^2\theta(H+nr^2)\le\log n .
 \end{aligned}
\]
Here $nr^2\le H$ and $r^2\theta H=4\cdot10^{-6}\log n$.

Apply Cauchy's coefficient bound to $F_\tau P_\tau$. On $|b|\le r/2$
the remainder after degree $L$ is at most $2^{-L}$ times the maximum
modulus above. The two priors integrate the lower degrees identically.
Summing against $\pi_0$ and changing measure with $F_\tau(\pm r)$
bounds the difference due to the remainders by $64\cdot2^{-L}e^G$.
Replacing the cutoff costs at most $\delta^4$ under each mixture
because its record probabilities sum to one. Over the $n$ replacements,
\[
 \big|\E_- [f g(h)]-\E_+ [f g(h)]\big|
 \le n\bigl(64\cdot 2^{-L}e^G+2\delta^4\bigr)=o(1).
\]
The same function $g$ of the biases and the leaf appears in every
comparison, so the intermediate weighted expectations cancel. We pay
only $2/50$ to remove the weights under the two original laws. Thus the
unweighted difference is at most $1/10$ for all sufficiently large $n$.

\paragraph{Expected cost and the remaining tolerances.}
Each value bound fails with probability at most $1/100$. The score
comparison from Theorem~\ref{thm:vm} therefore gives
\[
 2\left(\frac23-\frac{2Q}{q+1}\right)\le 1+\frac1{10}+\frac2{100},
 \qquad Q\ge R/20=\Omega\!\left(\frac{n D}{s^2\log n}\right).
\]
For $x<X_0$ the required tolerance is smaller than $s'=\sqrt{X_0/n}$.
Using the same hard inputs as at $s'$ gives $\Omega(n^2/\log n)$ with
an absolute constant, sufficient since $\log(2+x)\le\log(2+X_0)$.
If $x>\sqrt n$, then $s>n^{-1/4}$ and $D/\log n\le2$. Apply
Theorem~\ref{thm:vm} with $\alpha=1/4$.
\end{proof}

\paragraph{How small can the support radius be?}
In the range $X_0\le x\le\sqrt n$, the support radius is optimal up
to constants for these moment conditions. Indeed, suppose two laws on
$[-Bs,Bs]$, $B>0$, agree through degree $L$, with
$P_+(\{0\})\ge e^{-D}$ and $\E_{P_-}(b/s+8)_+^2\le4x^{-4}$.
Set $k'=\lceil D\rceil$ and take the largest odd integer $a$ satisfying
$2k'(a-1)\le L$. Then $a=\Theta(L/D)$. By the multiple-angle formula,
\[
 p(t)=\frac{\sin(a\arcsin(t/B))}{at/B},\qquad p(0)=1,
\]
is a polynomial of degree at most $a-1$. On $[-B,B]$ we have
$|p(t)|\le1$ by $|\sin(av)|\le a|\sin v|$, and $|p(t)|\le B/(4a)$
when $|t|>4$. Matching $p(b/s)^{2k'}$ and applying the tail condition
on $|b/s|\le4$ gives
\[
 e^{-D}\le P_-(|b/s|\le4)+(B/(4a))^{2k'}
 \le x^{-4}/4+(B/(4a))^{2k'}.
\]
Thus $B\ge4a(e^{-D}/2)^{1/(2k')}\ge4a/\mathrm e$. Under these
conditions, shrinking the support alone cannot remove the logarithmic loss.

\paragraph{The cost of distinguishing these two laws.}
For $X_0\le x\le\sqrt n$, with equal prior odds and error at most $1/3$,
the optimal expected cost of distinguishing our two matrix laws is
$\Theta(nD/(Ls^2))$. The capped record bound limits success to
$1/2+1/50+o(1)$ at cap $q$. Giving a default answer at truncation shows
that any successful test exceeds $q$ with constant probability.
For the matching upper bound we first locate columns likely to be marked,
then test fresh rows for a bias of zero. We work with the unconditioned laws.

Put $t_i=b_i/s$, $T_j=(H_j-\theta)/(1-\theta)$ and $a=\lceil D\rceil$.
The weak tail bound and moment matching give the same $\E t_i\le-7$
under both priors. Start with $p_0=\lceil nD/L\rceil$ fixed candidate
columns. At stage $\ell=1,\ldots,a$, read each surviving column through
row $\lceil\ell/s^2\rceil$ and retain it if its average sign is at most
$-3s$. Given only a column's mark, its signs are independent with common
mean at most $-7s$ if marked and nonnegative otherwise. By Hoeffding's
inequality, a marked column fails at some stage with probability at most
$\sum_{\ell\ge1}e^{-8\ell}<0.001$. An unmarked one survives stage
$\ell$ with probability at most $e^{-9\ell/2}$. Summing this geometric
bound and using $\theta a=O(1)$ gives expected cost $O(p_0/s^2)$.

Set $N=\lfloor10^5 D^2/(Ls^2)\rfloor$. With probability at least
$0.99$, at least $N$ columns survive and at most $Ne^{-2D}$ survivors
are unmarked. Indeed the initial marked count has mean
$p_0\theta=(10+o(1))N$ and is at least $6N$ with probability $1-o(1)$
by independence. The expected numbers of marked losses and unmarked
survivors are at most $0.001p_0\theta$ and $p_0 e^{-9a/2}$.
Apply Markov's inequality at $5N$ and $Ne^{-2D}$, respectively.
The second failure probability is $O(e^{-3D/2}/D)$. No independence
between the column tests is needed. Take the first $N$ survivors as
$J_0$, returning a default answer if too few remain. On the stated
event $\bar T=N^{-1}\sum_{j\in J_0}T_j\ge1-2e^{-2D}$.

Read $J_0$ on $\lceil n/D\rceil$ fresh rows, disjoint from the screening
prefix since $(a+1)/x+1/D<1/2$. For each such row, take the real part
of the average of
\[
 \prod_{j\in J_0}(1+\mathrm i\omega X_{ij}/(sN))
\]
over $\omega$ distributed as the sum of $2a$ independent uniforms on
$[-1,1]$. This average is a deterministic polynomial integral. The
product has modulus at most $\exp(2a^2/(Ns^2))\le n^{1/8}$.

Under either fixed law, conditional on the screening data and marks,
these row statistics are independent. Given also $t_i$, for fixed
$\omega$ the product has conditional mean
\[
 \prod_{j\in J_0}(1+\mathrm i\omega t_iT_j/N)
 =\exp(\mathrm i\omega t_i\bar T)+O(L^2/N),
\]
by expanding the logarithm and using $|\omega t_i|=O(L)$. The error
is uniformly $o(e^{-D/10})$ since $x\le\sqrt n$ and
$L^2/N=O(\log^3 n/\sqrt n)$. A uniform variable on $[-1,1]$ has
characteristic function $\sin z/z$, with value one at zero. Thus the
conditional mean of a row statistic is
$\E[(\sin(t_i\bar T)/(t_i\bar T))^{2a}]+o(e^{-D/10})$.
Under the strong prior the atom at zero contributes at least
$e^{-D/10}$. Under the weak prior $|t_i|\ge8$, so the expectation
is at most $7^{-2a}$ on the stated event. The average over fresh rows
has conditional variance $O(Dn^{-3/4})=o(e^{-D/5})$.

Declare the strong law if the average exceeds $e^{-D/10}/2$.
Chebyshev's inequality gives conditional error $o(1)$ on the stated
event. The total expected cost is $O(p_0/s^2+nN/D)$ as claimed.
For fixed $x$, reading all $p_0$ columns in full suffices in one batch
at cost $O_x(n^2/\log n)$. The test gives no value guarantee on arbitrary
inputs.

\paragraph{The first record on which the laws can differ.}
Centering also has an exact finite consequence. For this calculation
take $d=2\lfloor D/2000\rfloor+1$, preserving $|d-D/1000|\le1$ and
making the number of interpolation nodes $h=2L+d+3$ even. Write
$\mu_\pm=\E_{P_\pm} b^h$. The priors agree through degree $h-1$,
but $\mu_+\ne\mu_-$ because the interpolation error at zero for a
monic polynomial of degree $h$ is $\prod_{u\in\mathcal U}(-su)\ne0$.

With fewer than $2h$ distinct reads on every path, the record laws
coincide. With a cap of $2h$, their maximum total variation distance is
\[
 \frac12\left(\frac{\theta}{1-\theta}\right)^{h}
          \left|\mu_+^2-\mu_-^2\right|.
\]
Reading a rectangle of two rows and $h$ columns in one batch attains it.

To see this, fix the tape. A feasible leaf with address set $E$ has
probability $2^{-|E|}\E\prod_{(i,j)\in E}(1+X_{ij}b_i T_j)$,
where the leaf fixes the signs and $T_j=(H_j-\theta)/(1-\theta)$.
View a term in the expansion as a set of edges between rows and columns.
For the term to differ under the two priors, some row must have degree
at least $h$. Every used column has degree at least two since $\E T_j=0$.
Thus at least $2h$ edges are necessary. At equality the term uses all
edges, with $h$ columns of degree two sharing a row of degree $h$.

Each column contributes $\E T_j^2=\theta/(1-\theta)$. If all remaining
edges meet one row, the row factors differ by $\mu_+^2-\mu_-^2$.
Otherwise the remaining row moments agree, and their product has
absolute value at most $\min\{\mu_+,\mu_-\}$ by H\"older's inequality,
since $h$ is even and their degrees sum to $h$. Multiplying by
$|\mu_+-\mu_-|$ therefore gives no larger a difference. Under fair
independent signs the leaf probabilities sum to $\sum 2^{-|E|}=1$.
Summing the absolute differences and dividing by two proves the bound.
Averaging over the tape cannot increase it, and the rectangle attains
equality on every leaf. The first nonzero discrepancy can be much
smaller than a constant testing advantage.

\paragraph{A one-batch test for rank-one means.}
Keep the independent row biases, independent column marks and conditionally independent signs of the centered model. For fixed $x\ge X_0$, a single batch of $O_x(n^2/\log n)$ reads suffices to distinguish \emph{any} two row priors satisfying the atom and tail conditions in the support bound, provided their sign means are valid. The test needs neither
moment matching nor a further restriction on the support.

More generally, under either law suppose the latent vector $T\in[-1,1]^n$
satisfies $a=n^{-1}\sum_j T_j^2\ge d$ with probability $1-o(1)$.
Draw independent identically distributed pairs $(t_i,W_i)$ independently
of $T$, with $|t_i|\le\sqrt n$ and $|W_i|\le1$. Given these variables,
draw independent signs with means $t_iT_j/\sqrt n$. Assume that $W_i$
is available from $O(n)$ predetermined extra reads in row $i$, or take
$W_i=1$. Suppose there are constants $d,\kappa,b,\eta>0$ such that
\[
 \E_-[(Wt+\kappa)_+]\le\kappa/4,\qquad
 \Pr_-(|t|\le b)\le\eta/4,\qquad \Pr_+(t=0)\ge\eta .
\]
Then one batch of $O(n^2/\log n)$ reads distinguishes the laws with
error $o(1)$. To recover the preceding case, use the same $T_j$ and
take $t_i=\sqrt n\,b_i$, $W_i=1$, $\kappa=8\sqrt x$, $b=4\sqrt x$ and
$\eta=e^{-D}$. The weak tail condition gives the first two inequalities
by Cauchy--Schwarz and Markov's inequality, respectively, and
$a$ converges in probability to $\theta/(1-\theta)>0$. For instance, take $d=\theta/(2(1-\theta))$.

Read two disjoint groups of $h=\lceil A n/\log n\rceil$ full rows and
the first group's scores in one batch. The first group estimates a
direction correlated with $T$. Put
\[
 m=h^{-1}\sum_{i\le h}W_it_i,\quad
 S_j=h^{-1}\sum_{i\le h}W_iX_{ij},\quad
 R=\sum_j S_j^2-nh^{-2}\sum_{i\le h}W_i^2.
\]
If $R<d\kappa^2/8$, declare the strong law. To justify this decision,
condition on the first group's parameters and $T$. The residuals
$U_j=S_j-mT_j/\sqrt n$ are independent and centered, with variance at
most $1/h$ and fourth moment $O(h^{-2})$ by expansion. Hence
\[
 \E R=a\left(m^2-h^{-2}\sum_{i\le h}W_i^2t_i^2\right),\qquad
 \operatorname{Var} R=O(n/h^2+m^2/h).
\]
It follows that $R=\E R+o(1+m^2)$ and $\|U\|_2^2\le2n/h$ with probability
$1-o(1)$. Under the weak law the empirical mean of $(W_it_i+\kappa)_+$
has variance at most $(\sqrt n+\kappa)\kappa/(4h)$, so with probability
$1-o(1)$ it is at most $\kappa/2$. Then $m\le-\kappa/2$ and
$h^{-1}\sum_{i\le h}|W_it_i|=-m+2h^{-1}\sum_{i\le h}(W_it_i)_+
\le |m|+\kappa$. Thus
$h^{-2}\sum_{i\le h}W_i^2t_i^2\le\sqrt n(|m|+\kappa)/h=o(m^2)$.
Under the weak law we therefore continue with probability $1-o(1)$.
Under either law, on the stated events, continuation implies
$|m|\ge\sqrt d\,\kappa/4$.

Assign columns independently and uniformly to two classes. Normalize by
$Z=S/\max\{1,\sqrt{h/n}\|S\|_2\}$. For each class $J$, concentration
of the split and the variance bound for $U_j$ give
$n^{-1}\sum_{j\in J}T_j^2\ge d/3$ and
$n^{-1/2}\sum_{j\in J}U_jT_j=o(1)$ with probability $1-o(1)$.
Put $\gamma_J=n^{-1/2}\sum_{j\in J}Z_jT_j$. On continuation, both
projections then satisfy
\[
 |\gamma_J|
 \ge \frac{d|m|/3-o(1)}{1+\sqrt2+|m|}\ge c
\]
for a constant $c>0$ depending only on $d,\kappa$. Indeed $h\le n$ eventually for each fixed $A$, and $u/(1+\sqrt2+u)$ increases on $u\ge0$. Choose $K$ with $(Kbc)^{-2}\le\eta/4$ and
$A\ge\max\{2,16K^2\}$.

Condition on the split, the first group and $T$. For each row of
the second group, use class $J$ to test whether
$|\sum_{j\in J} Z_j X_{ij}|\le\log n$. Give a rejected row score zero.
Conditional on $t_i$, the sum has mean $\gamma_J t_i$. Since
$\|Z\|_2^2\le n/h$, Hoeffding's inequality bounds both the probability
of rejecting $t_i=0$ and that of accepting $|t_i|>2\log n/c$ by
$2n^{-A/2}$.

For an accepted row, average
$\prod_{j\in J'}(1+\mathrm i\omega Z_j X_{ij})$ over the sum $\omega$
of two independent uniforms on $[-K,K]$, using the other class $J'$,
and take the real part. The modulus is at most
$\exp(2K^2 n/h)\le n^{1/8}$. For $|t_i|\le2\log n/c$, the same
logarithmic expansion as above gives conditional mean
$(\sin(K\gamma_{J'}t_i)/(K\gamma_{J'}t_i))^2+o(1)$ given $t_i$,
with error $O(\log^2 n/h)$. Given $t_i$, the integral is independent
of the acceptance decision. Larger $|t_i|$ contribute $o(1)$ by
the rejection bound.

The atom at zero therefore gives mean score at least $\eta-o(1)$ under
the strong law. Under the weak law, $|t_i|\le b$ contributes at most
$\eta/4+o(1)$, and the remaining contribution is at most
$(Kbc)^{-2}+o(1)$. The mean is thus at most $\eta/2+o(1)$.
The average of the independent row scores has conditional variance
at most $n^{1/4}/h=o(1)$. Comparing it with $3\eta/4$ gives error $o(1)$.

\Needspace{10\baselineskip}
\section{The online problem at high accuracy}\label{sec:apps}
\subsection{A matching lower bound for the online problem}\label{sec:maxlower}

The benchmark in Lemma~\ref{lem:critical-online} uses one fixed mixture
for all rounds. We construct that mixture one round at a time. Each
update raises its payoff on the new vector and preserves its payoff on
every earlier vector. This proves sharpness for the online problem.
Lower bounds for algorithms that can query arbitrary matrix entries
require a separate argument.

\begin{proposition}\label{prop:maxlower}
For $n\ge2$ and $1\le T\le n$, consider any randomized learner whose
mixed action at each round depends only on the preceding vectors and
a private random tape. For each fixed prefix, assume that the coordinates
of the mixed action are measurable on the completed tape space.
There is a fixed sequence $v_1,\ldots,v_T\in[0,1]^n$ for which
\[
 T\max_{x\in\Delta_n}\min_{t\le T}x^\top v_t
 -\E\sum_{t=1}^T x_t^\top v_t
 \ \ge\ c\min\{T,\sqrt{T\log(\mathrm e n/T)}\}
\]
with $c=1/512$. Together with Lemma~\ref{lem:critical-online}
and the trivial upper bound $T$, this determines the minimax rate.
\end{proposition}
\begin{proof}
For each fixed prefix, average the learner's mixed action over its
random tape. The coordinates are bounded and measurable, so this
defines a deterministic rule. Write $x_t$ for its action. By linearity,
on every fixed sequence the rule earns exactly the original learner's
expected total reward. We can thus construct the entire sequence from
the averaged rule before the learner draws its tape.

If $T<128$, choose $i$ with $x_{1,i}\le1/2$. Set $v_1=e_i$ and
use the all-ones vector thereafter. Action $i$ earns one in every
round, so the shortfall is at least $1/2$.

For $T\ge128$ let
\[
 d=\lfloor T/64\rfloor,\qquad
 h=\min\{1,\sqrt{\log(\mathrm e n/T)/T}\},\qquad
 a=\tfrac12+\tfrac h4 .
\]
In each of the first $d$ rounds we will hold the learner to at most
$1/2$ while ensuring that a single mixture earns at least $a$ on
every vector so far. Start with the uniform mixture $p$. At each
$t\le d$, choose a vertex $z$ of the polytope
\[
 \left\{z\in[-1,1]^n:
  \sum_i p_i z_i=\sum_i p_i^2 z_i=0,\quad
  \sum_i p_i v_{j,i}z_i=0\ (j<t)\right\}.
\]
The polytope contains the origin. At most $d+2$ coordinates of a
vertex can satisfy $|z_i|<1$. Otherwise the $t+1$ homogeneous
equations admit a nonzero direction supported on these coordinates,
and small perturbations in both directions remain feasible.
By symmetry we can take $x_t^\top z\le0$. Set
\[
 v_t=(\mathbf1+z)/2,\qquad p_i'=p_i(1+h z_i).
\]
Since $h\le1$ and $p^\top z=0$, the new weights form a distribution.
The equations indexed by $j<t$ give $(p')^\top v_j=p^\top v_j$.

It remains to show that enough mass lies on coordinates with
$|z_i|=1$. This is the role of the constraint $\sum_i p_i^2 z_i=0$.
It cancels the cross term in the squared norm, so
$\sum_i(p'_i)^2\le(1+h^2)\sum_i p_i^2$.
Starting from squared norm $1/n$ and using $dh^2\le\log(\mathrm e n/T)$
gives $\sum_i p_i^2\le \exp(dh^2)/n\le\mathrm e/T$ before each update.
By Cauchy--Schwarz the coordinates with $|z_i|<1$ carry total mass at most
$\sqrt{(d+2)\mathrm e/T}<1/2$. Hence
\[
 (p')^\top v_t=\tfrac12+\tfrac h2\sum_i p_i z_i^2
 \ge a,\qquad x_t^\top v_t\le\tfrac12 .
\]
Replace $p$ by $p'$ and continue. For $t>d$ set $v_t=a\mathbf1$.
The final mixture earns at least $a$ in all $T$ rounds, while the
learner earns at most $d/2+(T-d)a$ in total. The shortfall is at
least $d h/4\ge T h/512$.
\end{proof}

\paragraph{A second proof via cube containment.}
The fat-shattering argument of \cite[Proposition~16]{BGM} gives the
same rate up to an absolute constant. We give the geometric construction
here because we will also use it to bound the accuracy of mixtures of
oracle replies.

Fix a sufficiently large absolute integer $K$. For each integer
$1\le d\le n/K$, there exist $n$ points $z_i\in[-1,1]^d$ whose
convex hull contains $[-h,h]^d$, where
\[
 h=\tfrac18\min\{1,\sqrt{\log(\mathrm e n/d)/d}\}.
\]
Up to constants this follows from \cite[Corollary~4.7]{LPRT} by
including both signs of each random point, or all vertices in small
dimension. We prove the stated inclusion directly.

For a uniform sign vector $Z$ and any $\|u\|_1=1$, we first show
\[
 \Pr\{u^\top Z\ge h\}\ge p:=\tfrac3{32}\exp(-16dh^2).
\]
If $\|u\|_2\ge2h$, apply Paley--Zygmund to $(u^\top Z)^2$ at
one quarter of its mean. Since $\E(u^\top Z)^4\le3\|u\|_2^4$,
we get $\Pr\{|u^\top Z|\ge h\}\ge3/16$. Symmetry gives at least
$3/32$ for the upper tail. Otherwise, keep the signs independent
but give them means $4h\,\mathrm{sign}(u_j)$. Under this law
$u^\top Z$ has mean $4h$ and variance at most $4h^2$, so Chebyshev's
inequality gives probability at least $5/9$ for the event.
Let $R$ be the likelihood ratio of the new law to the uniform law.
Under the uniform law, $\E R^2\le(1+16h^2)^d$. Cauchy--Schwarz thus bounds
the uniform probability below by $(5/9)^2(1+16h^2)^{-d}\ge p$.

Take the $2d$ points $\pm e_j$ and draw the remaining $n-2d$ points
independently from the law of $Z$. The polar of their convex hull
is the bounded polytope $\{w:w^\top z_i\le1\ \forall i\}$.
The polar of $[-h,h]^d$ is $\{w:\|w\|_1\le1/h\}$. Thus if containment
fails, some vertex of the first polar satisfies $\|w\|_1>1/h$.
Each vertex is determined by $d$ linearly independent tight constraints.
Fix a choice of $d$ indices and expose only those points. If the
corresponding equations determine such a $w$, take $u=w/\|w\|_1$.
Each of at least $n-3d$ unexposed random points independently satisfies
$u^\top z_i\ge h$ with probability at least $p$, in which case
$w^\top z_i>1$. A union bound over the choices gives failure probability at most
\[
 \binom nd\exp(-(n-3d)p)<1 .
\]
Indeed $p\ge(3/32)(\mathrm e n/d)^{-1/4}$, and for all $r=n/d\ge K$
we have $(3/32)(r-3)(\mathrm e r)^{-1/4}>\log(\mathrm e r)$
once $K$ is large enough.

For $T\ge2K$ set $d=\lfloor T/K\rfloor$ and fix such points.
Draw independent fair signs $\sigma_t$ for $t\le d$, independently
of the learner, and set $v_{t,i}=(1+\sigma_t z_{i,t})/2$.
All later entries equal $(1+h)/2$. In each of the first $d$ rounds
the learner's conditional expected reward is $1/2$. For every sign
pattern, cube containment gives a mixture $x\in\Delta_n$ with
$\sum_i x_i z_i=h\sigma$, earning $(1+h)/2$ in every round.
The expected shortfall is at least $dh/2$, of the claimed order since
$T/(2K)\le d\le T$. For $T<2K$, draw the first vector uniformly
from $e_1,e_2$ and set all later entries to one. The expected shortfall
is at least $1/2$. In either case some fixed sequence attains at least
the average shortfall.
\hfill$\square$

\subsection{Two applications of the minimum-payoff bound}
The same online guarantee lets us combine oracle replies and minimize
a convex function. In both cases the learner makes $1\le T\le n$ oracle
calls. Write
$e_T=1000\sqrt{\log(\mathrm e n/T)/T}$ for the error per round in
Lemma~\ref{lem:critical-online}.

\paragraph{Mixing oracle replies.}
At round $t$ an oracle maps each $x_t\in\Delta_n$ to a vector
$u_t=u_t(x_t)\in[0,1]^n$ with $x_t^\top u_t\ge\gamma$.
How large a minimum coordinate can a mixture of the replies guarantee?
Run the learner of Lemma~\ref{lem:critical-online}, querying the oracle
at $x_t$ and feeding back $\mathbf1-u_t$. The learner chooses $x_t$
from earlier replies, so this recursion defines the entire sequence.
Substituting into \eqref{eq:critical-online} gives
\[
 \min_{x\in\Delta_n}\max_{t\le T}x^\top u_t
 \ge T^{-1}\sum_t x_t^\top u_t-e_T\ge\gamma-e_T .
\]
By minimax, the left side is the largest minimum coordinate of a convex
combination of the $T$ replies. All calls count, even if some replies
receive zero weight. For signed predictions rescaled to $[0,1]$, the
same inequality gives a margin guarantee.

For $1\le T\le n/(2K)$, with $K$ as in Section~\ref{sec:maxlower},
the error $\min\{1,e_T\}$ is optimal up to constants for mixtures of
replies. Even a single best-response oracle suffices for the lower
bound. We adapt the sparsity argument from boosting~\cite{Boost}.
Take $d=2T$ in the cube construction of Section~\ref{sec:maxlower} and set
\[
 \bar z_i=d^{-1}\sum_{j=1}^d z_{i,j},\qquad
 U_{ij}=\tfrac12+(z_{i,j}-\bar z_i)/4\in[0,1].
\]
Given $x$, return a column maximizing $x^\top U_{\cdot j}$, breaking
ties by smallest index. The average column is $\mathbf1/2$, so the
oracle meets the guarantee with $\gamma=1/2$.

Fix any set $S$ of at most $T$ returned column indices. By cube
containment there is a distribution $p\in\Delta_n$ for which
$\sum_i p_i z_i$ equals $-h$ on $S$ and $h$ elsewhere.
Since $|S|\le d/2$, its coordinate average $\sum_i p_i\bar z_i$ is
nonnegative. Hence $p^\top U_{\cdot j}\le1/2-h/4$ for all $j\in S$.
The same upper bound holds for the $p$-average of any mixture of these
columns, and thus for its smallest coordinate. Here
$h=\Theta(\min\{1,\sqrt{\log(\mathrm e n/T)/T}\})$.
The argument applies to every run of any randomized algorithm.

\paragraph{First-order optimization.}
Following the reduction in~\cite[Lemma 2]{BGM}, let an oracle for a
convex function $f$ on $\Delta_n$ return its value and a subgradient
$g_t=g(x_t)$ with $\|g_t\|_\infty\le1$, chosen by a fixed rule.
Give the learner the vector
$v_t=((2+\langle g_t,x_t\rangle)\mathbf1-g_t)/4\in[0,1]^n$.
It pays $x_t$ exactly $1/2$. By the subgradient inequality, each
$y\in\Delta_n$ earns at least $1/2+(f(x_t)-f(y))/4$.
Taking the minimum over $t$ and applying \eqref{eq:critical-online}
gives $\min_t f(x_t)\le f(y)+4e_T$ for every $y$. Thus it suffices to return
the queried point of least value. Both upper bounds use the oracle
guarantees only at the points queried. Local computation is free.

\clearpage
\section{A zero-error joint algorithm at fixed tolerance}\label{app:endpoint}
\subsection{A joint algorithm with one logarithmic factor}\label{app:single-log}

For $0<s<1$, fix an integer $T$ with $1<s(T-1)$ and $T\le\lceil2/s\rceil+1$, and let
$\Delta=s(T-1)-1$. We will use at most $2T-1$ batches and
$O(nT^2\Delta^{-2}\log(2n))$ queries. One version respects both bounds on
every run and succeeds with probability at least $2/3$ on every input.
A second version always succeeds, with the same batch bound and the same
query bound in expectation on each input.

The algorithm plays on a growing submatrix. After each stage except
the last, a scan admits actions whose cumulative gain exceeds that of
every initial action. An action can gain almost one unit in the very
stage that triggers its admission. To control the two players' combined
loss, we omit the lowest-payoff stage from the row average and the
highest-payoff stage from the column average. The identity of each
omitted stage becomes known only at the end. We therefore keep a
separate weight for every possible omission, following the specialist
experts method~\cite{specialists}.

\paragraph{Play and admission.}
Let $E=nT$, $B=32E(2n)^3$, and set
\[
  \eta=1/\lceil8T/\Delta\rceil,\quad
  K=\lceil72T\log(B)/\Delta^2\rceil,\quad M=TK,\quad d=M+T .
\]
If $T\ge n$ or $d\ge n$, read the matrix in one batch and return its
value and an exact saddle point. Otherwise draw $m=\lceil\sqrt{nd}\rceil$
independent uniform samples with replacement on each side, independently
across sides. Call each sample position a \emph{slot}. Retain all sampled
actions, merging repeated labels.

Give every row $i$ a copy of weight $W_{i,q}$ for each $q\in[T]$, and do
the same for columns. All weights start at one. In stage $t$, a copy
participates if its action is retained and $q\ne t$. First read the
submatrix on the retained actions in one batch, skipping cached entries.
Use this submatrix for $K$ steps without further queries. At step $z$ the
players independently draw participating copies by the ticket rule
below. Write $(i_z,j_z)$ for the actions played and $p_z=A_{i_zj_z}$.
Multiply each participating row weight by $1+\eta(A_{ij_z}-p_z)$
and each participating column weight by $1+\eta(p_z-A_{i_zj})$.
Leave all other weights unchanged. Keep all weights between stages.

Let $x_t,y_t$ be the empirical marginals of play in stage $t$. Use the
mean of the paired payoffs $h_t=K^{-1}\sum_zp_z$ as the common benchmark.
For $t<T$, read all rows in the support of $x_t$ and all columns in
the support of $y_t$ in one more batch. This gives every coordinate
of $Ay_t$ and $x_t^\top A$. For row $i$ define
\[
 c_i(t,q)=\sum_{a\le t,\ a\ne q}\big((Ay_a)_i-h_a\big).
\]
Take the maximum of $c_i(t,q)$ over all \emph{initial} row labels and
all $q$ as the row threshold. Permanently admit every row whose score
strictly exceeds it for some $q$. Apply the same rule to columns using
gains $h_a-(x_a^\top A)_j$. Fix all tie rules in advance.
Stage $T$ ends as soon as we have $x_T,y_T,h_T$. We need no final scan.

\paragraph{Why the two omissions suffice.}
Suppose the total weight never exceeds $B$. A copy's gains $g$ on
its participating steps satisfy $|g|\le1$. Since
$\log(1+\eta g)\ge\eta g-\eta^2$, their sum over any prefix is at most
$\log(B)/\eta+\eta M$. Dividing by $K$ gives a bound in units of
stage averages,
\[
 R=\log(B)/(\eta K)+\eta T\le\Delta/4.
\]
Indeed, $\Delta/(9T)\le\eta\le\Delta/(8T)$ bounds each term by
$\Delta/8$. An initial copy participates from the start except in its
omitted stage, so every threshold is at most $R$.

Fix any omitted stage $q$. An initial row has total gain at most $R$
outside $q$. For any other row $i$, let $b$ be the first stage at which
it exceeds the threshold for \emph{any} omission, or $T$ if it never does.
Through stage $b-1$ its score for $q$ is at most $R$ by the preceding
scan (zero if $b=1$). Stage $b$ contributes at most $1-h_b$, even if
$b=q$. Copy $(i,q)$ still has weight one at the end of stage $b$.
Its participating steps account for all subsequent gains outside $q$,
so these gains sum to at most $R$.

Write $h_-=\min_t h_t$, $h_+=\max_t h_t$ and $S=\sum_t h_t$.
For any omission the total gain of a row is thus at most $1-h_-+2R$.
For a column the corresponding bound is $h_++2R$, since its gain in
stage $b$ is at most $h_b$. To form $\bar x$, average the $x_t$ after
removing a stage attaining $h_-$. To form $\bar y$, average the $y_t$
after removing a stage attaining $h_+$. The column bound applies to
$\bar x$ with benchmark sum $S-h_-$, and the row bound to $\bar y$
with sum $S-h_+$. Hence
\[
 \frac{S-h_--h_+-2R}{T-1}
 \le \min_j(\bar x^\top A)_j\le\val(A)\le\max_i(A\bar y)_i
 \le \frac{S-h_--h_++1+2R}{T-1}.
\]
The outer interval has width $(1+4R)/(T-1)\le s$. Return $\bar x,\bar y$
and the midpoint $(S-h_--h_++1/2)/(T-1)$, all determined by play alone.

\paragraph{Sampling with a finite random tape.}
If each player drew in exact proportion to the participating weights,
then conditional on the opponent's action the expected payoff of the
draw would be the corresponding weighted mean. Each side's expected
change in total weight would therefore be zero.

We implement approximate draws in a way that also lets us compare runs
on different samples. Put $H=\lceil64M(2n)^3 2^M\rceil$ and assign
$H2^M$ distinct tickets to each copy. For each player and step take a
fresh uniform permutation of that player's tickets, independently of the
initial samples and all other permutations. A participating copy of
weight $W$ offers its first $\lfloor HW\rfloor$ tickets. Play the owner
of the earliest offered ticket in the permutation. Every update factor
lies in $[1/2,2]$, so $2^{-M}\le W\le2^M$ throughout. Each participating
copy thus offers between one and $H2^M$ tickets.

Rounding down discards less than one unit per participating copy, at most
an $\varepsilon=2^M/H$ fraction of the total mass on either side.
The exact law is a mixture of the ticket law and the law of the discarded
mass. For payoffs in $[0,1]$ the two sampling means thus differ by at
most $\varepsilon$. Conditional on the past and the opponent's current
action, each side's expected weight increase is at most $\eta\varepsilon$
times its participating weight. For the combined weight $Z$ this yields
$\mathbb E[Z'\mid\text{history}]\le(1+\eta\varepsilon)Z$.
The inequality still holds if we stop $Z$ the first time it exceeds $B$.
Iterating from $Z_0=2E$ for $M$ steps and applying Markov's inequality
to the stopped variable gives
\[
 \Pr(\text{the uncorrected run ever crosses }B)
 \le \frac{2E}{B}(1+\eta\varepsilon)^M
 \le \frac{4E}{B}=\frac{1}{8(2n)^3}.
\]
Here $\eta M\varepsilon\le1/[64(2n)^3]<\log 2$.

For the zero-error version, check the proposed update at every step,
including in stage $T$. If it would take $Z$ above $B$, play a pair
in the known submatrix that does not increase $Z$, breaking ties by a
fixed rule. Such a pair exists because the mean increase under exact
sampling is zero. Use the replacement pair for both the updates and the
stage record. This correction enforces the hypothesis of the gain bound
on every run and changes play only if the uncorrected run crosses $B$.

\paragraph{Controlling the size of the submatrix.}
The number of admitted rows and columns can be correlated. To bound
their product, we estimate the second moment of each count by deleting
two sample slots. The following lemma uses an idea from stable sample
compression~\cite{compression}.

\begin{lemma}[Deleting initial sample slots]\label{lem:slot-replay}
Fix the matrix, the algorithm parameters, all labeled ticket orders and
the tie rules. Run the sampling procedure without correction or truncation
on two nonempty initial sample lists of arbitrary lengths. On each side
one can protect at most $d=T(K+1)$ slots so that deleting any unprotected
slots on either or both sides, leaving both lists nonempty, preserves
every action played, every threshold and, after each scan, the set of
labels on each side that have ever strictly exceeded their threshold.
\end{lemma}

\begin{proof}
For the analysis, compute one more set of scores after stage $T$ directly
from the fixed matrix. This costs the algorithm no queries. On each side
protect one slot for every initial action played and one for a label
attaining the threshold at each scan. Choose the least maximizing label
and the first occurrence of every protected label. This protects at most
$TK+T$ slots.

Replay after any allowed deletion. We induct on stages, keeping the same
sets of labels that have crossed the thresholds and the same weights for
all copies retained in both runs. Within a stage the tickets offered at
each step form a subset of the original offers. Tickets belong to copies,
so a repeated label needs only one surviving slot. The original winner
survives either because we protected its label or because it crossed a
threshold earlier. Thus the same ticket wins and the same updates apply
to all shared copies. The plays determine every score, and the protected
maximizer preserves each threshold. Exactly the same labels therefore
cross it, completing the induction. The queried submatrix can shrink.
\end{proof}

\paragraph{Deleting two slots.}
In the uncorrected, untruncated run, let $P$ and $D$ be the sets of rows
and columns that strictly exceed their respective thresholds at least
once in the first $T-1$ scans. Neither set contains an initial label on
its side. Start with $m+2$ row slots and $m$ column slots. Keep the same
parameters and labeled ticket orders when deleting one or two row slots.

Fix all samples and permutations. Count ordered pairs of distinct row
slots $(p,q)$ whose labels both belong to $P$ in the run with both
slots deleted. At least one member must be protected in the original
run by Lemma~\ref{lem:slot-replay}, since deleting two unprotected slots
would preserve the original $P$. Delete a protected member first. The
other is still an initial slot, so its label is absent from the new $P$.
Deleting it must change $P$ by hypothesis. It is therefore protected
in the run with $m+1$ row slots. There are at most $d$ choices at each
deletion and two orders for the pair, giving at most $2d^2$ ordered
pairs. This counts positions even if their labels coincide.

Now choose a uniform ordered pair. Condition on its positions, the
remaining samples and the permutations. These determine $P$ for the
reduced run. The deleted labels are still independent and uniform, so
both lie in $P$ with conditional probability $(|P|/n)^2$. The reduced
run has the law of the algorithm with $m$ slots on each side. Averaging
and dividing the count by the number of ordered pairs, then applying the
same argument to columns and using $m^2\ge nd$, gives
\[
 \mathbb E[(|P|/n)^2]\le
 \frac{2d^2}{(m+1)(m+2)},\qquad
 \max\{\mathbb E|P|^2,\mathbb E|D|^2\}\le 2nd.
\]
The final retained sets $I,J$ satisfy $|I|\le m+|P|$ and $|J|\le m+|D|$.
Since $m\le2\sqrt{nd}$, both sizes have second moment at most
$2m^2+4nd\le12nd$. Cauchy--Schwarz gives $\mathbb E[|I||J|]\le12nd$.
The submatrices are nested, so caching bounds their total cost by
$|I||J|$. The scans add at most $2nK(T-1)\le2nd$ queries since each
empirical strategy uses at most $K$ actions. Thus the expected cost
of the full uncorrected run is at most $14nd$ on each input.

\paragraph{Two ways to enforce the budget.}
For a worst-case cap, run without correction. Before each batch the
history and tape determine all fresh addresses. The previous scan
determines the retained sets, and play on the current submatrix determines
the supports to scan. If a batch would raise the cost above
$\min\{n^2,45nd\}$, stop and return a fixed output. The complete run
never costs more than $n^2$, so Markov's inequality bounds the probability
of truncation by $14/45$. Unless truncation occurs or the weight exceeds
$B$, the output meets both accuracy requirements. The failure probability
on each input is at most $14/45+1/64<1/3$.

For zero error use correction without truncation. Couple the two runs
using the same tape. They coincide until the first correction, and
caching bounds the cost on every path by $n^2$. The expected cost is
at most $14nd+n^2/[8(2n)^3]\le15nd$.

For $0<s<1$ the range of $T$ gives $0<\Delta\le2$. If $T<n$ then
$\log B=O(\log(2n))$, hence $d=O(T^2\Delta^{-2}\log(2n))$.
This covers the full read when $d\ge n$, since $n^2\le nd$.
For $T\ge n$ the same query bound follows from $\Delta\le2$ directly.
Every run takes at most $2T-1$ batches. Taking $T=\lceil1/s\rceil+2$
gives $\Delta\ge s$ and hence $O(ns^{-4}\log(2n))$ queries in
$2\lceil1/s\rceil+3$ batches. For $0<\gamma\le1$, taking
$T=\lceil(1+\gamma)/s\rceil+1$ gives $\Delta\ge\gamma$ and
$O(n\gamma^{-2}s^{-2}\log(2n))$ queries in $2\lceil(1+\gamma)/s\rceil+1$
batches. Caching also gives the upper bound $n^2$.\hfill$\square$

\section{Additional screening rules and the visible history}\label{sec:external}

Lemma~\ref{lem:engine} allows the retained sets to depend on past
play. Lemma~\ref{lem:designated} lets two rules act in sequence.
The first screens designated actions on shared samples. The second
can make further queries before proposing its own additions.
The point to check is what the second rule learns about the samples.
We specify the visible history and prove the probability bound for
each fixed second rule. Different rules may have different failure events.

\paragraph{A finite choice of plans.}
Fix a stage, its starting weights and its retained sets. A deterministic plan chooses each batch from the replies to earlier batches and computes the output from the complete record. For a grid matrix $B$, let $c(p,B)$ be the charge in Section~\ref{sec:engine} for plan $p$. For every distribution on the finite set of grid matrices, averaging over the random choices in the block simulation yields some deterministic plan with mean charge at most $L(w)+3K/n^2$ under that distribution. Here $w$ denotes the starting weights. Each such plan retains the same worst-case query and batch bounds.

Round every coordinate of $(c(p,B))_B$ down to a multiple of $1/n$ and keep one plan for each rounded vector. This leaves a finite set of plans and preserves the preceding bound for rounded charges against every distribution on matrices. Finite minimax now gives a single distribution on the retained plans such that for every $B$,
\[
                  \E_p c(p,B)\le L(w)+3K/n^2+1/n .
\]
Restoring the original charges costs at most the last term. The
distribution depends only on the starting state and the grid, so we
can choose it before specifying either screening rule.

There are finitely many possible initial sets. Given finitely many possible starting states, the plan supports, rounded replies and possible additions are all finite. Induction therefore gives finitely many possible starting states at every stage, even when the rule uses unrounded payoffs. On a fresh portion of the tape for each stage, draw independently one plan for each possible state. Use only the plan for the actual state. The lists of sampled positions are independent of these plans. This construction uses a finite tape with an input-independent law.

\paragraph{What the second rule sees.}
Fix the tape of the second rule, which is independent of the plans, lists and fresh initialization draws. The rule may keep arbitrary private state and use a bounded number of batches per stage, padding with empty batches if needed. At each stage it sees the retained sets at the start, the played pairs with their original payoffs, and the sets after the designated proposals. It also has its own past observations and query replies. The ordinary screening rule of Lemma~\ref{lem:engine} has the same information with no intervening designated proposals. Unused candidates, speculative reads, the shared list and cache hits remain private.

The stage plan receives each answer rounded to the grid. We can request the original paired payoffs in the same batch as the designated samples, charging at most $K$ extra reads to play. Given its observations and private state, the second rule is a tree of bounded depth whose nodes specify batches and whose branches depend only on the replies to those batches. In particular, two inputs that agree on all visible replies lead to the same next request, even if their unread entries differ. We concatenate the batch records and serve repeated requests from a common cache. After taking the union of both sets of proposals with the retained sets, check both capacity bounds, even if a stop has been requested or this is the last stage. A proposal exceeding capacity ends play with a default output. The prefix includes the proposals from that stage.

\Needspace{32\baselineskip}
\begin{proof}[Proof of Lemma~\ref{lem:designated}]
Fix the input, the earlier transcript determining $\mathcal D,S_0$ and the second rule's tape. The $M$ fresh draws give the same coverage bound as in Section~\ref{sec:screen}, since it ranges over all possible prefixes. Additional retained labels cannot weaken the interval bound for the initial ones.

At each stage use the score update only for $i\in\mathcal D$. A list of length $m$ costs at most $m|\mathcal D|$ queries, all in one batch. Since $m=\lceil256T\log W\rceil$, the total is at most $257|\mathcal D|T^2\log W$. In $\Phi_t$ restrict both sums to $\mathcal D$, keeping the divisors $n$ and $H_*$. Thus $\Phi_0\le2/W^4$. The first sum incurs at most $|\mathcal D|\le2n$ extra terms in the conditional bound, and the second at most $H_*$. The same $3/W^4$ bound on the expected increase follows.

To see why this suffices for adaptive choices, condition at the start of a stage on the entire past. The plan for the current state still has the distribution above. For each plan that passes the certificate, the independent list gives the stated conditional bound on $\Phi$. For a failed certificate freeze $\Phi$ before the draw. The second rule acts only after this update and can affect only the stopping decision and subsequent stages. Thus the stopped estimates of Sections~\ref{sec:engine} and~\ref{sec:screen} apply, including on the last completed stage. 

We may also compute this probability directly on the query tree. Fix the input and condition at each positive-probability stage prefix on the full history used in the analysis, including the plans and sample lists used so far. The external rule still sees only the specified public part. The conditional probability of a bad event by the horizon is one if the event has already occurred and zero if play has ended without it. Otherwise it is the average of the corresponding probabilities at the next histories over the current plan and list. For fixed input and external tape the query tree determines those histories. Backward induction gives the ordinary probability of a bad event at some prefix, bounded by
\[
 \frac1n+\frac{2n}{n^4}+\frac2{W^4}
 +T\left(\frac{3K}{n^2}+\frac1n+\frac3{W^4}\right)=o(1).
\]
Averaging over the external tape and earlier transcript preserves the bound. The exceptional event may depend on the rule.

On all remaining paths each designated action has cumulative gain at most $5+1/8$ on $B$ at every completed prefix. Rounding costs at most $T/T=1$ in this sum, giving gain less than $8$ on $A$. Counting the proposals as in Section~\ref{sec:screen} gives
\[
 |U_0|+|P|\le2\lceil n^{1-\nu}\rceil+M+2+H_*+n/W^2
 \le32N/\log n
\]
for large $n$. Here $H_*\le n^{1-\nu}=o(n/\log^2 n)$ and $W\ge\log(2n)$. The bound includes a final stage causing overflow and counts only the initialization and the designated proposals. The second rule can use the remaining capacity.
\end{proof}

The formal statements in \texttt{PaperExternal} concern the conditional probability identity above. Those in \texttt{PaperExternalPublic} concern the visible history and the query counts.

\clearpage
\Needspace{14\baselineskip}
\section{Public constraints and hidden signs}\label{app:forest}

A hard pair of input laws for value estimation must meet two
demands. The values must be separated, yet the signal that separates
them must be hard to locate even when the algorithm revisits a
column. We use a forest with $m$ leaves and $N=mt$ original signal
columns to construct two laws on binary games. Here $N$ is an integer,
$t\ge t_0$ may be real, and both dimensions after replication are $O(N)$.
Public columns enforce consistency with a fixed root symbol. The two
laws use different root symbols to generate the leaf labels that
govern the signal entries. We prove upper and lower bounds on the
respective game values, separated by $\gamma/(4\sqrt m)$ for a fixed
$\gamma>0$. Each bound fails with probability $\exp(-\Omega(m\log t))$.
Appendix~\ref{app:kernel} proves that for $t_0\le t\le m^{1/100}$ and
some fixed $p>0$, every adaptive test reading at most $\lfloor pNm\rfloor$
entries has transcript laws at total variation distance $o(1)$.

\Needspace{8\baselineskip}
\subsection{Two laws on the leaves of a forest}\label{sec:tree-labels}

The construction separates marginal information from joint consistency.
A single child has the same law for every parent symbol, although
two different parent symbols force disagreement at almost all child
positions. The first property will cancel terms in the comparison
of transcripts. The second gives the value gap.

Number levels from the leaves upwards. Write
\[
 q_\ell=2^{6+\ell},\qquad b_\ell=q_{\ell-1}\quad(\ell\ge1),\qquad
 B_0=1,\qquad B_\ell=\prod_{i=1}^{\ell}b_i .
\]
Level $\ell$ uses an alphabet of size $q_\ell$. Each vertex at level
$\ell\ge1$ has $b_\ell$ children and $B_\ell$ descendant leaves.
For any sufficiently large leaf budget $M$, choose $d$ with
$B_d\le M<B_{d+1}$ and take $T$ to be the largest power of two at
most $M/B_d$. Use $T$ trees of depth $d$, with $m=T B_d$ leaves in all.
Thus $1\le T<b_{d+1}$, $M/2<m\le M$ and $d\to\infty$ as $M\to\infty$.

\paragraph{The root and the child symbols.}
Fix distinct symbols $s_+,s_-$ at level $d$. Under law
$\sigma\in\{+,-\}$ every root receives $s_\sigma$.
At a vertex at level $\ell\ge1$, identify both the child alphabet
and the set of child positions with the field $\mathbb F_{b_\ell}$.
Use a fixed injection of the parent alphabet into $\mathbb F_{b_\ell}^2$,
possible since $q_\ell=2b_\ell$. If the parent symbol maps to $(a,a')$,
draw two independent uniform field elements $r,s$ and give the child
at position $\tau$ the symbol
\[
                   r+s\tau+a\tau^2+a'\tau^3 .
\]
Use fresh independent draws at every vertex. For each parent symbol,
each individual child is uniform because of $r$. Conditional on the
child symbols the respective subtrees use independent randomness.

A local state records the input symbol and the two draws, or just
the symbol at a leaf. There are $m/B_\ell$ vertices at level $\ell$,
so the total number of states summed over vertices is at most
\[
 m\left(q_0+\sum_{\ell=1}^d\frac{q_\ell b_\ell^2}{B_\ell}\right)=O(m).
\]
Indeed $B_\ell=2^{5\ell+\ell(\ell+1)/2}$. The number of pairs of
an edge and a possible symbol at its child is
$m\sum_{\ell=1}^d b_\ell/B_{\ell-1}=O(m)$.

\paragraph{Disagreement at the leaves.}
Different inputs to the same vertex give a nonzero difference
polynomial of degree at most three, whatever the draws. This leaves
at most three positions of agreement. Induction down each tree shows
that any two labelings from opposite laws differ on a fraction of
the leaves of \emph{each tree} at least
\[
 \prod_{\ell=1}^d(1-3/b_\ell)
 \ \ge\ 1-\sum_{\ell\ge1}3/b_\ell
 \ =\ 1-6/64\ >\ 9/10.
\]
For a leaf $v$ with symbol $s_v$, record this label by the signs
$b_{v,a}=2\ind_{\{s_v=a\}}-1$ for all symbols $a$.

\Needspace{9\baselineskip}
\subsection{Encoding tree consistency in a binary game}\label{sec:embed}

The row player maximizes. We first allow rational payoffs in $[-1,1]$,
implement them by blocks of signs and finally map each sign $u$ to
$(1+u)/2$. The public constraints use $s_+$ at every root under
\emph{both} laws. Only the signal columns depend on the sampled labels.

\paragraph{Rows and public columns.}
At each vertex introduce a row for each local state. At the roots
keep only states with input $s_+$. A leaf state may have several
row options with identical public coefficients. We count one option
per state for now and specify their number in
Section~\ref{sec:general-tree-game}. For a row distribution $x$, add
the masses of the options of each leaf state. Write $x_\ell$ for
the vector of state masses at level $\ell$ and $l=\|x_0\|_1$ for
the total leaf mass.

For each edge $e=(v,w)$ from level $\ell\ge1$ to the level below
and each child symbol $i$, put
\[
 z_{\ell,e,i}=\sum_{u:\,\operatorname{in}(u)=i}x_{w,u}
 -\frac{2}{b_\ell}\sum_{u:\,\operatorname{out}_e(u)=i}x_{v,u}.
\]
This residual compares the mass of child states with input $i$ to $2/b_\ell$ times the mass of parent states whose polynomial gives $i$ along $e$. The vector
$z_\ell$ has length $r_\ell=m b_\ell/B_{\ell-1}$. Take a Sylvester
Hadamard matrix $H_\ell$ of order $n_\ell$ equal to the least power
of two at least $r_\ell$, and pad $z_\ell$ to this length with zeros.
For each output coordinate introduce two columns with payoffs
$\pm(H_\ell z_\ell)_k/2$ against $x$. A child row contributes
$\pm1/2$, a parent row contributes a sum of $b_\ell$ signs divided
by $b_\ell$, and all other rows contribute zero. Thus all entries
have absolute value at most one. Since
$\|z_\ell\|_2^2=\|H_\ell z_\ell\|_2^2/n_\ell\le\|H_\ell z_\ell\|_\infty^2$,
using both signs gives
\begin{equation}\label{eq:guard}
 \text{all public column payoffs exceed }-\gamma/\sqrt m
 \quad\Longrightarrow\quad
 \|z_\ell\|_2\le 2\gamma/\sqrt m \quad(1\le\ell\le d).
\end{equation}

\paragraph{Exact implementation.}
Make four copies of each leaf option and $2b_\ell$ copies of each
state at level $\ell\ge1$. Make $2b_\ell$ copies of each level-$\ell$
constraint column. For an original entry $c$, the reduced denominator
$f$ of $(1+c)/2$ divides both copy counts. Indeed $f$ divides $b_\ell$
for a parent row, equals four for a child row and equals two for
a zero entry. In the corresponding block put $+1$ at position
$(i,j)$ if $(i+j)\bmod f<f(1+c)/2$ and $-1$ elsewhere.
Every row and every column of the block has average $c$.
Splitting row mass uniformly among copies realizes the original
payoff against every column copy. For any distribution on row copies,
averaging over each group of column copies gives the original payoff
after merging the row copies. In particular \eqref{eq:guard} applies
to the merged masses if all public column copies pass its threshold.

Since $n_\ell<2r_\ell$, the counts of internal row copies and public
column copies at level $\ell$ are bounded respectively by
\[
  \frac{4m b_\ell^4}{B_\ell},\qquad
  \frac{8m b_\ell^2}{B_{\ell-1}} .
\]
These bounds start at $2^{20}m$ and $2^{15}m$, with successive
ratios $8/b_\ell\le1/8$ and $4/b_\ell\le1/16$.
With one option per leaf state, both dimensions are therefore $O(m)$.

\Needspace{7\baselineskip}
\paragraph{Propagation of consistency errors.}
Write $b\cdot x_0=\sum_{v,i}b_{v,i}x_{v,i}$ and put
$H=4\sum_{\ell\ge1}2^{\ell-1}\sqrt{b_\ell/B_{\ell-1}}<\infty$.
If the leaf labels come from the negative law and the conclusion of
\eqref{eq:guard} holds, then
\begin{equation}\label{eq:relax}
 b\cdot x_0\le -\tfrac45 l+2H\gamma,\qquad
 1\le 2 l+3H\gamma .
\end{equation}
Keep the root masses and correct the other levels from the roots down.
At each child and for each input symbol, set the total mass of that
group of states to $2/b_\ell$ times the corrected parent mass that
outputs this symbol along the edge. Split the new mass in the original
proportions, using any split within a group of zero original mass.
This changes each group's vector in $\ell^1$ by exactly the absolute
change in its total mass. Without renormalizing, write $x'_\ell$ for
the corrected vectors. The errors
$h_\ell=\|x_\ell-x'_\ell\|_1$ satisfy
\[
 h_d=0,\qquad h_{\ell-1}\le \|z_\ell\|_1+2h_\ell
 \le 2\gamma\sqrt{b_\ell/B_{\ell-1}}+2h_\ell .
\]
The factor two comes from the $b_\ell$ outgoing edges, each with
coefficient $2/b_\ell$. In the sum of all errors, the contribution
of $\|z_\ell\|_1$ has coefficient at most $2^\ell-1$.
Thus $\sum_{\ell=0}^d h_\ell\le H\gamma$.

The corrected level masses are $l',l'/2,\ldots,l'/2^d$, where
$l'=\|x'_0\|_1$. Within each tree all vertices at a given level have
equal mass. In a tree of positive root mass, sample a root state in
proportion to its mass. At each child sample in proportion to the
masses within the input group specified by the parent. The corrected
group mass divided by the child's total mass is precisely the probability
of receiving that input. Hence induction gives the normalized state
masses at each vertex as the exact marginals. Each realization is a
legal positive labeling and agrees with the given negative labeling
on fewer than $1/10$ of the leaves of this tree. Taking expectations
and weighting by the leaf mass of each tree gives $b\cdot x'_0\le-4l'/5$.
Trees of zero root mass contribute zero. Now $|l-l'|\le h_0$,
$b\cdot x_0\le b\cdot x'_0+h_0$ and $1\le2l'+H\gamma$ give
\eqref{eq:relax}.

\Needspace{9\baselineskip}
\subsection{Value separation with sparse column marks}\label{sec:general-tree-game}

We now turn disagreement at the leaves into a payoff difference.
A mixture compatible with the public columns has limited mass on
the matching leaf symbols under the negative law. A random set of columns penalizes
mass on leaf positions that fail to match. Under the positive law
the row player can choose between several rows representing the same
symbol, thereby controlling the fluctuations on those columns.

In this construction write $L=\log t$ and fix $\lambda>0$.
We take $m\to\infty$, uniformly in $t\ge t_0$ with $N=mt$ integral.
The first summand of $H$ is $32$, and successive ratios are $2\sqrt{2/b_\ell}\le1/2$. Thus $H\le64$. Set $\gamma=\min\{1/6400,\lambda/10\}$, so $H\gamma\le1/100$. We choose large
constants $A,C,K$ in this order and then take $t_0$ sufficiently large.

\paragraph{Candidate positions.}
For each symbol at each leaf make $2R$ groups of options, with
\[
 R=\lceil CL\rceil,\qquad B_*=\left\lfloor\frac{t}{256(C+1)L}\right\rfloor
\]
positions per group. Each position is one original row. Take $t_0\ge\mathrm e$
with $t_0/\log t_0\ge\max\{512(C+1),4K\}$. Then
$L\ge1$ and $B_*\ge t/(512(C+1)L)\ge1$.
Then $R\le(C+1)L$, giving $2R B_* q_0\le t/2$ original rows per
leaf and at most $N/2$ such rows in all. Even including the $O(m)$ original internal
rows, the count is at most $N$ on increasing $t_0$ if needed.
Independently of the labeling, choose one uniform hidden position
in each group, independently across groups. That position is
\emph{active} exactly when its group's symbol agrees with the sampled
leaf label. All other positions are inactive. Every option has the
public coefficients of its leaf state.

\paragraph{The sign experiment.}
Independently of the preceding choices, mark each of the $N$ original
signal columns independently with probability $\theta=k/N$, where
$k=2KmL$. The choice of $t_0$ gives $\theta\le1/2$.
Write $M_j$ for the mark indicator and $\mathcal M=\{j:M_j=1\}$.
The mean count $k$ need not be integral. Chernoff's bound gives
$\Pr\{|\mathcal M|<\lceil KmL\rceil\}\le e^{-k/8}$.

Given the labels, hidden positions and marks, the original signal
entries $S_{uj}$ on leaf rows are independent signs. On unmarked
columns they are fair. On marked columns their means are
\[
 \mu_u=
 \begin{cases}
 0,&\text{active position},\\
 -\lambda/\sqrt m,&\text{inactive position}.
 \end{cases}
\]
The row parameters in Appendix~\ref{app:kernel} are therefore
$\sqrt m\,\mu_u/\lambda\in\{0,-1\}$. These describe individual
positions, while $b_{v,a}$ describes a whole leaf state.
Internal rows have zero signal entries. Keep all existing
row copies, four per leaf option and $2b_\ell$ per level-$\ell$
internal state. Make two copies of each original signal column.
Fill each leaf block with its single sign and each internal block
with alternating signs as in the rule for $c=0$. The leaf rows and
signal columns each contribute at most $2N$ copies. The level counts
above therefore bound both dimensions by $2^{21}N$.

All public columns, groupings and copy assignments may be given to
the tester. Each query then requires at most one original sign, with
repeats answered from the cache. The oracle returns only the requested
payoff. The labels, hidden positions and marks stay private.
The comparison in Appendix~\ref{app:kernel} fixes
only the row parameters on the other leaves when comparing a set of
target leaves. It averages over the hidden positions on the target
leaves and all marks, which retain their independent Bernoulli law.
It uses the original laws without conditioning on the mark count or
the value bounds.

For the value proof alone, fix the generating states, hidden positions,
pairing of active positions in group order and marks before sampling
the signs. Write $\bar S$ for the resulting conditional mean matrix
and $W=S-\bar S$. All estimates below are uniform in these choices,
with $|\mathcal M|\ge\lceil KmL\rceil$ required only on the negative side.
The independent signs are counted once per original cell.

\Needspace{8\baselineskip}
\paragraph{Negative labels.}
Suppose a row mixture earns more than $-\gamma/\sqrt m$ on every
public column copy. Merge the copies into a distribution $x$ on
original rows. By \eqref{eq:relax}, $2l\ge1-3H\gamma$. The mass on
active positions is at most the mass on matching symbols,
$(l+b\cdot x_0)/2\le l/10+H\gamma$. Hence for every $j\in\mathcal M$,
\[
       x^\top\bar S_{\cdot j}
       \le \lambda(-9l/10+H\gamma)/\sqrt m
       \le -3\gamma/\sqrt m .
\]
This is a deterministic inequality even if $x$ depends on $S$.

For a fixed row mixture $z$ and $j\in\mathcal M$ let
$X=z^\top W_{\cdot j}$ and $\sigma^2=\E X^2$. We have
$\Pr\{X\le0\}\ge c$ for an absolute $c>0$. The case $\sigma=0$
is immediate. Otherwise each centered leaf sign is bounded in absolute
value by two and has variance at least $1/2$ for large $m$.
Its fourth moment is at most eight times its squared variance.
Expanding the fourth power of the independent centered sum gives
$\E X^4\le C_0\sigma^4$ with local moment constant $C_0=8$.
By H\"older's inequality,
$\E(-X)_+=\E|X|/2\ge\sigma/(2\sqrt{C_0})$.
Cauchy--Schwarz gives the claimed probability bound with $c=1/32$.

Put $q=\lceil A m\rceil$. For each multiset of $q$ original row
indices, use its empirical mixture $z$. By independence across columns
and Chernoff's bound, at least a fraction $c/2$ of the marked columns
satisfy $z^\top W_{\cdot j}\le0$, except with probability
$\exp(-cKmL/8)$ for each multiset. For either rows or signal columns
the log count of multisets is at most
\[
 \log\binom{N+q-1}{q}\le q\log(\mathrm e(1+N/q))\le D_A mL,\qquad
 D_A=(A+1)(2+\log(1+1/A)).
\]
Here $q\le(A+1)m$, $N/q\le t/A$ and $L\ge1$.
Taking $K>256(D_A+1)$ gives the assertion for all row multisets
simultaneously except with probability at most $e^{-mL}$.

Fix such a matrix. If the mixture also earned more than $-\gamma/\sqrt m$
on all signal column copies, averaging the copies of each marked
column would give $x^\top W_{\cdot j}>2\gamma/\sqrt m$ there.
Draw $q$ rows independently from $x$ to form an empirical distribution
$z$. For each marked column the sampled average has variance at most
$4/q$ since $|W_{uj}|\le2$. By Chebyshev's inequality the probability
of $z^\top W_{\cdot j}\le0$ is at most $m/(q\gamma^2)$.
Choose $A>64/\gamma^2$ so that $1/(A\gamma^2)<c/2$. The expected fraction of
such columns would be below $c/2$, contradicting the simultaneous
bound. The value on the sign scale is therefore at most $-\gamma/\sqrt m$.

\Needspace{8\baselineskip}
\paragraph{Positive labels.}
Give the generating state at each vertex of level $\ell$ unnormalized
mass $B_\ell/(2^\ell m)$, for a total mass $Z=\sum_{\ell=0}^d 2^{-\ell}$.
In each selected leaf state split the $2R$ active options into $R$
pairs in group order. Give each pair mass $1/(mR)$, divisible arbitrarily
between its two options. Split evenly over row copies. Each child
receives $2/b_\ell$ times its parent's mass with the prescribed input,
so all public columns give zero.

Write $W_{vr1},W_{vr2}$ for the centered signal rows of pair $r$ at
leaf $v$. For $y\in\Delta_N$ put
\[
        F(y)=\frac{1}{mR}\sum_{v,r}\max_{a=1,2} W_{vra}y .
\]
For fixed $y$ the two terms of each pair are independent and centered.
Their difference has variance $2\|y\|_2^2$ and fourth moment at most
$C_1\|y\|_2^4$ with $C_1=12$, by expansion for fair signs.
The expected maximum is half the expected absolute
difference, so the same moment inequality gives
$\E F(y)\ge c_1\|y\|_2$ with $c_1=1/\sqrt6$.
Changing one sign in column $j$ changes $F(y)$ by at most
$2y_j/(mR)$. Summing the squared bounds gives $8\|y\|_2^2/(mR)$.
The bounded differences inequality gives
$\Pr\{F(y)<0\}\le\exp(-c_2mR)$ with $c_2=1/24$.
By the multiset count above, taking $C>24(D_A+1)$ after $A$ makes
$F(\widehat y)\ge0$ hold for all empirical distributions of $q$ signal
columns except with probability at most $e^{-mL}$.

Fix a matrix with this property. For any $y$ sample $q$ independent
columns according to $y$ to form $\widehat y$. Bound the change of
each maximum by the sum of the two absolute changes. The variance
of the sampled average on each row is at most $4/q$, so
\[
 \E_{\widehat y}|F(\widehat y)-F(y)|
 \le \frac{1}{mR}\sum_{v,r,a}\E_{\widehat y}|W_{vra}(\widehat y-y)|
 \le 4/\sqrt q .
\]
Choose $A$ initially so that also $4/\sqrt A\le\gamma/2$.
It follows that $F(y)\ge-\gamma/(2\sqrt m)$ for every $y$.
For any column mixture let $\rho$ be its total mass on signal columns.
If $\rho>0$, merge their copies and normalize to obtain $y$.
Choose a maximizer in each pair and normalize the row masses by $Z$.
All active rows have zero conditional mean, so the payoff is
$\rho F(y)/Z\ge-\gamma/(2\sqrt m)$ since $Z\ge1$.
For $\rho=0$ any split within each pair earns zero. Minimax gives the same lower bound
on the value.

\paragraph{Binary values.}
Average over the hidden variables and include the probability of too
few marks. After the affine change to $\{0,1\}$ the respective values
satisfy
\[
 v_+\ge\tfrac12-\gamma/(4\sqrt m),\qquad
 v_-\le\tfrac12-\gamma/(2\sqrt m)
\]
except with probability $\exp(-\Omega(m\log t))$ under each law.
The gap between the thresholds is $\gamma/(4\sqrt m)$.

\clearpage
\section{Simulating adaptive queries and completing the value lower bound}
\label{app:kernel}
Appendix~\ref{app:forest} separates the values of two families of
games. Can an algorithm find the marked columns by probing background
rows and then concentrate its reads on the informative entries?
We allow precisely this behavior. For each term in a signed expansion
of the difference of the two input laws, we simulate the \emph{entire
transcript} from a Gaussian observation on a small set of rows.

The observations are binary and the column marks are independent
Bernoulli variables. The expected mark count and the bias may carry
large constant factors. These constants determine the fraction of
entries that the algorithm can afford to read in our comparison.

\subsection{A comparison on a small set of rows}

In this comparison $D$ counts target rows.
Write $N=mt$ with $N,m$ integers and $t_0\le t\le m^{1/100}$, allowing real $t$.
The number of physical columns is $N$, and there are at most $N$
physical rows. Each column has an independent Bernoulli mark $M_j$
of probability $\theta=k/N$, where
$k=2Km\log t$ for a fixed $K>0$. Given the marks and fixed row
parameters $b_i$, all signs $X_{ij}$ are independent of one another,
with means $\zeta b_i M_j$, where $\zeta=\lambda/\sqrt m$ for a
fixed $\lambda>0$. A query returns one such sign. Deterministic entries,
duplications or known recodings may be simulated freely.

\paragraph{Uniform simulation for a fixed policy.}
Fix $\beta>0$ and write $\alpha=\beta\log t$. Choose $t_0$ sufficiently
large and $p>0$ sufficiently small, depending only on $K,\lambda,\beta$.
For all sufficiently large $m$, fix any deterministic adaptive policy
that halts on every path after at most $\lfloor pNm\rfloor$ distinct
reads. Fix any $1\le D\le m^{1/50}$ target rows and any parameters
in $[-1,1]$ for all other rows. Let $P_b$ be the transcript law at
target parameters $b$, with $P_0$ denoting the law at zero.
There is one probability kernel $\mathcal K$ from $\mathbb R^D$ to transcripts such that
\begin{equation}\label{eq:copy-kernel}
 \sup_{b\in[-1,1]^D}
 \big\|P_b-\mathcal K N(b,\alpha^{-1} I_D)\big\|_{\rm TV}
                   \le e^{-m^{1/10}}.
\end{equation}
The kernel may depend on the policy, target set and background parameters.
It works simultaneously for every $b$ and every transcript event.

We use the original, independent mark prior throughout. In particular we do not condition on the value gap or on having enough marked columns. For example, conditioning two independent fair $\{0,1\}$ bits on having positive sum destroys their independence.

Fix the private tape, order reads predictably within batches,
cache repeats and pad the stopped sequence with empty steps.
All probabilities below are for this fixed policy. On a fixed
transcript let $x_j\in\mathbb R^D$ consist of the target signs read
in column $j$, with zeros elsewhere. Write $w_j=P_0(M_j=1\mid
\text{transcript})$. Under $P_0$ the marks remain conditionally
independent. Each reachable transcript fixes its read positions
and signs, so by column factorization the likelihood ratio is
the following polynomial in $z\in\mathbb C^D$.
\[
 \ell(z)=\prod_{j=1}^N
      \left[1-w_j+w_j\prod_{i=1}^D(1+\zeta z_i x_{ij})\right].
\]
Indeed, for any feasible path the choices of addresses and the stopping decisions contribute a factor one. Only the probabilities of its observed signs remain. Under $P_0$ the target signs contribute constants and the other factors depend on one mark each. The same argument applies to every prefix.
In particular $\mathbb E_0\ell(z)=1$ for all complex $z$ by the
polynomial identity on a real open set. Set
\[
 h=\zeta\sum_j w_j x_j,\qquad
 H=\zeta^2\sum_j\left[w_j\operatorname{diag}(x_j^{\circ 2})
                         -w_j(1-w_j)x_jx_j^\top\right].
\]
With $R_0=m^{1/10}$, uniformly for $\|z\|\le4R_0$ on every transcript,
\begin{equation}\label{eq:copy-log}
 \ell(z)=\exp\{h^\top z-z^\top H z/2+E(z)\},
 \qquad \sup_{\|z\|\le4R_0}|E(z)|\le
 C N(\zeta\sqrt D R_0)^3=o(1).
\end{equation}
Indeed the sum of absolute increments in a column is at most
$4\zeta\sqrt D R_0=o(1)$, so expansion of the product and the
logarithm near one gives the claimed uniform cubic remainder.
To see the coefficients, put $a_i=\zeta z_i x_{ij}$, $S=\sum_i|a_i|$ and $w=w_j$. Each factor lies within $e^S-1<1/2$ of one. On this disk its logarithm is

\[
 w\sum_i a_i+\tfrac12 w(1-w)\Big(\sum_i a_i\Big)^2
 -\tfrac12w\sum_i a_i^2+O(S^3).
\]
Here $S=O(m^{-0.39})$, so the total remainder is $O(m^{-0.16})$.
For real $\|y\|\le4R_0$ all factors are positive since $\zeta\|y\|<1$. In particular $\E_0|\ell(y)|=1$ even outside the parameter cube.

\subsection{Controlling the quadratic term}
The curvature of the log likelihood determines whether the Gaussian
observation has enough precision to simulate the transcript. We need
a bound uniform in direction, even when the algorithm chooses which
column to revisit on the basis of the signs it has seen. We show that
\begin{equation}\label{eq:copy-good}
 \mathcal G=\{\|H\|_{\rm op}\le\alpha/4\},\qquad
 P_0(\mathcal G^c)\le e^{-m^{1/2}} .
\end{equation}
Under $P_0$ let $w_j$ also denote the running posterior. The potential
$V=\prod_j(1+(w_j-\theta)^2/(w_j+\theta))$ starts at one. A fresh
read with sign of conditional marked mean $a$, $|a|\le\zeta$,
changes just one posterior, from $w$ to
$w'=w(1+aX)/(1+waX)$. Thus
$\mathbb E[w'\mid\mathcal F]=w$ and $|w'-w|\le2\zeta w$.
For $\phi(w)=(w-\theta)^2/(w+\theta)$ the exact Taylor remainder
is $4\theta^2(w'-w)^2/((w+\theta)^2(w'+\theta))\le16\zeta^2\theta$.
Consequently
\[
 \mathbb E_0 V\le e^{16p\lambda^2 k},\qquad
 \sum_j w_j^2\le 2N\theta^2+8\log V.
\]
The last bound follows from
$(w-\theta)^2\le2\phi(w)\le4\log(1+\phi(w))$.
Fix a small constant $0<\eta<1/2$. First choose $t_0$ sufficiently
large, then $p$ sufficiently small. Markov's inequality gives
$\sum_j w_j^2\le\eta k/4$ except with probability $e^{-c_\eta k}$.
Conditionally on the transcript $\sum_j M_j w_j$ is a sum of
independent variables in $[0,1]$ with this conditional mean.
The exponential tail bound and a binomial tail for the total marks
therefore give, outside probability $O(e^{-c_\eta k})$,
\[
                \sum_j M_jw_j\le\eta k,\qquad \sum_j M_j\le2k .
\]
For explicit slack, take $\theta\le\eta/16$ and $p\le\eta/(2048\lambda^2)$. Then $\Pr_0(\log V>\eta k/64)\le e^{-\eta k/128}$. On the complementary event the conditional mean is at most $\eta k/4$, so the conditional exponential moment at one is at most $\exp((e-1)\eta k/4)$.

For the next two estimates we enlarge the filtration by the marks for analysis only. We never fix the terminal set of reads. For example, stopping after two fair signs precisely when they agree would bias their product conditional on stopping there.
Given all marks, expose every target sign only at its first read.
Under $P_0$ this sign is fair conditionally on the past. For any two
different target rows $a,b$, the product $x_{aj}x_{bj}$ in a marked
column is added to its sum when the second of the two signs is read.
The increments are conditionally centered and bounded by one, with
at most $N$ nonzero steps. Hence
\[
 \left\|\sum_j M_j(\operatorname{diag}(x_j^{\circ2})-x_jx_j^\top)
 \right\|_{\rm op}\le D m^{4/5}
\]
except with probability $2D^2\exp(-m^{8/5}/(2N))$, by the exponential
martingale and an entrywise bound.

For any fixed subset $J$ of at most $\lceil\eta k\rceil$ marked
columns and unit vectors $u,v$ on the target rows and $J$ respectively,
the sum $\sum_{j\in J}v_j u^\top x_j$ has a subgaussian tail of
variance proxy one. Indeed, each new coefficient is predictable and
the sum of the squares of the coefficients read is at most one.
On $\sum_j M_j\le2k$, a union over subsets and quarter-nets on
both sides thus gives
\[
 \sup_{J}\left\|\sum_{j\in J} x_jx_j^\top\right\|_{\rm op}
              \le C\eta\log(\mathrm e/\eta)k
\]
except with probability $e^{-c_\eta k}$. Indeed, put $h_0=\lceil\eta k\rceil$ and $X_J=(x_j)_{j\in J}$.
For fixed marks with $\sum_j M_j\le2k$, at most
$9^D\sum_{j=1}^{h_0}\binom{\lfloor2k\rfloor}{j}9^j$
pairs of net points suffice.
The logarithm of this count is $O(D+\eta\log(\mathrm e/\eta)k)$.
Since $\|X_J\|_{\rm op}\le2\max_{u,v}|u^\top X_J v|$ on these nets
and $D=o(k)$, the subgaussian tail gives the claim after squaring.
The same bound holds for $\sum_j M_j w_j x_jx_j^\top$ when
$\sum_j M_jw_j\le\eta k$, by maximizing the weighted sum of
nonnegative squares in each direction.
In fact the maximum over weights in $[0,1]$ of total mass at most $\eta k$ is bounded by the sum of the largest $\lceil\eta k\rceil$ squares. The union bound thus covers weights chosen after the reads.

Conditional expectation of the two marked matrices given the
transcript, added and multiplied by $\zeta^2$, is exactly $H$.
These matrices have deterministic norm $O(ND)$. Markov's inequality
on the conditional probability of the preceding exceptional events
therefore gives, outside probability $e^{-m^{1/2}}$,
\[
 \|H\|_{\rm op}\le \zeta^2\big(Dm^{4/5}
                   +C\eta\log(\mathrm e/\eta)k+o(1)\big).
\]
Choosing $\eta$ small enough in terms of $\lambda,K,\beta$ proves
\eqref{eq:copy-good}.
More explicitly, $\E_0(M_j w_j\mid\text{transcript})=w_j^2$, giving the stated coefficient of $x_jx_j^\top$ in $H$. The joint bad event has probability at most $e^{-\Omega(m^{0.59})}$ since $N\le m^{1.01}$. Its posterior probability exceeds $e^{-\sqrt m}$ on a set of transcripts of probability at most $e^{-\sqrt m}$. The discarded norm is thus $O(ND e^{-\sqrt m})$ on all other transcripts.

\subsection{From a signed density to a probability kernel}
To undo Gaussian averaging, we evaluate the likelihood at a complex
argument. An imaginary Gaussian perturbation will cancel the real
one by rotational symmetry. The difficulty is that the resulting
density can take negative values. We first control their total mass.
Let $\varphi$ be the density of $N(0,\alpha^{-1}I_D)$, put
$r=m^{7/100}$ and $H_*=m^{9/100}$. Take $t_0$ large enough that
$\alpha\ge1$. For real $y$ with $\|y\|\le r$ define a real signed
density on transcripts relative to $P_0$ by
\[
      K_y=\int_{\|g\|\le R_0}\varphi(g)\,\ell(y+\mathrm i g)\,dg .
\]
It is real by reflection of $g$, and $\mathbb E_0 K_y$ equals
$\int_{\|g\|\le R_0}\varphi(g)\,dg$ identically in $y$. We verify
that the integral of its negative part is negligible, uniformly
on this ball.

Positivity is a genuine issue. For instance, in a finite example with eight independent columns, one target, $\theta=\zeta=1/2$ and eight positive signs, $\ell(z)=(1+z/4)^8$. At $y=0$ and $\alpha=1$ the untruncated integral is $-2007/65536$. This example lies outside the estimates below. It shows why the identity for the total mass alone is insufficient.

First, Jensen's inequality for conditional expectation of the full
likelihood with the marks known gives
\begin{equation}\label{eq:copy-second}
         \mathbb E_0|\ell(z)|^2
               \le\exp(N\zeta^2\|z\|^2).
\end{equation}
Indeed each fresh target read at a marked column multiplies that
full likelihood by $1+\zeta z_i X_{ij}$, of conditional squared
modulus in expectation $1+\zeta^2|z_i|^2$. Dividing the squared modulus of the full likelihood by the product of these predictable second moments gives a nonnegative martingale starting at one. The product is bounded pathwise by $\prod_i(1+\zeta^2|z_i|^2)^N$, since each row has at most $N$ fresh reads. Taking expectations at the padded horizon gives \eqref{eq:copy-second}. By Cauchy--Schwarz and \eqref{eq:copy-good}, the integral
$\mathbb E_0[\ind_{\mathcal G^c}|K_y|]$ is at most
$\exp(-c m^{1/2})$, since $N\zeta^2 R_0^2=O(m^{21/100})$.

Also $P_0(\|h\|>H_*)\le\exp(-c m^{17/100})$. To see this, in each
unit direction $\zeta\sum_j M_j x_j$ is conditionally subgaussian
given the marks with variance proxy $N\zeta^2$, by the same
predictable coefficient bound. Take conditional expectation given
the transcript, apply Jensen, then a half-net of size $5^D$.
On $\mathcal G$, formula \eqref{eq:copy-log} gives
\[
 |\ell(y+\mathrm i g)|\le
       2\ell(y)\exp(\alpha\|g\|^2/8)\qquad(\|g\|\le R_0),
\]
so $|K_y|\le 2(4/3)^{D/2}\ell(y)$ there. Using
\eqref{eq:copy-second} at real $y$ and Cauchy--Schwarz gives
$\mathbb E_0[\ind_{\mathcal G}\ind_{\{\|h\|>H_*\}}|K_y|]
\le\exp(-c' m^{17/100})$, since
$N\zeta^2r^2=O(m^{15/100})$.

The complex shift below uses the entire extension of the Gaussian factor, with $w^\top w$ in the exponent, without complex conjugation.
On $\mathcal G\cap\{\|h\|\le H_*\}$ put
$B=\alpha I-H$ and $v=B^{-1}(h-Hy)$. Here $\|v\|\le
2H_*/\alpha+r=o(R_0)$. In $K_y$ shift the integration variable
from $g$ to $g+\mathrm i v$, keeping the real domain
$\|g\|\le R_0$. After extracting the positive factor
$(\alpha/(2\pi))^{D/2}\exp(h^\top y-y^\top H y/2)$, the integrand
at this shift equals
\[
 \exp\left(-g^\top B g/2-v^\top Bv/2+
                         E(y-v+\mathrm i g)\right).
\]
Its real part is nonnegative by the uniform $o(1)$ bound in
\eqref{eq:copy-log}. The difference made by the shift has absolute
value at most $\ell(y)e^{-c\alpha R_0^2}$. Indeed, differentiate under
the integral as the shift runs from $0$ to $\mathrm i v$. Analyticity
turns the derivative into the divergence in $g$ of the integrand
times $\mathrm i v$. On the boundary $\|g\|=R_0$ at intermediate
shift $\mathrm i u v$, $0\le u\le1$, the real quadratic exponent
after removing the positive factor is
$-g^\top B g/2-(u-u^2/2)v^\top Bv\le-3\alpha R_0^2/8$.
The normalization, surface area and derivative factor cost at most
$\exp(O(D\log m))$ since $\|v\|\le R_0$ and $\alpha=O(\log m)$.
Indeed, after removing the same prefactor, the exponent at $g+\mathrm i u v$ is
\[
 -g^\top B g/2+\mathrm i(1-u)g^\top Bv
 -(u-u^2/2)v^\top Bv+E(y-uv+\mathrm i g).
\]
The remainder is uniform along the shift since $r+\|v\|+R_0\le4R_0$. Restoring the exponential in $y$ costs a factor $\ell(y)e^{-E(y)}$.
This proves the error bound. Integration over $P_0$ and the preceding
two exceptional-event estimates give
\[
           \sup_{\|y\|\le r}\mathbb E_0(K_y)_-
                         \le e^{-c m^{15/100}} .
\]
Replace $K_y$ by its positive part normalized to integrate to one.
The change in $L^1(P_0)$ is at most $e^{-c' m^{15/100}}$ by the
total mass identity and the Gaussian tail. Outside $\|y\|\le r$
use any fixed probability law. This defines $\mathcal K$.
Precisely, for $q_R=\Pr(\|g\|\le R_0)$ and $d_y=\E_0(K_y)_-$, use
\[
 \widetilde K_y=\frac{(K_y)_+}{q_R+d_y},\qquad
 \E_0|\widetilde K_y-K_y|\le |1-q_R-d_y|+d_y\le1-q_R+2d_y.
\]
For the fixed tape there are finitely many possible transcripts. All of these operations are Borel in $y$ and the denominator is positive.

\subsection{Recovering the transcript law}
It remains to check that feeding one Gaussian observation into the
kernel recovers the desired law uniformly over the target parameters.
Let $x,g$ be independent with density $\varphi$. For
$\|b\|_\infty\le1$ consider the domain
$\|b+x\|\le r$, $\|g\|\le R_0$. It contains
$\|x\|^2+\|g\|^2\le r^2/4$. On this smaller ball, the integral
of $\ell(b+x+\mathrm i g)$ is exactly $\ell(b)$ times the
probability of the ball. Indeed every nonconstant homogeneous
term in the polynomial expanded about $b$ integrates to zero by
invariance under simultaneous rotation of all complex coordinates.
The missing probability is at most $\exp(-c\alpha r^2)$.
On the remaining domain either $\|x\|>r/4$ or $\|g\|>r/4$.
On $\mathcal G$ the bound
$|\ell(b+x+\mathrm i g)|\le2\ell(b+x)e^{\alpha\|g\|^2/8}$
and $\mathbb E_0\ell(b+x)=1$ show that its contribution in
$L^1(P_0)$ is at most $\exp(-c'\alpha r^2)$, by Gaussian tails
and $D=o(r^2)$. On $\mathcal G^c$ use \eqref{eq:copy-second}
as before. The change to the probability kernel, including the
Gaussian mass outside $\|b+x\|\le r$, costs at most
$\exp(-c''m^{14/100})$. This proves \eqref{eq:copy-kernel}.
For clarity, the ball inclusion uses $\sqrt D=o(r)$. The missing constant term costs at most $2^D e^{-\alpha r^2/16}$ in $L^1$. The weight $e^{\alpha\|g\|^2/8}$ changes the covariance of $g$ to $4I/(3\alpha)$ and contributes $(4/3)^{D/2}$. Thus the integral on the remaining good domain is at most $4(8/3)^{D/2}e^{-3\alpha r^2/256}$. No tail estimate for the untruncated polynomial is needed.

\subsection{Transferring the comparison through the forest}
Use the forest of Section~\ref{sec:tree-labels}, with $m$
leaves and depth $d$ tending to infinity. At each leaf symbol
coordinate make $2R=O(\log t)$ independent groups of
$B_*\ge c t/\log t$ physical rows each, where $c>0$ is fixed
and $2R B_*=O(t)$. Each row has a common parameter $b_0\in[-1,1]$.
For the selected leaf symbol, replace one uniformly chosen
parameter in each of its groups by $b_1\in[-1,1]$, with choices
independent across all groups and leaves. Other row parameters may
be fixed. In the game construction $b_0=-1$, $b_1=0$,
$R=\lceil C\log t\rceil$ and
$B_*=\lfloor t/(256(C+1)\log t)\rfloor$,
with $C$ fixed before choosing $t_0,p$.
We retain the restriction of at most $N$ physical rows. Indeed the game uses at most $2R B_*q_0\le t/2$ such rows per leaf.

For an independent $N(b,\alpha^{-1}I)$ observation the chi-square
divergence for one changed group relative to an unchanged group is
\[
               \frac{e^{\alpha(b_1-b_0)^2}-1}{B_*}.
\]
This follows by averaging the individual likelihood ratios and
using independence for distinct changed positions. Hence on a
whole leaf the $L^1$ distance between the output laws of any two
symbols is at most
\[
 \xi=2\sqrt{\left(1+\frac{e^{4\alpha}-1}{B_*}\right)^{2R}-1}.
\]
Taking $\beta<1/8$ and then $t_0$ large makes $\xi$ as small
as desired, uniformly over $t\ge t_0$.
In fact $2R(e^{4\alpha}-1)/B_*=O((\log t)^2 t^{4\beta-1})$.

Applying \eqref{eq:copy-kernel} to the full forest would exceed
the limit on target rows. A signed expansion reduces each comparison
to a small set of leaves.
At a vertex of level $\ell$ let $P_i$ be the law of all
descendant parameters of child $i$ for its assigned symbol,
let $R_i$ be the corresponding law for a fixed reference symbol
and set $\Delta_i=P_i-R_i$. For $b_\ell$ children expand the
tensor product by the positions of its first two differences,
keeping the later factors intact. The terms with no difference
or just one are $\bigotimes_i R_i$ and
$\sum_i \Delta_i\otimes\bigotimes_{j\ne i}R_j$ in the original
factor order. The other terms, indexed by $i<j$, use
$\Delta_i,\Delta_j$, the reference factors at all other positions
before $j$, and $P_h$ at $h>j$. This identity follows by multiplying
out $P_i=R_i+\Delta_i$. On averaging over the children and
subtracting the laws for two parent symbols, the first terms cancel
by the common one-child marginals. The remaining terms are signed
mixtures of products of two child differences and probability
measures on all other children. Their total absolute coefficient
is at most $2\binom{b_\ell}{2}$.

Iterating produces signed products of $J=2^d$ distinct leaf
differences and probability measures on the other leaves, with
total absolute coefficient at most
\[
  \prod_{\ell=1}^d(2b_\ell^2)^{2^{d-\ell}}\le C_*^J,\qquad
  C_*=\prod_{\ell\ge1}(2b_\ell^2)^{2^{-\ell}}<\infty .
\]
Here $\log_2 C_*=\sum_{\ell\ge1}(11+2\ell)2^{-\ell}=15$.

\paragraph{Passing a signed measure through the simulation.}
Write $G_b=N(b,\alpha^{-1}I_D)$ and $\|\nu\|_1=\int d|\nu|$.
For any finite signed measure $\nu$ on $[-1,1]^D$, \eqref{eq:copy-kernel} gives
\[
 \left\|\int P_b\,d\nu(b)\right\|_1
 \le \left\|\int G_b\,d\nu(b)\right\|_1+2e^{-m^{1/10}}\|\nu\|_1 .
\]
Indeed the same kernel acts on both signs of $\nu$ and contracts the
$L^1$ norm. The factor two converts total variation distance to $L^1$.

In each product, target all rows of the $J$ affected leaves. Fix the
other leaves' parameters without conditioning on marks or read positions.
There are $O(Jt)\le m^{1/50}$ of them for large $m$, since $J=m^{o(1)}$.
Different products may use different kernels. Within a product,
let $\nu$ be the tensor product of the $J$ leaf differences, so
$\|\nu\|_1\le 2^J$. The Gaussian image is a tensor product on disjoint
coordinates, each factor of norm at most $\xi$. Thus the
transcript measure has $L^1$ norm at most
\[
                    \xi^J+2^{J+1}e^{-m^{1/10}} .
\]
Taking $t_0$ large enough that $C_*\xi<1/2$, multiplying by $C_*^J$ and
telescoping over fewer than $b_{d+1}$ roots gives $o(1)$ total
variation. The estimate is uniform in the fixed tape. It permits
all adaptive choices of the addresses and the stopping time.

For a measurable event of the tape and the actual record, take its section at each tape. The difference of the two section probabilities is bounded in absolute value by the same deterministic estimate. These probabilities are measurable functions of the tape, being finite mixtures over binary inputs of measurable event indicators. Integrating gives the joint bound without choosing auxiliary kernels measurably across tapes.

\Needspace{10\baselineskip}
\subsection{Parameter choices and expected query cost}
\label{sec:new-range}
\begin{proof}[Value lower bound in Theorem~\ref{thm:main} at small tolerances]
For $0<s\le n^{-0.499}$ fix $\lambda=1$, choose $\gamma,A,C,K$
in order, then fix $0<\beta<1/8$. Take $t_0$ large and $p>0$ small
as above. By Section~\ref{sec:general-tree-game} both dimensions, including all copies, are at most $C_0 N$ with $C_0=2^{21}$. Set
\[
 N=\lfloor n/C_0\rfloor,\qquad
 M=\left\lfloor\min\left\{\frac{N}{2t_0},\ \frac{\gamma^2}{64s^2}\right\}\right\rfloor.
\]
Section~\ref{sec:tree-labels} gives $M/2<m\le M$, hence
$m=\Theta(\min\{n,s^{-2}\})=\Omega(n^{0.998})$.
Thus $t=N/m\ge2t_0$ and $t=O(n^{0.002})\le m^{1/100}$ for all
large $n$, with all constants chosen before $n,s$.

Map each sign $u$ to $(1+u)/2$ and repeat rows and columns to reach
order $n$. With probability $1-o(1)$ under the respective laws,
\[
 v_+\ge\tfrac12-\gamma/(4\sqrt m),\qquad
 v_-\le\tfrac12-\gamma/(2\sqrt m).
\]
The thresholds differ by at least $2s$. With the public structure
known, each game query needs at most one read of an original signal
cell on a leaf option. Internal states, constraint columns, copies
and padding reveal nothing further. The original signal rows for leaf
options have parameter zero at active positions and $-1$ elsewhere. With at
most $\lfloor pNm\rfloor$ distinct reads, the two transcript laws
have total variation distance $o(1)$ for each fixed random tape
and hence also after averaging.

If the worst-case expected cost is at most $pNm/24$, enforcing the
cap truncates a run with probability at most $1/24$ by Markov's
inequality. Testing at the midpoint then succeeds
with probability at least $5/8-o(1)$ under each prior, contradicting
the vanishing total variation distance. This proves the required
$\Omega(Nm)$ lower bound. Since $Nm=\Theta(\min\{n^2,n/s^2\})$, this is the claimed order.
\end{proof}

\paragraph{How far the choice of sizes extends.}
The same expected-cost proof works for $0<s\le(\gamma/16)n^{-50/101}$.
Indeed, let $x=n^{100/101}$. Then $\gamma^2/(64s^2)\ge4x$ and $N/(2t_0)\ge4x$ for large $n$.
Thus $m>M/2\ge x$ even after rounding, so $t\le n/m\le m^{1/100}$.
Here $\gamma/16=1/102400$. The exponent comes from the constraint on $t$ in the proof.

For any fixed $u>0$, choose $D\ge1$ with $(\gamma/16)D^{50/101}\ge u$ and put $k=\lfloor n/D\rfloor$. For large $n$ we have $k\ge n/(2D)$, and $s\le u n^{-50/101}$ implies $s\le(\gamma/16)k^{-50/101}$. Apply the bound at size $k$ and repeat rows and columns to reach size $n$. Replication preserves the value, and the simulator needs at most one original read per distinct address. Since $\min\{k^2,k/s^2\}\ge(2D)^{-2}\min\{n^2,n/s^2\}$, the bound holds throughout the larger range with a constant depending on $u$.

\paragraph{A stronger statement for a hard query cap.}
Fix $r>0$. For all sufficiently large $n$ and every $0<s\le n^{-0.499}$,
no algorithm capped at $\lfloor pNm\rfloor$ distinct reads on every path
can succeed on every input with probability at least $1/2+n^{-r}$. Indeed $B_d\le m<B_{d+1}$ implies $d=\Theta(\sqrt{\log n})$.
With $J=2^d$, the transcript distance in this appendix is at most
\[
 b_{d+1}\big(2^{-J}+2(2C_*)^J e^{-m^{1/10}}\big)=o(n^{-r}).
\]
The marked-column count and the two multiset union bounds in Section~\ref{sec:general-tree-game}
each fail with probability $\exp(-\Omega(m\log t))$ after choosing the
constants with strict slack. Thus the midpoint test cannot achieve the
stated advantage. This strengthening concerns a pathwise cap. The expected
cost in the main theorem is for constant success probability.

\Needspace{11\baselineskip}
\subsection{Detecting an anomalous row with hidden column marks}\label{sec:sim-tool}

How much does it cost to locate the columns that carry information?
We isolate this question in a test for a single anomalous row.
Revealing the column marks leaves a sequential screening problem.
When the marks are hidden, the same simulation that gives the value
lower bound quantifies the extra cost of finding the signal.

\paragraph{A comparison for bounded losses.}
We use the comparison of experiments by randomization~\cite{Mariucci}. Fix an integer $B\ge0$. All rules halt in finite time and any private tape is independent of the data. Let $P_b$ be the transcript law at parameter $b$ of a deterministic query rule capped at $B$ distinct reads. Suppose there is a reference experiment with laws $G_b$ such that for each rule a single probability kernel $\mathcal K$ satisfies
\[
 \sup_b\|P_b-\mathcal K G_b\|_{\rm TV}\le\eta.
\]
Fix a finitely supported prior on $b$ and a loss in $[0,1]$. Write $R_G$ for the infimum of the Bayes risk over randomized decisions based on one draw from $G_b$. Every randomized query rule with Bayes risk $R$ and prior mean cost $C$ satisfies
\[
                        R\ \ge\ R_G-\eta-\frac{C}{B+1}.
\]
Fix the tape $\omega$ and write $R_\omega,C_\omega$ for the risk and mean cost under the same prior. Stop before the $(B+1)$st distinct read and take a fixed action if the cap intervenes. By Markov's inequality this increases risk by at most $C_\omega/(B+1)$. Simulate the capped transcript from the reference experiment and apply the fixed-tape decision rule. Since the kernel works for every parameter in the prior, the simulated risk differs from the capped risk by at most $\eta$. It follows that $R_G\le R_\omega+C_\omega/(B+1)+\eta$. Only the original risk and cost need to be averaged over the tape, so no measurable choice of kernels across tapes is required.

\paragraph{Anomaly detection.}
Sequential screening~\cite{MN} can discard many null candidates cheaply. We allow the tester to probe background rows to learn which
columns carry the signal.
Let $N=mt$ for integers $m,t$ with $t\to\infty$ and $t\le m^{1/100}$. In an $N\times N$ array, mark columns independently with probability $\theta=128\log t/t$. Conditional on the marks, all entries are independent signs. Every entry in an unmarked column has mean zero. The set of $N-t$ background rows is public. Their entries in marked columns have mean $1/\sqrt m$. On the remaining $t$ candidate rows the mean vector in each marked column is $b/\sqrt m$, with
\[
             H_0:\ b=0,\qquad H_i:\ b=e_i\quad(1\le i\le t).
\]
The task is to decide whether any candidate is anomalous. Each query reveals one sign and may depend on all previous replies. We require error at most $1/3$ under each hypothesis, averaging over the marks, signs and private tape. Write $Q_{\rm hid}$ and $Q_{\rm pub}$ for the optimal expected numbers of distinct reads in the worst case over hypotheses, when the marks are hidden or supplied for free, respectively. Then
\[
 Q_{\rm hid}=\Theta(Nm),\qquad Q_{\rm pub}=\Theta(N).
\]
Thus concealing which columns carry the signal raises the cost by a factor of $\Theta(m)$.

\paragraph{Lower bound with hidden marks.}
Give $H_0$ half the prior mass and split the rest equally among the alternatives. Apply \eqref{eq:copy-kernel} with $K=64$, $\lambda=1$, $D=t$, $\beta=1/2$ and $B=\lfloor pNm\rfloor$. The target size is admissible, and the background parameters are all one. The restriction $\beta<1/8$ in the forest comparison is not needed for \eqref{eq:copy-kernel} itself. For $G_b=\mathcal N(b,\alpha^{-1}I_t)$ with $\alpha=(\log t)/2$, put $\overline G=t^{-1}\sum_iG_{e_i}$. At $Y\sim G_0$ the ratios $L_i=\exp(\alpha Y_i-\alpha/2)$ are independent with mean one and second moment $e^\alpha$. Hence
\[
 \|\overline G-G_0\|_{\rm TV}
 \le \tfrac12\sqrt{\E_{G_0}\left(t^{-1}\sum_i L_i-1\right)^2}
 =\tfrac12\sqrt{(e^\alpha-1)/t}=o(1).
\]
Under this prior the only decision is between the null law and
the uniform mixture of alternatives. The minimum error in the
Gaussian experiment is $(1-\|\overline G-G_0\|_{\rm TV})/2$. Taking $\eta=e^{-m^{1/10}}$ and $R\le1/3$ in the comparison gives $C=\Omega(Nm)$.

\paragraph{A screening rule for both upper bounds.}
Test a stream of independent signs of mean zero or $1/\sqrt m$ in $h=\lceil\log t\rceil$ blocks of $64m$ signs each. After block $r$, discard the stream if its cumulative average is below $1/(2\sqrt m)$. By Hoeffding's inequality a fair stream survives through block $r$ with probability at most $e^{-8r}$, and a biased one is ever discarded with probability at most $\sum_{r\ge1}e^{-8r}<1/4$. Thus a fair stream costs $O(m)$ reads in expectation and survives all blocks with probability at most $t^{-8}$.

With hidden marks, screen each column using its first $64mh$ background positions, which fit since $64mh\le N-t$ eventually. The expected cost is
\[
                O(Nm+N\theta mh)=O(Nm).
\]
The number of retained marked columns is a sum of independent indicators with mean at least $96m\log t$. With probability $1-o(1)$ at least $64m\log t$ survive by a Chernoff bound. The expected number of retained unmarked columns is at most $Nt^{-8}=o(m\log t)$, so with probability $1-o(1)$ at least half of the retained columns are marked.

The screening step has used only background rows. Read every
candidate on the retained columns. Report an anomaly if any row average exceeds $1/(4\sqrt m)$, reporting none if the set is empty. Conditional on the marks and screening data, the candidate signs remain independent. On the event above the expected sample average on an anomalous row is at least $1/(2\sqrt m)$, while each ordinary row has mean zero. Hoeffding's inequality bounds each error probability by $\exp(-64m\log t/(32m))=t^{-2}$. A union bound suffices, and the added cost is at most $tN=o(Nm)$.

With public marks the number of marked columns concentrates about $128m\log t$, so at least $64mh$ columns are marked with probability $1-o(1)$. If there are fewer, report no anomaly. Otherwise screen each candidate on the first $64mh$ marked columns and report an anomaly if any stream survives. The error is at most $1/4+t^{-7}+o(1)$, and the expected cost is $O(tm+mh)=O(N)$.

\paragraph{Lower bound with public marks.}
Let $T_i$ count distinct reads in marked columns of candidate row $i$. Write $P_0^*,P_i^*$ for the record laws under $H_0,H_i$, including the marks, tape and decision. Only these $T_i$ reads have different conditional laws. Pinsker's inequality and the relative entropy chain rule give
\[
 \frac{2}{9}\le\KL(P_0^*\|P_i^*)
     =-\tfrac12\log(1-1/m)\,\E_0 T_i
     \le \frac{\E_0 T_i}{m}.
\]
Indeed, the probabilities of reporting an anomaly differ by at least $1/3$. For the equality, cache repeats and pad to $N^2$ steps. Each informative read contributes the divergence of a fair sign from a sign of mean $1/\sqrt m$. Summing over $i$ under the same null law gives $\Omega(tm)=\Omega(N)$.

\clearpage
\setcounter{extension}{4}
\Needspace{14\baselineskip}
\section{Value estimation with a prescribed failure probability}\label{app:confidence-value}

How small a failure probability can we achieve at a fixed accuracy without increasing the order of the query cost?
Throughout this appendix the two input classes are binary games and games with rational payoffs in the unit interval, unless stated otherwise. We vary the confidence required of a scalar estimate.

As in Section~\ref{sec:confidence}, write $U=\log(1+ns^2)$ and $L=L_\delta$.
For $\delta>0$ put $L=\log(1/\delta)$ and for $\delta=0$ put $L=+\infty$.
On either input class, for fixed $0<s_0<1/2$ and $0<s\le s_0$,
\begin{equation}\label{eq:cv-basic}
 \QV^\delta=O_{s_0}\!\left(\frac n{s^2}\min\{U,L\}\right)
 \qquad(0\le\delta\le1/3).
\end{equation}
The term with $U$ follows from Theorem~\ref{thm:zero}. For $\delta>0$
take the median of independent runs of Proposition~\ref{prop:general},
using the smallest odd number of runs greater than or equal to $18L$.
Hoeffding's inequality bounds the probability of a majority of
failures by $e^{-L}$.

\paragraph{Two elementary bounds and the full curve.}
Sections~\ref{sec:plateau} and~\ref{sec:hidden-value} show how far $L$ can grow at constant-factor cost and when the elementary bound \eqref{eq:cv-basic} is sharp. Sections~\ref{sec:maximum-confidence} and~\ref{sec:confidence-window} treat two questions that can be answered even without the full curve. How large can the cost ratio be, and when does estimation reach the zero-error cost?

For a fixed power-law tolerance, the matching lower and upper bounds are in Sections~\ref{sec:mid-newlow} and~\ref{sec:matching-general}. The lower bound uses the balanced rows of Section~\ref{sec:correlated-hidden}. To follow the upper bound, start with the common law in Section~\ref{sec:plateau} and the comparison of partial and full observations in Section~\ref{sec:pilot}. Section~\ref{sec:witness-window} explains why a restriction on the shape of a strategy can change the answer. Section~\ref{sec:mask-tool} isolates the gain from randomizing a sampling rate.

\subsection{A range of confidence levels with the same asymptotic cost}\label{sec:plateau}

\begin{extension}[Value estimation at high confidence]\label{thm:plateau}
Let $n\ge2$, $0<s<1$ and $0<\delta\le1/3$.
For integers $1\le h\le H\le n$ put $d=1+\log(H/h)$.
There is an algorithm with a finite random tape that, on every
$A\in[0,1]^{n\times n}$, returns with probability at least $1-\delta$
an estimate of $\val(A)$ within $s/2$. On every path it reads at most
\[
 O\!\left(n\left[\frac{1+(\log n)/d+L/h}{s^2}
                 +\frac{L+H\log n}{s}\right]\right)
\]
entries. There is also an algorithm with a finite tape and a pathwise cap of
\[
 O\!\left(\frac n{s^2}
 \left[1+\frac{\log n}{\log(\mathrm e/s)}+sL\right]\right)
\]
queries at the same accuracy and confidence. In particular, fix $0<b<1/2$, $0<r<1$ and $C>0$. On either input class, uniformly for $0<s\le n^{-b}$ and $\exp(-Cs^{-1-r})\le\delta\le1/3$,
\[
 \QV^\delta=\Theta_{b,r,C}(\min\{n^2,n/s^2\}).
\]
\end{extension}

\begin{proof}
We first test whether the value is high or low, then use a sequence of tests to shrink the interval containing the value. The main difficulty is to control the errors on both classes with a single query policy. We construct the policy and the distribution used to analyze its errors together.

Consider two finite classes of matrices. Fix $0<g\le v\le1$.
High inputs have value at least $v$ and low inputs at most $v-g$.
Choose an optimal row strategy $p=p(A)$ for each high input and an
optimal column strategy $q=q(A)$ for each low input.
For any prior assigning positive mass to both classes, we construct
a policy of $N=nT$ steps, with the integer $T$ specified below.

\paragraph{A common law on transcripts.}
Record the query type, the addresses read and the answers. At a leaf $\ell$
let $w_\ell$ be the product of the action probabilities along the path.
Let $a_\ell^+,a_\ell^-$ be the original prior masses of the high and
low inputs consistent with all answers. For any compatible input the
probability of this path is $w_\ell$. Choosing the more likely class
at each leaf therefore gives Bayes error
\[
 \Omega=\sum_\ell w_\ell\min\{a_\ell^+,a_\ell^-\}.
\]
Each leaf contributes precisely the mass on which the two classes overlap. Normalize the summands by $\Omega$ to obtain a common law on leaves. Our policy will ensure $\Omega>0$. On each side draw the input at the
leaf from the original prior conditional on compatibility and class.
This gives two joint laws of input and transcript, called the
\emph{tilted laws}. At a history of positive common probability,
write $\mu,\sigma$ for the two conditional input laws, and put
$x=\E_\mu p$, $y=\E_\sigma q$.

Let $u$ be uniform on $[n]$. We want the following probabilities under
the original policy. The row and column draws within a type are independent.
\begin{itemize}
\item With probability $1/4$ read $A_{ij}$ with $i\sim l=(x+u)/2$, $j\sim y$.
\item With probability $1/4$ read $A_{ij}$ with $i\sim x$, $j\sim(y+u)/2$.
\item With probability $1/(4n)$ read the full column $j\sim y$.
With probability $1/(4n)$ read the full row $i\sim x$.
\item With the remaining probability record a dummy step.
\end{itemize}
The two single-entry types are distinguished in the transcript.
Tilting can change both the type and address probabilities.

\paragraph{Existence of the policy.}
The means depend on the transcript law, which in turn depends on the means. To resolve this dependence, work backwards on the finite tree of all histories. At a node where
both compatible masses are positive, fix all descendant policies.
For each trial pair $(x,y)$ use the displayed rules at this node and
compute the tilted laws on its subtree, starting the products of
action probabilities here. The all-dummy continuation has positive
probability since $n\ge2$, so the normalizing sum is positive.
The resulting pair of means of $p,q$ depends continuously on the
trial pair. Brouwer's theorem gives a fixed point on
$\Delta_n\times\Delta_n$. Elsewhere choose arbitrary pairs and
keep the same type probabilities. The factor for reaching a node
cancels in its conditional tilted laws, so choices at earlier nodes
preserve these fixed points.

\paragraph{The cost of changing the action law.}
Relative to the original process given its class, each tilted joint law
has relative entropy at most $B=\log(1/\Omega)$. For example, on a
compatible high input and leaf with positive original probability,
the density ratio is
$a_{\rm root}^+\min\{a_\ell^+,a_\ell^-\}/(\Omega a_\ell^+)\le1/\Omega$.
Write $K$ for the original action law at the current history and
$\widetilde K_A$ for the tilted action law given the history and input.
The chain rule, exposing the input first, bounds
$\sum_{t=1}^N\E\,\E_\mu\KL(\widetilde K_A\Vert K)$ by $B$ on the
high side. For the low side replace $\mu$ by $\sigma$.
Answers are determined by the input and action. Outer expectations
throughout the argument use the common transcript law.

For finite nonnegative measures define $D(P,Q)=\sum(\sqrt P-\sqrt Q)^2$.
It contracts under marginalization by Cauchy--Schwarz, and on probability
laws $D(P,Q)\le\KL(Q\Vert P)$.
Write $\gamma_\tau$ for the original probability of type $\tau$.
On the high side set
\[
 P_\tau(A,e)=\mu(A) K(\tau,e)/\gamma_\tau,\qquad
 Q_\tau(A,e)=\mu(A)\widetilde K_A(\tau,e)/\gamma_\tau ,
\]
where $e$ is the address. Thus $P_\tau$ is a product probability
law but $Q_\tau$ may have mass different from one. Including the dummy
type, we have $\sum_\tau\gamma_\tau D(P_\tau,Q_\tau)
=\E_\mu D(K,\widetilde K_A)$.
Omitting the type subscript for a specified type, we obtain on either side
\begin{equation}\label{eq:pt-cost}
                  \sum_{t=1}^N\E\,\gamma D(P,Q)\le B .
\end{equation}
We may append the answers to the addresses without changing this bound.

\paragraph{Encoding large coordinates.}
Sort each high input's $p$ in decreasing order, breaking all ties by
fixed rules. Restrict the sequence $h,2h,4h,\ldots$ to terms at most
$H$. Choose the term $k$ minimizing $kp_{(k+1)}$, using $p_{(n+1)}=0$.
The number of choices for $k$ is at least $d/2$.
The disjoint rank intervals $(k/2,k]$ show that the sum of these
quantities is at most two. Thus $kp_{(k+1)}\le4/d$.

Let $W=(k,w)$, where $w$ retains only the largest $k$ coordinates
rounded down to multiples of $1/n^2$. Put $r=p-w$.
Since $kd\le n^2$ and $p_{(k+1)}\le1/k$, we have
\[
 0\le r_i\le\min\{1/h,\beta_W\},\qquad \beta_W=4/(kd).
\]
For fixed $k$ there are at most $n^k(n^2+1)^k\le n^{4k}$ codes.
Write $\mathcal H$ for entropy, with zero summands at zero masses.
Put $\lambda=(\log n)/d$. For any code law $\pi$ we have
\[
 \mathcal H(\pi)\le5H\log n,\qquad
 \mathcal H_\beta(\pi):=\sum_W\beta_W\pi_W\log(1/\pi_W)\le20\lambda.
\]
Indeed $k$ has entropy at most $\log n$ and its weight is at most $4/d$.
Conditional on $k$, multiplying the entropy bound $4k\log n$ by
$4/(kd)$ cancels the factor $k$.

At the current history put $\pi=\mu_W$, $s_W=\E_\mu[r\mid W]$,
$\bar p_W=w+s_W$ and $z=p-\bar p_W=r-s_W$. Define
$D_*=1+\lambda+B/h$ and $G_*=B+H\log n$.
We will bound the cumulative difference on the high side by
\begin{equation}\label{eq:pt-high}
 \sum_{t=1}^N\E[v-x^\top(\E_\mu A)y]
 \le C\big(\sqrt{nND_*}+nD_*+nG_*\big)
\end{equation}
for an absolute constant $C$.

\paragraph{Reading a full column.}
Use $P,Q$ for the full-column type on the high side. Put
$O=(j,A_{\cdot j})$, $Z=(W,O)$, $R=\pi\otimes P_O$, and
\[
 a=v-\bar p_W^\top A_{\cdot j},\qquad f=z^\top A_{\cdot j},\qquad
 D_0=D(P,Q)+D(R,Q_Z),\qquad
 V_0=\int(\E_Q[f\mid Z])^2\,dQ_Z .
\]
Here $a$ is a function of $Z$, $|a|,|f|\le1$ and
$0\le f-a=p^\top A_{\cdot j}-v\le1$ on compatible high inputs.
The last inequality lets us compare the two integrals as follows.
\begin{equation}\label{eq:pt-full}
 v-x^\top(\E_\mu A)y=\int a\,dR
 \le\int f\,dP+7D_0+2\sqrt{2D_0 V_0}.
\end{equation}
The equality uses $\E_\pi\bar p_W=x$ and independence under $R$.
Let $P_Z,Q_Z,R$ have mass functions $p_0,q_0,r_0$, respectively.
Where $q_0>0$ let $m=\E_Q[f\mid Z]$ and $b_0=m-a\in[0,1]$.
Elsewhere set $m=a,b_0=0$.
With $e=|\sqrt{p_0}-\sqrt{q_0}|+|\sqrt{r_0}-\sqrt{q_0}|$,
expanding both squares about $\sqrt{q_0}$ gives
\[
 (r_0-p_0)a\le2\sqrt{q_0}e(|m|+b_0)+e^2,\qquad
 2\sqrt{q_0}e b_0\le q_0 b_0/2+2e^2.
\]
Pointwise $P\ge Q/2-(\sqrt P-\sqrt Q)^2$, so
$\int(f-a)\,dP\ge\tfrac12\int b_0\,dQ_Z-D(P,Q)$.
Subtract this term from $\sum(r_0-p_0)a$ and use
$\sum e^2\le2D_0$ and Cauchy--Schwarz to obtain \eqref{eq:pt-full}.

\paragraph{Summing the full-column errors.}
Apply the triangle inequality to the square roots through the
intermediate measure $\pi\otimes Q_O$. This gives
\[
 D(R,Q_Z)\le 2D(P,Q)+2\int\KL(Q_{W\mid O}\Vert\pi)\,dQ_O .
\]
Multiplying the integral by $\gamma=1/(4n)$ gives the full-column
contribution to the expected posterior divergence of $W$ under the
high tilted law. Indeed the next observation includes its type, and
$\gamma Q_O$ is the joint law of this type and $O$.
Summing the nonnegative contributions of all types gives the expected
drop in the entropy of $W$.

Given the input, draw a single latent label $I$ independently of the
whole transcript, with probabilities $r_i$ and remaining probability
on a dummy label. For fixed $O$, set $\phi_O(i)=A_{ij}$ and give
the dummy label value zero. Then $m$ is the change, conditional on $W$,
in the expectation of $\phi_O(I)$ from before to after the observation.
Indeed the prior probabilities of the ordinary labels are $(s_W)_i$.
Pinsker's inequality bounds $m^2$ by half the corresponding posterior
divergence. Thus $\gamma V_0$ is at most half the full-column
contribution to the expected drop in the entropy of $I$ conditional on $W$.
Telescoping over steps and using \eqref{eq:pt-cost} yields
\[
 \sum_t\E D_0\le12nB+40nH\log n\le40nG_*,
 \qquad \sum_t\E V_0\le2n\log(n+1)\le4nG_* .
\]
By Cauchy--Schwarz the errors in \eqref{eq:pt-full} sum in
expectation to at most $320nG_*$.

\paragraph{Reading a single entry.}
Now take $P,Q$ for the first single-entry type on the high side.
Put $F=z_iA_{ij}/l_i$. Summing over $i$ cancels $l_i$, so
$\int F\,dP$ equals the full-column integral in \eqref{eq:pt-full}
with integrand $f$. Since $\|z\|_\infty\le1/h$, $\|z\|_1\le2$
and $l_i\ge1/(2n)$, we have $\|F\|_\infty\le2n/h$ and
$\int F^2\,dP\le4n/h$. Writing $\sqrt Q-\sqrt P$ as the increment and expanding $Q-P$ gives
\begin{equation}\label{eq:pt-change}
 \left|\int F\,d(P-Q)\right|
 \le 2\sqrt{D(P,Q)\int F^2\,dP}+\|F\|_\infty D(P,Q).
\end{equation}
By \eqref{eq:pt-cost} and Cauchy--Schwarz the expected errors sum
to at most $8\sqrt{nNB/h}+8nB/h$.

For any next observation under the high tilted law use primes for
posterior quantities and put $a_i=\E_\mu r_i$. Holding $s_W$ at its
pre-observation value gives
\[
  \E_{\mu'}z_i=(a_i'-a_i)-\sum_W(\pi_W'-\pi_W)(s_W)_i .
\]
Define
\[
 U_t=\sum_{i:a_i>0}\frac{(\sqrt{a_i'}-\sqrt{a_i})^2}{2\sqrt{a_i}},
 \qquad J_t=\sum_W\beta_W(\sqrt{\pi_W'}-\sqrt{\pi_W})^2 .
\]
A summand of $U_t$ equals
$(a_i'-a_i)/(2\sqrt{a_i})+\sqrt{a_i}-\sqrt{a_i'}$.
The first term has conditional mean zero, and zero coordinates stay
zero. Thus $\E U_t$ equals the expected drop in $\sum_i\sqrt{a_i}$.
Likewise $(\sqrt a-\sqrt b)^2\le a\log(a/b)-a+b$ for nonnegative
scalars, with the usual conventions at zero. Applying this to
$\pi_W',\pi_W$ and using the martingale property of the posterior
probabilities bounds $\E J_t$ by the expected drop in
$\mathcal H_\beta(\pi)$. Telescoping gives
\[
             \sum_t\E U_t\le\sqrt n,\qquad
             \sum_t\E J_t\le20\lambda .
\]
Expanding $a_i'-a_i$ and $\pi_W'-\pi_W$ in the increments of their
square roots gives
\[
 \begin{aligned}
 |a_i'-a_i|&\le 2\sqrt2\,a_i^{3/4}\sqrt{U_t}+2\sqrt{a_i}\,U_t,\\
 \left|\sum_W(\pi_W'-\pi_W)(s_W)_i\right|&\le2\sqrt{x_i J_t}+J_t .
 \end{aligned}
\]
For the second bound use $(s_W)_i\le\beta_W$ and Cauchy--Schwarz with
$\sum_W\pi_W(s_W)_i^2/\beta_W\le a_i\le x_i$.
Given the first single-entry type, address and answer, the conditional
mean of $F$ is $A_{ij}\E_{\mu'}z_i/l_i$. For $0<\theta\le1$ we have
$x_i^\theta/l_i\le2n^{1-\theta}$, so the absolute conditional mean
is at most
\[
 4\sqrt2\,n^{1/4}\sqrt{U_t}+4\sqrt n\,U_t+4\sqrt{nJ_t}+2nJ_t .
\]
To recover $\int F\,dQ$, multiply the conditional mean by the type
indicator and take its expectation given the history under the common
law, then multiply by four. By Cauchy--Schwarz,
\[
 \sum_t\E\left|\int F\,dQ\right|
 \le 16\sqrt{2nN}+16n+16\sqrt{20nN\lambda}+160n\lambda .
\]
Combining this with \eqref{eq:pt-full} and \eqref{eq:pt-change}
proves \eqref{eq:pt-high}.

\paragraph{Combining the two sides.}
On the low side use $\ind-A^\top$ in \eqref{eq:pt-high}, interchanging
$x,y$ and using the full-row and second single-entry types. The threshold
$1-v+g$ gives the left side
$\sum_t\E[x^\top(\E_\sigma A)y-(v-g)]$.
For the first single-entry type, $x_i A_{ij}/l_i\le2$ is observable.
Its two tilted integrals coincide because the transcript law is common.
Its product-law integrals are $x^\top(\E_\mu A)y$ and
$x^\top(\E_\sigma A)y$. By \eqref{eq:pt-change} and \eqref{eq:pt-cost}
the expected absolute differences sum to at most $16\sqrt{NB}+16B$.
Adding both sides' bounds and this last comparison bounds $Ng$.
Divide by $N=nT$ and use $B/n\le B/h$ to obtain
\[
 g\le C\left(\sqrt{D_*/T}+\frac{D_*+G_*}{T}\right).
\]
For a target failure probability $0<\rho\le1/3$, write
$L'=\log(2/\rho)$ and choose
\[
 T=\left\lceil C_0\left(
       \frac{1+\lambda+L'/h}{g^2}
                  +\frac{L'+H\log n}{g}\right)\right\rceil .
\]
If $B\le L'$, this yields
$g\le C(C_0^{-1/2}+2/C_0)g$, impossible for a sufficiently large
absolute $C_0\ge6$. Hence $\Omega<\rho/2$.

\paragraph{Capping the cost and removing the prior.}
On every input the original policy reads a full row or column with
conditional probability $1/(2n)$ at each step. The count is binomial
with mean $T/2$. Stop with an arbitrary decision just before exceeding
$T$ such reads. The additional error is at most $e^{-T/6}\le\rho/2$
by the Chernoff bound, and at most $2nT$ entries are read on any path.

Sampling an action at every node in advance gives a mixture of
deterministic capped trees. End branches with unlisted answers
immediately by a default decision. For each prior, including a prior
supported on a single class, some mixture has Bayes error at most $\rho$.
Apply finite minimax with deterministic capped trees and promised
inputs as pure actions, and the error indicator as loss. A single
mixture then has error at most $\rho$ on every promised input. Its
cap holds for every input.

\paragraph{From testing to estimation.}
Choose an integer $J\ge8/s$ and round entries down on reading to
multiples of $1/J$. Every mixed payoff, and hence the value, changes by at most
$s/8$. On this finite grid start with the interval $[0,1]$.
Run one test per step, taking $v-g$ and $v$ to be the lower and upper
trisection points of the current interval. Retain the upper two thirds
after a high decision and the lower two thirds otherwise.
When the rounded value lies between the two points, either decision
retains it. Stop at the first $m$ with $(2/3)^m\le s/2$ and return
the midpoint.

Use fresh tapes. At step $j=1,\ldots,m$ set $\rho_j=\delta 2^{j-m-2}$.
The finite mixture for each test can be approximated within $\rho_j$
in total variation by dyadic probabilities, giving a finite binary tape
without a computational efficiency claim. Conditional on retaining the
rounded value so far, the chance of losing it is at most $2\rho_j$.
Their sum is less than $\delta$, and otherwise the final error is at
most $s/4+s/8<s/2$.

For $k=m-j$ the minimality of $m$ gives
$g_j=(2/3)^{j-1}/3>(s/6)(3/2)^k$, and
$\log(2/\rho_j)=L+(k+3)\log2\le(k+4)L$.
Keeping $h,H$ fixed, use $\sum_{k\ge0}(k+4)(2/3)^k=18$
to sum the caps $2nT$. This proves the query bound.

\paragraph{A sharper estimate for small failure probabilities.}
We now prove the second bound in the statement. The original full-column comparison pays for the entire code whenever the posterior changes. We will charge only a small fraction of that cost. A short sample from an optimal strategy detects large payoff deficits, and a separate sample controls the conditional variance. Both samples are for the analysis alone.

For $s\le n^{-1/2}$ we can read the entire matrix. Assume $s>n^{-1/2}$. Use the same test at gap $g>s/6$ and write
\[
 h=\lceil s^{-1}\rceil,\quad H=\lceil s^{-7/6}\rceil,\quad
 \xi=s^{1/3},\quad \varepsilon=s/4096,\quad
 r_*=\lceil 8\xi^{-2}\log(1/\varepsilon)\rceil .
\]
In particular $1\le h\le H\le n$. After constructing the policy, enlarge $W$ by a tuple of $h$ independent row indices sampled from $p$ given the high input. Draw this tuple once, independently of the transcript conditional on the input. Its conditional law is the same after tilting, because the tilt uses only the input and transcript. There are now at most $n^{5k}$ codes at scale $k$. The entropy bounds become $6H\log n$ and $24\lambda$. The vector $w$ and residual $r=p-w$ are unchanged. Recompute $\pi,s_W,\bar p_W,z$ with the enlarged code. Extending $P,Q$ by this same conditional law preserves $D(P,Q)$ and the means $x,y$. The quantities $a_i,U_t$ do not change. The enlarged posterior is still a martingale, with $\sum_t\E J_t\le24\lambda$, so the single-entry estimates continue to hold up to absolute constants. The residual label $I$ used to control $V_0$ is drawn independently of the tuple given the input.

Return to the full-column type and put $D_1=D(R,Q_Z)$, $D_2=D(P,Q)$, $V_1=\int f^2\,dQ$. Write $Q(1)$ for the mass of $Q$. If $\widehat p$ is the empirical law of the tuple, then $(\widehat p-\bar p_W)^\top A_{\cdot j}$ is a predictor of $f$ based on $Z$. The conditional mean minimizes squared error. Conditioning on the input and $O$ before averaging over the tuple gives
\[
 V_1-V_0\le\int\big((p-\widehat p)^\top A_{\cdot j}\big)^2\,dQ
 \le Q(1)/(4h),\qquad Q(1)\le 2+2D_2 .
\]
The last inequality follows by marginalizing to the total mass. It matters here that the first conditioning does not reveal the sampled indices.

For $a\le\xi$, put $b_*=\min\{m,\xi\}$. Since $a\le b_*\le m$ and $|b_*|\le |m|$, we have
\[
 r_0a-q_0m\le(r_0-q_0)b_*
 \le 2\sqrt{q_0}\,|\sqrt{r_0}-\sqrt{q_0}|\,|m|
       +\xi(\sqrt{r_0}-\sqrt{q_0})^2 .
\]
For $a>\xi$ simply use $q_0m\ge0$. Sum and apply \eqref{eq:pt-change} with $P,Q$ interchanged to obtain
\[
 \int a\,dR-\int f\,dP
 \le \int a\mathbf1_{\{a>\xi\}}\,dR
 +\xi D_1+2\sqrt{D_1V_0}+D_2+2\sqrt{D_2V_1}.
\]

To bound the remaining integral, draw another tuple $Y$ of $r_*$ independent indices from $p$ once, conditionally independent of the enlarged code and the transcript given the input. Let $R_*$ be the product of the current law of $Y$ and $P_O$, and let $Q_*$ be the joint law of $Y,O$ under $Q$. Write $C$ for the column in $O$ and $\widehat p_Y$ for the empirical distribution of $Y$. Put $E=\{\widehat p_Y^\top C<v-\xi/4\}$.

To couple $R$ and $R_*$, draw a high input from the current $\mu$ with its code and $Y$, then draw $O$ independently from $P_O$. Its column $C$ need not come from this input. Then $a=\E[v-p^\top C\mid W,O]$. On $a>\xi$, the conditional probability of $v-p^\top C>\xi/2$ is at least $a/2$, since the deficit is at most one. On this latter event Hoeffding's inequality gives $E$ except with probability at most $\varepsilon$. Under $Q$ the column is from the actual input, so $p^\top C\ge v$ and the same inequality gives $Q_*(E)\le\varepsilon Q(1)$. It follows that
\[
 \int a\mathbf1_{\{a>\xi\}}\,dR
 \le 2R_*(E)+2\varepsilon
 \le 4D(R_*,Q_*)+4\varepsilon Q(1)+2\varepsilon .
\]
The last step uses $(\sqrt x-\sqrt y+\sqrt y)^2\le2(\sqrt x-\sqrt y)^2+2y$. Apply the entropy argument for $D_1$ to $Y$ as well. The entropy of $Y$ is at most $r_*\log n$. With $\Sigma$ denoting the sum over steps of the expectations under the common law, we have
\[
 \begin{aligned}
 \Sigma D_2&\le 4nB,& \Sigma V_0&\le 2n\log(n+1),\\
 \Sigma D_1&=O(n(B+H\log n)),&
 \Sigma D(R_*,Q_*)&=O(n(B+r_*\log n)).
 \end{aligned}
\]
In particular $\Sigma V_1\le\Sigma V_0+(2N+8nB)/(4h)$. Applying Cauchy--Schwarz to the two square roots, the total error of the new full-column comparison is at most
\[
 10\varepsilon N+
 O\!\left(n\left[B+(\xi H+\sqrt H+r_*)\log n+
          \sqrt{BT/h}\right]\right).
\]
Repeat the argument for low inputs. Combining the two estimates with the single-entry comparison and writing $\Phi=1+(\log n)/\log(\mathrm e/s)$ yields
\[
 g\le20\varepsilon+
 O\!\left(\sqrt{\frac{\Phi+sB}{T}}+
 \frac{B+\Phi/s}{T}\right).
\]
Indeed $1+\lambda=O(\Phi)$ by $H/h\ge s^{-1/6}/2$, and
\[
 s(\xi H+\sqrt H+r_*)\log n
 =O\!\left((s^{1/6}+s^{5/12}+s^{1/3}\log(\mathrm e/s))\log n\right)
 =O(\Phi).
\]
Since $20\varepsilon<g/4$, choosing
\[
 T=\left\lceil C_1\left(
  \frac{\Phi+sL'}{g^2}+\frac{L'+\Phi/s}{g}\right)\right\rceil
\]
for a sufficiently large absolute $C_1$ again rules out $B\le L'$. The same cap, minimax argument and trisection schedule now cost $O(ns^{-2}(\Phi+sL))$ queries. Combining with \eqref{eq:cv-basic} proves the second bound. If $s\le n^{-b}$ and $L\le C/s$, then $\Phi+sL=O_{b,C}(1)$. Theorem~\ref{thm:main} gives the matching lower bound.

\paragraph{Extending the plateau by sampling parts of a column.}
Fix $0<b<1/2$, $0<r<1$ and a constant $C>0$. We prove the last assertion for $L\le C s^{-1-r}$ and $n^{-1/2}<s\le n^{-b}$. The two remaining obstacles are rare large deficits under the product law and a possible discrepancy between the second moments under the two action laws. We handle the first by testing a few entries before committing to a full column, and the second by sampling a random subset of rows.

Write $\ell=\log n$ and $\nu=(1-r)/16$. In this argument $r$ denotes the fixed exponent. Retain the enlarged code, changing the parameters to
\[
 \begin{aligned}
 h&=\lceil s^{-1-r-2\nu}\rceil,& H&=\lceil s^{-1-r-3\nu}\rceil,&
 \lambda&=O_{b,r}(1),\\
 a_*&=s^{r+\nu},& u_0&=s^r,& \xi&=s^{r+4\nu}.
 \end{aligned}
\]
We have $H\le n$ for all large $n$ and $\ell=O_b(\log(1/s))$. Use
\[
 T=\left\lceil\frac{A_0}{sg}+s^{-2+\nu}\right\rceil,\qquad N=nT .
\]
The constant $A_0$ will be chosen large. As before assume for a contradiction that $B\le L'$. In all trisection tests $g>s/6$ and $L'=L+O(\log(1/s))$, so $B=O(s^{-1-r})=o(T)$. All estimates below are uniform over the tests. Constants may depend on $b,r,C$.

\paragraph{The extra observations.}
For $w\in\{u_0,\xi\}$ use the scales $\mathcal U(w)=\{2^i w:i\ge0,\ 2^i w\le1\}$ with integer $i$. Let $J$ be the sum of the two cardinalities. At scale $u$ put
\[
 t=\min\{1,a_*/u\},\qquad \gamma_u=\frac1{32ntJ},\qquad
 d_u=\lceil128u^{-2}\log(1/s)\rceil,\qquad \epsilon=s^8.
\]
Each of the following types has probability $\gamma_u$ and starts with $j\sim y$. Write $C_j$ for the actual column. On the low side apply the same rules to $\ind-A^\top$ at threshold $1-v+g$. Deduct all new probabilities from the dummy step.
\begin{itemize}
\item For $u\in\mathcal U(u_0)$, read a uniform subset of $\lceil nt\rceil$ entries of the column, without replacement.
\item For $u\in\mathcal U(\xi)$, let $Y_u$ be a fixed latent tuple of $d_u$ independent indices drawn from $p$ given the input, independently of the transcript. Draw a separate tuple from its current posterior marginal $M_u$, independently of the actual input and column given the history under the product law. Read the indicated entries. If their average is below $v-u/4$, read the entire column. Call this a trigger.
\end{itemize}
Treat each operation as one action with a deterministic answer. Record its indices, the sampled values, the trigger bit when applicable and the full column if triggered. Charge the indicated number of entries even for repeats. Stop adding observations once the accumulated charge reaches $K_0 nT$, using dummy steps thereafter. A step costs at most $2n$, since
\[
 J=O(\ell),\qquad
 \max_u d_u\ell/t=O(\ell^2/\xi^2)=o(T),\qquad d_u\le nt .
\]
Indeed $1/(u^2t)\le1/\xi^2$ and $2r+8\nu<2-\nu$. In particular the dummy probability stays positive. The backward fixed point construction works on the two simplexes of conditional input laws. Trial laws give $x,y$ and all tuple marginals by linear averaging. The distribution of each action varies continuously, and its answer and charge given the input are fixed. Thus the same all-dummy argument gives a continuous self-map. No probe uses the actual latent tuple.

Let $\Sigma$ now sum expectations over active steps only. Dividing by the original type probability gives finite measures $P^u,Q^u$ as before, with $D^u=D(P^u,Q^u)$. We have $\Sigma D^u\le32ntJB$, and on each side $\sum_u\gamma_u\Sigma D^u\le B$ over all the new types. A latent label of entropy at most $E_0$ contributes at most $E_0/\gamma_u$ to the cumulative posterior divergence for this type. Both conclusions follow by the same chain rules, since inactive steps carry no information.

\paragraph{Large deficits and the cost of triggers.}
Fix $u\in\mathcal U(\xi)$. Given $O=(j,C_j)$, let $w(O)$ be the chance of triggering under an independent draw from $M_u$. The true tuple $Y_u$ passes the same trigger test with conditional probability at most $\epsilon$ given the actual input and the observation. This follows from $p^\top C_j\ge v$ and Hoeffding's inequality, even after a trigger, since the actual probe used a different tuple.

Whenever the column is revealed, let $i$ be the relative entropy of the posterior of $Y_u$ after the whole observation relative to $M_u$. Comparing the probabilities of the trigger test under these two laws gives $w(O)\le2\epsilon+2i$. For ordinary full columns this and the square-root comparison imply
\[
 \int_{\{w\le t\}}w\,dP_O
 \le2tD_2+4\epsilon Q(1)+4\int i\,dQ_O .
\]
For the probe, let $H_+$ and $H_-$ be the trigger events with $w>t$ and $w\le t$, respectively. This split is used only after the full column is read. Put $I_u=\int_{H_+\cup H_-}i\,dQ^u$. Since $2\epsilon\le t/2$, we get
\[
 \begin{aligned}
 Q^u(H_+)&\le4I_u/t,&Q^u(H_-)&\le2t+2D^u,\\
 \int_{\{w>t\}}w\,dP_O&=P^u(H_+)\le 2D^u+8I_u/t .
 \end{aligned}
\]
The first bound integrates $t\le2\epsilon+2i$ on $H_+$. The others use $P^u(H_-)\le t$ and the comparison of event masses. Since $Y_u$ has entropy at most $d_u\ell$, summing gives
\[
 \Sigma\int w\,dP_O
 =O\big(ntJB+nJd_u\ell+\epsilon(N+nB)\big).
\]
Couple the current input and code to an independent column as above. By conditional Jensen,
\[
 \int a\mathbf1_{\{a>\xi\}}\,dR
 \le 2\E(v-p^\top C_j-\xi/2)_+
 \le 4\sum_{u\in\mathcal U(\xi)} u\Pr(v-p^\top C_j>u/2).
\]
For the second inequality, if $D=v-p^\top C_j>\xi/2$, take the largest $u\in\mathcal U(\xi)$ with $u/2<D$. Then $u/2<D\le 2u$. Indeed, either $2u$ is available and maximality gives $D\le u$, or $D\le1<2u$. Each probability is at most $\int w\,dP_O+\epsilon$ by Hoeffding. Since $ut\le a_*$ and $ud_u=O(\ell/\xi)$, the cumulative left side is $o(n/s)$.

These estimates also justify the cap. Before charging triggered completions, the original expected charge at each active history is $O(1)$ by $d_u\le nt$. For any charge $0\le c\le n$ we have $\int c\,dQ^u\le2\int c\,dP^u+2nD^u$. Summing over types with their original probabilities gives a total base charge of $O(N+nB)$ under the common law. For one probe scale,
\[
 \gamma_u\Sigma Q^u(H_+\cup H_-)
 \le 2t\gamma_u N+2\gamma_u\Sigma D^u+4d_u\ell/t.
\]
Summing over both sides gives $O(T)$ triggers in expectation, since $\sum_u d_u\ell/t=O(\ell^3/\xi^2)=o(T)$. Thus the expected charge under the common law is $O(nT)$ independently of $K_0$. Choose $K_0$ large enough that the expected number of active steps is at least $N/2$, by Markov's inequality.

\paragraph{The error from changing the column law.}
In the ordinary full-column term clip $f$ to $[-u_0,u_0]$. The cost of clipping under $Q$ is at most $V_1/u_0$. Apply \eqref{eq:pt-change} to the clipped function, interchanging $P,Q$. This gives
\[
 \int f\,d(Q-P)\le u_0D_2+2\sqrt{D_2V_1}+V_1/u_0
   +2\sum_{u\in\mathcal U(u_0)} u P\{|f|>u\}.
\]
The first three terms total $O(n/s)+o(n/s)$ for each fixed $A_0$. Indeed $\Sigma V_1=O(n\ell+(N+nB)/h)$ and $u_0 B=O(1/s)$. Only the first term contributes at order $n/s$, with a constant independent of $A_0$.

Fix $u\in\mathcal U(u_0)$ and use the uniform subset type. Write $M$ for its subset and $t'=\lceil nt\rceil/n$. Set
\[
 \widehat C_i=\mathbf1_{\{i\in M\}}A_{ij}/t',\qquad
 F_u=(p-\bar p_W)^\top\widehat C .
\]
Under $P^u$, given the input, code and column index, the mean is $f$. With $a_i=(p_i-(\bar p_W)_i)A_{ij}$ the conditional variance is
\[
 \frac{1-t'}{t'(n-1)}
  \left(n\sum_i a_i^2-\left(\sum_i a_i\right)^2\right)
 \le \frac2{ht}.
\]
This follows by expanding the two inclusion probabilities and using $\|p-\bar p_W\|_\infty\le1/h$, $\|p-\bar p_W\|_1\le2$. Here $t'\ge1/n$ gives $n(1-t')/(n-1)\le1$. As $htu^2=ha_*u\ge ha_*u_0\to\infty$, Chebyshev's inequality and the event comparison imply
\[
 P\{|f|>u\}\le2P^u\{|F_u|>u/2\}
 \le 4D^u+16u^{-2}\int F_u^2\,dQ^u .
\]
The conditional mean of $F_u$ given $W$ and the partial observation is again a change in the mean of the residual label, now tested by a function in $[0,1/t']$. Its squared integral therefore sums to $O(nJ\ell/t)$ by conditional entropy. For the conditional variance use the predictor $(\widehat p-\bar p_W)^\top\widehat C$ as before. Given the input and observation, its mean squared error over the tuple is at most $p(M)/(h(t')^2)$, where $p(M)=\sum_{i\in M}p_i$. Since $\int p(M)\,dP^u=t'$, we have $\int p(M)\,dQ^u\le2t'+2D^u$. Consequently
\[
 \Sigma\int F_u^2\,dQ^u
 =O\!\left(\frac{nJ\ell}{t}+\frac{N}{ht}+\frac{nJB}{ht}\right).
\]
Here $ut=a_*$. Dividing by $n$, the cumulative tail contribution at this scale is
\[
 O\!\left(Ja_* B+\frac{J\ell}{a_*}+
              \frac{T+JB}{ha_*}\right)=o(1/(sJ)).
\]
In fact $a_* B=O(s^{-1+\nu})$, $1/a_*=s^{-r-\nu}$ and $1/(ha_*)\le s^{1+\nu}$. The estimate is uniform in $u$.

\paragraph{Finishing the test.}
Use the truncated comparison of $R$ to $Q_Z$ proved above. Its remaining terms total
\[
 \xi\Sigma D_1+2\sqrt{(\Sigma D_1)(\Sigma V_0)}
 =O\!\left(n\left[\xi(B+H\ell)+\sqrt{(B+H\ell)\ell}\right]\right)=o(n/s).
\]
Thus each side pays at most $O(n/s)+o(n/s)$ for the full-column or full-row comparison. The old single-entry estimates are unchanged on active steps. Their total, including the common-observation comparison, is $O(n\sqrt T+n)$ because $1+\lambda+B/h=O(1)$. At least half the steps are active in expectation. Adding both sides and dividing by $n$ gives
\[
 gT/2\le C_2(\sqrt T+1/s)+o(1/s).
\]
The constant $C_2$ is independent of $A_0$. This is impossible for large fixed $A_0$, since $gT\ge A_0/s$ and $g^2T>A_0/6$. Thus the capped test already has Bayes error below $\rho/2$. Apply the same finite minimax and rounding arguments. The sum of the caps over the trisection tests is
\[
 O\big(n/s^2+ns^{-2+\nu}\log(1/s)\big)=O(n/s^2).
\]
This proves the extended plateau. All latent samples are drawn once per test. The algorithm has access only to the fixed policy and its own observations.
\end{proof}

\Needspace{12\baselineskip}
\subsection{A lower bound from a hidden row}\label{sec:hidden-value}

\begin{extension}[Two ranges of matching bounds]\label{thm:confval-low}
Fix $0<s_0<1/2$. For $0<s\le s_0$ and $0<\delta\le1/3$ put
\[
 M=\min\left\{\frac{U}{s^2},\frac{L}{s^2},
              \frac{\sqrt{L\log(2+ns/\sqrt L)}}{s}\right\}.
\]
For $\delta=0$ set $M=U/s^2$. On either input class, for all
sufficiently large $n$, uniformly over $0<s\le s_0$ and
$0\le\delta\le1/3$, we have $\QV^\delta=\Omega_{s_0}(nM)$.
In particular,
\[
 \QV^\delta=\Theta_{s_0}\!\left(\frac n{s^2}\min\{U,L\}\right)
 \qquad (L\le s^2\log n \ \text{or}\ L\ge U/s^2).
\]
\end{extension}

\begin{proof}
It suffices to use binary inputs. An increase in one row's average payoff need not raise the value, since the column player can avoid the changed entries. We add balanced rows that force every near-optimal column strategy to stay close to uniform. Changing the number of ones in just one row then separates the two values, even though the algorithm does not know which positions changed.

\paragraph{Balanced rows.}
Suppose $m\ge2$ is even and $n/m\ge2^{25}$. We claim there is a
collection of at most $n/2$ rows $R_i\in\{-1,1\}^m$, each with equally
many signs of either kind and the collection closed under negation,
such that
\[
 \max_i R_i z\ge r\|z\|_1\quad(z\perp\ind),\qquad
 r=\frac1{32}\min\left\{1,\sqrt{\frac{\log(n/m)}m}\right\}.
\]
Take a uniform perfect matching of the $m$ coordinates. Assign opposite
signs to the two members of each pair by independent fair coins.
Fix $z\perp\ind$ with $\|z\|_1=1$. The sum $D$ of the absolute
differences within pairs is at most one and satisfies
\[
 \E D=\frac1{2(m-1)}\sum_{i,j}|z_i-z_j|
 \ge\frac1{2(m-1)}\sum_i\left|\sum_j(z_i-z_j)\right|
 =\frac m{2(m-1)}.
\]
Hence $\Pr(D\ge1/4)\ge1/3$. Given such a matching, write
$Rz=\sum_h\varepsilon_h d_h$, with $d_h$ the absolute differences
and $\varepsilon_h$ independent fair signs.

Temporarily give the signs mean $\mu=8r\le1/4$, so $\E Rz\ge2r$.
For a centered sign the ratio of its fourth moment to its squared
variance is $(1+3\mu^2)/(1-\mu^2)\le3$.
By independence, $X=Rz-\E Rz$ has positive variance and
$\E X^4\le3(\E X^2)^2$. Moment interpolation gives
$\E|X|\ge(\E X^2)^{1/2}/\sqrt3$.
Since $\E X_+=\E|X|/2$, Cauchy--Schwarz yields $\Pr(X>0)\ge1/12$.
The likelihood ratio of the biased signs relative to the fair signs
has second moment $(1+64r^2)^{m/2}$ under the fair law.
Apply Cauchy--Schwarz to this ratio times the indicator of $Rz>r$,
then average over the matchings. Under the original law,
\[
 \Pr(Rz>r)\ge\frac1{432}\exp(-32mr^2)
             \ge\frac1{432}(m/n)^{1/32}.
\]
Choose $m-1$ deterministic balanced rows spanning $\ind^\perp$.
They exist because swapping any two prescribed opposite signs gives
a difference proportional to $e_i-e_j$. Add $\lfloor n/8\rfloor$
independent random rows as above and include all negatives, for at most
$n/2$ rows in total. The polytope
$\{z\perp\ind:\max_iR_i z\le r\}$ is bounded by the spanning property
and symmetry. If it contains a point of $\ell_1$ norm greater than
one, some vertex has norm greater than one by convexity.

Each vertex is specified by $m-1$ linearly independent tight constraints.
Fix their indices and expose only the underlying rows they use,
counting a row and its negative as a single draw. If these constraints
determine a point of norm greater than one, normalize that point
and apply the probability bound just proved. Each of at least
$\lfloor n/8\rfloor-(m-1)\ge n/16$ remaining independent rows excludes
the point with probability at least $(m/n)^{1/32}/432$.
A union bound gives failure probability at most
\[
 \binom n{m-1}\exp\!\left(-\frac n{6912}(m/n)^{1/32}\right)<1 .
\]
Indeed, for $w=n/m\ge2^{25}$, the logarithm of the binomial
coefficient is at most $m\log(2ew)<mw^{31/32}/6912$.
The strict inequality holds at $2^{25}$ and the ratio of the right
side to the left side increases thereafter. A successful realization
gives the claim by homogeneity.

\paragraph{Two possible row counts.}
First take $s\le2^{-12}$ and set $c=2^{-25}$.
Fix an algorithm with failure probability at most $\delta$ on each
input. Let $Q$ be its worst-input expected number of distinct queries.
If $cM<32$, a linear lower bound suffices. Couple the all-zero input
and an input with a uniformly chosen row changed to all ones by using
the same tape. Their values are zero and one. Unless the algorithm
reads the chosen row, the two outputs coincide and at least one fails.
The probability of reading this row on the all-zero input is therefore
at least $1-2\delta$, giving $Q\ge n/3$.

For $cM\ge32$ let $m$ be the largest even integer at most $cM$.
Then $m\ge32$, $m\ge cM/2$ and $U\le ns^2$ implies $m\le cn$.
Take the binary rows $(\ind+R_i)/2$ and fill the matrix to $n$ rows
with candidate rows. There are at least $n/2$ candidates.
Duplicate columns in a fixed layout to reach $n$ columns.
Adding up the probabilities of copies gives every column mixture on
the original $m$ columns, so the value is unchanged. Counting each
original entry only once can only decrease the query count.

If each candidate has $m/2$ ones, the uniform column mixture
$u=\ind/m$ and an equal mixture of two complementary rows certify
value $1/2$. Now give one candidate $m/2+a$ ones, where
\[
                   a=\lceil4ms/r\rceil,\qquad b=a/m .
\]
If the new value were at most $1/2+s$, an optimal column strategy
$y$ would satisfy $r\|y-u\|_1\le\max_i R_i(y-u)\le2s$.
Since the coordinates of $y-u$ sum to zero, the changed row earns
against $y$ at least
\[
       \frac12+b-\frac12\|y-u\|_1
        \ge\frac12+\frac{3s}{r}>\frac12+s,
\]
a contradiction. The two closed intervals of valid estimates are disjoint.

\paragraph{Checking the parameters.}
Since $m\le cU/s^2$ and $e^{U/2}-e^{-U/2}\ge U$,
\[
 \frac nm\ge\frac{e^U-1}{cU}\ge\frac{e^{U/2}}c,\qquad
 \frac sr\le32\max\{s,\sqrt{2c}\}\le2^{-7}.
\]
Thus $b\le4s/r+1/m\le1/16$, so both row counts are feasible.
For $L<\infty$ put $x=ns/\sqrt L$.
Using $m\le c\sqrt{L\log(2+x)}/s$ and $m\le cn$ gives
\[
 \frac nm\ge\frac1c\max\left\{1,\frac{x}{\sqrt{\log(2+x)}}\right\}
           \ge\sqrt{2+x}.
\]
For $x\le2$ use the first term, and for $x>2$ use $\log(2+x)\le x$.
Since also $m\le cL/s^2$ and $L\ge\log3$,
\[
 \begin{aligned}
 mb^2&\le 2/m+2^{15}\max\{ms^2,m^2s^2/\log(n/m)\}\\
     &\le 2/m+2^{15}\max\{c,2c^2\}L
      \le(1/16+2^{-10})L<L/8.
 \end{aligned}
\]

\paragraph{Testing the hidden row.}
Under $P$ draw each candidate independently and uniformly among rows
with $m/2$ ones. Independently choose a uniform candidate index $I$.
Under $P'$ also choose $I$ uniformly. Draw a uniform row with
$m/2+a$ ones at index $I$ and draw all other rows independently as before.
The algorithm does not observe $I$.

For analysis let the record $H$ contain $I$, the private tape and
the list of first reads of original entries, with their addresses
and bits. Order each batch in advance. Stop the record at termination
or once the algorithm has read from row $I$ a total of
$k=\lfloor m/8\rfloor$ distinct original entries, whichever comes first. Record whether this cap was reached and keep
the output only if it was not. Pad the list with null steps to length $nm$.

Fix the tape and $I$. Every completion consistent with a reachable prefix
replays the same queries through that prefix. Repeated queries and
empty batches can be replayed without revealing new entries.
Thus within each candidate row the remaining ones are uniform among unread
positions. The balanced rows are fixed. If in row $I$ the algorithm has read $j<k$ distinct bits,
including $h$ ones, the two conditional probabilities that a new bit there is one are
\[
           p=\frac{m/2-h}{m-j},\qquad q=\frac{m/2+a-h}{m-j}.
\]
Since $0\le h\le j<m/8$ and $a\le m/8$, we have
$1/4\le p\le q\le3/4$ and $q-p\le2b$.
Using $\log t\le t-1$, the Bernoulli relative entropy per such read is
\[
 d(p\Vert q)=p\log\frac pq+(1-p)\log\frac{1-p}{1-q}
 \le\frac{(p-q)^2}{q(1-q)}\le32b^2 .
\]
All other reads have the same conditional law in both experiments.
The cap indicator and any retained output are determined by replay.
Apply the chain rule on finite lists and integrate over the common law
of the tape and index. This works for arbitrary tape laws since the
list probabilities for fixed tape and index are measurable finite sums
over binary inputs. Under $P$ the original uncapped run is independent
of $I$. The expected number of original entries read in that row is
therefore at most $2Q/n$, and capping only decreases this number.
Consequently
\[
                 \KL(P_H\Vert P'_H)\le64b^2 Q/n .
\]

\paragraph{From testing error to query cost.}
Suppose $Q\le nm/384$. Since $k\ge m/16$, Markov's inequality
bounds the probability of reaching the cap under $P$ by $1/12$.
Let $F$ be the event of terminating below the cap with an estimate in
$[1/2-s/2,1/2+s/2]$. Then $\alpha=P_H(F)\ge1-\delta-1/12\ge7/12$,
whereas $\beta=P'_H(F)\le\delta$ by the strict separation of values.
The log-sum inequality gives $\KL(P_H\Vert P'_H)\ge d(\alpha\Vert\beta)$.

For $\delta=0$ this is infinite, contradicting the finite upper bound.
For $L\ge3$ finite, the binary entropy bound gives
$d(\alpha\Vert\beta)\ge(7/12)L-\log2\ge L/3$.
For $\log3\le L<3$, Pinsker's inequality gives
$d(\alpha\Vert\beta)\ge2(\alpha-\beta)^2\ge1/8\ge L/24$.
Thus for every positive $\delta$ in the stated range, $mb^2<L/8$ yields
\[
 Q\ge\frac{nL}{1536b^2}>\frac{nm}{192},
\]
again a contradiction. Hence $Q>nm/384$ in all cases of this
construction. Since $m\ge cM/2$, this proves the small-tolerance bound.

For $2^{-12}<s\le s_0$ use the binary estimation lower bound at fixed
tolerance $s_0$ from Section~\ref{sec:confidence-ratio}. It gives
$\Omega_{s_0}(n\min\{\log n,1+L\})$, including at $\delta=0$.
Decreasing the tolerance cannot reduce the cost, and
$M=O(\min\{\log n,L\})$ throughout this range.

\paragraph{The two matching ranges.}
If $L\le s^2\log n$, concavity gives $U\ge s^2\log(1+n)\ge L$.
Also $ns/\sqrt L\ge n/\sqrt{\log n}$, so
$\log(2+ns/\sqrt L)\ge(\log n)/2\ge L/(2s^2)$.
Thus $M\ge L/(\sqrt2\,s^2)$.

If $U/s^2\le L<\infty$, then $L\ge U$.
For $f(t)=t\log(2+ns/\sqrt t)$ and $x=ns/\sqrt t$, we have
\[
              f'(t)=\log(2+x)-\frac{x}{2(2+x)}
                    \ge\log2-\frac12>0\qquad(t>0).
\]
For $U\le1$ we have $\log(2+ns^2/\sqrt U)\ge\log2\ge U/2$.
For $U\ge1$ the same bound follows from
$(e^U-1)/\sqrt U\ge e^{U/2}\sqrt U\ge e^{U/2}$. Hence
\[
 \frac{\sqrt{f(L)}}s\ge\frac{\sqrt{f(U/s^2)}}s
     =\frac{\sqrt{U\log(2+ns^2/\sqrt U)}}{s^2}
     \ge\frac U{\sqrt2\,s^2}.
\]
Thus $M\ge U/(\sqrt2\,s^2)$ in the second range. For $\delta=0$,
$M=U/s^2$ by definition. Comparing with \eqref{eq:cv-basic} proves both
matching bounds.
\end{proof}

\Needspace{12\baselineskip}
\subsection{The largest separation at a given confidence}\label{sec:maximum-confidence}

Different confidence levels may favor different tolerances. We therefore optimize separately at each confidence level. Fix $0<s_0<1/2$. On either input class, uniformly for $0\le\delta\le1/3$, we have
\[
 \Gamma(n,L):=\sup_{0<s\le s_0}\frac{\QS^\delta}{\QV^\delta}
 \asymp_{s_0}1+\log(1+n/L),\qquad n/\infty=0 .
\]
The same estimate holds with $\QJ^\delta$ in the numerator. In particular, the ratio tends to infinity exactly when $L=o(n)$. It has order $\log n$ exactly when $L\le n^{1-\kappa}$ for all sufficiently large $n$ and some fixed $0<\kappa<1$. The costs here are worst-case expectations.

\begin{proof}
For the upper bound let $x=ns^2$. Theorems~\ref{thm:main} and~\ref{thm:zero} bound the ratio by $O_{s_0}(1+U)$, which suffices for $L\le\log n$ or $x\le n/L$. Otherwise $L\ge U$ for large $n$. If $L\ge U/s^2$ the ratio is bounded. In the remaining case $\log(2+ns/\sqrt L)\ge U/2$ by the last calculation in Section~\ref{sec:hidden-value}. Theorem~\ref{thm:confval-low} bounds the ratio by
\[
 O_{s_0}\!\left(1+\sqrt{\frac{nU}{Lx}}\right)
 =O_{s_0}\!\left(1+\sqrt{\log(1+n/L)}\right),
\]
since $\log(1+x)/x$ decreases.

\paragraph{Choosing a tolerance.}
For $L\le\sqrt n$, take $s=n^{-3/8}$. Theorems~\ref{thm:plateau} (with $r=1/2$) and~\ref{thm:jointconf} give a ratio of order $\log n$. For bounded $n/L$, including zero error, $s=n^{-1/2}$ gives a constant ratio. It remains to handle large $R=n/L$ with $L\ge\sqrt n$. The upper bound used the hidden row in Section~\ref{sec:hidden-value}. For the converse we modify the multiscale algorithm of Theorem~\ref{thm:plateau}. We use $R$ for the scale ratio and $R_0=\pi\otimes P_O$ for the independent product law.
\[
 \begin{aligned}
 G&=1+\log R,& s^2&=R^{1/4}/n,&
 H&=\lceil L R^{1/8}\rceil,& h&=\lceil L R^{1/16}\rceil,\\
 u_0&=1/(sL)=sR^{3/4},& a_*&=sR^{23/32},&
 \xi&=sR^{9/16},& g_0&=sR^{1/32}.
 \end{aligned}
\]
Here $s\le n^{-7/16}$ and $u_0\le n^{-1/16}$. As $U\asymp G$ and $L\ge U$, the strategy and joint costs have order $nG/s^2$. We show that estimation costs $O(n/s^2)$, even if $R$ grows arbitrarily slowly. All small-order estimates below are uniform as $R$ grows, with $R\le\sqrt n$.

Round the matrix as in Theorem~\ref{thm:plateau}. On this same grid use Theorem~\ref{thm:zero} at tolerance $g_0$ for an initial estimate. Its expected cost is $O(nG/g_0^2)=O(n/s^2)$. Round the estimate to the nearest multiple of $g_0/4$ and center an interval of length $2g_0$ there, shifting it inside $[0,1]$ if necessary. This gives finitely many initial intervals and retains the rounded value. Use the same trisection and error schedule for the remaining $O(G)$ tests. Thus $g>s/6$ and $\log(2/\rho)\le2L$ in every test. Set
\[
 T=\left\lceil A_0/(sg)+s^{-2}/G\right\rceil,\qquad N=nT .
\]
The sum of $T$ over the tests is $O_{A_0}(s^{-2})$. Fix $A_0$ sufficiently large. Suppose for a contradiction that $B=\log(1/\Omega)\le\log(2/\rho)$ for the capped policy below. In particular $B=o(T)$.

\paragraph{A shorter code.}
Take $d=1+\log(H/h)\asymp G$ and select $k$ as before. Round the largest $k$ weights down to multiples of $1/\lceil kd\rceil$. The residual $r=p-w$ still satisfies $0\le r_i\le\min\{1/h,4/(kd)\}$. Enlarge $W$ by recording the counts of $h$ independent draws from $r$, with a dummy label for the remaining mass. Given the input these draws are independent of the entire transcript. For fixed $k$ the code count is at most
\[
 \binom nk\binom{\lceil kd\rceil+k}{k}\binom{n+h}{h}
 \le\exp(O(kG)).
\]
Indeed the rounded numerators sum to at most $\lceil kd\rceil$, and $\log(n/h)=O(G)$. There are at most $n/h$ scales, so $\mathcal H(W)=O(HG)$ and $\mathcal H_\beta=O(G/d)=O(1)$. For the separate residual label $I$, let $\alpha$ be the mean residual mass under the initial tilted law. Its entropy is at most $\log 2+\alpha\log n$, and even given the input and $W$ it is at least $\alpha\log h$ since $r_i\le1/h$. Hence the total posterior information about $I$ conditional on $W$ is $O(G)$. The empirical frequencies $\widehat r$ predict $r$ with the same bound $V_1-V_0\le Q(1)/(4h)$ for the column functional.

The single-entry estimates now cost $O(n\sqrt T+n)$, since $B/h=O(1)$. For ordinary columns truncate the deficit at $\xi$ and clip $f$ at $u_0$. Excluding the two tails, the earlier inequalities give a cumulative cost divided by $n$ of at most a constant times
\[
 \xi(B+HG)+\sqrt{(B+HG)G}
 +u_0 B+\sqrt{B(G+(T+B)/h)}+\frac{G+(T+B)/h}{u_0}.
\]
Here $u_0 B\le2/s$. After multiplication by $s$, the other four terms have orders at most $O(GR^{-1/16})$, $O(GR^{-5/16})$, $O_{A_0}(\sqrt G R^{-3/8}+R^{-1/32})$ and $O_{A_0}(GR^{-3/4}+R^{-1/16})$, respectively.

\paragraph{Sharing the budget among scales.}
On each side, for each active history and type, write
\[
 \Delta_\tau=\sum\big[Q_\tau\log(Q_\tau/P_\tau)-Q_\tau+P_\tau\big].
 \qquad D(P_\tau,Q_\tau)\le\Delta_\tau,\qquad
 \sum_\tau\gamma_\tau\Sigma\Delta_\tau\le B .
\]
Here $\Sigma$ sums expectations on active steps. The scalar inequality follows from $\log x\le x-1$ applied to the square root of the inverse density. The linear terms cancel on summing over all types, leaving the action divergence. This joint budget avoids a factor for the number of scales.

Keep the ordinary types and use two families of extra observations, on both sides as before. For $u=2^j\xi\le1$ or $u=2^ju_0\le1$, $j\ge0$, put
\[
 b_j=\min\{1,a_*/u\},\qquad t_j=b_j/(j+1)^2,\qquad
 \gamma_j=1/(32nb_j).
\]
At the first family of scales use the same trigger rule with
\[
 d_j=\lceil128u^{-2}\log(\mathrm e u/s)\rceil,\qquad
 \epsilon_j=(s/u)^8 .
\]
Only the counts of the $d_j$ indices matter. At the second family of scales include each row independently with probability $t_j$ and read the entries in the resulting subset. The total added probability is $O((G+1/a_*)/n)=o(1)$. The decisions, low-side transformation, cap $K_0 nT$ and backward fixed point are as before. In particular the probe draws fresh counts from the current marginal. It never sees any latent sample.

\paragraph{The deficit tail and the cap.}
In the first family, the entropy of the latent counts is at most
\[
 E_j=d_j\log\big(\mathrm e(1+n/d_j)\big)=O\big(u^{-2}(G+j)^2\big),
\]
since $nu^2=R^{11/8}4^j$. Hoeffding's inequality gives both error probabilities at most $\epsilon_j\le t_j/4$. Apply the trigger estimates with cutoff $t_j$. For the ordinary columns the integral over $w\le t_j$ sums to $O(nt_jB+nE_j+\epsilon_j(N+nB))$. The integral over $w>t_j$ sums to $O(\Sigma\Delta_j+E_j/(\gamma_j t_j))$ by the probe estimate. Multiplying by $u$ and summing, the dyadic deficit bound with factor four gives
\[
 \Sigma\int a\mathbf1_{\{a>\xi\}}\,dR_0
 =O\big(na_*B+nG^2/\xi+(N+nB)s(s/\xi)^7\big)=o(n/s).
\]
Indeed $\sum_j u t_j=O(a_*)$, $u/\gamma_j\le32na_*$, $\sum_j u E_j(j+1)^2=O(G^2/\xi)$ and $sa_* B=O(R^{-1/32})$.

The expected number of triggers is $O(T+B+\sum_j E_j/t_j)=O(T)$, since the sum is $O(G^2/\xi^2)=o(T)$. The original expected cost before completions is bounded at each active step, since $\sum_j d_j/(nb_j)=O(G/(n\xi^2))=o(1)$ in the first family and $\sum_j t_j/b_j=O(1)$ in the second. Each base charge is at most $n$. The event comparison applied to charges and the joint budget therefore give total expected base cost $O(N+nB)$ under the tilted law. As before, for large fixed $K_0$ at least $N/2$ steps are active in expectation.

\paragraph{The change of measure on the residual.}
Consider the second family. Write $t=t_j$, $S$ for the subset, $C$ for the selected column, and $P_j,Q_j$ for the two action measures. For a vector $v'$ write $v'(S)=\sum_{i\in S} v'_i$. Define
\[
 \widehat C_i=C_i\mathbf1_{\{i\in S\}}/t,\quad
 F=(r-s_W)^\top\widehat C,\quad
 m=\E_{Q_j}[F\mid W,S,O_j].
\]
Here $O_j$ gives the column index and all values read. Given the input, code and column under $P_j$, the mean of $F$ is $f$ and the variance is at most $2/(ht)$. For $v'=s_W$ or $r$, independence and $hv'_i\le1$ give $\E_{P_j}\exp(hv'(S))\le\exp((\mathrm e-1)ht)$ by convexity. Since $htu^2\gtrsim R^{25/32}2^j/(j+1)^2$, Chebyshev's inequality and the event comparison give, for an absolute $c>0$,
\[
 P\{|f|>u\}\lesssim e^{-cht}+\Delta_j+
 Q_j\{|F|>u/2,\ s_W(S)\le2t\}.
\]
We must multiply by $u$ and sum over steps and scales. The divergence costs $O(na_*B)=o(n/s)$. For the first term use $ht\ge htu^2$ and $e^{-x}\lesssim x^{-2}$ for $x>0$. This gives a bound independent of the number of scales, even for arbitrarily slow growth of $R$,
\[
 \frac1s\sum_j u e^{-cht}
 \lesssim R^{24/32-50/32}\sum_{j\ge0}(j+1)^4 2^{-j}=o(1).
\]

When $|m|\ge u/4$ and $s_W(S)\le2t$, the posterior divergence of $I$ conditional on $W$ is at least a constant times $tu^2$. To see this, test the label with the observed function $i\mapsto C_i\mathbf1_{\{i\in S\}}$, zero on the dummy label. Its prior second moment is at most $2t$ and its mean changes by $tm$ in signed value. Apply \eqref{eq:pt-change} to the two label laws. The information bound for $I$ thus charges at most
\[
 O\left(\sum_j\frac{G}{\gamma_j t_j u}\right)=O(nG/u_0)=o(n/s).
\]

It remains to bound $|F-m|>u/4$. A second moment here could charge for every scale. Instead use the fourth moment. Write $Z=r(S)$. Conditional Jensen bounds the fourth moment of $F-m$ by sixteen times that of $(r-\widehat r)^\top\widehat C$. The predictor $(\widehat r-s_W)^\top\widehat C$ is measurable given $(W,S,O_j)$. We next condition on the input and $(S,O_j)$ alone, so the counts retain their original multinomial law. Given the input and observation, $(r-\widehat r)^\top\widehat C$ is the centered average of $h$ independent draws. Before division by $t$, one draw lies in $[0,1]$ with second and fourth moments at most $Z$. Expanding the fourth power, only single indices and pairs of pairs survive. Thus
\[
 \int |F-m|^4\,dQ_j\lesssim
 t^{-4}\int (Z^2/h^2+Z/h^3)\,dQ_j .
\]
To transfer the subset estimate to $Q_j$, put $Y=h(Z-4t)_+$. Then
\[
 \int Y\,dQ_j\le\Delta_j+\int(e^Y-1)\,dP_j
 \le\Delta_j+e^{-2ht}.
\]
The first inequality is $xy\le x\log x-x+e^y$ with $x=dQ_j/dP_j$. The second uses the exponential moment above. Now $Z\le4t+Y/h$, $Z^2\le16t^2+2Y/h$, $Q_j(1)\le2+2\Delta_j$ and $ht\ge1$. Consequently
\[
 uQ_j\{|F-m|>u/4\}\lesssim
 \frac{1+\Delta_j}{h^2t^2u^3}
 +\frac{\Delta_j+e^{-2ht}}{h^3t^4u^3}.
\]
Here $t=a_*/(u(j+1)^2)$. Summing the terms without $\Delta_j$ costs at most
\[
 O\left(\frac{N}{h^2a_*^2 u_0}+
 \frac{N(\log n)^8}{h^3a_*^4}\right)=o(n/s).
\]
Indeed $ha_*\asymp R^{1/32}/s$, $h^3a_*^4\asymp R^{26/32}/s^2$, and $\sum_j u=O(1)$. For the divergence terms divide the coefficients by $\gamma_j$ and take the largest over $j$. Since $\sup_j(j+1)^4/4^j<\infty$, their total is
\[
 O\left(nB\left[\frac1{h^2a_*u_0^2}
 +\frac{(\log n)^8}{h^3a_*^3}\right]\right)
 =O\left(\frac ns\left[R^{-51/32}+ns^4(\log n)^8\right]\right)=o(n/s).
\]

\paragraph{Conclusion.}
Combining the two sides and the common-observation estimate gives $gT/2\le C(\sqrt T+1/s)+o(1/s)$ with $C$ independent of $A_0$. Since $gT\ge A_0/s$ and $g^2T>A_0/6$, this is impossible for sufficiently large fixed $A_0$ and then sufficiently large $R$. Apply the finite minimax argument and dyadic approximation to each test. The tests have a combined pathwise cap of $O(n/s^2)$. Including the initial zero-error estimate gives the claimed expected cost.
\end{proof}

\Needspace{12\baselineskip}
\subsection{When does estimation cost as much as zero error?}\label{sec:confidence-window}

We now hold the tolerance sequence fixed and ask when a positive allowance for failure still saves a diverging factor. The comparison applies beyond power-law tolerances.

Fix $0<s_0<1/2$, take $0<s\le s_0$ and write $G=U=\log(1+ns^2)$ and $P_*=s^2 L$. Suppose $G\to\infty$. On either input class, in the range
\[
 \frac1{G^2\log G}\le P_*\le G,\qquad
 d=\log(\mathrm e G/P_*),\qquad X=(P_*G^2d)^{1/3},
\]
we have the uniform bound
\begin{equation}\label{eq:window}
 \QV^\delta=O_{s_0}\!\left(\frac n{s^2}X\right).
\end{equation}
For comparison, when $\delta>0$, Theorem~\ref{thm:confval-low} gives
\[
 \frac{s^2}{n}\QV^\delta
 \gtrsim_{s_0}\min\big\{G,L,\sqrt{P_*\log(2+ns/\sqrt L)}\big\}.
\]
For example, fix $0<a<1/2$ and take $s=n^{-a}$ and $P_*=1$. The upper bound improves the factor $G$ to $(G^2\log(\mathrm e G))^{1/3}$. Since $L=n^{2a}$ and $\log(2+ns^2)\asymp G$, the minimum above has order $\sqrt G$. In this example Section~\ref{sec:pilot} further reduces the factor in the upper bound to $O_a(\sqrt G\log G)$. Sections~\ref{sec:mid-newlow} and~\ref{sec:matching-general} determine its order to be $\Theta_a(\sqrt{G\log G})$.
At the lower endpoint of the general range, $X$ has constant order. By monotonicity and Theorem~\ref{thm:main}, if $P_*\le C/(G^2\log G)$ for any fixed $C>0$, estimation costs $\Theta(n/s^2)$. Over the entire range of failure probabilities we have
\[
 \QV^\delta=o(\QV^0)\ \Longleftrightarrow\ P_*=o(G),\qquad
 \QV^\delta=\Theta(\QV^0)\ \Longleftrightarrow\ P_*=\Omega(G).
\]

\begin{proof}
The code in Section~\ref{sec:plateau} represents the large coordinates of an optimal strategy. Charging its entropy with a weight equal to the largest residual coordinate is too expensive here. We reduce the weight by refining the code whenever a conditional mean becomes large. These refinements occur only in the analysis.

\paragraph{Refining a latent code.}
Consider one test from Section~\ref{sec:maximum-confidence}, with the same policy construction and tilted laws. On the high side fix an integer $1\le h\le n$ with $\log(\mathrm e n/h)=O(G)$. Round the largest $h$ coordinates of $p$ down to multiples of $1/h$ and set the others to zero, leaving the residual $r^0$. The initial code records this rounded vector and the counts from $h$ independent draws from $r^0$ with a dummy label for the remaining mass. Conditional on the input, these draws are independent of the transcript. Its entropy is $O(hG)$ by the count in Section~\ref{sec:maximum-confidence}. Set
\[
 \beta=1/h,\qquad \tau=1/(hG),\qquad r=r^0,\qquad 0\le r_i\le\beta.
\]
Let $W$ denote the current code. Before the first observation and after each observation, fix the history and work separately within each current code of positive posterior mass. As long as some coordinate has conditional mean greater than $2\tau$, choose the first such $i$, append the integer $M=\lfloor r_i/\tau\rfloor$ to the code and subtract $\tau M$ from $r_i$. Recompute the conditional means within the resulting classes before continuing. The choices and the stopping decision depend only on the history and the preceding code, so no information about the input beyond the integer is required in a refinement. Each coordinate is selected at most once along a path, even if $M=0$, because its new residual is less than $\tau$. The old code is retained at every refinement. In particular $r^0-r$ is known given the history and $W$.

The conditional entropy of each appended integer is at most $(1+\E M)\log 2$ by comparison with the law $2^{-j-1}$ on integers $j\ge0$, with the expectation taken just before the refinement. This is at most $2(\E M)\log 2$ since $\E M>1$. The sum of appended integers on each path is at most $1/\tau$. Hence the sum of all expected entropy increases from refinements is $O(hG)$. Apply the chain rule within each history, padding finished branches with deterministic symbols if necessary. Consequently the cumulative expected entropy drop of the current code due to observations is $O(hG)$.

\paragraph{Single entries and full columns.}
At each active step use the refined code just before the observation. In the notation of Section~\ref{sec:plateau} we have
\[
 s_W=\E_\mu[r\mid W],\qquad 0\le(s_W)_i\le 2\tau,\qquad
 z=r-s_W=p-\E_\mu[p\mid W] .
\]
Here $\mu$ includes the latent draws. Use primes for the posterior immediately after the observation, \emph{before} the next refinement. Let $a_i=\E_\mu r_i$ and $\pi=\mu_W$. Holding $s_W$ fixed at its old value gives
\[
 \E_{\mu'}z_i=(a_i'-a_i)-\sum_W(\pi_W'-\pi_W)(s_W)_i .
\]
Use the potentials $U_t,J_t$ of Section~\ref{sec:plateau}, with weight $2\tau$ in $J_t$. Across the observation, $a_i$ has mean increment zero. During the subsequent refinement it can only decrease, since we average the subtractions over the new classes at the same history. Thus the expected drop in $\sum_i\sqrt{a_i}$ across the observation still pays for $U_t$, and the intervening drops are nonnegative. With $\Sigma$ summing expectations over active steps,
\[
 \Sigma U_t\le\sqrt n,\qquad \Sigma J_t=O(\tau hG)=O(1).
\]
The second estimate uses the entropy budget just proved. Since $\|z\|_\infty\le\beta$, the single-entry calculation there, including the change of action law, the low side and the common observation, costs
\[
 O\!\left(n\sqrt{T(1+B/h)}+n(1+B/h)\right).
\]

In the ordinary full-column comparison use $\bar p_W=\E_\mu[p\mid W]$. The estimate for $D_1$ now gives $\Sigma D_1=O(n(B+hG))$. For the conditional information bound draw a separate label $I$ from $r^0$ with a dummy label, independently of the initial counts and transcript given the input. The changes in the conditional means of $r^0$ and $r$ across an observation agree given the current code, since the amounts already subtracted are known. Refining the code can only decrease the conditional entropy of $I$ on average. Its initial entropy minus its entropy given the input is $O(G)$ by $r_i^0\le1/h$ and the argument of Section~\ref{sec:maximum-confidence}. The latter entropy is still a lower bound at the end, because the entire refinement process is determined by the input, transcript and initial counts. Thus $\Sigma V_0=O(nG)$, with the same conditional information budget for the subset observations.

Finally, let $\widehat r^0$ be the initial empirical frequencies, omitting the dummy. In predicting $z$ use $\widehat r^0-(r^0-r)-s_W$, which is available given the history and current code. Its error is $\widehat r^0-r^0$. Given the input and observations alone, before conditioning on the code, the initial counts still have their original multinomial law. Thus the second and fourth moment arguments in Section~\ref{sec:maximum-confidence} hold unchanged, using $r^0$ for the empirical error and its subset mass. No refinement affects the action probabilities or the transcript.

For clarity, the subset cutoff must also use the initial residual.
Write $s_W^0=\E_\mu[r^0\mid W]$ at the current history. Since $r^0-r$
is known given $W$, we have $z=r^0-s_W^0$. In the subset argument of
Section~\ref{sec:maximum-confidence}, take $Z=r^0(S)$ and keep the event
$s_W^0(S)\le2t$. Both $r^0$ and $s_W^0$ have mass at most one and
coordinates at most $1/h$. Thus under $P_j$, conditional on the input
and code, the independent mask gives
\[
 \Pr\{s_W^0(S)>2t\}\le \exp(-(3-\mathrm e)ht)
\]
by the same exponential moment estimate. On the retained event, the
test $i\mapsto C_i\mathbf1_{\{i\in S\}}$ of the fixed label $I$ has
prior second moment at most $s_W^0(S)\le2t$, and its posterior mean
minus its prior mean equals $tm$. Hence the conditional divergence
bound for $|m|\ge u/4$ still applies. The smaller mass $s_W(S)$
alone would not control this second moment. For a fixed code and observation, \texttt{Paper.FrozenLabel.retained} in the supplement verifies the finite-sum identity for the difference of means and the prior second-moment bound. The mask tail estimate and subsequent entropy calculation are separate arguments.

\paragraph{Scales and test lengths.}
If \eqref{eq:window} fails, take a sequence along which the cost divided by $nX/s^2$ tends to infinity. Certification and amplification force $G/X\to\infty$ and $L/X\to\infty$. In particular $G/P_*\to\infty$. Set
\[
 \begin{aligned}
 Y&=X/P_*=G^2d/X^2,&
 h&=\lceil L/X\rceil,&
 g_0&=s\sqrt{G/X},\\
 \xi&=sGd/X,& a_*&=sY,& u_0&=C_0 a_* .
 \end{aligned}
\]
Here $1\le X\le G$, $Y\to\infty$, $s^2Y=X/L\to0$, $g_0\to0$ and $h\asymp1/(s^2Y)$. In particular $1\le h\le n$ and $\log(\mathrm e n/h)=O(G)$ since $Y$ is bounded by a power of $G$. Also $\xi/s\to\infty$ and $\xi/a_*=X/G\to0$.

Use the zero-error localization at tolerance $g_0$ on the same rounded grid as in Section~\ref{sec:maximum-confidence}. It costs $O(nG/g_0^2)=O(nX/s^2)$ in expectation. Use the same trisection and error schedule. For the test with $k$ tests remaining after it, write $R=k+1$. Then
\[
 (s/6)(3/2)^k<g\le g_0,\qquad
 \log(2/\rho)=L+(k+3)\log 2=O(RL).
\]
Take $T=\lceil A_0 RX/(sg)\rceil$, $N=nT$. Thus $\sum T=O_{A_0}(X/s^2)$ over all tests. Assuming $B\le\log(2/\rho)$ gives $B/h=O(RX)$ and $B=o(T)$ uniformly, since
\[
 T\ge\frac{A_0 R X^{3/2}}{s^2\sqrt G}
 =A_0 R L\sqrt{Gd/P_*}.
\]
Choose $C_0\ge1$ and then $A_0\ge1$ sufficiently large.

Use the ordinary types, trigger and subset families, low-side transformation and cap from Section~\ref{sec:maximum-confidence}. Excluding both tails, the ordinary column terms divided by $n$ are bounded up to an absolute factor by
\[
 \begin{aligned}
 &\xi(B+hG)+\sqrt{(B+hG)G}
 +u_0B+\sqrt{B(G+(T+B)/h)}+\frac{G+(T+B)/h}{u_0}\\
 &\qquad\lesssim (1+C_0)RX/s+\sqrt{TRX}+Ts/C_0 .
 \end{aligned}
\]
Indeed $\xi hG\asymp X/s$, $G\sqrt h\lesssim X/s$, $\sqrt{BG}\lesssim RX/s$ and $a_*B=O(RX/s)$. For the last term use $G/Y\le X$ and $1/(hu_0)\le s/C_0$.

\paragraph{The two tails.}
At $u=2^j\xi\le1$ or $u=2^ju_0\le1$ use $b_j=\min\{1,a_*/u\}$, $t_j=b_j/(j+1)^2$ and $\gamma_j=1/(32nb_j)$. Either family may be empty. The added probabilities sum to $O((1+\log(G/X)+1/a_*)/n)=o(1)$, so the same fixed point and joint divergence estimates apply.

In the first family take $d_j=\lceil128u^{-2}\log(\mathrm e u/s)\rceil$ and $\epsilon_j=(s/u)^8\le t_j/4$. Since $\log(\mathrm e\xi/s)=O(d)$ and $nu^2=(e^G-1)(Gd/X)^2 4^j$, the latent counts have entropy at most
\[
 E_j=d_j\log(\mathrm e(1+n/d_j))=O(u^{-2}(d+j)(G+j)).
\]
We have $\sum_j u t_j=O(a_*)$, $u/\gamma_j\le32na_*$ and $\sum_j u E_j(j+1)^2=O(Gd/\xi)$. Hence the deficit bound in Section~\ref{sec:maximum-confidence} gives a total cost
\[
 O\big(na_* B+nGd/\xi+(N+nB)s(s/\xi)^7\big)
 =O(nRX/s)+o(Ns).
\]
For the trigger count, $1/b_j\le2^j$ gives
\[
 \sum_j E_j/t_j=O(Gd/\xi^2)
 =O\big(P_*G/(s^2 X)\big)=o(T),
\]
since the ratio to the lower bound on $T$ is $O((P_*/G)^{1/6}d^{-5/6})$. Thus the expected number of triggers is $O(T)$. Also $\sum_j d_j/(nb_j)=O(d/(n\xi^2))=o(1)$ and in the second family $\sum_j t_j/b_j=O(1)$. This bounds the expected base charge by $O(N+nB)$ under the tilted law. A sufficiently large fixed cap constant keeps at least $N/2$ steps active in expectation.

In the second family $t_j=a_*/(u(j+1)^2)$, so $ht_j u^2\gtrsim C_0Y2^j/(j+1)^2$. Since $u\le1$ and $u_0/s=C_0Y$, the same estimate using $e^{-x}\lesssim x^{-2}$ gives $\sum_j u\exp(-cht_j)=O_c(s/(C_0Y))=o(s)$ for each fixed $c>0$. Write $D_s=\log(\mathrm e/s)$, so $j+1=O(D_s)$. The subset estimate, including the fourth moment terms, costs at most a constant times
\[
 \begin{aligned}
 &o(Ns)+na_*B+\frac{nG}{u_0}
 +\frac{N}{h^2a_*^2u_0}+\frac{ND_s^8}{h^3a_*^4}
 +\frac{nB}{h^2a_*u_0^2}+\frac{nBD_s^8}{h^3a_*^3}\\
 &\quad\le o(Ns)+O\!\left(\frac{nRX}{s}+\frac{nG}{sY}
 +\frac{Ns}{Y}+\frac{Ns^2D_s^8}{Y}
 +\frac{nRP_*}{sY}+nsRP_*D_s^8\right)\\
 &\quad =o(Ns)+O(nRX/s).
 \end{aligned}
\]
Here $ha_*\ge1/s$, $P_*\le X$, $G/Y\le X$ and $sD_s^8\to0$.

\paragraph{Conclusion.}
Combining the two sides with the single-entry bound and dividing by $n$ gives
\[
 gT/2\le C\big((1+C_0)RX/s+\sqrt{TRX}+RX+Ts/C_0\big)+o(Ts)
\]
with $C$ independent of $C_0,A_0$. Since $g>s/6$, take $C_0$ large enough to absorb the last term inside the parentheses. Then $gT\ge A_0RX/s$ and $g^2T>A_0RX/6$ give a contradiction for large fixed $A_0$. Apply finite minimax and dyadic approximation as before. Summing the caps and adding the initial expected cost proves \eqref{eq:window}.

If $P_*=o(G)$, first replace $P_*$ by the lower endpoint $1/(G^2\log G)$ whenever it lies below that endpoint. We still have $X/G=((P_*/G)\log(\mathrm e G/P_*))^{1/3}=o(1)$ and hence, by monotonicity, $\QV^\delta=o(\QV^0)$. If $P_*=\Omega(G)$, by monotonicity it suffices for the lower bound to take $P_*=cG$ for fixed $c>0$. Then $L=cG/s^2\ge cG$ and $\log(2+ns/\sqrt L)=\log(2+ns^2/\sqrt{cG})\asymp G$. The minimum in Theorem~\ref{thm:confval-low} therefore has order $G$ in units of $n/s^2$, giving $\QV^\delta=\Theta(\QV^0)$. Applying these implications on subsequences proves both converses.
\end{proof}

\paragraph{A limit of the hidden-row construction.}
One might try to strengthen the lower bound of Section~\ref{sec:hidden-value} by changing many rows at different biases. The following estimate explains the difficulty when the rows are sampled independently at prescribed counts. It concerns the change in game value, regardless of how the queries are chosen.

Consider an $n$-by-$m$ matrix before column duplication. Fix an arbitrary set $S$ of rows. Outside $S$ fix any rows in $[0,1]^m$ of mean at most $1/2$. Independently for $i\in S$, choose a binary row uniformly among those containing exactly $m(1/2+b_i)$ ones, with integral counts. Let $P$ denote this law. Outside $S$ put $b_i=0$ and let $D=\sum_i b_i^2$. If $0<D\le2^{-12}$, then for any $s>0$,
\[
 P\{\val(A)\ge1/2+s\}\le
 \exp\!\left(h\log n-m/2048\right),\qquad
 h=\left\lceil 2^{18}D/s^2\right\rceil .
\]
For $D=0$ the uniform column strategy already gives value at most $1/2$.

Suppose the event holds and let $w$ be an optimal row strategy. Averaging over columns gives $b^\top w\ge s$. From $w$ draw $h$ independent samples and let $z$ be their empirical distribution. Conditional on this matrix, $b^\top z$ has variance at most $D/h$, and each $(z^\top A)_j$ has mean at least $1/2+s$ and variance at most $1/(4h)$. Hence
\[
 F(z)=\frac1m\sum_{j=1}^m(1/2-(z^\top A)_j)_+,\qquad
 \E[F(z)\mid A]\le\frac1{2\sqrt h}.
\]
By Chebyshev and Markov, the probabilities of violating the two inequalities below are at most $4D/(hs^2)$ and $32\sqrt D/(s\sqrt h)$, whose sum is less than one. Some empirical distribution therefore satisfies
\[
 b^\top z\ge s/2,\qquad F(z)\le s/(64\sqrt D).
\]

Now fix any such candidate $z$ satisfying the first inequality alone and return to the random matrix. Put $q=\|z_S\|_2\ge s/(2\sqrt D)$. The centered sum $X_j=\sum_{i\in S}z_i(A_{ij}-1/2-b_i)$ has the same marginal law for each column. A Bernoulli variable with mean $p\in[1/4,3/4]$ has standardized fourth moment $1/(p(1-p))-3\le3$. Independence across rows therefore gives
\[
 \E_P X_j^2\ge 3q^2/16,\qquad
 \E_P X_j^4\le 3(\E_P X_j^2)^2,\qquad
 \E_P(-X_j)_+=\tfrac12\E_P|X_j|\ge q/8.
\]
The last step uses moment interpolation. By convexity, averaging the deterministic contribution of the fixed rows across columns before taking the positive part can only decrease the expected deficit. Thus
\[
 \E_P F(z)\ge \E_P(-X_1-b^\top z)_+
 \ge q/8-\sqrt D\,q\ge3q/32 .
\]
Expose the random rows in sequence, one bit at a time. Within row $i$ the completions for the two possible next bits can be coupled by exchanging that bit with a uniformly chosen opposite bit later in the row. This preserves the uniform conditional laws and changes $F(z)$ by at most $2z_i/m$. Hence the sum of squared bounds on the Doob martingale increments is at most $4q^2/m$. Since $s/(64\sqrt D)\le q/32$, Azuma's inequality bounds the probability of the second inequality by $\exp(-m/2048)$. There are at most $n^h$ empirical distributions. This proves the estimate.

In particular, take $s=n^{-a}$ with fixed $0<a<1/2$ and $L=s^{-2}$. If one retains the budget $mD=O(L)$ and takes $m/(s^{-2}\sqrt{\log n})\to\infty$, then $D=o(1)$ and $h\log n=o(m)$ whenever $D>0$. The desired value shift now has probability at most $\exp(-m/4096)$. Even replacing $P$ by a law $P'$ with $\KL(P'\Vert P)=O(L)$ gives probability at most $4096(\KL(P'\Vert P)+\log2)/m=o(1)$ by the binary log-sum inequality. Thus this particular extension of the construction cannot maintain a constant probability of separation on the larger scale. The estimate places no such restriction on arbitrary hard input distributions.

\Needspace{12\baselineskip}
\subsection{How much can correlated hidden rows raise the value?}\label{sec:correlated-hidden}

The preceding obstruction for independent rows suggests making the hidden rows dependent. Even a row with a high mean can pay very little in some columns. How well can the remaining rows cover these losses? When the number of columns is polynomially smaller than the row budget, a quantity determined by the hidden block gives the answer up to constants. A query lower bound would also have to show that the resulting change in value is hard to detect.

Fix a nonempty block $H\in[0,1]^{S\times m}$ with row means $\ind/2+b$. Form $A$ by permuting all its columns together and adding fixed rows in $[0,1]^m$ with means at most $1/2$, for at most $n$ rows in total. The entries of $H$ may have arbitrary dependencies. For the upper bound the permutation is uniform. We can thus also condition on the fixed rows and the multiset of hidden columns whenever the order is conditionally uniform.

For $z\in\Delta(S)$ and $c\in[-1/2,1/2]$, write $x_j=(z^\top H)_j-1/2$ and $w_j=\min\{x_j,c\}$. Let $\mu$ and $\sigma$ be the mean and standard deviation of $w$ under the uniform law on columns. For $q>0$ put
\[
 R_H(q)=\max_{z,c}\frac{\max\{0,\mu\}}{1+\sqrt{m/q}\,\sigma}.
\]
Clipping discards surplus payoff on good columns. It can reduce the cost of compensating the bad columns without sacrificing much of the mean.

\begin{extension}[Value gain from a hidden block]\label{thm:gain}
For $n\ge2$ and any fixed rows as above,
\[
 \Pr\{\val(A)>1/2+\sqrt{32}\,R_H(\log n)\}\le n^{-3}.
\]
Conversely, for even $m\ge2$ and $n/m\ge2^{25}$, using only $n,m$, we can choose at most $n/2$ balanced binary rows so that for any $1\le |S|\le n/2$, any block $H$ of this size and every permutation,
\[
 \val(A)\ge 1/2+R_H(\log(n/m))/33 .
\]
\end{extension}

In particular, if $m\le n^{1-\eta}$ for fixed $0<\eta<1$, then $R_H(\log(n/m))\ge\sqrt\eta\,R_H(\log n)$. With the balanced rows in the theorem the two estimates hold together with probability at least $1-n^{-3}$. Duplicating rows or columns afterwards leaves the value unchanged.

\begin{proof}
\paragraph{A column strategy for the upper bound.}
For $t>0$ define
\[
 \Delta_H(t)=\max_{z,c}\{\mu-t\sigma\},\qquad
 Y_t=\left\{y\in\Delta_m:m\sum_j(y_j-1/m)^2\le t^2\right\}.
\]
For every $s>0$ we have
\[
 \Pr\!\left\{\val(A)>\tfrac12+\max\{\Delta_H(t),s\}\right\}
 \le n\exp\!\left(-\frac{ms^2}{8t^2}\right).
\]

Indeed, for each $z$ we claim $\min_{y\in Y_t}x^\top y=\max_c(\mu-t\sigma)$. The lower bound follows from $x\ge w$ and Cauchy--Schwarz. If uniform play on the minimizing indices of $x$ belongs to $Y_t$, equality holds at $c=\min_j x_j$. Otherwise, for $a>\min_j x_j$ consider
\[
 y_j(a)=\frac{(a-x_j)_+}{\sum_\ell(a-x_\ell)_+}.
\]
This continuous path starts at the uniform strategy on the minimizing indices and converges to the uniform law on all columns. Pick $a$ where the quadratic constraint is tight and take $c=\min\{a,\max_j x_j\}$. Then $y_j(a)$ is proportional to $a-w_j$, and vanishes wherever $x_j>w_j$. Thus both inequalities are equalities. Minimax now gives a single $y\in Y_t$ holding every row of $H$ to at most $1/2+\Delta_H(t)$.

Choose $y$ before the permutation and permute it with the block. Against any fixed row its expected payoff is at most $1/2$. Reveal the new positions of its weights in decreasing order of $|y_j-1/m|$. Completions for two possible positions of the current weight can be coupled by exchanging it with a remaining weight. The resulting change in payoff is at most $2|y_j-1/m|$. The sum of squared bounds on the martingale increments is thus at most $4t^2/m$. Azuma's inequality and a union bound prove the claim.

Put $R=R_H(\log n)$. If $R=0$, take $c=1/2$ and pure $z$ to see that every hidden row has mean at most $1/2$, so uniform play suffices. Otherwise take $t=R\sqrt{m/\log n}$. By definition $\mu-t\sigma\le R$ for every $z,c$. The probability bound with $s=\sqrt{32}\,R$ gives the first assertion.

\paragraph{Balanced rows for the lower bound.}
We need a single set of balanced rows that works for every hidden block. Section~\ref{sec:mid-newlow} will use this same construction on blocks of columns.
Write $\ell=\log(n/m)$ and set
\[
 B=\{v\perp\ind:\|v\|_\infty\le1,\ \|v\|_2\le\sqrt\ell\},\qquad
 D(y)=\max_{v\in B}v^\top y .
\]
We strengthen the balanced-row argument of Section~\ref{sec:hidden-value}. We claim that the convex hull of at most $n/2$ balanced sign rows contains $B/16$.

Fix $0\ne y\perp\ind$ and a maximizer $v$. For a uniform perfect matching $M$, let $P_M$ swap the members of every pair. Then
\[
 Z=\sum_{\{i,j\}\in M}(v_i-v_j)(y_i-y_j)
   =D(y)-(P_Mv)^\top y\le 2D(y),\qquad
 \E Z=\frac{m}{m-1}D(y).
\]
The inequality follows from the symmetries of $B$ and the expectation from $\sum v_i=0$. Thus $Z\ge D(y)/2$ with probability at least $1/3$.

On such a matching, order each pair and assign opposite signs to its two entries. Temporarily bias the first sign in each pair independently to have mean $(v_i-v_j)/8$. The resulting sign row $R'$ satisfies $\E[R'y\mid M]\ge D(y)/16$. The biases have magnitude at most $1/4$ and the variance is positive. The fourth moment argument of Section~\ref{sec:hidden-value} therefore gives conditional probability at least $1/12$ of exceeding the mean, even with unequal biases. The likelihood ratio relative to fair signs has second moment at most
\[
 \prod_{\{i,j\}\in M}\left(1+(v_i-v_j)^2/64\right)
 \le\exp(\|v\|_2^2/32)\le(n/m)^{1/32}.
\]
By Cauchy--Schwarz, under the original law $\Pr(R'y>D(y)/16)\ge (m/n)^{1/32}/432$.

Use the rows spanning $\ind^\perp$, random rows and negatives from Section~\ref{sec:hidden-value}. If $\{y\perp\ind:\max_iR_i y\le1/16\}$ contains a point with $D(y)>1$, convexity gives such a vertex. Exposing its defining rows leaves at least $n/16$ independent draws, each excluding it with at least the probability just proved. The same union bound over $\binom n{m-1}$ choices gives a realization with $\max_i R_i y\ge D(y)/16$ by homogeneity. Separation in $\ind^\perp$ proves the claim.

After converting signs to bits and subtracting $1/2$, the convex hull contains $B/32$. If $R_H(\ell)=0$, mixing a row and its complement suffices. Otherwise take an optimizing $z,c$, order $w$ according to the permutation, and put
\[
 \alpha=\frac1{33(1+\sqrt{m/\ell}\,\sigma)} .
\]
Since $\|w-\mu\ind\|_\infty\le1$ and $\|w-\mu\ind\|_2=\sqrt m\,\sigma$, we have $-\alpha(w-\mu\ind)/(1-\alpha)\in B/32$. Use the corresponding mixture of fixed rows with weight $1-\alpha$ and the hidden mixture with weight $\alpha$. As $x\ge w$ before permutation, every column pays at least $1/2+\alpha\mu$. This proves the second assertion.
\end{proof}

\paragraph{Consequences at the critical confidence.}
For fixed $0<a<1/2$ take $s=n^{-a}$, $L=s^{-2}$, $D=\|b\|_2^2$ and $t=s\sqrt{m/(128\log n)}$. If the probability of reaching value at least $1/2+s$ exceeds $n^{-3}$, applying the bound with $s/2$ gives $\Delta_H(t)>s/2$. Thus some $z,c$ satisfy
\[
 b^\top z\ge\mu>s/2,\qquad
 \frac{\sigma}{\|z\|_2}<\frac{\mu-s/2}{t\|z\|_2}
 \le\frac{\sqrt D}{t}.
\]
If $mD=O(L)$ and $m/(L\sqrt{\log n})\to\infty$, the final bound is $O(L\sqrt{\log n}/m)=o(1)$. Thus the hidden block alone must admit a mixture retaining a positive mean shift after upper clipping while having standard deviation negligible compared with the Euclidean norm of the mixture. By the binary log-sum inequality this is also necessary if a law of relative entropy $o(\log n)$ with respect to the uniform permutation law gives the event probability bounded away from zero.

\paragraph{Why the two logarithms can differ.}
Write $\ell=\log(n/m)$. One cannot replace $\log n$ by $\ell$ in the upper bound uniformly in $m$.
Take $n=2^{25}m$ with $m$ even and large. Let $H$ consist of one binary row
with $k=\lfloor(\log m)/4\rfloor$ zeros. Writing $p=k/m$, we have
\[
 R_H(q)=\frac{1/2-p}{1+\sqrt{mp(1-p)/q}},
\]
since the ratio in the definition is maximized at $c=1/2$.
Thus $R_H(\ell)\to0$, whereas $R_H(\log n)$ stays bounded away from zero.

Draw $n/2$ independent uniformly random balanced binary rows.
For each $k$-set $T$, keep the rows that equal one throughout $T$.
Each row is kept with probability at least $3^{-k}$, and conditional
on retention its mean at each coordinate outside $T$ is
$(m/2-k)/(m-k)\ge 2/5$. By Chernoff bounds, the probability that fewer
than $n3^{-k}/4$ rows are kept or that their average at a given outside
coordinate is below $1/3$ is $\exp(-\Omega(n3^{-k}))$.
A union bound over at most $m^{k+1}$ choices fixes a single collection
that works for every $T$. For any placement of $H$, take $T$ to be
its zero set. Mixing the retained rows uniformly with total weight
$3/5$ and playing $H$ with weight $2/5$ guarantees $3/5$ in every column.

In the other direction, let $64$ divide $m$ and take a single binary row with bias $1/64$, still with $n=2^{25}m$. A uniform permutation of this row is uniform among binary rows of that count. For any fixed rows as above, pad to $n$ rows with zero rows if needed and apply the independent-row estimate at the end of Section~\ref{sec:confidence-window}, using the exact count $\binom{n+h-1}h$ in place of $n^h$. At $s=2^{14}/\sqrt m$ it gives $h=\lceil m/2^{22}\rceil$ and $h\log(\mathrm e(n+h)/h)\le m/4096$ for large $m$. The probability of a gain of at least $s$ is then at most $\exp(-m/4096)$, whereas $R_H(\log n)/s\to\infty$ by the same single-row formula. Thus the lower bound cannot uniformly use $\log n$ either.

\Needspace{12\baselineskip}
\subsection{Matching bounds for diffuse or sparse strategies}\label{sec:witness-window}

Consider the confidence level where the log of the reciprocal failure probability equals the reciprocal squared tolerance. A strategy spread over many actions can be tested by controlling a second moment. A strategy supported on very few actions has a short description. The algorithm can exploit either property without knowing which one holds.

\begin{extension}[Matching bounds at critical confidence]\label{thm:witness}
Fix $0<a<1/2$ and $M>0$. Put
\[
 s=n^{-a},\qquad L=s^{-2},\qquad \delta=e^{-L},\qquad
 G=\log n,\quad d=\log G,\quad X=\sqrt G .
\]
Suppose that each player has an $s/128$-optimal strategy $p$ satisfying at least one of
\[
 \textup{(i)}\quad \sum_i p_i^2\le M Xs^2,\qquad
 \textup{(ii)}\quad |\operatorname{supp}p|\le k=\left\lfloor\frac{ML}{Gd}\right\rfloor .
\]
The choice may differ between players and inputs and need not be known.
For sufficiently large $n$, estimation with failure probability at most $\delta$ and error at most $s/2$
has worst-case expected query complexity $\Theta_{a,M}(nX/s^2)$ on this class, for both binary and rational inputs in $[0,1]$. The lower bound holds even if both players have exact optimal strategies satisfying (i).

\end{extension}
\begin{proof}
Round entries down to a grid of mesh at most $s/128$.
Use the zero-error localization of Section~\ref{sec:maximum-confidence} at $g_0=sG^{1/4}$.
It costs $O(nG/g_0^2)=O(nX/s^2)$ in expectation.
Use the same trisection and error schedule on the rounded matrix, with
$s/6<g\le g_0$ and thresholds $v-g,v$.
If the rounded value is at least $v$, the original row witness guarantees at least $v-s/32$ on the grid,
even after rounding a sparse witness down in multiples of $s/(128k)$
and placing the missing mass on one support coordinate.
Indeed the three losses from near-optimality, rounding the input and rounding the strategy are each at most $s/128$.
Similarly, if the rounded value is at most $v-g$, the low column witness guarantees at most $v-g+s/32$.

Run four tests, one for each pair of high and low witness types, dividing the error allowance equally.
The two finite input classes in each test are defined by existence of the indicated witnesses
at these relaxed thresholds, with sparse witnesses on the stated mesh including the correction.
If a class is empty, decide for the other class, breaking ties arbitrarily. Otherwise fix one such witness per input on each side.
Return high if some high type wins against both low types.
A valid high type wins both its tests except for testing errors, and a valid low type defeats both high types under the same proviso.
Between the trisection points either decision is admissible.
The relaxed classes remain disjoint because $g-s/16>g/2$.
The witnesses define the test classes and the prior-dependent policies in the proof.
The final algorithm receives no witness.

For one pair and any prior charging both classes, use the ordinary actions, common law and cap of
Sections~\ref{sec:plateau} and~\ref{sec:maximum-confidence} with
$T=\lceil A_0X/(sg)\rceil$, $N=nT$.
Only a side of type (ii) adds probes, specified below.
Use the transformed game $\ind-A^\top$ on the low side.
Write $v_*$ for the respective lower guarantee, $v-s/32$ or $1-v+g-s/32$.
We argue on the high side, writing $x=\E_\mu p$, $y=\E_\sigma q$ as before.
Assume for contradiction that $B=\log(1/\Omega)\le\log(2/\rho)$ for the individual test allowance $\rho$.
Thus $B=O(L)=o(T)$ uniformly, since there are $O(d)$ stages and $T\ge A_0LG^{1/4}$.
Let $\Sigma$ sum expectations over active steps.

\paragraph{Small squared norm.}
For the first single-entry type put $F=(p_i-x_i)A_{ij}/l_i$.
Then $v_*-x^\top(\E_\mu A)y\le\int F\,dP$.
Here $\int F^2\,dP\le2nMXs^2$ by $l_i\ge1/(2n)$.
Although $p_i/l_i$ can be large, $F\ge-2$ because $x_i/l_i\le2$.
Expanding $Q-P$ about $\sqrt P$ as in \eqref{eq:pt-change} gives
\[
 \int F\,d(P-Q)\le2\sqrt{D(P,Q)\int F^2\,dP}+2D(P,Q).
\]
The square-root potential in Section~\ref{sec:plateau} with $r=p$ and constant code
gives $\Sigma|\int F\,dQ|=O(n\sqrt T+n)$, since $J_t=0$.
By \eqref{eq:pt-cost} the cost of the change of measure is
$O_M(\sqrt{nNXs^2B}+B)=O_M(n\sqrt{TX}+B)$.

\paragraph{Strategies with small support.}
For this case we record the entire rounded witness $W$. Its initial entropy under the tilted law satisfies $H=O_{a,M}(kG)=O_{a,M}(L/d)$
by counting supports, rounded weights and the correction coordinate.
For $O=(j,C_j)$ under the ordinary full-column product law $P_O$,
draw $p'$ independently from the current marginal of $W$ and put
$Z=v_*-(p')^\top C_j$.
The product expectation of $Z$ is $v_*-x^\top(\E_\mu A)y$.
Set $b=sX$, $\xi=bd$, $t=1/d$ and $w(O)=\Pr(Z>0\mid O)$.
Whenever a column is fully revealed, the posterior of the actual $W$
assigns zero probability to violation. Its divergence $i$ from its prior at that step is therefore
at least $-\log(1-w)\ge w$.

With probability $\gamma=1/(32nt)$ draw $j\sim y$ and a fresh $p'$ as above.
Read the support of $p'$ in the column, completing the column if $Z>0$.
This is the trigger argument of Section~\ref{sec:plateau} with zero false-alarm probability.
In detail, ordinary columns give
$\Sigma\int_{w\le t}w\,dP_O=O(ntB+nH)$
by $P_O\le2Q_O+2(\sqrt{P_O}-\sqrt{Q_O})^2$ and the entropy chain rule.
On a trigger with $w>t$, $i\ge t$ even given the complete probe record including the drawn strategy.
Hence the probe and event comparison give
\[
 \Sigma\int_{w>t}w\,dP_O
 \le 2\Sigma D(P_{\rm probe},Q_{\rm probe})+2H/(\gamma t)
 =O(ntB+nH).
\]
Thus $0<Z\le\xi$ contributes at most $O(n\xi(tB+H))=O(nX/s)$.
The expected number of completions under the common law is $O(T+B+H/t)$,
since the product probability of a trigger with $w\le t$ is at most $t$.

For $Z>\xi$ use only the first family of Section~\ref{sec:maximum-confidence},
at $u=2^j\xi\le1$ with
$b_j=b/u$, $t_j=b_j/(j+1)^2$, $\gamma_j=1/(32nb_j)$,
$d_j=\lceil128u^{-2}\log(\mathrm e u/s)\rceil$ and $\epsilon_j=(s/u)^8$.
The latent counts have entropy at most $E_j=d_jG=O(u^{-2}(d+j)G)$, and $\epsilon_j\le t_j/4$.
The same dyadic deficit estimate with the joint divergence budget gives
\[
 \Sigma\,\E[Z\mathbf1_{\{Z>\xi\}}]
 \lesssim nbB+nGd/\xi+(N+nB)s(s/\xi)^7
 =O(nX/s)+o(Ns).
\]
Indeed $\sum_j ut_j=O(b)$, $u/\gamma_j=32nb$ and $\sum_j uE_j(j+1)^2=O(Gd/\xi)$.
The number of these completions has expectation $O(T+B+\sum_j E_j/t_j)=O(T)$
since $\sum_j E_j/t_j=O(Gd/(b\xi))=O(L)$.

\paragraph{Combining the tests.}
The added probabilities on either side sum to $O((d+1/b)/n)=o(1)$.
Both sides' probes use fresh draws from marginals linear in the trial input laws.
With the witness tables fixed, answers and charges given an action and input are deterministic.
Thus the simultaneous backward fixed point on the two input simplexes applies.
The added base cost per step under the product law is
$O(kd/n+\sum_j d_j/(nb_j))=O(kd/n+d/(nb\xi))=o(1)$.
Each base charge is at most $n$, so event comparison and the joint budget
bound the expected total base cost under the common law by $O(N+nB)$.
Here and in Sections~\ref{sec:pilot} and~\ref{sec:matching-general}, $K_0nT$ is the threshold for switching to dummy steps.
We finish the current step, including any completion, so the pathwise charge is at most $K_0nT+2n$, even counting repeats.
A probe and its possible completion can be executed in two successive batches.
The completion rule is fixed before the probe, hence the combined answer and charge are deterministic given the action and input.
If the expected charge under the common law is at most $CnT$ with $C$ independent of $K_0$, Markov's inequality bounds the probability of any inactive step by $C/K_0$.
Taking $K_0\ge2C$ leaves at least $N/2$ active steps in expectation.

The common observable $x_i A_{ij}/l_i$ costs $O(\sqrt{NB}+B)$ as in Section~\ref{sec:plateau}.
Since the relaxed gap is at least $g/2$, adding both sides and dividing by $n$ gives
\[
 gT/4\le C_{a,M}\big(X/s+\sqrt{TX}+1+B/n\big)+o(Ts).
\]
Here $gT\ge A_0X/s$ and $g^2T>A_0X/6$, a contradiction for sufficiently large fixed $A_0$ and then large $n$.
Single-class priors are trivial. Finite minimax and dyadic approximation apply to each test as before.
The caps sum to $O_{a,M}(nX/s^2)$, and the midpoint and input rounding together cost less than $s/2$ in accuracy.

\paragraph{A matching binary lower bound.}
We give both players \emph{exactly} optimal strategies satisfying (i). The testing argument needs a gap between values, but here a lower bound on the high value alone would leave the optimal strategies uncontrolled. Two additional groups of columns fix that value exactly.

Take $m$ to be the largest even integer at most $cL X$. We choose a large constant $K$ and then a small constant $c>0$, depending only on $a,M$. Start with $\lfloor n/8\rfloor$ balanced binary rows and $\lfloor n/8\rfloor$ candidate rows on $m$ columns. In the two experiments of Section~\ref{sec:hidden-value}, all candidates have mean $1/2$ except for one randomly chosen candidate in the high experiment. Its mean is $1/2+b$ with $b=\lceil mK G^{-1/4}\rceil/m$.

We need a mixture of the balanced rows in which no row has much weight. Put $r=\sqrt{\log(n/m)/m}/32$. We may choose these rows so that, after subtracting $1/2$, their mixtures with each weight at most $1/m$ contain every vector $v$ with $v\perp\ind$ with $\|v\|_\infty\le r/4$. Indeed, on the unit $\ell_1$ sphere in $\ind^\perp$ take an $r/2$-net of size at most $(1+4/r)^m$ by volume comparison. At each net point a random sign row of Section~\ref{sec:hidden-value} scores above $r$ with probability at least $(m/n)^{1/32}/432$. The expected count is much larger than $m\log n$ since $m=n^{2a+o(1)}$. Chernoff's inequality and a union bound ensure at least $m$ hits at every net point. Thus every direction on the sphere has $m$ rows scoring at least $r/2$. Average those rows, divide the scores by two to convert to centered binary payoffs, and apply separation to the convex set of allowed mixtures.

On the low side choose such a mixture realizing zero. On the high side give the changed row $H$ weight $\alpha=12s/b$ and use the remaining weight to realize
\[
 -\frac{\alpha}{1-\alpha}\big(H-(1/2+b)\ind\big)
\]
in centered payoffs. For large $n$ this is feasible since $r/(sG^{1/4})\to\sqrt{(1-2a)/c}/32$. Indeed, choose $K$ with $144/K^2<M/2$, then $c$ so small that $\alpha/(1-\alpha)\le r/4$ and $mb^2\le L/8$ eventually. These strategies pay exactly $1/2$ and $1/2+12s$ respectively in each original column. Their squared norms are at most $1/m+\alpha^2$.

Let $h=\lfloor1/(8s)\rfloor$ and add a group of $h$ new columns and one further column. Original rows pay one throughout the group and zero in the last column. Add rows indexed by $[h]\times\{+,-\}$. In the original columns the two signs play a fixed balanced binary row and its complement. In the group of $h$ columns each row pays one only at its own index, and in the last column it always pays one. Give each added row $\lfloor m/(2h)\rfloor$ copies in total, each group column $\lfloor m/h\rfloor$ copies and the last column $m$ copies. All counts fit for large $n$ since $h=o(m)$ and $m=o(n)$. Fill to a square by further duplicating added rows and the last column.

Put $V=1/(2-1/h)$. Give the original strategy mass $1-V$ and distribute $V$ equally over added row types. In both experiments the new columns pay $1-V+V/h=V$ and $V$. Original columns pay $1/2$ on the low side and $1/2+12s(1-V)>V$ on the high side, since $2s<V-1/2<3s$ eventually. Uniform play on the original columns certifies the low value $1/2$. Putting mass $V$ uniformly on the group and $1-V$ on the last column gives every row exactly $V$, certifying the high value $V$. Split each mass uniformly among copies. The column strategies have squared norm $O(1/m)$ and the row strategies have squared norm at most $\alpha^2+O(1/m)\le MXs^2$.

The new entries are fixed independently of the hidden index. Thus the capped-record argument of Section~\ref{sec:hidden-value} applies with $\lfloor n/8\rfloor$ candidates. More explicitly, for worst-case expected cost $Q$, the relative entropy is at most $32b^2Q/\lfloor n/8\rfloor$, and the low-side cap probability is at most $16Q/(m\lfloor n/8\rfloor)$. If $Q=o(nm)$ along a subsequence, these are $o(L)$ and $o(1)$. The event of stopping below the cap with a valid low estimate has probabilities $1-o(1)$ and at most $e^{-L}$, forcing relative entropy at least $(1-o(1))L$. This contradiction proves the lower bound.
\end{proof}

\paragraph{The promise excludes some games.}
Take a power of two $r\asymp L/G^{3/4}$. On the first $r$ rows, use every nonconstant column of the Walsh matrix of order $r$ and its negative, mapping signs to bits. Set all other rows to zero and repeat columns to reach a square. Uniform play on the first $r$ rows and an equal mixture of a complementary pair of columns certify value $1/2$. For any $s/128$-optimal row strategy $p$, write $w=\sum_{i\le r}p_i$. Testing both signs of each column gives $w\ge 1-s/64$ and bounds each nonconstant Walsh coefficient of the restriction to the first $r$ rows in absolute value by $s/64$. Parseval's identity gives
\[
 \frac{w^2}{r}\le\sum_{i\le r}p_i^2\le\frac{w^2}{r}+(s/64)^2.
\]
The lower bound rules out (i). By Cauchy--Schwarz the upper bound forces support size at least $(1-o(1))r$, ruling out (ii). This example limits the scope of the promise. It need not be hard to estimate.

\Needspace{13\baselineskip}
\subsection{Comparing partial and full columns at critical confidence}\label{sec:pilot}

Without the promise in Section~\ref{sec:witness-window}, some strategies fall between the two cases. At each step we identify the rows with large \emph{posterior mean} weights. Reading just these entries lets us sample a column more often. To measure the cost of the missing entries, we compare partial and full observations while keeping their common part fixed. This first comparison loses a doubly logarithmic factor relative to the promised case. Section~\ref{sec:matching-general} determines how much of that loss is necessary.

\begin{extension}[Estimation with no strategy promise]\label{thm:pilot-general}
Fix $0<a<1/2$, let $s=n^{-a}$ and take $\delta=\exp(-s^{-2})$. On both input classes,
\[
 \frac{n}{s^2}\sqrt{\log n}\ \lesssim_a\ \QV^\delta\
 \lesssim_a\ \frac{n}{s^2}\sqrt{\log n}\,\log\log n .
\]
More generally, for $G=\log n$, $L=\log(1/\delta)$ and $P_*=s^2 L$ with $1/G\le P_*\le G$, put
\[
 X=\sqrt{P_*G}\log(\mathrm e G/P_*).
\]
Then $\QV^\delta=O_a(nX/s^2)$ uniformly in this interval.
\end{extension}

\begin{proof}
The lower bound follows from Theorem~\ref{thm:confval-low}. We prove the upper bound on the whole interval. Suppose along a sequence that the ratio to $nX/s^2$ tends to infinity. The zero-error bound forces $X/G\to0$. In particular $G/P_*\to\infty$. Write
\[
 Y=X/P_*,\qquad b=sY,\qquad g_0=s\sqrt{G/X}.
\]
Here $Y\to\infty$, $b,g_0=o(1)$, $X\gtrsim\log G$ and
\begin{equation}\label{eq:pilot-scale}
 bL=X/s,\qquad G\log^2(\mathrm eY)\lesssim XY,\qquad
 G/b^2\le L .
\end{equation}
For the middle inequality use $Y=\sqrt{G/P_*}\log(\mathrm eG/P_*)$.

Use the finite grid, zero-error localization at $g_0$ and trisection of Section~\ref{sec:maximum-confidence}. Localization costs $O(nG/g_0^2)=O(nX/s^2)$ in expectation. There are $O(\log G)$ tests. At gap $s/6<g\le g_0$ take $T=\lceil A_0 X/(sg)\rceil$, $N=nT$, with $A_0$ a sufficiently large fixed constant. For each test use the common law of Section~\ref{sec:plateau}. Assume for contradiction that $B=\log(1/\Omega)\le\log(2/\rho)$ for the allotted error $\rho$. Then
\[
 B=O(L)=o(T),\qquad
 T/L\ge A_0 Y\sqrt{X/G}\longrightarrow\infty .
\]
Indeed $L\ge n^{2a}/G$ and $Y\sqrt{X/G}=(G/P_*)^{1/4}\log^{3/2}(\mathrm eG/P_*)$.

\paragraph{Observations.}
Keep the ordinary types of Section~\ref{sec:plateau} and add the following types on both sides. We describe the high side. Its input law at the current history is $\mu$, the optimal strategy is $p$, and $x=\E_\mu p$. Write $C=A_{\cdot j}$, with $j$ drawn from $y$ under the original action law. The notation $C$ for an observation includes its column index.

\begin{itemize}
\item With probability $\gamma_H=G/(32n)$ draw $j$ from $y$ and independently select a set $H$ by including each $i$ independently with probability
$\min\{1,(nx_i/G-1)_+\}$. Read $D=(H,j,C_H)$. In particular $|H|\le n/G$ and $x_i\le 2G/n$ outside $H$.
\item At each $u=2^k b\le1$ with integer $k\ge0$ use a separate type of probability $\gamma_u=u/(32nb)$. Choose a column from $y$ and sample
$d_u=\lceil 128u^{-2}\log(\mathrm e u/s)\rceil$ row indices independently from $x$. Read these entries. Complete the column if their average is below $v-u/2$.
\end{itemize}

All choices within each type are independent before answers are read. Record the full action and its answers. The added probabilities are $O((G+1/b)/n)=o(1)$, and
$\sum_u\gamma_u d_u=O(\log(\mathrm eY)/(nb^2))=o(1)$. The probabilities depend continuously on the trial means, including at the two cutoffs for $H$. Thus the backward fixed point of Section~\ref{sec:plateau} applies. We use the cap $K_0nT$ as in Section~\ref{sec:maximum-confidence} and justify it below. Write $\Sigma$ for the sum of expectations over active steps.

Let $P,Q$ denote the original product law and tilted measure of the full-column type, normalized by its original probability $1/(4n)$ as in Section~\ref{sec:plateau}. In both measures append an independent $H$ with the above law, only for the analysis. Thus the full observation is now $O=(H,C)$, and $D$ is a function of $O$. Use $P^H,Q^H$ for the partial type. We have $P_D^H=P_D$. In $Q^H$, the posterior is taken after the entire partial action, including its choice of $H$.
In the full action the appended $H$ is independent even after tilting. We do not assume that the two tilted marginals on $D$ coincide.
Write $\mathfrak h^2$ for the squared Hellinger distance $D(\cdot,\cdot)$ used earlier, to distinguish it from the partial observation.

\paragraph{Columns with little tilted mass.}
Call $O$ good when $P_O(O)\le2Q_O(O)$. The remaining observations have total product mass $O(nB)$ after summation, by \eqref{eq:pt-cost}. We bound their contribution to the integral of $v-x^\top C$. Deficits up to $b$ cost $O(nbB)$. At scale $u$ the probe completes with probability at least $1-\epsilon_u$ when $v-x^\top C>u$, and at most $\epsilon_u$ when $v-x^\top C\le u/4$, where $\epsilon_u=(s/u)^8$ by Hoeffding's inequality.

Let $E_u$ be the event of completion with $v-x^\top C>u/4$, and $P^u,Q^u$ the measures divided by the original probability of that type. On $E_u$ the new posterior mean $x'$ has $(x')^\top C\ge v$, since all compatible high inputs have this guarantee. The posterior divergence of a single latent row drawn from $p$ is at least $2(u/4)^2$ by Pinsker's inequality. This label is drawn independently of the transcript given the input. Its initial entropy is at most $G$, so the chain rule gives
\[
 \sum_u\gamma_u u^2\Sigma Q^u(E_u)\le8G .
\]
Thus $\Pr_P(v-x^\top C>u)\le 2P^u(E_u)$, where $\Pr_P$ refers to the ordinary column law. By $P^u(E_u)\le2Q^u(E_u)+2\mathfrak h^2(P^u,Q^u)$, the joint budget \eqref{eq:pt-cost} and the dyadic tail bound, all deficits above $b$ together cost
\[
 O(nbB+nG/b).
\]
Indeed $u/\gamma_u=32nb$ and $u\ge b$. The expected number of completions is $O(G/b^2+B+T)=O(T)$, since the remaining completions cost at most $2B+2N\sum_u\gamma_u\epsilon_u=O(B+T)$ in count. Before completions the expected cost per step under the product law is bounded and each charge is at most $n$. The same event comparison, integrated over charge levels, gives total expected base cost $O(N+nB)$ under the common law. With $K_0$ large enough, at least $N/2$ steps are active in expectation.

\paragraph{Three measures on the good observations.}
Let $M$ be $P_O$ restricted to the good observations. Define a joint measure $Q'$ with marginal $M$ by using the full tilted posterior of $p$ given $O$. Thus $Q'\le2Q$ on $(p,O)$. Write $\eta_D$ for the conditional law of $p$ given $D$ under $Q'$. For the other conditional law $\nu_D$, take the partial tilted posterior given $D$ under $Q^H$ when $P_D(D)\le 2Q^H_D(D)$ and the prior law $\mu_p$ otherwise. Define
\[
 S(dp,dO)=\eta_D(dp)\,M(dO),\qquad
 R(dp,dO)=\nu_D(dp)\,M(dO).
\]
Zero-mass conditionals may be chosen arbitrarily. In passing from $Q'$ to $S$, we remove only the dependence between $p$ and the unobserved part of the column conditional on $D$. The switch defining $\nu_D$ is made in the proof and has no effect on the policy.

We use the following two estimates.
\begin{align}
 \Sigma\mathfrak h^2(R,S)&=O(nB),\label{eq:pilot-h}\\
 \Sigma\mathfrak h^2(F_{Z,O},F'_{Z,O})&=O(ndG)
 \quad(F,F'\in\{R,S,Q'\}).\label{eq:pilot-info}
\end{align}
Here $Z$ consists of $d$ independent draws from $p$ given the input. To prove \eqref{eq:pilot-h}, work on the space $(p,D)$. The full and partial types have the same original joint law $P_{p,D}$, since both read the same entries there. This law may correlate $p$ and the values read. First,
\[
 \Sigma\mathfrak h^2(Q',P_{p,O})=O(nB).
\]
On the good set replacing the marginal $Q_O$ by $P_O$ costs at most $\mathfrak h^2(Q,P)$ by contraction, and the omitted product mass on the bad set sums to $O(nB)$. Apply the triangle inequality for square roots. Projecting to $(p,D)$ gives the same bound for $S_{p,D}$.

For $R$, first use marginal $P_D$ with conditional law $\nu_D$. Where this is the partial tilted posterior, the same marginal replacement and triangle inequality bound the squared distance to $P_{p,D}$ by a constant times $\mathfrak h^2(P^H,Q^H)$. On the prior branch the distance costs at most twice the mass of that branch under $P_D$, again bounded by a constant times $\mathfrak h^2(P^H,Q^H)$. The cumulative cost is $O(B/\gamma_H)$. Replacing $P_D$ by $M_D$ costs at most the omitted mass, cumulatively $O(nB)$. Thus $R_{p,D}$ and $S_{p,D}$ are both close to $P_{p,D}$. They use the same conditional law of $O$ given $(p,D)$, proving \eqref{eq:pilot-h}.

For \eqref{eq:pilot-info} compare all three measures to $\mu_Z\otimes M$. The chain rule bounds the cumulative posterior divergence of $Z$ by its initial entropy $dG$ before division by type probabilities. For $Q'$ the change of weight is at most two, so its integrated divergence is at most $8ndG$. Conditional averaging gives the same bound for $S$. For $R$ the bound is $2dG/\gamma_H$, with zero contribution on the prior branch. Squared Hellinger distance is bounded by divergence for these equal-mass measures. The square-root triangle inequality proves the estimate.

\paragraph{Costs of the two posterior means.}
Set $\theta=v-p^\top C$, using the vector of column entries in inner products. Applying the single-label entropy bound to the partial type and using Cauchy--Schwarz gives
\begin{equation}\label{eq:pilot-first}
 \Sigma\int(v-x^\top C)\,dM
 \le \Sigma\int\theta\,dR+O\big(\sqrt{NG/\gamma_H}\big).
\end{equation}
Indeed the difference is bounded by the integral of $\|\E_{\nu_D}p-x\|_1$, and the square of this norm is bounded by twice the posterior divergence. The prior branch costs nothing.

We also have
\begin{equation}\label{eq:pilot-light}
 \Sigma\int\theta\,d(S-Q')=O(n\sqrt{T\log G}).
\end{equation}
The two measures agree on $(p,D)$, so the coordinates in $H$ cancel. For the others, conditional Jensen bounds the absolute difference by twice the integral under $Q'$ of $\sum_{i\notin H}|x'_i-x_i|$, where $x'$ is the posterior mean after the full observation. Appending $H$ changes no posterior.

Here is the entropy estimate for this last integral. Put $c=4G/n$ and use the convex potential
\[
 \Phi(x)=\sum_i\phi(x_i),\qquad
 \phi(t)=
 \begin{cases}
 t\log(t/c)-t+c & (0\le t\le c),\\
 0 & (t>c).
 \end{cases}
\]
Its range has length at most $1+\log(nc)$, since Jensen gives $nc-1-\log(nc)=n\phi(1/n)\le\Phi(x)\le nc$. For $0<t\le c/2$ and $z\ge0$,
\[
 \phi(z)-\phi(t)-\phi'(t)(z-t)\ge
 \tfrac12(\sqrt z-\sqrt t)^2 .
\]
Up to $c$ this follows from the scalar divergence bound. Above $c$ the left side has slope at least $\log2$. A zero posterior mean stays zero. The means form a martingale, so summing the expected remainders across all observations costs $O(\log G)$. On the full type every $i\notin H$ has $x_i\le c/2$. Restoring its type probability and using $Q'\le2Q$ gives a cumulative squared square-root difference of $O(n\log G)$ on those coordinates. Cauchy--Schwarz and $M(1)\le1$ give \eqref{eq:pilot-light}.

\paragraph{Comparing gains and losses.}
For $z\ge0$ set
\[
 A_b(z)=\int_0^z\min\{1,u/b\}\,du,\qquad B_b(z)=z-A_b(z).
\]
Thus $B_b\le b/2$, $B_b^2\le 2b A_b$, and $A_b(z/\lambda)\le\lambda^{-2}A_b(z)$ for $0<\lambda\le1$. We use this split to keep the full credit for the surplus on a compatible input.

For $Z_0=\theta_+$ or $Z_0=\theta_-:=(-\theta)_+$ and any two of the three measures, we claim
\begin{equation}\label{eq:pilot-tail}
 \Sigma\int A_b(Z_0)\,dF\le
 \tfrac32\Sigma\int A_b(Z_0)\,dF'+O(\mathcal E),
 \qquad
 \mathcal E=\frac{Ns^2+nG\log^2(\mathrm eY)}b .
\end{equation}
For $s\le u\le1$ estimate $p^\top C$ by the sample mean on
$d=\lceil 8192u^{-2}\log(\mathrm e u/s)\rceil$ latent draws. The error exceeds $u/32$ with probability at most $2(s/u)^8$ under either measure, conditional on $p,O$. Apply the scalar inequality
$f\le(9/8)f'+9(\sqrt f-\sqrt{f'})^2$
to the event that the estimated $Z_0$ exceeds $31u/32$ on the projected space $(Z,O)$. By \eqref{eq:pilot-info},
\[
 \Sigma F\{Z_0>u\}
 \le\tfrac98\Sigma F'\{Z_0>15u/16\}
   +O\big(ndG+N(s/u)^8\big).
\]
Integrate with weight $\min(1,u/b)$. Below $s$ the trivial bound costs $O(Ns^2/b)$, and the same bound covers the sampling errors. The entropy integral uses
\[
 \int_s^1\min(1,u/b)\frac{\log(\mathrm e u/s)}{u^2}\,du
 \lesssim \frac{\log^2(\mathrm eY)}b .
\]
The coefficient is at most $(9/8)(16/15)^2<3/2$. These samples serve only to compare measures. The estimate holds separately for each $u$ with the same policy.

Write $F[f]=\Sigma\int f\,dF$ for the rest of the proof. For $Z_0$ of either sign,
\[
 \left|R[B_b(Z_0)]-S[B_b(Z_0)]\right|
 \le\tfrac18 S[A_b(Z_0)]+O(nbB).
\]
Indeed, expand the difference of densities about the square root of the density of $S$, use $B_b^2\le2b A_b$, and apply Young's inequality and \eqref{eq:pilot-h}. Since $\theta\le0$ under $Q'$, \eqref{eq:pilot-tail} bounds both $R[A_b(\theta_+)]$ and $S[A_b(\theta_+)]$ by $O(\mathcal E)$. Hence
\[
 (R-S)[\theta_+]\le O(nbB+\mathcal E).
\]
For the other sign set $Z_0=\theta_-$. Apply \eqref{eq:pilot-tail} from $S$ to each of $R,Q'$ and average. This gives
\[
 \tfrac98 S[A_b(Z_0)]
 \le \tfrac{27}{32}(R+Q')[A_b(Z_0)]+O(\mathcal E).
\]
In particular $(S-R-Q')[Z_0]\le O(nbB+\mathcal E)$ by the bound for $B_b$. Using both comparisons is important here. A factor larger than one multiplying the surplus under $Q'$ alone would not suffice. We have proved
\[
 R[\theta]=(S-Q')[\theta]+(R-S)[\theta_+]+(S-R-Q')[\theta_-]
 \le (S-Q')[\theta]+O(nbB+\mathcal E).
\]

\paragraph{Conclusion.}
Together with the bad observations and \eqref{eq:pilot-first}--\eqref{eq:pilot-light}, this bounds the high-side error. Use the transformed game $\ind-A^\top$ on the low side and the ordinary common single-entry comparison of Section~\ref{sec:plateau}. Divide by $n$ and use \eqref{eq:pilot-scale} and the expected number of active steps. We obtain
\[
 \frac{gT}2\lesssim
 \sqrt{T\log G}+\frac{X}{s}+\frac{Ts}{Y}
   +\frac{\sqrt{NB}+B}n .
\]
Since $B=o(T)$ and $B=o(n)$, the last term is $O(\sqrt T+1)$. But $gT\ge A_0 X/s$, $g^2T>A_0 X/6$ and $X\gtrsim\log G$. This is impossible for sufficiently large fixed $A_0$ and then large $n$. As before, finite minimax, dyadic approximation and the trisection schedule give the required accuracy and error probability. The sum of the caps is $O(nX/s^2)$, contradicting the assumed sequence.
\end{proof}

\paragraph{All confidence levels at a fixed power-law tolerance.}
Let $P_*=\infty$ when $\delta=0$. For $0\le\delta\le1/3$ put
\[
 W=\max\{1,\min\{G,\sqrt{P_*G}\}\}.
\]
Uniformly over these failure probabilities,
\[
 W\ \lesssim_a\ \frac{s^2}n\QV^\delta\ \lesssim_a\ W\log(\mathrm eG/W).
\]
Indeed, on $1/G\le P_*\le G$ we have $L\gg G$ and $\log(2+ns^2/\sqrt{P_*})\asymp_a G$, so Theorem~\ref{thm:confval-low} gives the lower bound. Theorem~\ref{thm:pilot-general} gives the upper bound since $\log(\mathrm eG/P_*)=1+2\log(G/W)$ there. To the left use monotonicity and the constant-confidence lower bound. To the right use monotonicity and the zero-error upper bound.
Section~\ref{sec:mid-newlow} strengthens the lower bound. In particular, for $P_*=1$ the factor on the left increases from $\sqrt G$ to $\sqrt{G\log G}$.

\Needspace{13\baselineskip}
\subsection{A stronger lower bound from several partitions of the columns}\label{sec:mid-newlow}

The construction alters two rows on entire blocks of columns. A short list of block indices can then specify many changed columns, but a single public partition would let the algorithm inspect just one representative per block. We use several partitions of the same columns. Every small set of inspected columns misses enough whole blocks in at least one partition to allow a change that raises the value.

\begin{extension}[Lower bound from several column partitions]\label{thm:mid-newlow}
Fix $0<a<1/2$ and put $s=n^{-a}$, $G=\log n$, $L=\log(1/\delta)$ and $P_*=s^2L$. On binary matrices, the worst-case expected number of queries needed to estimate the value with failure probability at most $\delta$ and error at most $s/2$ satisfies
\[
 \QV^\delta\ \gtrsim_a\ \frac{n}{s^2}
       \sqrt{GP_*\log(\mathrm eG/P_*)}
 \qquad\left(\frac1{G\log G}\le P_*\le G\right).
\]
By inclusion, this lower bound extends to all rational games in $[0,1]$. At the critical confidence level $\delta=\exp(-s^{-2})$, the lower bound becomes
$\Omega_a((n/s^2)\sqrt{\log n\,\log\log n})$.
\end{extension}

\begin{proof}
The proof has three steps. We first construct the partitions. We then convert a change on a few blocks into a uniform gain against every column. Finally we compare the queries on one low-value game with those on the high-value alternatives, one row pair at a time.

Put $R=G/P_*$ and $m=2\lceil 8\sqrt{R\log(\mathrm eR)}\rceil$. For a sufficiently small constant $c_a>0$ set
\[
 d=\lfloor\log m\rfloor,\qquad b=\lfloor c_a L/d\rfloor,\qquad
 M=bm,\qquad N=Md,\qquad q=m^2 .
\]
The point of choosing $d\asymp\log(\mathrm eR)$ and $m^2P_*\asymp Gd$ is to meet two constraints at once. The logarithm of the number of ways to choose $b$ of the $M$ blocks is $O(b\log m)=O(c_a L)$. The vector used to offset the payoff differences has squared norm $O(bm^2s^2)=O(c_a G)$. Uniformly in the stated range, $m=G^{O(1)}$, $b=n^{2a+o(1)}$ and
\[
 N\asymp_a Lm\asymp_a s^{-2}\sqrt{GP_*\log(\mathrm eG/P_*)}=o(n).
\]

\paragraph{One split repeated across groups.}
Arrange $[N]$ in $M/2$ groups of $2d$ columns each. For each $d$-subset $D\subseteq[2d]$, split every group into the positions in $D$ and the remaining positions. This gives at most $\binom{2d}{d}\le 2^{2d}\le q$ partitions, each with $M$ blocks of size $d$.

Fix $T\subseteq[N]$ with $|T|\le N/32$. At least $M/4$ groups contain at most $d/4$ elements of $T$, since the average is at most $d/16$. In each such group, with $u$ elements of $T$, the fraction of choices of $D$ whose block misses $T$ is
\[
 \frac{\binom{2d-u}{d}}{\binom{2d}{d}}
 =\prod_{j=0}^{u-1}\frac{d-j}{2d-j}
 \ \ge\ 4^{-u}\ \ge\ 2^{-d/2}\ \ge\ m^{-1/2}.
\]
The average over $D$ therefore guarantees a partition with at least $M/(4\sqrt m)\ge M/m=b$ untouched blocks, since $m\ge16$.

\paragraph{Public rows and candidate pairs.}
Take $r=\lfloor n/(2q)\rfloor$ and $\ell=\log(r/M)=(1-2a+o(1))G$. As $M$ is even and $r/M\to\infty$, the convex hull argument in Section~\ref{sec:correlated-hidden} gives at most $r/2$ balanced binary rows of length $M$ whose convex hull, after centering at $1/2$, contains
\[
 \{z\perp\ind:\ \|z\|_\infty\le1/32,\quad
                          \|z\|_2^2\le\ell/1024\}.
\]
For each partition, copy these rows and repeat each coordinate throughout its block. This uses at most $n/4$ public rows. Add $h=\lfloor n/4\rfloor$ candidate pairs, each consisting of a fixed balanced binary row of length $N$ and its complement. Fill the remaining rows with copies of a public row. Uniform play on $[N]$ holds every row to $1/2$, and mixing the two rows of any one pair equally guarantees $1/2$. This low game has value $1/2$.

For a high game choose a pair, a partition and a set $A\subseteq[M]$ of $b$ blocks in it. Set both rows of the pair to one on these blocks, leaving all other entries unchanged. The pair now averages $(1+\mathbf 1_A(j))/2$ on block $j$. Put $t=4ms=o(1)$. The public rows for this partition can realize the centered vector
\[
 z=\frac{t}{2(1-t)}\left(\frac{\ind}{m}-\mathbf 1_A\right).
\]
Indeed, $z\perp\ind$ since $M=bm$, $\|z\|_\infty\le t$, and for large $n$,
\[
 \|z\|_2^2\le t^2(b-b/m)\le 16c_a m^2P_*/d
            \le C c_a G\le\ell/1024
\]
for an absolute $C$ and sufficiently small $c_a$. Give each row of the pair mass $t/2$ and the public mixture mass $1-t$. Every column pays $1/2+t/(2m)=1/2+2s$, so the values differ by more than $s$. In every game duplicate the first column to reach $n$ columns without changing the value.

\paragraph{A separate union bound for each pair.}
Fix any estimator satisfying the error guarantee separately on every input. For a fixed candidate pair $i$, run it with the same private tape on the low game and all high games that change this pair. There are at most $1+q\binom{M}{b}$ such inputs. The logarithm of this count is at most
\[
 \log(2q)+b\log(\mathrm e m)\le o(L)+3c_a L\le L/2.
\]
With probability at least $1-e^{-L/2}$ all estimates are therefore accurate to within $s/2$. This event concerns only the alternatives for the fixed pair. We need no simultaneous guarantee across pairs.

On such a tape let $T_i$ be the original column indices queried in either row of pair $i$ on the low game, counting copies under their original index. If $|T_i|\le N/32$, some partition has $b$ blocks disjoint from $T_i$. The corresponding high game agrees with every answer on the low path. This alternative can depend on the tape because the accuracy event covers the entire finite family for $i$.
Given the tape and equal histories, the next batch or the stop decision is the same.
Induction over the batches therefore gives identical transcripts and estimates, even with repeated queries or adaptive stopping.
This contradicts the disjointness of the two closed error intervals of radius $s/2$.

Thus $|T_i|>N/32$ on this event. Every comparison starts from the same low game. On every tape the number of distinct addresses read on the low game is at least $\sum_i|T_i|$, since the row pairs are disjoint. Hence linearity of expectation gives a cost of at least $(1-e^{-L/2})hN/32=\Omega(nN)$, as claimed.
\end{proof}

\Needspace{9\baselineskip}
\paragraph{Comparing the two bounds.}
Let $Z=\min\{G,\sqrt{P_*G}\}$, $W=\max\{1,Z\}$ and $H=\log(\mathrm eG/W)$, again taking $P_*=\infty$ at zero error. Theorems~\ref{thm:pilot-general} and~\ref{thm:mid-newlow} give, uniformly over $0\le\delta\le1/3$,
\[
 \max\{1,Z\sqrt H\}\ \lesssim_a\ \frac{s^2}{n}\QV^\delta\ \lesssim_a\ WH .
\]
Section~\ref{sec:pilot} gives the upper bound. For the lower bound use $\log(\mathrm e G/P_*)\asymp H$ when $1/(G\log G)\le P_*\le G$. If $P_*<1/(G\log G)$ then $Z\sqrt H=O(1)$, so the constant-confidence bound suffices. If $P_*>G$ use monotonicity from $P_*=G$. Thus for $P_*\ge1/G$ the bounds differ by at most a factor of $O_a(\sqrt H)$.
The remaining discrepancy comes from the upper bound. At critical confidence it is the square root of a doubly logarithmic factor. We next match the lower bound at every confidence level.

\Needspace{14\baselineskip}
\subsection{The full confidence curve at a fixed power-law tolerance}\label{sec:matching-general}

Section~\ref{sec:pilot} bounds the joint entropy of $d$ latent row indices by $dG$ at each payoff scale. Integrating separately at every scale costs $O(nG\log^2(\mathrm eY)/b)$ in \eqref{eq:pilot-tail}. We save one factor of $\log(\mathrm eY)$ by distinguishing two uses of information. In comparing observation laws, we weight the cost of each scale by the probability mass of strategy coordinates near $1/d$, with geometrically decreasing contributions from more distant coordinates. The sum of these weights is bounded for each strategy. Under the joint law, a single additional row index controls the movement of the posterior mean. Its conditional entropy is at most $G$, regardless of $d$.

\begin{extension}[Value estimation at all confidence levels]\label{thm:matching-general}
Fix $0<a<1/2$ and put $s=n^{-a}$ and $G=\log n$. For $0\le\delta\le1/3$ let $L=\log(1/\delta)$, taking $L=\infty$ at zero error, and set
\[
 P_*=s^2L,\qquad Z=\min\{G,\sqrt{GP_*}\},\qquad
 H=\log\!\left(\frac{\mathrm eG}{\max\{1,Z\}}\right).
\]
For this fixed $a$, there are constants $c_a,C_a>0$ and a threshold $n_a$ common to all $n\ge n_a$, all these failure probabilities and both input classes.
With absolute error at most $s/2$ and failure probability at most $\delta$ on each input, the optimal worst-input expected number of distinct entries read satisfies
\[
 \QV^\delta=\Theta_a\!\left(\frac n{s^2}\max\{1,Z\sqrt H\}\right).
\]
In particular, at $\delta=\exp(-s^{-2})$,
\[
 \QV^\delta=\Theta_a\!\left(\frac n{s^2}
                \sqrt{\log n\,\log\log n}\right).
\]
\end{extension}

\paragraph{Proof of the upper bound.}
Theorem~\ref{thm:mid-newlow} and the comparison that follows it give the lower bound. For the upper bound it suffices to consider
\[
 1/(G\log G)\le P_*\le G .
\]
At the left endpoint the normalized bound is of constant order. Monotonicity handles smaller $P_*$ and the zero-error algorithm handles larger $P_*$. In the displayed range put
\[
 R_*=G/P_*,\qquad Y=\sqrt{R_*\log(\mathrm e R_*)},\qquad
 X=P_*Y,\qquad b=sY,\qquad J=\log(\mathrm eY).
\]
Then $X\asymp\max\{1,Z\sqrt H\}$ since $\log(\mathrm eR_*)\asymp H$ and $X$ is bounded away from zero. Suppose the ratio of the complexity to $nX/s^2$ tends to infinity along a sequence. The zero-error bound forces $X/G\to0$, hence $R_*\to\infty$ and $Y\to\infty$. Also $Y\le G^3$, $b=o(1)$ and
\begin{equation}\label{eq:renew-scale}
 bL=X/s,\qquad GJ\le XY=b^2L .
\end{equation}

\paragraph{How the proof fits together.}
We compare a full column with successively smaller subsets of its entries. Each comparison separates the change in the posterior mean from the cost of changing the observation law. To bound the latter cost we need a second moment for the clipped deviation. Lemma~\ref{lem:renew-condbridge} supplies it by summing over payoff scales. After bounding both tails, we combine the two players' estimates to rule out a large testing error.

\paragraph{The policy.}
Follow Section~\ref{sec:pilot} on the finite grid, with zero-error localization at $g_0=s\sqrt{G/X}$ and trisection. At each gap $s/6<g\le g_0$ put $T=\lceil A_0 X/(sg)\rceil$, $N=nT$. Use witnesses obtained by rounding optimal strategies down to multiples of $n^{-3}$ and putting the remaining mass on one coordinate on both sides. For thresholds $v_{\rm lo},v_{\rm hi}$ separated by $g$, the high guarantee is $v=v_{\rm hi}-n^{-2}$ and the low guarantee in the transformed game is $1-v_{\rm lo}-n^{-2}$. Use these guarantees also in the probes. The effective gap is $g-2n^{-2}$.

For any prior charging both classes, use the common law of Section~\ref{sec:plateau}. Suppose that $B=\log(1/\Omega)\le\log(2/\rho)$ for test allowance $\rho$. There are $O(\log G)$ tests and $L\ge n^{2a}/(G\log G)$. Thus
\[
 B=O(L)=o(T),\qquad
 T/L\ge A_0Y\sqrt{X/G}=A_0R_*^{1/4}\log^{3/4}(\mathrm eR_*).
\]

\paragraph{A nested family of actions.}
Keep the ordinary actions. On the high side let $\mu$ be the current conditional input law, $p$ the rounded strategy for each input and $x=\E_\mu p$. For the column actions below, write $C=A_{\cdot j}$ for the column indexed by $j\sim y$, where the sampling law is the low-side mean strategy. For $1\le l\le K=\lceil2\log_2 G\rceil$, include row $i$ in $H_l$ with probability
\[
 \min\{1,(nx_i/2^{l-1}-1)_+\}
\]
independently over rows and levels. The sets are nested almost surely since inclusion with positive probability at the next level implies certain inclusion now. Independently of these sets, take $\Lambda$ uniform on $[1/2,1]$ and $\xi_i$ independent uniform on $[0,1]$, independent of $\Lambda$. Set
\[
 t_l=2^{-l},\quad U_l=\{i:\xi_i\le t_l\Lambda\},\quad
 \mathcal D=(H_l,U_l)_{1\le l\le K},\quad
 D_l=(\mathcal D,j,C_{H_l\cup U_l}).
\]
The continuous random variables serve only to generate the finite pattern of sets. For a partial observation the algorithm records the pattern along with the column index and observed entries. With probability $\gamma_l=t_l^{-15/16}/(32n)$ draw the sets and index independently and read $D_l$. For the ordinary full column of probability $\gamma_0=1/(4n)$, append an independent $\mathcal D$ for analysis, so $O=D_0=(\mathcal D,j,C)$. For this full action the extra sets never enter the transcript. At a fixed history we append them independently under both laws, after tilting. Each $D_l$ is a function of $D_{l-1}$. Since $|H_l|\le 2nt_l$ and $\E |U_l|\le nt_l$, the added base cost per step is $O(\sum_l t_l^{1/16})=O(1)$ in expectation.

For $u_k=2^kb\le1$, $k\ge0$ integral, add a probe with parameters
\[
 \alpha_k=\frac{2^k}{32n},\qquad
 d_k=\lceil64(k+1)/u_k^2\rceil,\qquad \beta_k=\frac{2^{-k}}{(k+1)^2}.
\]
With probability $\alpha_k$ choose $j\sim y$ and a fresh strategy from $\mu_p$, independently of each other and of the actual input under the original action law. Draw $d_k$ independent indices from this one strategy. Read the indicated entries and complete the column if their average is below $v-u_k/2$. Record the tuple and all answers. The latent tuples used below are separate. The added probabilities sum to $O((G^2+1/b)/n)=o(1)$, and $\sum_k\alpha_k d_k=O(1/(nb^2))=o(1)$. Use the same rules on $\ind-A^\top$ at threshold $1-v_{\rm lo}-n^{-2}$, deducting probabilities from dummy mass. The action probabilities vary continuously on the pair of trial input simplexes, so the backward fixed point of Section~\ref{sec:plateau} applies. Use the threshold $K_0 nT$ and finish the current step as in Section~\ref{sec:witness-window}.

More explicitly, fix the two witness tables before fitting any node.
At a history with positive compatible masses on both sides, the trial variables are probability laws on the two sets of compatible inputs.
Given all descendant rules, weight each descendant leaf by the product of the action probabilities from this node times the smaller of its two compatible prior masses.
Normalize these weights and draw the input at the leaf separately on each side as in Section~\ref{sec:plateau}.
This gives a continuous self-map of the product of the two simplexes. The all-dummy continuation keeps its denominator positive.
The answer and charge for a fixed action are independent of the trial laws, including the decision to complete a probe once its sampled values are known.
At a fixed point both trial laws are the actual conditional tilted laws. Earlier choices cancel upon conditioning, so both sides and all observation levels use one tree.

\paragraph{Measures and budgets.}
Write $\Sigma$ for the sum of expectations over active steps under the common law. For each action type $\tau$ divide its original product measure and tilted measure by its original probability $\pi_\tau$, obtaining $P_\tau,Q_\tau$. Only $P_\tau$ is necessarily a probability law. The chain rules of Section~\ref{sec:plateau} give
\[
 \sum_\tau\pi_\tau\Sigma\mathfrak h^2(P_\tau,Q_\tau)\le B,\qquad
 \sum_\tau\pi_\tau\Sigma\int i_\tau\,dQ_\tau\le dG ,
\]
where $\mathfrak h^2(F,F')=\sum(\sqrt F-\sqrt{F'})^2$. The second bound uses any fixed latent tuple $U$ of $d$ independent draws from the input's $p$, independent of the transcript given the input. Its initial entropy is at most $dG$ and $i_\tau$ is the divergence of its posterior after the entire observation from its current law $\mu_U$.

Use subscripts $l$ for the nested types. Put $M=P_{0,O}$ on \emph{all} observations. Its $D_l$ marginal is $P_{l,D_l}$. Let $\nu_l$ be the tilted posterior of $p$ given $D_l$ under $Q_l$ if $M_{D_l}\le2Q_{l,D_l}$ at that point, and $\mu_p$ otherwise. Define
\[
 R_l(dp,dO)=\nu_l(dp\mid D_l)M(dO),\qquad
 S_l(dp,dO)=R_{l-1}(dp\mid D_l)M(dO).
\]
Thus $R_l$ is defined also at $l=0$. Zero-mass conditionals are immaterial. Write $F[f]=\Sigma\int f\,dF$ and $\theta=v-p^\top C$.

\paragraph{The initial shortfall.}
We claim $R_0[\theta_+]=O(nbB+nG/b)$. Only the set $\mathcal B=\{M>2Q_{0,O}\}$ contributes, since on its complement each compatible strategy guarantees $v$. By Hellinger contraction $\Sigma M(\mathcal B)=O(nB)$. Here $p$ has law $\mu_p$ independently of $O$ under $R_0$ conditional on $\mathcal B$ at a fixed history. Deficits at most $b$ cost $O(nbB)$.

At scale $k$ let $w(O)$ be the probability of completing this column with the independent probe tuple. Hoeffding's inequality gives conditional completion probability at least $1-\eta_k$ whenever the fresh strategy has deficit above $u_k$, with $\eta_k=e^{-32(k+1)}\le \beta_k/4$. Thus
\[
 R_0[\mathbf1_{\{\theta>u_k\}}]\le2\Sigma\int_{\mathcal B}w\,dM .
\]
For fixed $j,C$, the probability under the current prior that the latent tuple meets the trigger condition is precisely $w$. Write $i_k$ for $i_\tau$ of this probe. On a completion, the true latent tuple of length $d_k$ would meet the trigger condition with posterior probability at most $\eta_k$, since every compatible input guarantees $v$. Comparing event masses before and after observing the whole record gives $w\le2\eta_k+2i_k$ by the squared Hellinger bound. Denote the probe measures by $P^k,Q^k$, their squared distance by $\Delta_k$, and completion with $w>\beta_k$ by $E_k$. Then
\[
 \begin{aligned}
 \Sigma Q^k(E_k)&\le4d_kG/(\alpha_k \beta_k),\\
 \Sigma\int_{\mathcal B}w\,dM
 &\le \beta_k\Sigma M(\mathcal B)+\Sigma P^k(E_k)
 \le O(n\beta_k B)+2\Sigma\Delta_k+8d_kG/(\alpha_k \beta_k).
 \end{aligned}
\]
Indeed $w$ only depends on $j,C$, so no extra subset information is needed for the probe. Multiply by $2u_k$ and sum to bound the tail above $b$ up to an absolute factor. Use
\[
 \sum_k u_k \beta_k=O(b),\qquad
 u_k/\alpha_k=32nb,\qquad
 \sum_k d_kG/\beta_k=O(G/b^2)
\]
and the joint distance budget to prove the claim. The expected number of completions with $w>\beta_k$ summed over scales is $O(G/b^2)=O(L)$. The rest contribute at most $2B+2N\sum_k\alpha_k \beta_k=O(B+T)$. Each base charge is at most $n$ for large $n$. Applying the same event comparison to its level sets bounds the total expected base charge by $O(N+nB)$. Thus the total expected charge is $O(nT)$ independently of $K_0$, and for large fixed $K_0$ at least $N/2$ steps are active in expectation.

\paragraph{Two comparisons between adjacent levels.}
For $l\ge1$ put $q_l=t_l^{15/16}$. We have
\begin{align}
 \Sigma\mathfrak h^2(R_l,S_l)&=O(nBq_l),\label{eq:newlevel-h}\\
 \Sigma\mathfrak h^2(F_{U,O},F'_{U,O})&=O(ndGq_l),
 \quad F,F'\in\{R_{l-1},R_l,S_l\}.\label{eq:newlevel-u}
\end{align}
For $0\le m\le K$, on $(p,D_m)$ the distance squared from $R_m$ to $P_m$ is $O(\mathfrak h^2(P_m,Q_m))$. On the posterior branch, replacing the tilted marginal by the original one costs at most the squared distance of the marginals. Use contraction and the triangle inequality for $\mathfrak h$. On the prior branch the cost is at most twice the original mass there, itself bounded by a constant times the same squared distance. Project this estimate from $m=l-1$ to $(p,D_l)$. Both original joint laws there coincide, including the dependence of $p$ on the observed entries. Both $S_l$ and $R_l$ use the same kernel for $O$ given $p,D_l$. This proves \eqref{eq:newlevel-h} by the distance budget.

For \eqref{eq:newlevel-u} compare with $\mu_U\otimes M$. The cumulative conditional divergence for $R_m$ is at most $2dG/\gamma_m$ by the posterior branch weight bound and vanishes on the prior branch. Conditional Jensen gives the same bound for $S_l$ as for $R_{l-1}$. Apply the divergence bound for squared Hellinger distance of probability laws and the triangle inequality.

\paragraph{Movement of posterior means.}
The one-label case at level $K$, Pinsker's inequality and Cauchy--Schwarz give
\[
 |M[v-x^\top C]-R_K[\theta]|\lesssim
 \sqrt{NG/\gamma_K}=O(n\sqrt T).
\]
At each earlier level,
\[
 |(S_l-R_{l-1})[\theta]|\lesssim n\sqrt{T(l+1)q_l}.
\]
Indeed the terms on $H_l$ cancel since the laws agree on $(p,D_l)$. For the rest the absolute difference is bounded by twice the integrated sum of $|x'_i-x_i|$ over $i\notin H_l$, where $x'$ is the mean of $\nu_{l-1}$, by conditional Jensen. It equals $x$ on the prior branch. On the posterior branch use the convex potential
\[
 c=2^{l+1}/n,\qquad
 \Phi(x)=\sum_{i:x_i\le c}\big(x_i\log(x_i/c)-x_i+c\big).
\]
As in Section~\ref{sec:pilot} its range has length at most $1+\log(nc)=O(l+1)$ by Jensen. The scalar tangent remainder at $0<x_i\le c/2$ is at least $(\sqrt{x'_i}-\sqrt{x_i})^2/2$, by the scalar divergence bound below $c$ and the slope $\log(c/x_i)\ge\log2$ above $c$. A zero mean stays zero. Since $x_i\le c/2$ outside $H_l$, telescoping this potential along the tilted posterior martingale bounds the cumulative sum of these squared differences under $M$ by $O((l+1)/\gamma_{l-1})$, using the factor two on the posterior branch. Cauchy--Schwarz proves the estimate. Its sum over levels is $O(n\sqrt T)$.

It remains to bound the signed differences $(R_l-S_l)[\theta]$. The next lemma estimates the second moment needed for small deviations. Its factor $2^{6l/7}$ is outweighed by the factor $q_l=2^{-15l/16}$ in \eqref{eq:newlevel-h}.

\paragraph{Sharing information across payoff scales.}
Let $G=\log n$, $s=n^{-a}$ for fixed $0<a<1/2$, $1\le Y\le G^3$, $J=\log(\mathrm eY)$ and $b=sY$. We work on the high side with a strategy $p$ on a grid of denominator $n^3$. Recall that $O$ consists of the index $j$, the column $C$ and all the independently appended sets. Write $M$ for its original marginal. Under $R_0$ we use $M$ and the tilted full-column posterior on good observations, reverting to the current prior on bad ones. In particular, conditional on the current history the appended sets are independent of $(p,j,C)$ under $R_0$, since goodness is unchanged by appending them.

Fix $1\le l\le K$ and write $t=t_l=2^{-l}$. Recall that $D_l$ gives all these sets, $j$ and the entries on $H_l\cup U_l$, where $U_l=\{i:\xi_i\le t\Lambda\}$. The $\xi_i$ are independent uniforms on $[0,1]$ and $\Lambda$ is uniform on $[1/2,1]$, independent of the $\xi_i$ and of the family of sets $H_l$. We need only the marginal law of the sets at the chosen level. The observation level stays fixed throughout the lemma, while the payoff threshold and the precision of the strategy description vary.

\begin{lemma}\label{lem:renew-condbridge}
Put $F_l(dp,dO)=R_0(dp\mid D_l)M(dO)$, $\theta=v-p^\top C$ and $\psi(z)=\min\{|z|,b\}^2$. With $F[f]=\Sigma\int f\,dF$ denoting the sum over active steps, we have
\[
 F_l[\psi(\theta)]\ \lesssim\
 Ns^2+nGJ\,2^{6l/7}+bR_0[|\theta|].
\]
\end{lemma}

\begin{proof}
The proof uses three descriptions of the strategy at each payoff scale. To compare the changes between descriptions it suffices to look at a random fraction of the column. These additional masks serve only in the analysis. The randomization of the density of $U_l$ makes the information charge proportional to the size of an additional mask.

\paragraph{Information in an extra mask.}
For a finite latent variable $V$ drawn from the strategy $p$ with independent randomness, write $H(V)$ for its initial entropy under the tilted law. At each history write $I_{R_0}$ for mutual information under $R_0$. In particular,
\begin{equation}\label{eq:condbridge-chain}
 \Sigma I_{R_0}(V;O)\le 8n H(V).
\end{equation}
Indeed, in the integrated divergence of the posterior of $V$ we may replace the reference marginal under $R_0$ by the current law of $V$ under the tilted process, which can only increase that integral. On bad observations the divergence from this reference is zero. On good ones the posterior given $O$ is the tilted one and the weight is at most twice the tilted weight after division by the original type probability $1/(4n)$. Restore this probability and apply the entropy chain rule. More generally, draw $(V,W)$ once given $p$, independently of the whole transcript conditional on the input. Use the current tilted law of $V$ given $W$ as the reference and integrate over $(W,O)$.
The divergence is zero on bad observations. On good observations the same weight comparison holds jointly with $W$ since its conditional law given $O$ is the tilted one.
If $Y_r$ denotes the actual record of step $r$ including the type, with a deterministic dummy after deactivation, this gives
\[
 \Sigma I_{R_0}(V;O\mid W)
 \le \frac{2}{\gamma_0}\sum_{r=1}^N I_{\rm tilt}(V;Y_r\mid W,Y_{<r})
 \le 8n H(V\mid W).
\]
The middle sum includes all types, each contributing a nonnegative posterior divergence. Drawing a new latent pair at every history would not justify this telescoping bound.

Let $A_\gamma$ be a fresh mask with independent inclusion probability $\gamma$ on all rows and write $E_\gamma=(A_\gamma,C_{A_\gamma})$. Then
\begin{equation}\label{eq:condbridge-mask}
 I_{R_0}(V;E_\gamma\mid D_l)
 \le \min\{1,2\gamma/t\}\,I_{R_0}(V;O).
\end{equation}
To see this, fix the heavy sets and average first at a fixed $\lambda=t\Lambda$. Let $f(z)$ denote the information about $V$ in the index, the entries on $H_l$ and those on an independent mask of density $z$, including the mask. This is a nondecreasing function on $[0,1]$ by thinning, bounded by $I_{R_0}(V;O)$. The information increment at $\lambda$ is
\[
 f(\lambda+(1-\lambda)\gamma)-f(\lambda).
\]
Indeed the union with the new mask has the stated density. Given the observed indices, the identities of the masks supply no further information. The full set pattern and $\lambda$ are jointly independent of $(V,j,C)$. Although $\lambda$ is unrecorded, conditioning on it does not affect the law of $(V,j,C)$ given the pattern. Hence we may average the information increments for the corresponding fixed sets. Extending $f$ constantly past one, the integral of $f(\lambda+\gamma)-f(\lambda)$ on $[t/2,t]$ is at most $\gamma I_{R_0}(V;O)$. Averaging over $\lambda$ and the heavy sets proves \eqref{eq:condbridge-mask}.

\paragraph{Three descriptions of a strategy.}
Use thresholds $u=b\,2^{-k}$ with integers $k\ge0$ and $u\ge s$. For a large absolute constant $A$, let $d$ be the least power of two at least $AJ/u^2$. These $d$ are distinct and successive ones differ by a factor of four. For each power of two $m\ge1$ let $w_m$ be the total mass of coordinates of $p$ in $(1/(2m),1/m]$. The histogram $(w_m)_m$ has entropy $O(G^2)$ because there are $O(G)$ possible nonempty bins and each mass is a multiple of $n^{-3}$. Put
\[
 \alpha=\alpha_d(p)=\max_m w_m\,2^{-|\log_2(m/d)|/2}.
\]
We have $0<\alpha\le1$. Bounding the maximum by a sum and exchanging the sums gives
\[
 \sum_d\alpha_d(p)\le\sum_m w_m\sum_{j\in\mathbb Z}2^{-|j|/2}=3+2\sqrt2 .
\]
This estimate holds for each strategy before averaging. We can therefore add the costs of the different scales under a single initial law, even if the observations later change the posterior weights.

Let $W_0$ contain the histogram and all indices and weights in bins $m<d$. Let $W_1$ extend this record to all bins $m<d\alpha^{-1/3}$. Let $W_2$ append to $W_1$ a tuple of $d$ independent draws from $p$. If $k_h$ is the number of coordinates recorded in $W_h$ for $h=0,1$, then
\begin{equation}\label{eq:condbridge-bins}
 \begin{aligned}
 k_0&\lesssim d\alpha,&
 \sum_{m\ge d}\sum_{i\text{ in bin }m}p_i^2&\lesssim\alpha/d,\\
 k_1&\lesssim d\sqrt{\alpha},&
 \sum_{m\ge d\alpha^{-1/3}}\sum_{i\text{ in bin }m}p_i^2
 &\lesssim\alpha^{7/6}/d.
 \end{aligned}
\end{equation}
Indeed each bin contains at most $2mw_m$ coordinates and contributes at most $w_m/m$ to the squared norm. Use $w_m\le\alpha\sqrt{d/m}$ below $d$ and $w_m\le\alpha\sqrt{m/d}$ above it, then sum the geometric series.

\paragraph{Comparing the descriptions on the two laws.}
Given the current history write
\[
 r_h=\E_{R_0}[p\mid D_l,W_h]\quad(0\le h\le2),\qquad
 z_0=v-r_0^\top C,\qquad z_h=(r_{h-1}-r_h)^\top C\quad(h=1,2).
\]
Under $F_l$ the column and strategy are independent given $D_l$, with the same conditional strategy law as under $R_0$. Therefore
\begin{equation}\label{eq:condbridge-tail}
 F_l[\mathbf1_{\{|\theta|>u\}}]
 \le \sum_{h=0}^2 F_l[\mathbf1_{\{|z_h|>u/4\}}]+O(Ne^{-8J}).
\end{equation}
Indeed, conditional on $p,O$, the empirical average of $C$ on the tuple in $W_2$ differs from $p^\top C$ by a subgaussian error with variance proxy $1/(4d)$ by Hoeffding's lemma. Its difference from $r_2^\top C$ has the same bound by conditional Jensen applied to the exponential moments given $W_2,O$. In detail, if the average is $Z_2$, then at a fixed history under $F_l$ we have $\E[p\mid W_2,O]=r_2$, whence
\[
 \E e^{\lambda(Z_2-r_2^\top C)}
 \le \E e^{\lambda(Z_2-p^\top C)}
 \le e^{\lambda^2/(8d)}.
\]
Taking $A$ large enough makes the total error probability $O(e^{-8J})$.

For $h=1,2$ select a dyadic mask rate $\Gamma_h$, the smallest power of two at least $\max\{G^{-4},\alpha\}$ for $h=1$, or $\max\{G^{-4},\alpha^{7/6}\}$ for $h=2$. On $\Gamma_h=\gamma$, the vector $r_{h-1}-r_h$ vanishes on the coordinates recorded in $W_{h-1}$, has maximum absolute entry at most $1/d$ and squared norm $O(\gamma/d)$, by \eqref{eq:condbridge-bins} and conditional Jensen. The tail coordinate set and the value of $\alpha$ are fixed given $W_{h-1}$. Thus the estimate
\[
 \widehat z_h=\gamma^{-1}\sum_{i\in A_\gamma}
                  (r_{h-1,i}-r_{h,i})C_i
\]
differs from $z_h$ by more than $u/16$ with probability $O(e^{-8J})$ under either law, conditionally on the descriptions and the full observation. In fact the summands after centering have total variance $O(1/d)$ and absolute values at most $1/(\gamma d)$. Apply Bernstein's inequality using $u/\gamma\le bG^4=o(1)$.

For each $h=1,2$ and rate $\gamma$ let $V_{h,\gamma}$ be $W_h$ if $\Gamma_h=\gamma$ and a single null symbol otherwise. The event that this variable is non-null and $|\widehat z_h|>3u/16$ is observable from $V_{h,\gamma},D_l,E_\gamma$. The squared Hellinger distance on these variables between $F_l$ and $R_0$ is bounded by $I_{R_0}(V_{h,\gamma};E_\gamma\mid D_l)$, since $F_l$ uses the conditional product of the two marginals. Use $f\le2f'+2(\sqrt f-\sqrt{f'})^2$ for the two event masses, then \eqref{eq:condbridge-mask} and \eqref{eq:condbridge-chain}. This gives
\begin{equation}\label{eq:condbridge-transfer}
 \begin{aligned}
 F_l[\mathbf1_{\{|z_h|>u/4\}}]
 &\le 2R_0[\mathbf1_{\{|z_h|>u/8\}}]\\
 &\quad+O\!\left(Ne^{-8J}
 +nt^{-6/7}\sum_\gamma\gamma^{6/7} H(V_{h,\gamma})\right).
 \end{aligned}
\end{equation}
The sampling errors sum without a factor for the number of rates, as the events $\Gamma_h=\gamma$ partition the description space. We used $\min\{1,2\gamma/t\}\lesssim(\gamma/t)^{6/7}$. For $h=0$ compare the laws on $W_0,O$ directly using $I_{R_0}(W_0;O\mid D_l)\le I_{R_0}(W_0;O)$, so the entropy charge is $O(n H(W_0))$.

\paragraph{Summing the charges.}
Write $\E_0$ for expectation under the initial tilted input law. We have $H(W_0)\lesssim G^2+Gd\E_0\alpha$. For $h=1,2$,
\[
 H(V_{h,\gamma})\lesssim G^2+
 Gd\,\E_0\!\left[\mathbf1_{\{\Gamma_h=\gamma\}}
               (\sqrt\alpha+\mathbf1_{\{h=2\}})\right].
\]
Indeed the histogram fixes the rates and bounds the counts. Encoding the actual counts takes $O(G)$ additional bits. Each index and grid weight uses $O(G)$ bits, and the tuple appears only in the last description. Since $\sum_\gamma\gamma^{6/7}=O(1)$ and
\[
 \alpha^{6/7}\sqrt\alpha\le\alpha,\qquad
 (\alpha^{7/6})^{6/7}=\alpha,
\]
the total entropy charge before multiplication by $O(nt^{-6/7})$ at each scale is at most
\[
 H(W_0)+\sum_{h=1}^2\sum_\gamma\gamma^{6/7}H(V_{h,\gamma})
 \lesssim G^2+Gd\big(\E_0\alpha_d+G^{-24/7}\big).
\]
Multiply by $u^2$ and sum over thresholds. We have $O(J)$ thresholds, $du^2=O(J)$, $\sum_d\alpha_d\lesssim1$ pointwise and $b^2G^2=o(1)$. This gives $O(GJ)$. The decisive point is that the descriptions all use the same initial law. They affect only the analysis, so we do not pay for a new query policy at each threshold.

\paragraph{The remaining terms under the joint law.}
Let $r_h'=\E_{R_0}[p\mid W_h,O]$. Then
\[
 R_0[\|r_h'-r_h\|_1^2]\lesssim nG .
\]
To see this, append one more latent label $I\sim p$, independent of the descriptions and transcript given the input. Under $R_0$ its laws conditional on $W_h,D_l$ and on $W_h,O$ are $r_h$ and $r_h'$ respectively. Pinsker's inequality bounds the left side by $2\Sigma I_{R_0}(I;O\mid W_h,D_l)\le2\Sigma I_{R_0}(I;O\mid W_h)$. Apply the conditional version of \eqref{eq:condbridge-chain} with initial conditional entropy at most $G$. This charge does not depend on the length of the description.

Since $v-(r_h')^\top C=\E_{R_0}[\theta\mid W_h,O]$, Markov's inequality gives
\[
 \sum_{h=0}^2 R_0[\mathbf1_{\{|z_h|>u/8\}}]
 \lesssim \frac{nG}{u^2}+\frac{R_0[|\theta|]}{u}.
\]
Multiply \eqref{eq:condbridge-tail} and the subsequent comparisons by $u^2$ and sum. The last display contributes $O(nGJ+bR_0[|\theta|])$ and the sampling errors cost $O(Nb^2 e^{-8J})=O(Ns^2)$. The dyadic tail bound, with $O(Ns^2)$ for the bottom interval, proves the lemma.
\end{proof}

\paragraph{Absorbing the small deviations.}
We return to the comparison across observation levels. The preceding lemma has already summed over the payoff thresholds. Write
\[
 E=Ns^2+nGJ+nb^2B,\qquad \mathcal S=R_0[|\theta|],\qquad
 c(\theta)=\max\{-b,\min\{b,\theta\}\}.
\]
The initial shortfall bound gives
$R_0[\theta]=2R_0[\theta_+]-\mathcal S\le O(E/b)-\mathcal S$.
For $V=R_l,S_l$ we have $\Sigma\mathfrak h^2(V,F_l)=O(nB)$. Indeed, project the comparison with the original joint law from levels $l,l-1,0$ to $(p,D_l)$ as in \eqref{eq:newlevel-h}. All three lifted laws $R_l,S_l,F_l$ use the same conditional distribution of $O$ given $(p,D_l)$. Since $\psi\le b^2$, Lemma~\ref{lem:renew-condbridge} yields
\[
 V[\psi(\theta)]\lesssim t_l^{-6/7}(E+b\mathcal S).
\]
Apply Cauchy--Schwarz to the sum and difference of the square roots of the densities, using $c^2=\psi$ and \eqref{eq:newlevel-h}. This gives
\[
 \sum_{l=1}^K|(R_l-S_l)[c(\theta)]|
 \le C_1\sqrt{nB(E+b\mathcal S)}
 \sum_{l=1}^K t_l^{(15/16-6/7)/2}
 \le \mathcal S/4+O(E/b).
\]
Here $C_1$ is absolute. The exponent is $9/224$, so the geometric sum is bounded. Use $nb^2B\le E$ and Young's inequality for the last step.

\paragraph{The two tails.}
Take $z=\theta_+$ or $\theta_-$, and let $V,V'$ be $R_l,S_l$ in either order. For $0<h\le1/16$ and $b\le u\le1$, use
\[
 d=\left\lceil8(l+1)h^{-2}u^{-2}\log(\mathrm e u/s)\right\rceil .
\]
Estimate $z$ by substituting the empirical average on the latent tuple $U$ for $p^\top C$. The probability of error exceeding $hu$ is at most $2e^{-8(l+1)}(s/u)^8$ under either law, by Hoeffding's inequality. Compare the event that the estimate exceeds $(1-h)u$ on $(U,O)$, using
$f\le(1+h)f'+(1+1/h)(\sqrt f-\sqrt{f'})^2$ and \eqref{eq:newlevel-u}. We obtain
\[
 V[\mathbf1_{\{z>u\}}]\le(1+h)V'[\mathbf1_{\{z>(1-2h)u\}}]
 +O\!\left(ndGq_l/h+Ne^{-8(l+1)}(s/u)^8\right).
\]
The auxiliary tuple may vary with $u$. Only tail masses under the fixed laws $V,V'$ and explicit error terms remain, so we need no jointly measurable choice of tuples. Integrating from $b$ to $1$ gives
\begin{equation}\label{eq:renew-largetail}
 \begin{aligned}
 V[(z-b)_+]&\le\frac{1+h}{1-2h}\,V'[(z-(1-2h)b)_+]\\
 &\quad+O\!\left(\big((l+1)q_lh^{-3}+e^{-8(l+1)}\big)E/b\right).
 \end{aligned}
\end{equation}
Indeed the integrals of $u^{-2}\log(\mathrm e u/s)$ and $(s/u)^8$ are respectively $O(J/b)$ and $O(s^2/b)$. The first term on the right of \eqref{eq:renew-largetail} is at most
\[
 V'[(z-b)_+]+5hV'[(z-b/2)_+].
\]
Before taking expectations, compare the two piecewise linear functions of the payoff pointwise. Since $h\le1/16$, the claim follows by comparing their values at $(1-2h)b$ and $b$ and their slopes on the last interval.

For a uniform bound on the second expectation, compare $V'$ directly with $R_0$ on $(U,O)$. The squared distance summed over steps is $O(ndG)$ by comparison with $\mu_U\otimes M$ as in \eqref{eq:newlevel-u}. Repeat the preceding integration from $b/2$ with $h=1/16$, replacing $l+1$ and $q_l$ by one throughout. Since $Y\to\infty$, this gives
\[
 V'[(z-b/2)_+]\lesssim\mathcal S+E/b .
\]
Now set $h=h_0t_l^{1/16}$. Both $\sum_l h=O(h_0)$ and
$\sum_l (l+1)q_lh^{-3}=O(h_0^{-3})$ are bounded independently of $K$. Taking $h_0$ sufficiently small, using both orders and summing over the two signs yields
\[
 \sum_{z\in\{\theta_+,\theta_-\}}\sum_{l=1}^K
 |(R_l-S_l)[(z-b)_+]|\le\mathcal S/4+O(E/b).
\]

\paragraph{Finishing the test.}
Expand $R_K[\theta]$ as
\[
 R_0[\theta]+\sum_{l=1}^K(S_l-R_{l-1})[\theta]
             +\sum_{l=1}^K(R_l-S_l)[\theta].
\]
The negative term $-\mathcal S$ absorbs the charges from the clipped part and both tails. The estimates on movement of the means therefore give
$M[v-x^\top C]\lesssim n\sqrt T+E/b$.
Use the same argument on the low side. The ordinary single-entry comparison of Section~\ref{sec:plateau}, the active-step bound and \eqref{eq:renew-scale} yield
\[
 (g-2n^{-2})T/2\lesssim
 \sqrt T+X/s+Ts/Y+(\sqrt{NB}+B)/n .
\]
Since $B=O(L)=o(n)$ the last term is $O(\sqrt T+1)$. Divide by $gT$ and use
$gT\ge A_0X/s$, $g^2T>A_0X/6$, $X\gtrsim1$ and $s/g<6$.
This is impossible for sufficiently large fixed $A_0$ and then sufficiently large $n$, as $Y\to\infty$.
Thus for every prior there is a policy with Bayes error at most $\rho/2$, including the trivial single-class case.
On the finite grid, sample all node actions in advance. This gives a mixture of deterministic bounded trees.
Finite minimax now gives one mixture per threshold pair, independent of the prior, with error at most $\rho/2$ on every promised input. Approximate its probabilities in total variation within $\rho/2$ by dyadic ones.

For clarity, round each payoff down with mesh at most $s/8$ and localize the rounded value as in Section~\ref{sec:maximum-confidence}.
With $m$ remaining trisections use fresh tapes and $\rho_j=\delta 2^{j-m-2}$ at step $j$.
Conditionally on any previous history retaining the rounded value, the probability of losing it is at most $\rho_j$, since either answer is admissible between the trisection points. The sum is less than $\delta$.
If the rounded value is retained throughout, the final midpoint has error at most $s/4+s/8<s/2$ for the original value.
Rounding the witnesses affects only the testing gap.
Since $g_j>(s/6)(3/2)^{m-j}$, the pathwise test charges sum to $O(nX/s^2)$. The initial localization has this bound in expectation.
This contradicts the assumed sequence and proves Theorem~\ref{thm:matching-general}. The construction permits different trees for different $(n,s,\delta)$ and gives no bound on the time needed to find them.
\hfill$\square$

\Needspace{12\baselineskip}
\subsection{The value of a second sample of features}\label{sec:mask-tool}

Why randomize the sampling rate in \eqref{eq:condbridge-mask}? A single additional feature may reveal a label that was completely hidden. This happens, for example, when the set of features observed first crosses a threshold in size. More generally, the threshold can be any family of sets closed under taking supersets. Maximizing the probability of crossing such a threshold gives the exact fraction of the total information that a second sample can contribute.

\paragraph{A sharp coefficient for nested masks.}
Let $V$ be a finite label and $X=(X_1,\ldots,X_m)$ a vector of finite features with arbitrary dependence, where $m\ge1$. Draw two random sets $S\subseteq T\subseteq[m]$ with $(S,T)$ independent of $(V,X)$. Write $D=(S,X_S)$ and $D'=(D,T,X_T)$. For each nonempty upward-closed family $\mathcal U\subseteq 2^{[m]}$ excluding $\varnothing$, put
\[
 a_{\mathcal U}=\Pr(S\notin\mathcal U,\ T\in\mathcal U),\qquad
 b_{\mathcal U}=\Pr(T\in\mathcal U),\qquad
 c=\max_{\mathcal U} a_{\mathcal U}.
\]
Then
\[
 I(V;D'\mid D)\le c\,I(V;X).
\]
For every distribution of the masks this coefficient is optimal over finite feature alphabets. A single fair bit as the label suffices to attain it.

Indeed, for any nondecreasing set function $f$ with $f(\varnothing)=0$, its level sets $\mathcal U_z=\{A:f(A)\ge z\}$ for $0<z\le f([m])$ give
\[
 \E[f(T)-f(S)]=\int_0^{f([m])} a_{\mathcal U_z}\,dz,\qquad
 \E f(T)=\int_0^{f([m])} b_{\mathcal U_z}\,dz .
\]
Take $f(A)=I(V;X_A)$. Independence gives $I(V;D)=\E f(S)$ and $I(V;D')=\E f(T)$. We may record additional sampling randomness at either stage, provided all the sampling randomness is jointly independent of the label and features.

For equality use the classical construction for monotone formulas~\cite{BL}. For each minimal member $B$ of a maximizing family draw a uniform string of $|B|$ bits of parity $V$. Given $V$, these strings are independent across $B$. Feature $i$ contains the corresponding bit of every string with $i\in B$. A set in the family recovers $V$. Any other set sees a strict subset of each string, so the joint law of all its bits is independent of $V$. Thus $f(A)=H(V)\mathbf1_{\{A\in\mathcal U\}}$. The feature alphabets can be large. Chen and Waggoner~\cite[Theorem~4.1.2]{CW} realize arbitrary nondecreasing set functions by varying the decision problem. Below, a fixed squared loss suffices for sharpness.

\paragraph{When the size alone suffices.}
Write $K=|S|$ and $L=|T|$. If each set separately is uniform conditional on its size, then
\[
 c=\max_{1\le j\le m}\Pr(K<j\le L).
\]
Take prefixes of a uniform permutation. For an upward-closed family, the fraction of $j$-sets that belong to it is nondecreasing in $j$. Its increments from size zero to size $m$ sum to one. Since $a_{\mathcal U}=\Pr(T\in\mathcal U)-\Pr(S\in\mathcal U)$, these increments express $a_{\mathcal U}$ as a convex combination of the displayed probabilities. Size thresholds attain each term. Only the two marginal symmetries are needed.

\paragraph{Why the rate matters.}
For $0<t\le1$, sample a rate uniformly from $[t/2,t]$ and call it $\lambda$. Given $\lambda$, retain coordinates independently with probability $\lambda$ to form $S$. Add an independent Bernoulli mask of rate $\gamma\in[0,1]$ to obtain $T$. Then
\[
 c\le \min\{1,(2/t-1)\gamma\}.
\]
To see this, couple the counts by thresholding the same $m$ fresh independent uniforms on the unit interval at $\lambda$ and $\lambda+(1-\lambda)\gamma$. For the $j$th order statistic $z$, crossing size $j$ means $\lambda<z\le\lambda+(1-\lambda)\gamma$. Indeed, $\lambda\ge t/2$ gives $z-(1-t/2)\gamma\le\lambda<z$. For fixed $z$ this restricts $\lambda$ to an interval of length at most $(1-t/2)\gamma$. For $\gamma<1$ the exact crossing interval is $[t/2,t]\cap[(z-\gamma)/(1-\gamma),z)$. Its length is bounded and continuous in $z$. Choose $j/m\to z_*=t/2+(1-t/2)\gamma$. At $z_*$ the second interval starts at $t/2$, so the intersection has length $\min\{t/2,(1-t/2)\gamma\}$. The order statistic converges in probability to $z_*$, hence the expected length divided by $t/2$ approaches the stated bound. For $\gamma=1$ take $j=m$ and use $\E\lambda^m\to0$.

To recover \eqref{eq:condbridge-mask}, condition on the history, the column index, the heavy sets and the entries on $H_l$. Apply the bound to the remaining coordinates under $R_0$ and average, with zero gain if none remain. The record can include every mask pattern because their joint law is independent of the label and the column at the given history. More precisely, put $B=(j,(H_k)_{k=1}^K,C_{H_l})$ at a fixed history. The conditional mask bound and the chain rule give
\[
 I_{R_0}(V;E_\gamma\mid D_l)
 \le c_* I_{R_0}(V;C\mid B)
 \le c_* I_{R_0}(V;O),\qquad c_*=\min\{1,(2/t-1)\gamma\}.
\]
We average over the light masks given $B$. The bound need not hold pointwise after fixing their realized values.

If instead $\lambda\in(0,1)$ is fixed, for every fixed $0<\gamma\le1$ the coefficient tends to one. Take $j/m$ tending to a point strictly between the cutoffs and use the law of large numbers. For nested uniform sets of fixed sizes $k,k+1$, one added coordinate gives $c=1$. Independence from the data is essential. With constant features, $S=\varnothing$ and $T=\{1+V\}$ for a fair bit and $m\ge2$, the index alone reveals the label.

\paragraph{Application to sequential binary prediction.}
These one-round bounds also control the cumulative benefit of second samples, even when past forecasts guide future experiments.
Predict a fixed bit $V$ with $\Pr(V=1)=p$ under squared loss. At each active history $h$, choose an experiment producing a vector with arbitrary conditional law given $h,V$. First observe $D$, then $D'$. After both forecasts, with probability $\rho\in(0,1]$ an audit reveals all of $X$. Conditional on $h$, the mask pair is independent of $(V,X)$ and the audit coin is independent of all these variables. Experiments and mask laws may depend on past observations, and one may stop after any complete round.

Denote the posterior probabilities just before and after the second sample in round $r$ by $p_r^-,p_r^+$, with zero change after stopping. At each active history define the coefficient of the local mask law by the maximum below. Let $C$ be a common upper bound on these coefficients. The inequality follows from $b_{\mathcal U}\ge a_{\mathcal U}$.
\[
 c_\rho=\max_{\mathcal U}
       \frac{a_{\mathcal U}}{\rho+(1-\rho)b_{\mathcal U}}
 \le \frac{c}{\rho+(1-\rho)c}.
\]
The total expected reduction in optimal squared loss due to the second samples satisfies
\[
 \sum_r\E[(p_r^+-p_r^-)^2]\le C p(1-p).
\]
The same bound holds for the sum of expected squared changes in the conditional classification error $\min\{p_r^\pm,1-p_r^\pm\}$, by its Lipschitz property.

The posterior mean minimizes expected squared loss. By conditional orthogonality the gain from more data is the expected squared change in this mean. At $h$ use $f(A)=\Var(\Pr(V=1\mid h,X_A)\mid h)$. By total variance this is nondecreasing, and the second sample contributes $\E[f(T)-f(S)]$ under the local mask law. The expected drop in posterior variance over the whole round is $\rho f([m])+(1-\rho)\E f(T)$. The two level-set identities bound the former by $c_\rho$ times the latter. Sum over histories and telescope, taking increasing finite horizons if needed. Using conditional mutual information as the set function gives the analogous bound $C H(V)$ on cumulative information from the second samples.

For a fixed mask law and $0<p<1$, no smaller coefficient than $C=c_\rho$ works uniformly over finite horizons. When $p=0$ or $p=1$ the prior already determines the label, and all gains vanish. Repeat the parity experiment for a maximizing family with fresh randomness until the label is recovered or the horizon is reached. In each unresolved round the probability of recovery is $\rho+(1-\rho)b_{\mathcal U}$, and the probability that recovery first occurs at the second sample is $a_{\mathcal U}$. Until recovery the posterior stays at $p$. For a horizon $R$, the total expected reduction due to second samples is therefore
\[
 p(1-p)a_{\mathcal U}\sum_{r=0}^{R-1}
 \big((1-\rho)(1-b_{\mathcal U})\big)^r
 \ \longrightarrow\ p(1-p)c_\rho .
\]
For $p=1/2$ it also gives equality in the limit for squared changes in classification error.

\clearpage
\section{Uniform envelope and matching ranges for scalar value estimation}\label{app:frontier}

Theorem~\ref{thm:matching-general} fixes an exponent before sending $n$ to infinity. Substituting a changing exponent into that theorem would leave both the constants and the first admissible dimension uncontrolled. We give bounds with these quantifiers in the opposite order. For example, they determine the entire confidence curve at $s=1/(\log n\log\log n)$.

\paragraph{Model and notation.}
For each of the two input classes, binary matrices and rational matrices in $[0,1]^{n\times n}$, let $\QV^\delta$ be the infimum of the worst-input expected number of distinct entries read by an adaptive algorithm returning a scalar $\widehat v$ with
\[
 \Pr\{|\widehat v-\val(A)|>s/2\}\le\delta,\qquad
 \val(A)=\max_{x\in\Delta_n}\min_j (x^\top A)_j .
\]
The guarantee is per input. Batches, private randomness and stopping are as in Section~\ref{sec:intro}. The bounds below concern queries alone. The upper bounds use finite trees selected with fair bits. Generating the trees efficiently is a separate problem.

Write $G=\log n$, $U=\log(1+ns^2)$ and $L=\log(1/\delta)$, with $L=\infty$ at zero error. Use the same profile as in Section~\ref{sec:matching-general}. For $\delta>0$ put
\[
 \begin{aligned}
 P_*&=s^2L,& Z&=\min\{G,\sqrt{GP_*}\},&
 H&=\log\frac{\mathrm e G}{\max\{1,Z\}},\\
 \Phi&=\max\{1,Z\sqrt H\},&
 \Phi_-&=\max\{1,\min\{sL,\Phi\}\}.&&
 \end{aligned}
\]
At $\delta=0$ set $\Phi_-=\Phi=G$ directly. At all confidence levels put
\[
 P_0=\frac1{G\log G},\qquad F_s=sG\sqrt{1+\log(1/s^2)},\qquad
 \Phi_+=\max\{\Phi,F_s\}.
\]
\begin{theorem}[Uniform bounds]\label{thm:frontier}
Fix $0<b<1/2$ and $0<s_0<1/2$. There are $c>0$ and $n_0$ depending only on $b,s_0$ and an absolute $D>0$ such that, for either input class, all $n\ge n_0$, $n^{-b}\le s\le s_0$ and $0\le\delta\le1/3$,
\begin{equation}\label{eq:frontier-envelope}
 c\,\frac n{s^2}\Phi_-\ \le\ \QV^\delta\ \le\
 D\,\frac n{s^2}\Phi_+ .
\end{equation}
\end{theorem}
\paragraph{Interpretation of the envelope.}
The envelope holds on the entire strip. In the ranges of Theorem~\ref{thm:frontier-match} the upper and lower profiles agree to within constants. Elsewhere the envelope can be loose. For instance, at $s=1/\sqrt G$ and $\delta=1/n$, Theorem~\ref{thm:window} improves its upper bound by a factor of order $\sqrt{\log G}$.
The upper bound can also be combined with \eqref{eq:cv-basic} by taking the smaller budget. The next two subsections prove \eqref{eq:frontier-envelope}.

\subsection{A lower bound with a limit on the block width}\label{sec:frontier-lower}
The first construction gives a lower bound linear in $L$ up to a cutoff. Beyond that cutoff we will vary the block width.

\begin{lemma}\label{lem:frontier-clipped}
For all sufficiently large $n$, suppose that
\[
 0<s\le1/8192,\quad sG^2\ge1,\quad
 1024\log(1/s)\le\lambda\le G(1+\log(1/s)),\quad
 0\le\delta\le\mathrm e^{-\lambda}.
\]
Then every feasible expected budget $Q$ satisfies $Q\ge 2^{-29}n\lambda/s$.
\end{lemma}

\begin{proof}
We construct binary games. Here the number of changed blocks is small enough to find many balanced rows avoiding all of them. Put
\[
 m=2\left\lfloor\frac1{256s}\right\rfloor,\qquad
 d=\lfloor\log m\rfloor,\qquad
 h=\left\lfloor\frac{\lambda}{512d}\right\rfloor,\qquad M=hm,\quad N=Md .
\]
Here $m$ is even, $m\ge16$, $1/256\le ms\le1/128$, $2^d\le m$ and $\log m\le2d$. Further, $d\le\log(1/s)$ and $1+\log(1/s)\le11d$ since $1/s\le256m$. Thus $\lambda/1024\le hd\le\lambda/512$ and $h\le11G/512<G/32$. In particular $m\le G^2$, $M=O(G^3)$ and $N=o(n)$ uniformly.

\paragraph{Covering the unread columns.}
Use a list of $m^2$ partitions (repetitions allowed) of the $N$ columns into $M$ blocks of size $d$. Mark any set of at most $N/32$ columns. We need a partition in which at least $h$ entire blocks have no marks. Arrange the columns in $M/2$ groups of $2d$ positions and use the same split in every group. At least $M/4$ groups contain $u\le d/4$ marked columns each. A uniform $d$-subset of the $2d$ positions avoids the marks of such a group with probability
\[
 \prod_{j=0}^{u-1}\frac{d-j}{2d-j}\ge4^{-u}\ge m^{-1/2}.
\]
By averaging, some split misses at least $M/(4\sqrt m)\ge h$ blocks. There are at most $2^{2d}\le m^2$ choices. This is the construction in {\small\ttfamily KXMiss.\allowbreak{}exists\_\allowbreak{}perms} and Section~\ref{sec:mid-newlow}.

\paragraph{Balanced rows avoiding a given set.}
Choose $r=\lfloor n/(8m^2)\rfloor$ independent uniform subsets $A$ of $[M]$ of size $M/2$. For any $h$-subset $S$ of $[M]$ and $j\notin S$,
\[
 \alpha=\Pr\{A\cap S=\varnothing\}
 =\prod_{i=0}^{h-1}\frac{M/2-i}{M-i}\ge4^{-h}\ge n^{-1/16},
 \qquad
 \Pr\{j\in A\mid A\cap S=\varnothing\}
 =\frac12+\frac1{2(m-1)} .
\]
The variable $X=\ind_{\{A\cap S=\varnothing\}}(\ind_{\{j\in A\}}-1/2-1/(4m))$ lies in $[-1,1]$ and has mean at least $\alpha/(4m)$. By Hoeffding's inequality the probability that its empirical mean is nonpositive is at most $\exp(-r\alpha^2/(32m^2))$. The exponent in magnitude is $\Omega(n^{7/8}/m^4)$, which dominates $\log(M2^M)$. A union bound over $S,j$ gives one list that works simultaneously. For each $S$ there is at least one indicator row avoiding $S$, and the uniform mixture of rows avoiding $S$ pays at least $1/2+1/(4m)$ at every position outside $S$.

\paragraph{Changing two rows.}
For each partition expand these same $r$ indicator rows by repeating each coordinate across its block. The public rows occupy at most $rm^2\le n/8$ slots. Add $\lfloor n/4\rfloor\ge n/8$ pairs of complementary balanced rows on the $N$ columns. Fill the square by copying a public row and an original column as needed. Uniform play on the original columns and equal mixing on any pair certify value $1/2$.

Choose a pair and $h$ blocks $S$ in one partition. Set both rows to one on these blocks, including all copies. Give the pair total mass $t=3/4$, split equally, and the remaining mass to the public mixture avoiding $S$. Columns in $S$ pay $3/4$. All other columns pay at least
\[
 \frac12+\frac1{16m}\ge\frac12+2s .
\]
Thus the success intervals of radius $s/2$ are disjoint.

\paragraph{Counting separately for each pair.}
Fix one pair. On a common tape the probability of an error on the base game or any alternative for this pair is at most $(1+m^2\binom Mh)\delta\le 2\exp(-3\lambda/4)<1/2$. Indeed, $\log(m^2\binom Mh)\le 4d+h(1+2d)\le7hd\le\lambda/4$. Discard also the null set of nontermination on this finite family. Count a query to a copied column under its original index. On the remaining good tapes the base run must inspect more than $N/32$ original indices in this pair. Otherwise some alternative agrees on every answer, batch by batch through the first stop, and forces the same estimate for disjoint success intervals. Each index counted requires a distinct address in this pair. Summing expectations over disjoint pairs on the one base game gives
\[
 Q\ \ge\ \frac n8\cdot\frac12\cdot\frac N{32}
       \ \ge\ 2^{-29}\,\frac{n\lambda}{s}.
\]
Each union bound concerns just one pair. The formal proof {\small\ttfamily XII.\allowbreak{}Estimate.\allowbreak{}clip\_\allowbreak{}lower} obtains this bound using the convex hull construction of Section~\ref{sec:mid-newlow}. The argument above uses only the rows avoiding $S$.
\end{proof}

\paragraph{A geometric lemma for larger sets of blocks.}
When $h$ is large, the chance of avoiding all $h$ blocks can be too small. We use balanced rows whose mixtures can offset small changes in every direction. Let $M\ge16$ be even, $r$ a positive integer and $\ell\ge0$. Suppose
\[
 2M\log(2048M+1)<
 \frac{r}{2^{20}(1+\ell/32+1/2)^2\exp(\ell/32+1/2)} .
\]
There are $2r$ binary rows of length $M$, each with $M/2$ ones, whose convex hull after subtracting $\ind/2$ contains
\[
 \mathcal Z=\{z\in\mathbb R^M:\ \textstyle\sum_i z_i=0,\quad
              \|z\|_\infty\le1/32,\quad \|z\|_2^2\le\ell/1024\}.
\]
These numerical conditions agree with {\small\ttfamily KXHull.\allowbreak{}exists\_\allowbreak{}balanced}. We give a direct proof.

\begin{proof}
Under $P$, choose a uniform perfect matching with partner map $\pi$ on $[M]$. Independently in each pair, select one endpoint by a fair coin. Let $X$ be the indicator row of selected endpoints minus $\ind/2$.

Fix a unit vector $y$ orthogonal to $\ind$. For any $z\in\mathcal Z$ put $u=z+y/8$, so $\sum_i u_i=0$ and $v=\|u\|_\infty\le5/32$. Under $Q$, keep the same matching law and make the choices conditionally independent with endpoint probabilities
\[
 Q(i\text{ selected}\mid\pi)=\tfrac12+b_i,\qquad
 b_i=\frac{M-1}{M}(u_i-u_{\pi(i)}) .
\]
We have $b_{\pi(i)}=-b_i$, $|b_i|\le2v<1/2$ and $\E_Q X_i=u_i$ since $\pi(i)$ is uniform outside $i$. On the joint space of matching and choices, the likelihood ratio $D=Q/P$ satisfies
\[
 \E_P[D^2\mid\pi]=\prod_{i<\pi(i)}(1+4b_i^2)
 \le \exp(8\|u\|_2^2)\le\exp(\ell/64+1/4).
\]
Indeed, the sum of squared differences over the pairs is at most $2\|u\|_2^2$.

Given $\pi$, the variance of $y^\top X$ under $Q$ is at most $\sum_{i<\pi(i)}(y_i-y_{\pi(i)})^2/4\le1/2$. The conditional mean is $(1-1/M)(y^\top u-\sum_i y_i u_{\pi(i)})$. For $i\ne j$, separating the case that they are paired gives
\[
 \E_Q[u_{\pi(i)}u_{\pi(j)}]=
 \frac{u_i u_j}{M-1}+
 \frac{(u_i+u_j)^2-\sum_{k\notin\{i,j\}}u_k^2}{(M-1)(M-3)} .
\]
Its absolute value is at most $3v^2/(M-1)$ since $M\ge16$. As $\sum_{i\ne j}|y_i y_j|\le M-1$, the second moment of $\sum_i y_i u_{\pi(i)}$ is at most $4v^2$. Thus $\Var_Q(y^\top X)\le1/2+4v^2\le1$.

Let $W=y^\top(X-z)-1/16$. We have $\E_Q W=1/16$. Cauchy--Schwarz gives
\[
 (1/16)^2\le(\E_Q W^2)Q(W\ge0)\le(1+1/256)Q(W\ge0).
\]
Applying it again to $D\ind_{\{W\ge0\}}$ yields
\[
 P(W\ge0)\ge Q(W\ge0)^2/\E_P D^2
 \ge p,\qquad p=257^{-2}\exp(-\ell/64-1/4).
\]

Take a $1/(32M)$-net of the unit sphere in $\ind^\perp$ with at most $(1+64M)^M$ points, by packing disjoint balls of half that radius around a maximal separated set. For each net point $y$ choose $z$ maximizing $y^\top z$ over $\mathcal Z$. Among $r$ independent draws from $P$, the probability that some net direction lacks a row with $W\ge0$ is at most $(1+64M)^M\exp(-rp)<1$ by the assumed inequality. Fix a successful list. Since $\|X-z\|_2\le\sqrt M$ for every $z\in\mathcal Z$, moving to a direction within $1/(32M)$ loses at most $1/(32\sqrt M)$ of the $1/16$ margin. Every unit direction in $\ind^\perp$ therefore has a row dominating all of $\mathcal Z$ in that direction. Separation proves the inclusion. Add the complementary rows to reach $2r$.
\end{proof}

\paragraph{Covering the remaining lower-bound cases.}
In the range of Theorem~\ref{thm:frontier}, $ns^2\ge n^{1-2b}\to\infty$, so Theorem~\ref{thm:main} already gives $\Omega(n/s^2)$. Also $\Phi\le G$ for $G\ge4$ since $1+\log x\le x$ for $x\ge1$ gives $H\le G/\max\{1,Z\}$.

For $s\ge2^{-16}$ it suffices to prove $\Omega_{s_0}(n\min\{G,L\})$ when $L\ge8$, including $L=\infty$. Take $w=\lfloor\min\{G,L\}/4\rfloor$, $\gamma=(1/2-s_0)/2$ and $k=\lfloor\gamma w\rfloor$. On $w$ columns include as public rows the indicators of all $k$-subsets. They use at most $2^w\le n/2$ rows. Set the remaining rows to zero and duplicate the first column to reach $n$ columns. Uniform play on the original columns bounds the value by $\gamma$. Change one zero row to the complement of a public row, including the copies. Mixing these two rows equally gives value at least $1/2$, a gain greater than $s$.

For a fixed zero row outside the public list, the probability of any error on the base game or any of its changes is at most $(1+2^w)\delta<1/2$. On good tapes the base run must read more than $k$ original column indices in that row. Otherwise a $k$-subset containing them gives an undetectable change. As in Lemma~\ref{lem:frontier-clipped}, sum over these rows to get the bound, using $k+1\ge\gamma w$ and $w\ge\min\{G,L\}/8$.

\paragraph{The wider range.}
For $s\le2^{-16}$ write $\bar P=\min\{P_*,G\}$, with $\bar P=G$ at zero error. We show $\Omega_b((n/s^2)\Phi)$ whenever
\begin{equation}\label{eq:frontier-room}
 \bar P\ge P_0\quad\Longrightarrow\quad
 26542080\,G(17+\log(G/\bar P))s^2\le\bar P .
\end{equation}
For $\bar P<P_0$ the implication is vacuous and $\Phi\le2$ by $H\le2\log G$. Otherwise put
\[
 a=\log(1/s)/G,\quad \bar L=\bar P/s^2,\quad
 R=G/\bar P,\quad Y_R=\sqrt{R(1+\log R)},\quad
 \kappa_a=(1-2a)/10^8 .
\]
Here $0<a\le b$, so $\kappa_a\ge\kappa_b>0$. We have $\delta\le\exp(-\bar L)$ even at zero failure. Set
\[
 m=2\lceil8Y_R\rceil,\qquad d=\lfloor\log m\rfloor,\qquad
 h=\lfloor\kappa_a\bar L/d\rfloor,\qquad \ell=(1-2a)G .
\]
Since $\sqrt R\le Y_R\le R\le G^3$, we have $16Y_R\le m\le18Y_R$, $1+\log R\le5d$ and $d\le17+\log R$. Thus $m^2\bar P\le1620Gd$. As $26542080=1620\cdot128^2$, \eqref{eq:frontier-room} yields $ms\le1/128$ and $\bar L\ge26542080Gd$. Uniformly for large $n$,
\[
 \kappa_b\bar L/2\le hd\le\kappa_a\bar L,\qquad
 16m^2s^2h\le25920\kappa_aG\le\ell/1024 .
\]
The rounding bound follows since $\kappa_a\bar L/d\ge26542080\kappa_b G\to\infty$. As before put $M=hm$, $N=Md$ and $r=\lfloor n/(8m^2)\rfloor$.

For uniformity, $M\le N\le20n^{2a}G^4=o(n)$ and $r\ge n/(6400G^6)$. In the hull condition above, the ratio of the left side to the right side is
\[
 O\!\left(G^{13}n^{2a+(1-2a)/32-1}\right)=o(1),
\]
since the exponent increases up to its strictly negative value at $b$. Use the partitions and candidate pairs of Lemma~\ref{lem:frontier-clipped}. For each partition expand the $2r$ rows supplied by the geometric lemma across its blocks. This costs at most $2rm^2\le n/4$ rows. The base value remains $1/2$.

When both rows of a pair change to one on a set $S$ of $h$ blocks, use the compensation from Section~\ref{sec:mid-newlow}. Set
\[
 t=4ms\le1/32,\qquad
 z=\frac{t}{2(1-t)}\left(\frac{\ind}{m}-\ind_S\right).
\]
Here $\sum_j z_j=0$, $\|z\|_\infty\le t$ and $\|z\|_2^2\le t^2h\le\ell/1024$. Give the pair total mass $t$, split equally, and the public mixture realizing $\ind/2+z$ the remaining mass. Every column pays $1/2+t/(2m)=1/2+2s$. Since $7hd\le\bar L/4$, the same per-pair union bound and query count give $\Omega(nN)$. Finally,
\[
 N\ge(\kappa_b/2)\bar L Y_R,\qquad
 \bar L Y_R=s^{-2}\sqrt{G\bar P\log(\mathrm eG/\bar P)}\ge\Phi/s^2 .
\]
The last comparison is equality at $\bar P=G$. Otherwise $\max\{1,Z\}\ge\bar P$ and $G\bar P\log(\mathrm eG/\bar P)\ge1$ by monotonicity in $\bar P$ on $[P_0,G]$. This proves the lower bound throughout \eqref{eq:frontier-room}.

\paragraph{When the blocks are too wide.}
If \eqref{eq:frontier-room} fails, then for large $G$,
\[
 \delta>0,\qquad sG^2\ge1,\qquad
 L\le10^9G(1+\log(1/s)).
\]
Indeed $\bar P=G$ satisfies the condition since $s\le2^{-16}$. If $sG^2\le1$, the left side of the numerical inequality is $O(G^{-3}\log G)=o(P_0)$ for $\bar P\ge P_0$. Finally, for $L\ge G$ and $\bar P=P_*<G$ one has $G/\bar P\le1/s^2$. Substitute this into the failed inequality and cancel $s^2$ to obtain the asserted bound on $L$. These are the cases of {\small\ttfamily XII.\allowbreak{}Estimate.\allowbreak{}Clip.\allowbreak{}fit\_\allowbreak{}or\_\allowbreak{}clip}.

If $L\le1024\cdot10^9\log(1/s)$, then $sL$ is bounded by an absolute constant. Otherwise apply Lemma~\ref{lem:frontier-clipped} with $\lambda=L/10^9$ to get $\Omega(nL/s)$. Taking the larger of this and the base bound proves the lower half of \eqref{eq:frontier-envelope}. The corresponding formal lower bound is {\small\ttfamily XII.\allowbreak{}Estimate.\allowbreak{}clip\_\allowbreak{}global}.

\subsection{A uniform comparison argument for the upper bound}\label{sec:frontier-upper}
In Section~\ref{sec:matching-general} the cutoff $sY$ tends to zero. Here it can exceed one. We cap the cutoff at one and replace the histogram in each strategy description by a single bin. The latter change keeps the entropy bound uniform even at the largest cutoff.

\begin{lemma}[Central range]\label{lem:frontier-central}
For all sufficiently large $n$, suppose
\[
 0<s\le1,\quad ns^2\ge2G,\quad
 \delta>0,\quad L\ge2G,\quad P_0\le P_*\le G .
\]
There is a finite fair-bit estimator with error at most $s/2$ except with probability at most $\delta$ and expected cost at most $C(n/s^2)\Phi$ on each input. The absolute constant $C$ is given at the end of the proof.
\end{lemma}

\paragraph{Parameters.}
Under the hypotheses of Lemma~\ref{lem:frontier-central}, put $P=P_*$ and
\[
 X=\sqrt{GP\log(\mathrm e G/P)},\qquad Y=X/P,\qquad
 \beta=\min\{1,sY\}.
\]
We will use
\begin{equation}\label{eq:frontier-scales}
 \Phi\le X\le 2\Phi,\quad X\le G,\quad
 1\le Y\le G^3,\quad G(1+\log Y)\le XY,\quad G\le X/s .
\end{equation}
Indeed, $Z^2=GP$. If $Z\ge1$, then $H=1+\frac12\log(G/P)$. Otherwise $H=1+\log G$ and $P_0\le P<1/G$ gives $H\le\log(\mathrm e G/P)\le4H$ and $Z^2H\ge1$. These comparisons give the first pair of inequalities. Since $1+\log(G/P)\le G/P$, we have $X\le G$, $1\le Y\le G/P\le G^3$ and $XY=G\log(\mathrm e G/P)\ge G(1+\log Y)$. Finally $(X/s)^2=GL\log(\mathrm e G/P)\ge G^2$. We take $n$ large enough that
\[
 G\ge256,\quad 4G^2\le n,\quad sn^2\ge24,\quad
 n\beta^2\ge106,\quad 2(1+\log Y)\le G^{1/4}.
\]
This choice is uniform by $\beta\ge s$, $ns^2\ge2G$ and $\log G=o(G^{1/4})$.

\paragraph{Grid and localization.}
Round the entries down to multiples of $1/\lceil8/s\rceil$ as they are read. Every mixed payoff changes by at most $s/8$, hence so does the value. From now on $A$ denotes a grid matrix. For every such matrix fix optimal row strategies in $A$ and $\ind-A^\top$, of values $\val(A)$ and $1-\val(A)$ by minimax. Round the strategies down to multiples of $n^{-3}$ and assign the unused mass to the first coordinate. Each resulting witness loses at most $n^{-2}$ against every column, since the discarded mass is at most $n/n^3$ and payoffs are in $[0,1]$.

\begin{lemma}[Zero-error localization]\label{lem:frontier-localize}
For $n\ge2$ and $0<w_0\le1$, a finite randomized tree returns an interval in $[0,1]$ of width $w_0$ containing $\val(A)$ with certainty, at expected cost at most $20nG/w_0^2$ on every grid input.
\end{lemma}
\begin{proof}
Start with zero vectors $U,V$. For $t=\lceil4G/w_0^2\rceil$ rounds, draw $i,j$ independently with probabilities proportional to $\exp(w_0U_i)$ and $\exp(-w_0V_j)$ respectively. Read the column and row, adding $A_{\cdot j}$ to $U$ and $A_{i\cdot}$ to $V$. The two empirical strategies give
\[
 \min_j V_j\le t\val(A)\le\max_i U_i .
\]
If the resulting interval after division by $t$ is too wide, read the whole matrix and use its exact value. In either case enlarge the resulting interval to width $w_0$ inside $[0,1]$.

For $\mathcal P=(\sum_i e^{w_0U_i})(\sum_j e^{-w_0V_j})$, conditional independence gives
\[
 \frac{\E[\mathcal P_{\rm next}\mid U,V]}{\mathcal P}
   =\E[e^{w_0 A_{ij}}\mid U,V]\,\E[e^{-w_0 A_{ij}}\mid U,V]
   \le e^{w_0^2/4}
\]
by Hoeffding's lemma, since the linear terms cancel. A full read requires $\mathcal P>e^{tw_0^2}$. The initial potential is $n^2$, so this happens with probability at most $n^2e^{-3tw_0^2/4}\le1/n$. The expected cost is at most $2nt+n\le20nG/w_0^2$.
\end{proof}

Take the absolute constant $K\ge1$ in \eqref{eq:jcomparison-constants} below and set $A_0=10000K^2$. For $Y<200K$, localization to width $s/2$ suffices since $G\le XY<200KX$. For the rest of the comparison assume $Y\ge200K$. Localize first to width $W=s\sqrt{G/X}\in[s,1]$ by \eqref{eq:frontier-scales}, at expected cost at most $20nX/s^2$.

\paragraph{One comparison.}
For any $a\in\mathbb R$ and $s/2<w\le W$, set
\[
 g=w/3,\quad v_-=a+g,\quad v_+=a+2g,\quad
 \rho=\delta/(2n),\quad T=\lceil A_0X/(sg)\rceil,\quad N=nT .
\]
The high and low decisions retain $[v_-,a+w]$ and $[a,v_+]$, respectively. Restrict any grid prior to $\val(A)>v_+$ and $\val(A)<v_-$, retaining the original masses. Both decisions are acceptable between the thresholds, including equality. If either restriction has zero mass a constant decision has zero Bayes loss and costs nothing. Otherwise $0<v_-<v_+<1$ because both restrictions have positive mass and all values lie in $[0,1]$. The high and low sides use $A$ and $\ind-A^\top$ with respective targets $v_+-n^{-2}$ and $1-v_--n^{-2}$. Both targets belong to $[0,1]$ since $\min\{v_+,1-v_-\}>g>s/6\ge4/n^2$. Each witness on its side guarantees the corresponding target $v$ against every oriented column.

\paragraph{Actions and stopping.}
At an active history with both compatible masses positive, use trial laws on the compatible inputs on the two sides, with mean witnesses $x,y$. If either mass has vanished, use the two normalized root restrictions to define the actions there. For the high side let $\mu_p$ be the trial law of the witness $p$. The low side uses its own witness law and interchanges $x,y$ in the following rules. Under the original rule all actions are drawn independently of the actual input given the history. On each side take $j\sim y$ independently of the other draws.
\begin{itemize}
\item With probability $1/4$, read entry $i$ of column $j$ with $i\sim(x+\mathrm{Unif}[n])/2$. With probability $\gamma_0=1/(4n)$ read the whole column.
\item For each $1\le l=\ell+1\le K_0=\lceil2\log_2G\rceil$, put $q=2^{-l}$. With probability $\gamma_l=q^{-15/16}/(32n)$ draw the full pattern $\mathcal D=(H_l,U_l)_{l=1}^{K_0}$ and read column $j$ on $H_l\cup U_l$. The heavy sets include row $i$ independently over rows and levels with probability
\[
 \min\{1,(nx_i/2^{l-1}-1)_+\}.
\]
Independently draw $\Lambda$ uniform on $[1/2,1]$ and uniforms $\xi_i$ on $[0,1]$, all mutually independent, and use $U_l=\{i:\xi_i\le 2^{-l}\Lambda\}$ at every level. Both families are nested, since positive inclusion probability in $H_{l+1}$ implies certain inclusion in $H_l$. Integrating out the uniforms gives a finite law on patterns.
\item For each $k\ge0$ with $r_k=2^k\beta\le1$, use a probe of probability $\pi_k=2^k/(32n)$. Draw one fresh witness from $\mu_p$ and then $m_k^{\rm pr}=\lceil64(k+1)/r_k^2\rceil$ independent labels from this witness. Read the corresponding entries of column $j$. If their average, counting multiplicities, is strictly below $v-r_k/2$, read the rest of the column.
\end{itemize}
The record includes the side, type, index choices, full pattern or probe tuple when applicable, and all answers. The fresh probe witness is integrated out. The remaining probability goes to a dummy action. Indeed, if $K_p$ is the number of probes per side, then $2^{K_0}+2^{K_p}\le2G^2+2/\beta\le n$. Thus the partial actions and probes together on both sides use at most $(4\cdot2^{K_0}+2\cdot2^{K_p})/(32n)\le1/8$. This includes the single probe $k=0$ when $\beta=1$.

Charge each address only once within a step, so even a completed probe costs at most $n$. Start with $60000N$ units. Begin a step exactly when fewer than $N$ have run and at least $n$ units remain. The initial charge, before any completion, has original conditional expectation at most $9$. Indeed, the single entries and full reads together contribute $1$. On each side $|H_l|\le2nq$ almost surely and $\E|U_l|\le nq$. Thus partial reads and probes contribute respectively at most
\[
 \frac3{32}\sum_{l\ge1}2^{-l/16}\le3,\qquad
 \frac{65}{32n\beta^2}\sum_{k\ge0}(k+1)2^{-k}\le1,
\]
using $2^{-1/16}\le31/32$ and $n\beta^2\ge106$.

\paragraph{The common law.}
At leaf $z$ let $a_z^\pm$ be the two compatible prior masses and $w_z$ the product of the action probabilities on the path. Put
\[
 \Omega=\sum_z w_z\min\{a_z^+,a_z^-\},\qquad B=\log(1/\Omega).
\]
The all-dummy path gives $\Omega>0$. Normalize the summands to get the common record law. On each side draw the input given $z$ from the corresponding prior restricted to the compatible inputs and normalized. This defines the two tilted laws.

\begin{lemma}[Fitting and information bounds]\label{lem:frontier-fitted}
The trial laws can be chosen to equal the respective conditional tilted input laws at every history of positive common probability. Write $\Sigma$ for summation over active histories weighted by their common probabilities. At each such history and on either side, form the original joint law of the current tilted input and an independent action, with its answer, and the tilted joint law of the same variables. Restrict both to type $\tau$ and divide by its original probability $\pi_\tau$, obtaining $P_\tau,Q_\tau$. Only $P_\tau$ is necessarily normalized. In this action notation $0$ denotes a full read on the chosen side and $l\ge1$ the corresponding partial read.

Draw a finite latent pair $(V,W')$ once given the input, independently of the record conditional on that input. Let $i_\tau(V\mid W')$ be the divergence of the tilted law of $V$ given $W'$ after the step from that before it, evaluated at the observed record and $W'$. With $\mathfrak h^2(P,Q)=\sum(\sqrt P-\sqrt Q)^2$ and $H$ denoting initial tilted entropy,
\begin{equation}\label{eq:frontier-chain}
 \sum_\tau\pi_\tau\Sigma\mathfrak h^2(P_\tau,Q_\tau)\le B,\qquad
 \sum_\tau\pi_\tau\Sigma\int i_\tau(V\mid W')\,dQ_\tau\le H(V\mid W').
\end{equation}
The second integral includes the latent draw.
\end{lemma}
\begin{proof}
Work backwards with the stopping rule already imposed. Where both compatible masses are positive, fix the descendant rules and compute the two tilted input laws on this subtree for each trial pair, starting the path products here. The action probabilities are continuous in the trial laws, including the probe tuple probabilities $\E_{\mu_p}\prod_j p_{i_j}$. For a fixed action and input, the answers, charge and stopping decision are fixed. The all-dummy continuation keeps the denominator positive. Brouwer's theorem on the product of the two compatible input simplexes gives a fixed point. Earlier path factors cancel upon conditioning. Histories where either mass vanishes have zero common probability.

On either side, relative to the original experiment conditional on that class, the tilted density on a compatible input and leaf is
\[
 \frac{a_{\rm root}^{\pm}\min\{a_z^+,a_z^-\}}{\Omega a_z^\pm}\le 1/\Omega .
\]
Thus the joint relative entropy is at most $B$. Expose the input first and apply the chain rule. At each history the squared Hellinger distance for the entire step is bounded by the corresponding relative entropy and splits over types with weights $\pi_\tau$. This proves the first bound without normalizing the separate $Q_\tau$. For the second, pad stopped paths with deterministic records. Restoring the type probabilities gives the sum of the conditional mutual informations of $V$ with each successive record given $W'$ and the past. This telescopes to at most $H(V\mid W')$.
\end{proof}

To rule out $\Omega\ge\rho/2$, assume this inequality for the remaining estimates. Then
\begin{equation}\label{eq:frontier-length}
 0\le B\le L+\log(4n)\le2L\le n,\qquad
 sYB\le2X/s,\qquad T\ge\max\{B,G/\beta^2\}.
\end{equation}
Indeed $P=s^2L\le G\le ns^2/2$ and $sYL=X/s$. Since $G\le XY$ and $Y\ge1$, $g\le W\le sY$. Hence $T\ge2X/(s^2Y)=2L\ge G/(sY)^2$, and $T\ge X/s\ge G$. All subsequent comparisons use this same fitted tree.

\paragraph{Three descriptions at each payoff scale.}
Set
\[
 J=\log(\mathrm e\beta/s),\quad u_i=\beta2^{-i},\quad
 m_0=\lceil\log_2(\beta/s)\rceil,\quad d_i=d_0+2i ,
\]
where $d_0$ is the least nonnegative integer with $\beta^2 2^{d_0}\ge98304J$. Then $J\ge1$, $m_0\le3J$, $u_{m_0}\le s$ and $98304J\le u_i^2 2^{d_i}\le196608J$. For $0\le i<m_0$ write $d=d_i$, $m=2^d$. For a witness $p$ let $a_j$ be the mass of the coordinates in $(2^{-j-1},2^{-j}]$, $j\ge0$, and put
\[
 \alpha=\alpha_d(p)=\max_{j\ge0}a_j2^{-|j-d|/2}\in(0,1].
\]
All three descriptions carry a maximizing index $j$ (with fixed tie breaking) and the integer $n^3a_j$. These determine $\alpha$ exactly. The description $W_0$ lists the indices and grid weights in bins $2^j<m$. In $W_1$ the list extends to $2^j<m\alpha^{-1/3}$. The description $W_2$ appends to $W_1$ a tuple of $m$ independent labels from $p$, drawn once at this resolution independently of the record given the input. Lists use increasing index order. Deleting the tuple and filtering the list recover the earlier descriptions, including at bin boundaries. These variables are used only in the proof.

Round $\max\{u_i,\alpha\}$ and $\max\{u_i,\alpha^{7/6}\}$ up to the nearest powers of two, giving the two auxiliary mask rates $q_1,q_2$. Both are determined by $W_0$ and lie in $[u_i,1]$. For each power of two $r$ in that interval let $V_{h,r}$ equal $W_h$ if $q_h=r$ and a null symbol otherwise. On either side, with entropies under the initial tilted law, set
\[
 E_i=H(W_0)+\sum_{h=1}^2\sum_r r^{6/7} H(V_{h,r}).
\]

\begin{lemma}[Entropy across resolutions]\label{lem:frontier-billing}
Each coordinate omitted from $W_0$ or $W_1$ has weight at most $1/m$. The sums of squared omitted weights are at most $4\alpha/m$ and $4\alpha^{7/6}/m$, respectively. Moreover,
\begin{equation}\label{eq:frontier-billing}
 \sum_{i<m_0}u_i^2 E_i\le34000G\,(196608J).
\end{equation}
\end{lemma}
\begin{proof}
Bin $j$ has at most $2^{j+1}a_j$ entries and contributes at most $2^{-j}a_j$ to the squared norm. Use $a_j\le\alpha2^{|j-d|/2}$. For $j=d+t$, $t\ge0$, the squared contribution is at most $(\alpha/m)2^{-t/2}$. Sum from $t=0$ or $t=\lceil\frac13\log_2(1/\alpha)\rceil$ to obtain the two tail bounds. The first list has length at most $2m\alpha\sum_{t\ge1}2^{-t/2}\le5m\alpha$. The additional bins satisfy $0\le t<\frac13\log_2(1/\alpha)$ and contribute at most
\[
 2m\alpha\sum_{0\le t<\frac13\log_2(1/\alpha)}2^{3t/2}
 \le \frac{2m\sqrt\alpha}{1-2^{-3/2}} .
\]
Thus the second list has length at most $12m\sqrt\alpha$.

Only $0\le j\le\lfloor3\log_2 n\rfloor$ can carry mass. The header, including the list length and the null flag, has entropy at most
\[
 \log\!\big(2(n+1)(10G(n^3+1)+1)\big)\le43G .
\]
Conditional on the header, each listed pair costs at most $\log(n(n^3+1))\le5G$ in entropy and each label at most $G$, by counting the possible strings. A null word costs nothing further. Hence the variable parts of the three bounds are at most $61Gm$ times the expectations of $\alpha,\sqrt\alpha,\sqrt\alpha+1$, respectively, with each censored part counted only at its selected rate. The header multiplier is at most $1+2\sum_{j\ge0}2^{-6j/7}\le9$. Since rounding increases a rate by at most a factor two,
\[
 \alpha+q_1^{6/7}\sqrt\alpha+q_2^{6/7}(\sqrt\alpha+1)
 \le 7(\alpha+u_i^{6/7}),
\]
using $\alpha^{6/7}\sqrt\alpha\le\alpha$ and $(\alpha^{7/6})^{6/7}=\alpha$.

The initial marginal of $p$ is unchanged by each latent draw. Before averaging, bound the maximum by a sum and use $\sum_j a_j=1$ to get
$\sum_{d\ge0}\alpha_d(p)\le1+2\sum_{t\ge1}2^{-t/2}=3+2\sqrt2$.
The $d_i$ are distinct. Since $\sum_i u_i^2\le2$ and $\sum_i u_i^{6/7}\le4$, the left side of \eqref{eq:frontier-billing} is at most
\[
 774G+61G\,(196608J)\,7(3+2\sqrt2+4)
 \le34000G\,(196608J).
 \qedhere
\]
\end{proof}

\paragraph{The conditional second moment.}
Fix either side and write $v$ for its target. At each active history let $C=c_j$ be the full column in this orientation. For the full action under $P_0$ and $Q_0$ append an independent pattern $\mathcal D$. For $Q_0$ do this after tilting. Write
\[
 D_0=O=(\mathcal D,j,C),\qquad D_l=(\mathcal D,j,C_{H_l\cup U_l}),
 \qquad M=P_{0,O},\qquad \theta=v-p^\top C .
\]
Let $R_0$ have marginal $M$ on $O$. Where $0<M(O)\le2Q_{0,O}(O)$, condition on $O$ and use the $Q_0$ posterior of $p$. Elsewhere use the current tilted law $\mu_p$. The pattern probabilities cancel in this comparison, so under $R_0$ the pattern $\mathcal D$ remains independent of $(p,j,C)$. Put
\[
 F_l(dp,dO)=R_0(dp\mid D_l)M(dO),\qquad
 \mathcal M_\ell=F_l[\min\{|\theta|,\beta\}^2],\qquad
 \mathcal S=R_0[|\theta|].
\]
Here $l=\ell+1$, $q=2^{-l}$ and $F[f]=\Sigma\int f\,dF$, with $F[A]=F[\ind_A]$ for events. Null conditionals are immaterial. This construction of $F_l$ preserves the joint law of $(p,D_l)$. Given $D_l$, the strategy $p$ is independent of the remaining entries.

\begin{lemma}[Uniform conditional moment]\label{lem:jmoment}
On the fitted tree with positive overlap, for $G\ge256$, $0<s\le\beta\le1$ and $1\le l\le K_0$,
\[
 \mathcal M_\ell\le132Ns^2+10^{12}nGJq^{-6/7}+2560\beta\mathcal S .
\]
\end{lemma}

\begin{proof}
We give the constants in the argument of Lemma~\ref{lem:renew-condbridge}. Its two information estimates apply unchanged. Using $p$, draw latent variables $(V,W)$ once, independently of the transcript given the input. Take a fresh independent Bernoulli mask $A_r$ of rate $r$ with observation $Z_r=(A_r,C_{A_r})$. Then
\[
 \begin{aligned}
 \Sigma I_{R_0}(V;O\mid W)&\le8nH(V\mid W),\\
 I_{R_0}(V;Z_r\mid D_l)&\le\min\{1,2r/q\}\, I_{R_0}(V;O).
 \end{aligned}
\]
Indeed, in the first line, given $W$, use the current tilted conditional law of $V$ as reference in the posterior divergence. This can only increase its mean. The contribution is zero where $R_0$ uses the current law. On the posterior branch the joint weight of $(W,O)$ is at most twice its weight under $Q_0$. Thus \eqref{eq:frontier-chain} gives the factor $2/\gamma_0=8n$ as in \eqref{eq:condbridge-chain}, also with deterministic padding after the hard stop. The second line is \eqref{eq:condbridge-mask} with $t=q$, using just the independent pattern and the uniform density parameter on $[q/2,q]$.

Fix $i<m_0$ and abbreviate $u=u_i$, $m=2^{d_i}$, so $m u^2\ge98304J$. Under both laws use the same kernel given $p$ for the latent tuple in $W_2$. Define
\[
 r_h=\E_{R_0}[p\mid D_l,W_h],\quad t_h=v-r_h^\top C,\quad
 z_0=t_0,\qquad z_h=t_h-t_{h-1}\quad(h=1,2).
\]
Under $F_l$, $\E[p\mid W_2,O]=r_2$. Take the labels in $W_2$ and denote the average of the corresponding $m$ entries by $Z$. Conditional Jensen and Hoeffding's lemma give, at each history,
\[
 \E_{F_l}e^{\lambda(Z-r_2^\top C)}
 \le\E_{F_l}e^{\lambda(Z-p^\top C)}\le e^{\lambda^2/(8m)} .
\]
Each difference exceeds $u/8$ in absolute value with probability at most $2e^{-m u^2/32}$. Since $\sum_h z_h=t_2$ and $\Sigma 1\le N$,
\[
 F_l[|\theta|>u]\le 4Ne^{-8J}+\sum_{h=0}^2 F_l[|z_h|>u/4].
\]

For $h=1,2$ put $a=r_{h-1}-r_h$. On $q_h=r$ the previous description fixes the rate and all recorded coordinates, on which $a$ vanishes. By Lemma~\ref{lem:frontier-billing} the omitted coordinates of $p$ have squared norm at most $4r/m$ and entries in $[0,1/m]$. Both conditional means inherit these bounds there. Thus $\|a\|_2^2\le16r/m$ and $\|a\|_\infty\le1/m$. Use $\widehat z_h=r^{-1}\sum_{k\in A_r}a_k C_k$ to estimate $z_h=a^\top C$. Given the descriptions and $O$, the centered summands have total variance at most $16/m$ and absolute values at most $1/(rm)$. Under either law, Bernstein's inequality and $r\ge u$ give
\[
 \Pr\{|\widehat z_h-z_h|>u/16\}
 \le 2\exp\!\left(-\frac{m u^2}{256(32+u/(24r))}\right)\le 2e^{-8J}.
\]
This use of the floor $u$ works even at $\beta=1$.

The event $q_h=r,\ |\widehat z_h|>3u/16$ is determined by $(V_{h,r},D_l,Z_r)$ since the nonempty description recovers its predecessor. On these variables $F_l$ uses the conditional product given $D_l$, so the squared Hellinger distance to $R_0$ is at most the divergence from $R_0$ to $F_l$, namely $I_{R_0}(V_{h,r};Z_r\mid D_l)$. Outside the sampling error event, $|z_h|>u/4$ implies $|\widehat z_h|>3u/16$, which in turn implies $|z_h|>u/8$. For the event masses under $F_l,R_0$ apply $x\le2y+2(\sqrt x-\sqrt y)^2$ and sum over $r$. Since the sets $\{q_h=r\}$ partition the space, the sampling errors cost at most $(2+2\cdot2)Ne^{-8J}$. The information estimates and $\min\{1,2r/q\}\le2(r/q)^{6/7}$ give
\[
 F_l[|z_h|>u/4]\le 2R_0[|z_h|>u/8]+6Ne^{-8J}
 +32nq^{-6/7}\sum_r r^{6/7}H(V_{h,r}).
\]
For $z_0$ use $(W_0,O)$ directly. Since $D_l$ is a function of $O$, the information cost is $2\Sigma I_{R_0}(W_0;O\mid D_l)\le2\Sigma I_{R_0}(W_0;O)\le16nH(W_0)$, with no sampling error.

Finally put $r'_h=\E_{R_0}[p\mid W_h,O]$. Draw one more latent label $I\sim p$ independently of the descriptions and transcript given the input. Its conditional laws given $(W_h,D_l)$ and $(W_h,O)$ are $r_h,r'_h$. By Pinsker's inequality in the weaker form $\|P-Q\|_1^2\le4\KL(P\|Q)$,
\[
 R_0[\|r'_h-r_h\|_1^2]\le4\Sigma I_{R_0}(I;O\mid W_h,D_l)
 \le32nH(I\mid W_h)\le32nG.
\]
Write $t'_h=v-(r'_h)^\top C=\E_{R_0}[\theta\mid W_h,O]$ and $b_h=\|r'_h-r_h\|_1$. Since $|t_h|\le|t'_h|+b_h$, expanding $(u-16b_h)^2\ge0$ gives
\[
 u^2\ind_{\{|t_h|>u/16\}}\le32u|t'_h|+256b_h^2.
\]
For $h=1,2$, $|z_h|>u/8$ implies $|t_{h-1}|>u/16$ or $|t_h|>u/16$. Including $z_0$ gives multiplicities $2,2,1$ for the three bounds. Since $R_0[|t'_h|]\le\mathcal S$, combining all bounds yields
\[
 u^2F_l[|\theta|>u]\le16Ne^{-8J}u^2+32nq^{-6/7}u^2E_i
       +81920nG+320u\mathcal S .
\]
Pointwise,
\[
 \min\{|\theta|,\beta\}^2\le4s^2+
 4\sum_{i<m_0}u_i^2\ind_{\{|\theta|>u_i\}},
\]
since $u_{m_0}\le s$ and successive thresholds halve. Use $\sum_i u_i^2\le2\beta^2$, $\beta^2e^{-8J}\le s^2$, $\sum_i u_i\le2\beta$ and $m_0\le3J$. Lemma~\ref{lem:frontier-billing} and $q^{-6/7}\ge1$ bound the coefficient of $nGJq^{-6/7}$ by $128\cdot34000\cdot196608+12\cdot81920<10^{12}$, as claimed.
\end{proof}

\paragraph{Number of active steps.}
Put $c_*=10^{13}$ and $E=n(Ts/Y+3X/s)$. Write $A_{\rm act}$ for the number of steps executed and $C_{\rm run}$ for their total charge. Expectations use the common record law.

\begin{lemma}[Triggers and initial shortfall]\label{lem:frontier-active}
If $\Omega\ge\rho/2$, then on each side the expected number of triggers is at most $T/8+2B+13520G/\beta^2$ and
\[
 R_0[\theta_+]\le368n\beta B+1730560nG/\beta\le c_*E .
\]
For the whole tree, $\E C_{\rm run}\le27067N$ and $N/2\le\E A_{\rm act}\le N$.
\end{lemma}

\begin{proof}
We track the constants in the probe argument of Section~\ref{sec:matching-general}. Fix one side. On $\mathcal B=\{M>2Q_{0,O}\}$ the law $R_0$ uses the current witness marginal independently of the column. Elsewhere $R_0$ gives $\theta\le0$ almost surely, since every compatible witness guarantees $v$. On $\mathcal B$ we have $M\le12(\sqrt M-\sqrt{Q_{0,O}})^2$. Contracting the full-action distance in \eqref{eq:frontier-chain} gives
\[
 \omega_{\mathcal B}:=\Sigma M(\mathcal B)
 \le12\Sigma\mathfrak h^2(M,Q_{0,O})\le48nB .
\]

For probe $k$ divide the original and tilted measures by the original probability $\pi_k$ to obtain $P^k,Q^k$. Set $\Delta^k=\Sigma\mathfrak h^2(P^k,Q^k)$. Given the input, draw a latent tuple $V_k$ of $m_k^{\rm pr}$ independent indices from its witness, independently of the transcript. Write $i_k$ for the divergence of its posterior after the entire probe record from its law just before the step. By \eqref{eq:frontier-chain},
\[
 \sum_k\pi_k\Delta^k\le B,\qquad
 \pi_k\Sigma\int i_k\,dQ^k\le m_k^{\rm pr}G\quad\text{for each }k .
\]
At a fixed history let $w_k(j,C)$ be the probability that a tuple drawn from the current marginal of $V_k$ triggers on the specified column. Under $P^k$ the probe uses a fresh draw from this marginal, independent of $(j,C)$. It counts repeats in the average. Put
\[
 b_k=\frac{2^{-k}}{(k+1)^2},\qquad
 \eta_k=\exp(-32(k+1))\le b_k/4 .
\]
Conditional on the fresh witness having deficit above $r_k$, the probe triggers with probability at least $1-\eta_k$ by Hoeffding's inequality, since $m_k^{\rm pr}r_k^2\ge64(k+1)$. Conversely, after a trigger the column is known and every compatible witness has mean payoff at least $v$ on it. The same inequality bounds the posterior probability that $V_k$ would trigger on this column by $\eta_k$.

For any event $F$ and finite measures $U,V$, summing $U\le2V+2(\sqrt U-\sqrt V)^2$ gives $U(F)\le2V(F)+2\mathfrak h^2(U,V)$. Apply this to the tuple laws before and after a trigger. Squared Hellinger distance is bounded by relative entropy, so $w_k\le2\eta_k+2i_k$. Split the trigger event into $H_k^+$ where $w_k>b_k$ and $H_k^-$ where $w_k\le b_k$. On $H_k^+$ we have $i_k\ge b_k/4$, while $P^k(H_k^-)\le b_k$. Thus, using only $\Sigma 1=\E A_{\rm act}\le N$,
\[
 \Sigma Q^k(H_k^+)\le\frac{4m_k^{\rm pr}G}{\pi_k b_k},
 \qquad \Sigma Q^k(H_k^-)\le2Nb_k+2\Delta^k .
\]
The $(j,C)$ marginal before sampling the probe tuple is that of $M$ under the original law. Hence $P^k(H_k^+)=\int_{\{w_k>b_k\}}w_k\,dM$. The detection probability on $\mathcal B$ and the reverse event comparison give
\[
 \begin{aligned}
 R_0[\ind_{\{\theta>r_k\}}]
 &\le2\Sigma\int_{\mathcal B} w_k\,dM
 \le2b_k \omega_{\mathcal B}+2\Sigma P^k(H_k^+)\\
 &\le2b_k\omega_{\mathcal B}+4\Delta^k+\frac{16m_k^{\rm pr}G}{\pi_k b_k}.
 \end{aligned}
\]

Since $r_k=32n\beta\pi_k\le1$ and $m_k^{\rm pr}\le65(k+1)/r_k^2$,
\[
 \sum_k\pi_k b_k\le\frac1{16n},\qquad
 \sum_k r_k b_k\le2\beta,\qquad
 \sum_k\frac{m_k^{\rm pr}}{b_k}
 \le\frac{65}{\beta^2}\sum_{k\ge0}\frac{(k+1)^3}{2^k}
 =\frac{3380}{\beta^2}.
\]
Here $\sum_{j\ge1}j^{-2}\le2$ and the cubic sum follows by differentiating the geometric series. Restoring the probe probabilities gives the expected trigger count
\[
 \sum_k\pi_k\Sigma Q^k(H_k^+\cup H_k^-)
 \le 2N\sum_k\pi_k b_k+2B+4G\sum_k m_k^{\rm pr}/b_k
 \le T/8+2B+13520G/\beta^2 .
\]
For the shortfall, the dyadic intervals $(r_k,2r_k]$ cover $(\beta,1]$. Thus
\[
 \begin{aligned}
 R_0[\theta_+]
 &\le\beta \omega_{\mathcal B}+\sum_k r_k R_0[\ind_{\{\theta>r_k\}}]\\
 &\le5\beta \omega_{\mathcal B}+128n\beta B+512n\beta G\sum_k m_k^{\rm pr}/b_k .
 \end{aligned}
\]
This gives the stated constants, and $\beta B\le2X/s$ and $G/\beta=\max\{G,G/(sY)\}\le X/s$ give the last inequality.

Both sides count triggers on the same records. Since $B,G/\beta^2\le T$, their total expected count is at most $27046T$. The initial charge lies in $[0,n]$ and has original mean at most $9$ at each node. Apply the pointwise comparison above to this charge using the full step laws on one side, then allow $n$ per trigger on either side. By \eqref{eq:frontier-chain},
\[
 \E C_{\rm run}\le18N+2nB+27046nT\le27067N .
\]
If $A_{\rm act}<N$, fewer than $n$ units remain. Hence $60000N\le60000A_{\rm act}+C_{\rm run}+n$ on every path. Taking expectations and using $n\le N$ gives the lower bound on $\E A_{\rm act}$.
\end{proof}

\paragraph{Combining the two sides.}
Assume $Y\ge200K$ and $\Omega\ge\rho/2$ for a comparison with both classes present. Work first on either side. Put $b=sY$, so $\beta=\min\{1,b\}$, and write $r=2^{-1/16}$. The constants in the comparison are
\begin{equation}\label{eq:jcomparison-constants}
 \begin{gathered}
 L_*=\frac{170c_*}{1-2^{-9/224}},\qquad
 F_*=300000c_*,\qquad h_*=\frac1{40F_*},\\
 C_{\rm t}=\frac{36c_*}{[h_*(1-r)]^3(1-r^{12})^2}
             +\frac{3c_*}{1-\mathrm e^{-8}},\\
 D_*=2c_*+L_*^2+\tfrac12+6C_{\rm t},\qquad
 K=6D_*+5c_* .
 \end{gathered}
\end{equation}
In particular $K$ is absolute and $K\ge1$.

For $1\le l=\ell+1\le K_0$ apply the same correction as at level zero to the actual partial action. Use $\nu_l=Q_l(dp\mid D_l)$ where $0<M_{D_l}\le2Q_{l,D_l}$ and $\nu_l=\mu_p$ elsewhere. Define
\[
 R_l(dp,dO)=\nu_l(dp\mid D_l)M(dO),\qquad
 S_l(dp,dO)=R_{l-1}(dp\mid D_l)M(dO).
\]
Write $\Delta(V,W)=\Sigma\mathfrak h^2(V,W)$ and $\Delta_m=\Delta(P_m,Q_m)$ for the action measures of \eqref{eq:frontier-chain}. Thus $\Delta_m\le B/\gamma_m$, with $\gamma_0^{-1}=4n$ and $\gamma_m^{-1}=32nr^{15m}$ for $m\ge1$.

\begin{lemma}[Clipped comparison]\label{lem:jclip}
For $f=\max\{-b,\min\{b,\theta\}\}$,
\[
 \sum_{l=1}^{K_0}|(R_l-S_l)[f]|
 \le \mathcal S/4+(L_*^2+1/4)E .
\]
\end{lemma}
\begin{proof}
On $(p,D_m)$ the correction costs at most $24\Delta_m$ in squared distance from the original law. Indeed, on a fibre of original and tilted masses $a,a'$, the posterior branch changes the tilted law by $(\sqrt a-\sqrt{a'})^2$ in squared distance. This is at most the original-to-tilted squared distance on that fibre by Cauchy--Schwarz, so the squared triangle bound gives a factor four. The fallback costs at most $2a\le24(\sqrt a-\sqrt{a'})^2$ when $a>2a'$, and zero when $a=0$.

The original actions $l,l-1,0$ have the same joint law of $(p,D_l)$, since each starts from the current input law and the same independent index and pattern draws. Projecting to this pair contracts the distance, and adjoining $O$ by the common kernel $M(dO\mid D_l)$ preserves it. Thus, as in \eqref{eq:newlevel-h},
\[
 \begin{aligned}
 \Delta(R_l,S_l)&\le48(\Delta_l+\Delta_{l-1}),\\
 \Delta(R_l,F_l)+\Delta(S_l,F_l)&\le48(\Delta_l+\Delta_{l-1}+2\Delta_0).
 \end{aligned}
\]
Set $d_*=c_*E/b$. Since $nbB\le 2nX/s\le E$, we have $\Delta_l+\Delta_{l-1}\le64nB r^{15\ell}\le d_* r^{15\ell}$ and $\Delta_0\le d_*$. Also $f^2=\min\{|\theta|,\beta\}^2$ since $|\theta|\le1$. Lemma~\ref{lem:jmoment}, $GJ\le XY$, $bE=Ns^2+3nXY$ and $q^{-6/7}\le2\cdot2^{6\ell/7}$ give
\[
 F_l[f^2]\le c_*b(E+\mathcal S)2^{6\ell/7}.
\]
For $V=R_l,S_l$ we have $V[f^2]\le2F_l[f^2]+2b^2\Delta(V,F_l)$ by applying $(a+a')^2\le2a^2+2(a')^2$ to $\sqrt V=\sqrt{F_l}+(\sqrt V-\sqrt{F_l})$. Hence
\[
 (R_l+S_l)[f^2]\le292c_*b(E+\mathcal S)2^{6\ell/7}.
\]
Factoring the difference of masses into the sum and difference of their square roots gives by Cauchy--Schwarz
\[
 |(R_l-S_l)[f]|\le\sqrt{2\Delta(R_l,S_l)(R_l+S_l)[f^2]}
 \le170c_*\sqrt{E(E+\mathcal S)}\,2^{-9\ell/224},
\]
since $2\cdot48\cdot292\le170^2$. Sum the geometric series and use
$L_*\sqrt{E(E+\mathcal S)}\le L_*^2E+(E+\mathcal S)/4$.
\end{proof}

To make \eqref{eq:newlevel-u} quantitative, take $V=R_m$ or $S_l$. Draw $d$ independent labels $U$ from $p$ conditional on $(p,O)$ and denote the resulting marginal on $(U,O)$ by $V^{(d)}$. Write $\mu_U$ for the current law of this tuple. For $V=R_m$ we have
\begin{equation}\label{eq:jtuple}
 \Sigma\KL(V^{(d)}\Vert\mu_U\otimes M)\le 2dG/\gamma_m .
\end{equation}
Indeed, \eqref{eq:frontier-chain} applied to one latent tuple with initial entropy at most $dG$ bounds the integrated posterior divergence under $Q_m$ by $dG/\gamma_m$. The posterior branch uses at most twice this weight, and the fallback has zero divergence. For $V=S_l$ the same bound holds with $m=l-1$ by conditional Jensen given $D_l$.

\begin{lemma}[Signed tails]\label{lem:jtail}
Put $e_a(z)=(z-a)_+$. For either choice
$(V_l,W_l,z)=(R_l,S_l,\theta)$ or $(S_l,R_l,-\theta)$,
\[
 \sum_{l=1}^{K_0}(V_l-W_l)[e_b(z)]\le(\mathcal S+E)/8+3C_{\rm t}E .
\]
\end{lemma}
\begin{proof}
For $b\ge1$ both tails vanish. Otherwise $s\le b/2$ by $Y\ge200K$. Squared Hellinger distance between probability laws is bounded by relative entropy. Thus \eqref{eq:jtuple} and the squared triangle bound through $\mu_U\otimes M$ give
\[
 \Delta(V^{(d)},W^{(d)})\le c_*ndG\lambda
\]
for $(V,W,\lambda)=(V_l,W_l,r^{15\ell})$ or $(W_l,R_0,1)$, since $4(\gamma_l^{-1}+\gamma_{l-1}^{-1})\le256nr^{15\ell}$ and each inverse probability is at most $32n$.

For $s\le a\le u\le1$, $m\ge1$ and $0<h\le1/16$, take
$d=\lceil8m h^{-2}u^{-2}\log(\mathrm e u/s)\rceil$.
Replace $p^\top C$ in $z$ by the sample average on $U$. Under either law the mass of errors exceeding $hu$ is at most $2N\mathrm e^{-2dh^2u^2}\le2N\mathrm e^{-8m}(s/u)^8$ by Hoeffding's inequality and the mass bound $N$. Compare the event that the estimate exceeds $(1-h)u$ using
$t\le(1+h)t'+(1+1/h)(\sqrt t-\sqrt{t'})^2$
on the projected masses. When the error is at most $hu$, $z>u$ implies that the estimate exceeds $(1-h)u$, which in turn implies $z>(1-2h)u$. Thus
\[
 V[\ind_{\{z>u\}}]\le(1+h)W[\ind_{\{z>(1-2h)u\}}]
 +2c_*ndG\lambda/h+3c_*N\mathrm e^{-8m}(s/u)^8 .
\]
The ceiling is bounded by replacing $8$ by $9$. Integrate from $a$ to $1$ using
$\int_a^1u^{-2}\log(\mathrm e u/s)\,du\le2\log(\mathrm e a/s)/a$
and $\int_a^1(s/u)^8\,du\le s^2/a$. Changing variables in the first tail and extending its upper limit to $1$ yields
\[
 \begin{aligned}
 V[e_a(z)]&\le\frac{1+h}{1-2h}W[e_{(1-2h)a}(z)]\\
 &\quad+36c_*nG\lambda m h^{-3}\frac{\log(\mathrm e a/s)}a
       +3c_*N\mathrm e^{-8m}\frac{s^2}a .
 \end{aligned}
\]
Only the fixed marginals and explicit bounds enter this integral.

First compare $W_l$ with $R_0$ at $a=b/2$, $m=\lambda=1$, $h=1/16$. Since $nGJ/b\le nX/s$ and $Ns^2/b=nTs/Y$,
\[
 W_l[e_{b/2}(z)]\le \tfrac{17}{14}\mathcal S+
 (72\cdot16^3+6)c_*E\le F_*(\mathcal S+E).
\]
Next compare $V_l$ with $W_l$ at $a=b$, $m=\ell+2$, $\lambda=r^{15\ell}$ and $h=h_*(1-r)r^\ell$. Pointwise,
\[
 \frac{1+h}{1-2h}e_{(1-2h)b}(z)\le e_b(z)+5h e_{b/2}(z).
\]
Indeed the left side vanishes up to $(1-2h)b$, is at most $5hb/2$ at $b$, and thereafter has slope at most $1+5h$. The total shift therefore costs at most $5h_*F_*(\mathcal S+E)=(\mathcal S+E)/8$. The two errors sum to at most $3C_{\rm t}E$ by
$\lambda h^{-3}=r^{12\ell}/[h_*(1-r)]^3$,
$\sum_{\ell\ge0}(\ell+2)r^{12\ell}\le2/(1-r^{12})^2$
and $\sum_{\ell\ge0}\mathrm e^{-8\ell}=1/(1-\mathrm e^{-8})$.
\end{proof}

\begin{lemma}[One-sided deficit]\label{lem:jside}
Let $\bar p$ be the current mean witness on the chosen side. Then
\[
 H_{\rm side}:=M[v-\bar p^\top C]\le D_*E+2c_*n\sqrt T.
\]
\end{lemma}
\begin{proof}
At level $K_0$ the law of one label given $O$ under $R_{K_0}$ is the corrected mean. Since $C_i\in[0,1]$, Pinsker's inequality, Cauchy--Schwarz and \eqref{eq:jtuple} with $d=1$ give
\[
 |H_{\rm side}-R_{K_0}[\theta]|\le\sqrt{NG/\gamma_{K_0}}\le c_*n\sqrt T ,
\]
using $2^{K_0}\ge G^2$ and $G\ge1$.

To bound the change from $R_{l-1}$ to $S_l$, let $x'$ be the conditional mean of $p$ given $O$ under $R_{l-1}$. Under $S_l$ this mean is $\E_M[x'\mid D_l]$. Thus
\[
 (S_l-R_{l-1})[\theta]
 =M[(x'-\bar p)^\top(C-\E_M[C\mid D_l])]
 \le M\Big[\sum_{i\notin H_l}|x'_i-\bar p_i|\Big].
\]
Indeed the entries on $H_l$ are visible, and outside $H_l$ we have $\bar p_i\le c/2$ for $c=2^{l+1}/n$ by the inclusion rule. For this fixed $c$ use the convex function
$\phi(t)=t\log(t/c)-t+c$ on $[0,c]$ (by continuity at zero) and $0$ above $c$. On the simplex $\sum_i\phi(x_i)$ lies between $nc-1-\log(nc)$ and $nc$, by Jensen and $\phi\le c$. For $0<x\le c/2$ the remainder $\phi(t)-\phi(x)-\phi'(x)(t-x)$ is at least $(\sqrt t-\sqrt x)^2/2$. Up to $c$ it equals $t\log(t/x)-t+x\ge(\sqrt t-\sqrt x)^2$ by $\log u\le u-1$ at $u=\sqrt{x/t}$ and continuity at zero. Beyond $c$ its slope is $\log(c/x)\ge1/2$, while the derivative of $(\sqrt t-\sqrt x)^2/2$ is $(1-\sqrt{x/t})/2\le1/2$.

Along the tilted tree the actual posterior means form a martingale. Zero coordinates stay zero and the expected linear terms vanish, so all expected tangent remainders sum to at most $1+\log(nc)$ by telescoping. Keep only the level $l-1$ action, whose tilted measure is $\gamma_{l-1}Q_{l-1}$. On the posterior branch $M_{D_{l-1}}\le2Q_{l-1,D_{l-1}}$, and on the fallback $x'=\bar p$. Hence
\[
 M\Big[\sum_{i\notin H_l}(\sqrt{x'_i}-\sqrt{\bar p_i})^2\Big]
 \le 4(1+\log(nc))/\gamma_{l-1}.
\]
The quantities $(\sqrt{x'_i}+\sqrt{\bar p_i})^2$ total at most four per observation. Cauchy--Schwarz therefore bounds the change by
\[
 \sqrt{16N(1+\log(nc))/\gamma_{l-1}}
 \le32n\sqrt T\,(\ell+2)r^\ell ,
\]
since $\gamma_{l-1}^{-1}\le32nr^{15\ell}$ and $1+\log(nc)\le2(\ell+2)^2$. Summing costs at most $c_*n\sqrt T$ because $r\le31/32$ and $\sum_{\ell\ge0}(\ell+2)r^\ell\le2/(1-r)^2$.

Finally expand
\[
 R_{K_0}[\theta]=2R_0[\theta_+]-\mathcal S
 +\sum_{l=1}^{K_0}(S_l-R_{l-1})[\theta]
 +\sum_{l=1}^{K_0}(R_l-S_l)[\theta].
\]
Use $\theta=f+e_b(\theta)-e_b(-\theta)$ with $f$ from Lemma~\ref{lem:jclip}. That lemma and the two directions of Lemma~\ref{lem:jtail} bound the last sum by
$\mathcal S/2+(L_*^2+1/2+6C_{\rm t})E$.
Lemma~\ref{lem:frontier-active} bounds the initial positive term by $2c_*E$. Adding the two mean estimates leaves $-\mathcal S/2$, which we may drop.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:frontier-central}]
Use the grid and the localization of Lemma~\ref{lem:frontier-localize}. In the branch $Y\ge200K$ consider a comparison with both classes present and suppose $\Omega\ge\rho/2$. Apply Lemma~\ref{lem:jside} on both sides of the same fitted tree. Write $a_\pm$ for the current expectations of $x^\top A y$ under the high and low input laws, respectively. The two deficits satisfy
\[
 H_++H_-=(g-2/n^2)\E A_{\rm act}-\Sigma(a_+-a_-),
\]
since the transformed low payoff is $1-x^\top A y$.

For the single-entry action in the high orientation, let $P^\pm$ be the original laws of address and answer given the type. Let $Q$ denote the tilted measure on this record divided by the type probability $1/4$. It is common to both sides because the address and answer are in the shared transcript. By \eqref{eq:frontier-chain} and projection, $\Delta(P^\pm,Q)\le4B$. The score $Z=x_i A_{ij}/[(x_i+1/n)/2]$ lies in $[0,2]$ and has original means $a_\pm$ because the address law is $[(x_i+1/n)/2]y_j$. With $P'=P^\pm$, expand
$Q-P'=2\sqrt{P'}(\sqrt Q-\sqrt{P'})+(\sqrt Q-\sqrt{P'})^2$ pointwise. Cauchy--Schwarz and $P'[Z^2]\le4N$ give
\[
 |(Q-P')[Z]|\le2\sqrt{4N\cdot4B}+8B .
\]
Subtract the two comparisons to obtain
\[
 (g-2/n^2)\E A_{\rm act}\le H_++H_-+16(\sqrt{NB}+B).
\]
Now $g\ge 4/n^2$. Substitute Lemmas~\ref{lem:frontier-active} and~\ref{lem:jside}, divide by $n$, and use $E/n=Ts/Y+3X/s$ and $K=6D_*+5c_*$ to get
\begin{equation}\label{eq:frontier-gap}
 \frac{(g-2/n^2)T}{2}\le K\left(\sqrt T+\frac Xs+
                  \frac{Ts}{Y}+\frac{\sqrt{nTB}+B}{n}\right).
\end{equation}

\paragraph{The contradiction and the cost.}
The left side of \eqref{eq:frontier-gap} is at least $gT/4$ since $g\ge4/n^2$. On the right, $B\le n$ bounds the last term in parentheses by $\sqrt T+1$. Each of $K\sqrt T,KX/s,KTs/Y,K$ is at most $gT/25$ by $g^2T\ge A_0X/6$, $gT\ge A_0X/s$, $X\ge1$ and $Y\ge200K$. Thus the right side is at most $gT/5$, a contradiction. Hence $\Omega<\rho/2$. At each leaf choose the side with larger compatible mass. Its error contribution is $w_z\min\{a_z^+,a_z^-\}$, so the Bayes loss is exactly $\Omega$.

\paragraph{Removing the prior.}
For each threshold pair, play the finite game of grid inputs against deterministic comparison trees of depth at most $N$ and charge at most $60000N$, with loss one for a wrong decision and zero otherwise. There are finitely many possible actions and records, including probe tuples. Fixing the internal draws of any prior-specific test gives a tree in this game. Since every prior admits loss below $\rho/2$, finite minimax gives one mixture with loss at most $\rho$ on every input, at cost at most $60000\cdot 2A_0nX/(sg)$ since $A_0X/(sg)\ge1$.

Each comparison shrinks the width by $2/3$. As $s\ge1/n$ and $n(2/3)^n\to0$, at most $n$ comparisons suffice to reach width $s/2$. Summing backwards from the last gap $g>s/6$ gives $\sum 1/g\le18/s$. With fresh draws, the conditional probability of losing a still-covered value is at most $\rho$ at every step. Hence the grid failure probability is at most $n\rho=\delta/2$, and on success the midpoint error is at most $s/4$. Including localization gives expected cost at most $(20+36\cdot60000 A_0)nX/s^2$. For $Y<200K$, localization alone costs at most $80nG/s^2\le16000K nX/s^2$ with zero grid failure.

\paragraph{Fair bits and the original input.}
In either branch the whole procedure has a finite law $(p_j)_{j=1}^r$ on deterministic trees. Assign $\lfloor2^m p_j\rfloor$ fair strings of length $m$ to tree $j$ and use a zero-query default on the remaining fraction, at most $r2^{-m}<\delta/2$ for large enough $m$. Expected cost cannot increase, and grid failure stays below $\delta$. Round answers as read. The number of distinct addresses is bounded by total reads and $s/4+s/8<s/2$. Since $X\le2\Phi$, both branches fit
\[
 C=4(16000K+20+36\cdot60000 A_0).
\]
\end{proof}

\begin{proof}[Completing the proof of Theorem~\ref{thm:frontier}]
Since $ns^2\ge n^{1-2b}\ge2G$ eventually, the dimension conditions hold uniformly. At $\delta=0$ or $P_*\ge G$ we have $\Phi=G$. Localize to width $s/2$ at expected cost at most $80(n/s^2)G$ by Lemma~\ref{lem:frontier-localize}. For zero failure, send all unused strings to one tree of positive original mass. Make their fraction at most that mass. The new law is supported on the original trees and bounded pointwise by twice the old law, so the expected cost is at most $160(n/s^2)G$.

For $\delta>0$, $L\ge2G$ and $P_*<P_0$, use the central test at $\exp(-P_0/s^2)<\delta$, since $P_0/s^2>L$. At $P_0$ the profile is at most $2$ by $Z^2=1/\log G$ and $H\le2\log G$. Together with Lemma~\ref{lem:frontier-central} this proves the upper bound with $\Phi$ for $L\ge2G$.

If $L<2G$, choose $P'=\max\{P_0,2Gs^2\}\le G$ and $\delta'=\exp(-P'/s^2)\le\delta$. At $P'=P_0$ use the same bound of $2$. Otherwise the profile at $P'$ is at most
\[
 \sqrt{GP'\log(\mathrm e G/P')}
 \le \sqrt2\,sG\sqrt{1+\log(1/s^2)}=\sqrt2 F_s .
\]
Thus $D=2C+160$ suffices. Taking the infimum preserves the lower bound, and each displayed upper budget is feasible.
\end{proof}

\subsection{Two matching ranges and the limit of the envelope}\label{sec:frontier-match}
\begin{theorem}[Matching ranges]\label{thm:frontier-match}
Fix $0<b<1/2$. In each of the following two ranges, for either input class and $0\le\delta\le1/3$,
\[
 \QV^\delta=\Theta\!\left(\frac n{s^2}\Phi\right).
\]
\begin{enumerate}[label=(\roman*)]
\item Fix $k>0$ and require $n^{-b}\le s$ and $sG\log G\le k$.
\item Fix $k\ge1$ and $0<s_0<1/2$. Require $n^{-b}\le s\le s_0$ and either $\delta=0$ or $G(1+\log(1/s^2))\le kL$.
\end{enumerate}
Only the fixed parameters in each part affect its constants and starting dimension.
\end{theorem}

\begin{proof}
In (i), $s\le1/4$ eventually. If $\Phi_-<\Phi$, then $\delta>0$, $sL\le\Phi_-$ and
\[
 \Phi\le\max\{1,\sqrt{2sG\log G}\sqrt{sL}\}
       \le\max\{1,\sqrt{2k}\}\Phi_- ,
\]
using $H\le2\log G$ and $\Phi_-\ge1$. If $\Phi_-=\Phi$ the conclusion is immediate. Also, with $x=sG$, the identity $\log(1/s^2)=4\log G+2\log(1/(sG^2))$ gives
\[
 F_s^2\le 5x^2\log G+2s\le5k^2+2 .
\]
The first inequality uses $\log y\le y$ and $\log G\ge1$. Thus $\Phi_+\le3(1+k)\Phi_-$, proving (i). It includes every fixed $s=n^{-a}$ with $0<a<1/2$ by choosing $a\le b<1/2$.

For (ii) write $R_s=1+\log(1/s^2)$. Since $s^2R_s\le1$, $F_s\le G$. At zero error the claim follows. If $P_*\ge G$ then $\Phi=G\le sL$ and the same conclusion holds. For $P_*<G$ we have $H\ge1$, so
\[
 F_s^2=s^2G^2R_s\le kGP_*\le k\Phi^2 .
\]
When $P_*\le P_0$ the profile is at most $2$. In the remaining case $P_0<P_*<G$ use the middle-range comparison, $\log(\mathrm eG/P_*)=R_s+\log(G/L)$, $G/L\le k$ and $GR_s\le kL$ to get
\[
 \Phi^2\le GP_*\log(\mathrm eG/P_*)\le
 s^2L\,G(R_s+\log k)\le 4k^2(sL)^2 .
\]
The last step uses $G\log k\le kL\log k$ and $1+\log k\le k$. Consequently $\Phi\le2k\Phi_-$ and $\Phi_+\le2k\Phi$. This proves (ii).
\end{proof}

\paragraph{The critical point.}
At $s=G^{-1/2}$ and $\delta=1/n$, Lemma~\ref{lem:frontier-clipped} with $\lambda=G$ gives $\QV^{1/n}\ge2^{-29}nG^{3/2}$ since $512\log G=o(G)$. Lemma~\ref{lem:frontier-central} at $\delta'=n^{-2}$ gives $\QV^{1/n}\le2C nG^{3/2}\sqrt{\log G}$ since $s^2\log(1/\delta')=2$. Both matching conditions fail here. Theorem~\ref{thm:window} removes the extra $\sqrt{\log G}$.

\clearpage
\subsection{Two scales for high-confidence estimation}\label{sec:interpolation-proof}

We isolate the part of Theorem~\ref{thm:interpolation} where the upper envelope can lose a factor. Write $u=s^{-2}$ and $P=s^2L=P_*$.
\begin{lemma}[The range $L\le G\log G$]\label{lem:interpolation-short}
Under the hypotheses of Theorem~\ref{thm:interpolation}, if $L\le G\log G$, then $\QV^\delta\asymp_{C,p_0} nL/s$ on either input class.
\end{lemma}
\begin{proof}
We have
\[
 \frac{G}{C^2}\le u\le\frac{L}{p_0}\le\frac{G\log G}{p_0},
 \qquad p_0\le P\le C^2\log G .
\]
Thus $\log(1/s)=\tfrac12\log G+O_{C,p_0}(\log\log G)$. For all sufficiently large $n$, uniformly in this range,
\[
 s\le 1/8192,\qquad sG^2\ge1,\qquad
 1024\log(1/s)\le L/4\le G(1+\log(1/s)).
\]
Since $\delta=\exp(-L)$, Lemma~\ref{lem:frontier-clipped} at $\lambda=L/4$ gives $\QV^\delta\ge 2^{-31}nL/s$. For the upper bound, $u$ sets the dimension of a single test and $L/u$ sets the repetition count.

\paragraph{Setting the dimension from the margin.}
Fix a candidate and one side of the verification in Section~\ref{sec:window-proof}. Use its finite family of rounded arrays with positive margin $s/16$. In the block construction of Section~\ref{crit:blocks}, take
\[
 k=\lceil u/G\rceil+1,\qquad m=n^k,\qquad N=nm,\qquad
 \varepsilon=\mathrm e^{-u}/4 .
\]
Then $u+2G\le\log N\le u+3G\le(1+3C^2)u$. Hence
\[
 \frac1{16\sqrt{\log N}}\le\frac{s}{16},\qquad
 \frac1{8N}\le\frac{\varepsilon}{128}\quad(n\ge8).
\]
Although $k$ may grow with $n$, the large test uses only Lemma~\ref{lem:core-test} at the fixed normalized margin $1/16$ and error exponent $3$. Its cap $T=A N(\log N)^{3/2}$ and starting dimension are uniform over all finite families, for an absolute $A$.

For clarity, the only size conditions in Section~\ref{crit:blocks} are the two displayed inequalities and the threshold for $N$. For any prior, embed the target at a uniform random block and fill the others with independent draws repaired to be positive. If no positive array exists, always reject. Fix the large tree and its sampled rows by averaging, simulate the other blocks for free and reject at the first read exceeding $128T/m$ in the target. On a positive target the untruncated run agrees with the all-repaired run. In the latter, the target index is independent of all block counts, whose sum is at most $T$. Thus
\[
 \Pr\{+,\text{cut}\}\le1/128,\quad
 \varepsilon\Pr\{+,\text{reject}\}+\Pr\{-,\text{accept}\}
 \le 1/(8N)+\varepsilon/128\le\varepsilon/64 .
\]
Here $+$ and $-$ denote the two promises. Fixing the other draws and index by averaging, then applying finite minimax and dyadic rounding as in Section~\ref{crit:blocks}, gives loss at most $\varepsilon/32$ on each input. Hence false rejection is at most $1/24$, false acceptance at most $\mathrm e^{-u}/4$, and every path costs at most $128T/m=O_C(nu^{3/2})$.

\paragraph{Setting the repetition count from the confidence.}
Take the least odd integer $r\ge\max\{5,2(L+\log 4)/u\}$. On each side use a majority of $r$ independent tests with fresh tapes, conditional on the input and the candidate. A wrong majority contains at least $r/2$ errors. A union bound over subsets gives
\[
 \Pr\{\text{false acceptance}\}\le 2^r(\mathrm e^{-u}/4)^{r/2}
 =\mathrm e^{-ru/2}\le\delta/4,\qquad
 \Pr\{\text{false rejection}\}\le 6^{-r/2}\le1/24 .
\]
Since $L/u\ge p_0$, we have $r=O_{p_0}(L/u)$. Both sides together cost $O_{C,p_0}(nL/s)$.

\paragraph{Returning an estimate.}
Theorem~\ref{thm:main} at tolerance $s/8$ generates a candidate for
$O(nu\log(1+64uG))=O_C(nu^{3/2})$ queries, using $G\le C^2u$. On joint success both sides pass immediately or are positive. If the estimate errs by more than $s/2$, at least one side rejects immediately or is negative. These implications follow from the rounding inequalities in Section~\ref{sec:window-proof}. Each attempt therefore rejects with probability at most $1/3+2/24<1/2$ and accepts a wrong value with probability at most $\delta/4$.

Use independent attempts on the same input, returning the first accepted estimate or zero after $j$ rejections with $2^{-j}<\delta/2$. The expected number of attempts is at most two and total error is at most $2(\delta/4)+2^{-j}\le\delta$. The grid and tapes are finite at each dimension, and rational replies allow only countably many candidates. Each attempt costs $O_{C,p_0}(nL/s)$ since $L/u\ge p_0$, giving the same bound in expectation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:interpolation}]
Since $P\ge p_0$, we eventually have $Z\ge1$ and $\Phi=Z\sqrt{\log(\mathrm eG/Z)}$. For $P<G$,
\[
 \frac{\Phi^2}{(sL)^2}=\frac GL\left(1+\tfrac12\log\frac GP\right).
\]
If $L\le G\log G$, then $P\le C^2\log G<G$. The ratio is at least $1/3$ for large $n$, so Lemma~\ref{lem:interpolation-short} gives the asserted minimum up to constants. For $L=o(G\log G)$ the ratio diverges.

If $L>G\log G$, then $u\le L/p_0$ gives
\[
 G(1+\log u)\le G(1+\log(L/p_0))\le 2L.
\]
Indeed, $(1+\log(L/p_0))/L$ decreases here, so it suffices to check the left endpoint. Theorem~\ref{thm:frontier-match}(ii) with $k=2$ and $s_0=1/4$ gives $\QV^\delta\asymp_b nu\Phi$. When $P<G$, the ratio above is at most $(1+\tfrac12\log(G/p_0))/\log G<1$ eventually. When $P\ge G$, we have $\Phi=G\le P/s=sL$. Thus $\Phi$ realizes the minimum throughout this second range.

On $P=1$, put $L=u$ to obtain $sL=1/s$ and $\Phi=\sqrt{G(1+\tfrac12\log G)}$, proving the specialization.
\end{proof}

The Lean proof combines the full envelope with the $O(nL/s)$ construction before taking the minimum (Section~\ref{sec:checked}). The split here lets one check Lemma~\ref{lem:interpolation-short} without the upper envelope.

\clearpage
\section{Proof of the sparse public-prior bound}\label{sec:critical-lower}
We prove Theorem~\ref{thm:window-lower} on page~\pageref{thm:window-lower}. Throughout this appendix $G=\log n$, $s=G^{-1/2}$, $H_n=nG^{3/2}$ and $v=1/2$. Here $L$ counts blocks. Recall
\[
 \beta=2\sqrt{2/3},\qquad q_*=\frac{4\beta}{3}=\frac{8\sqrt6}{9},
 \qquad a(q)=\frac q{4\beta},\qquad
 R(q)=\frac{q^2}{4(1-a(q))(1+a(q))^2}.
\]
On $0<q\le2\beta$ the function $R$ increases strictly from zero, since both $a/(1+a)$ and $1/(1-a)$ increase with $a$. In particular $R(q_*)=1$.

\paragraph{Which construction proves the theorem?}
The sparse fibers in Section~\ref{lowwin:fibers} give the support bound. Section~\ref{lowwin:count} makes one pair of laws work for every fixed parameter pair. The sparse proof is formalized in Lean (\S\ref{sec:formal-critical}). Section~\ref{lowwin:dense} gives an independent balanced construction with a larger log-support bound $18H_n$. It can be skipped when checking the theorem.

\paragraph{Consequences for estimation.}
Equation~\eqref{lowwin:single} follows from \eqref{lowwin:pair} by bounding the two errors by the mixture error divided by the respective mixing weights. The factors $G$ and $(1-G^{-1})^{-1}$ cost $n^{o(1)}$. If $e_{P_n}(\lambda)\le n^{-d+o(1)}$, then $\Pr_{P_n}\{T>qH_n\}\to1$ whenever $\lambda^2R(q)<d$. Such a positive $q$ exists for all fixed $\lambda,d>0$. When $\lambda=d=1$, take $q\uparrow q_*$ after taking the lower limit in $n$ to get
\[
 \liminf_{n\to\infty}\frac{\E_{P_n}T}{H_n}\ge q_* .
\]
A per-input error guarantee implies the same average guarantee, and worst-case expectation dominates this expectation. This gives the strengthened constant stated after Theorem~\ref{thm:window} on both input classes, independently of Lemma~\ref{lem:core-cover}. More generally, for $\gamma=(d-\lambda^2R(q))/2>0$ the mixture with weight $n^{-\gamma}$ on $L_n$ gives a lower-tail probability at most $n^{-\gamma+o(1)}$ under its average error bound $n^{-d+o(1)}$. Under per-input reliability the bound on $B_n$ itself is $n^{-2\gamma+o(1)}$.

\paragraph{The boundary in expected cost.}
Fix $\lambda,d>0$. For $0<q\le2\beta$ and $\lambda^2 R(q)\le d$, both input classes satisfy
\begin{equation}\label{lowwin:closed}
 \liminf_{n\to\infty}\frac{\QV^{n^{-d}}}{H_n}\ge q
 \qquad\bigl(\text{tolerance } \lambda/\sqrt G\bigr).
\end{equation}
Indeed, every $q'<q$ with $q'>0$ satisfies the strict inequality by monotonicity of $R$. Apply the preceding argument at $q'$, then let $q'$ increase to $q$. This order of limits allows equality at either boundary in~\eqref{lowwin:closed} without any assertion about the tail at equality.

\paragraph{How the prior works.}
An alternative with matching polarity changes one local table of candidate actions. Its average change can force a value shift only if a strategy can compensate for the fluctuations from position to position. Section~\ref{lowwin:channel} constructs a channel that exploits uncertainty in the unread entries to reduce this cost. Section~\ref{lowwin:tuning} assigns two observation thresholds to each possible output. Sections~\ref{lowwin:fibers} and~\ref{lowwin:codes} turn the channel into finite lists of actions that work simultaneously for all adaptive observations. Section~\ref{lowwin:game} realizes both directions of change in one game. Finally, Section~\ref{lowwin:count} shows that outside the exceptional event, each retained cheap transcript admits alternatives in at least a $\kappa$ fraction of the tables, with $\kappa$ fixed for that finite stage. This multiplicity pays for mixing over the location of the change.

\subsection{A finite channel for compensating a single position}\label{lowwin:channel}

The dictionary must approximate a count \(Y\) even after some of its bits have been read. In the Gaussian limit, averaging the encoding law over the unread bits subtracts a conditional mutual information at every level. We need this saving even when two encodings share only a subset of the lists.

\paragraph{Finite-channel lemma.}
Fix a design point \(0<a<1\) and an accuracy. We can choose a depth \(p_0\ge1\), positive weights \(w_i\), constants \(D_i\ge J>0\) and \(S>0\), then a sufficiently small \(\epsilon>0\), so that the price
\begin{equation}\label{lowwin:channel:price}
 \begin{aligned}
 c_i(\alpha)&=D_i-(1-\alpha)J+10\epsilon,\\
 \mathcal K(\alpha)&=S+10\epsilon+\sum_{i=1}^{p_0}w_i\sqrt{2c_i(\alpha)},
 & A(\alpha)&=1/\mathcal K(\alpha)
 \end{aligned}
\end{equation}
approximates \(F(a)=2\sqrt a/(1+a)\) at \(a\) to the prescribed accuracy and satisfies \(\mathcal K(\alpha)\ge F(\alpha)+10\epsilon\) for every \(0<\alpha<1\). It is positive, strictly increasing and concave on \([0,1]\). For finitely many design points we can make the depths and the level prices \(c_i(a)\) at the respective design points identical.

The reference law \(Q_0\) draws \(k_i'\) fair signs at each level \(i\), independently within and across levels. Write \(M_i\) for their sum divided by \(\sqrt{k_i'}\). Consider the input at a single position, with independent \(X_j\sim\Bern(\pi_j)\),
\[
 Y=z+\frac{\sum_j(\pi_j-X_j)}{\sqrt{A_0}},\qquad
 V=\Var Y=\frac{\sum_j\pi_j(1-\pi_j)}{A_0}.
\]
Given \(Y=y\), we draw the signs with a normalized density \(W_y(M_1,\ldots,M_{p_0})\) relative to \(Q_0\). After mixing over \(Y\), let \(K_i\) be the relative entropy of the first \(i\) levels against their reference law. Put \(K_0=0\) and \(d_i=K_i-K_{i-1}\).

There exist nonnegative \(\kappa_0,\ldots,\kappa_{p_0},C_0\) depending only on the ideal channel below. For any mean cutoff \(B_{\rm in}\ge1\) and tolerance \(\delta_0>0\), one choice of truncation works for all sufficiently large \(A_0,\min_i k_i'\), all numbers of summands, all \(\pi_j\in[0,1]\) and all \(z\). The density has uniform positive lower and finite upper bounds for that choice, and
\begin{equation}\label{lowwin:channel:bounds}
 \begin{aligned}
 d_i&\le D_i-JV+J(V-1)_+ +\kappa_i(z^2+V-1)+e(z,V),\\
 \E\Big(Y-\sum_i w_i M_i\Big)^2
   &\le S^2+\kappa_0(z^2+V-1)+e(z,V),\\
 e(z,V)&=\delta_0+C_0(1+z^2+V)\ind_{\{|z|>B_{\rm in}\ \text{or}\ V>2\}}.
 \end{aligned}
\end{equation}
The sign of \(z^2+V-1\) matters. In the application its average over positions is small even when individual deviations are large. Section~\ref{lowwin:codes} uses \(B_{\rm in}=2B\). If a fixed subset \(\mathcal I\) contains \(r_i\) signs of level \(i\), its mixed marginal satisfies
\begin{equation}\label{lowwin:channel:subset}
 \KL(P_{\mathcal I}\|(Q_0)_{\mathcal I})\le\sum_i\frac{r_i}{k_i'}d_i .
\end{equation}
Indeed, conditioning on all preceding levels can only decrease the conditional Shannon entropy of the selected signs. Within a level, conditional exchangeability makes successive conditional entropies nonincreasing. The first \(r_i\) terms therefore contribute at least a fraction \(r_i/k_i'\) of the complete conditional entropy. Subtract from the entropy of fair signs and sum over levels.

\paragraph{Two recursions for the ideal channel.}
The backward recursion prices the remaining levels. In this subsection only, $v$ denotes a rotation coefficient. Choose \(\xi>0\) and put
\[
 r=e^{-\xi/a},\quad \sigma=e^{-\xi},\quad u=\sqrt{1-r^2},\quad v=\sqrt{1-\sigma^2},
 \qquad P_0=1,\quad P_{l+1}=uv+r\sigma P_l.
\]
For \(1\le i\le p_0\) set
\[
 k_i=r^{i-1}P_{p_0+1-i},\qquad
 w_i=r^{i-1}(\sigma u-rvP_{p_0-i}),\qquad k_{p_0+1}=r^{p_0}.
\]
Cauchy--Schwarz gives \(uv+r\sigma\le1\), hence \(0<P_l\le1\). Since \(r<\sigma\) and \(v<u\), each \(w_i>0\). We will use both identities
\[
 k_i-vw_i/\sigma=k_{i+1}/\sigma,\qquad
 r^{i-1}u-w_i/\sigma=vk_{i+1}/\sigma.
\]
The forward recursion generates the output. Start with \(E_0=Y,\ U_0=0\). Using fresh independent standard normals \(Z_i\), set
\[
 N_i=uE_{i-1}+rZ_i,\quad E_i=rE_{i-1}-uZ_i,\qquad
 M_i=\frac{N_i+vU_{i-1}}{\sigma},\quad U_i=\frac{U_{i-1}+vN_i}{\sigma}.
\]
Here \(r^iE_i\) is the residual after the first \(i\) observations, and \(k_{i+1}U_i\) is the additional error of the weighted sum. Indeed, substituting the two identities above proves inductively that
\[
 Y-\sum_{j\le i}w_jM_j=r^iE_i+k_{i+1}U_i.
\]
For a standard normal input, the first pair of updates is an orthogonal transformation. Thus \(N_1,\ldots,N_i,E_i\) are independent standard normals. In particular \(x_i^2:=\E U_i^2=\sigma^{-2i}-1\) and \(\E M_i^2=1+v^2/\sigma^{2i}\). Put \(J=-\log r\). Given \(Y\) and the previous outputs, \(M_i\) has variance \((r/\sigma)^2\). Its expected conditional relative entropy against a standard normal is therefore \(D_i=v^2/(2\sigma^{2i})+\log(\sigma/r)\). The last residual identity gives the root mean square error \(S\). Hence
\begin{equation}\label{lowwin:channel:common}
 D_i-(1-a)J=\frac{1-\sigma^2}{2\sigma^{2i}},
 \qquad S=(r/\sigma)^{p_0}.
\end{equation}
At the design point the level prices depend only on \(\sigma\) and \(\epsilon\). To compute the total price before slack, divide the first identity for \(k_i\) by \(\sigma^{i-1}\) and sum. This gives
\[
 S+\sum_i w_i v/\sigma^i=P_{p_0}
    =P_\infty+(1-P_\infty)(r\sigma)^{p_0},\qquad
 P_\infty=\frac{uv}{1-r\sigma}.
\]
Since \(P_\infty\to F(a)\) as \(\xi\downarrow0\), first choose \(\xi\) small, then \(p_0\) large and finally \(\epsilon\) small. The same choices work for finitely many design points.

\paragraph{Why one price curve can select many cutoffs.}
Let \(0<\alpha<1\), \(v_\alpha=\sqrt{1-r^{2\alpha}}\) and \(H_i^2=F(\alpha)^2r^{2i}+k_{i+1}^2x_i^2\), with \(H_i\ge0\). The tangent bound for \(1-r^{2\alpha}\) at \(a\) gives \(2\sigma^2 c_i(\alpha)\ge v_\alpha^2+v^2 x_{i-1}^2\). We claim that
\[
 w_i\sqrt{2c_i(\alpha)}+H_i\ge H_{i-1}.
\]
Write \(t=w_i/\sigma\). Since \(\sigma^2 x_i^2=x_{i-1}^2+v^2\), the two identities for \(k_i,w_i\) show that the left side dominates the sum of the lengths of
\[
 t(vx_{i-1},v_\alpha),\qquad
 \left((k_i-vt)x_{i-1},\sqrt{F(\alpha)^2r^{2i}+(r^{i-1}u-t)^2}\right).
\]
Their first coordinates sum to \(k_i x_{i-1}\). Projecting the terms inside the radical onto the unit vector \((r^\alpha,v_\alpha)\) shows that the second coordinates sum to at least
\[
 r^{i-1}\big(uv_\alpha+r^{1+\alpha}F(\alpha)\big)\ge r^{i-1}F(\alpha).
\]
The last inequality is Cauchy--Schwarz for \(e^{-x},e^{-\alpha x}\) on \([0,-\log r]\). The triangle inequality proves the claim. Sum over \(i\) and use \(H_0=F(\alpha)\), \(H_{p_0}\le S\). This proves the floor \(F(\alpha)+10\epsilon\) in \eqref{lowwin:channel:price}.

\paragraph{The saving from unread bits.}
Now let \(Y\sim N(z,V)\), including \(V=0\). Write \(M_i=m_iY+\sum_{j\le i}b_{ij}Z_j\), with \(b_{ii}=r/\sigma\). Changing the input adds \(m_i^2(z^2+V-1)\) to \(\E M_i^2\) and leaves the variance given \(Y,M_{<i}\) unchanged. Mixing over \(Y\) then subtracts the conditional mutual information. With \(t_i=r^{-2i}-1\) we obtain the exact identities
\[
 \begin{aligned}
 d_i&=D_i+\tfrac12m_i^2(z^2+V-1)
       -\underbrace{\tfrac12\log\frac{1+Vt_i}{1+Vt_{i-1}}}_{I(Y;M_i\mid M_{<i})},\\
 \E\Big(Y-\sum_i w_iM_i\Big)^2
     &=S^2+\Big(1-\sum_i w_i m_i\Big)^2(z^2+V-1).
 \end{aligned}
\]
To compute the information term, recover from the prefix all \(N_j\) and hence \(L_j=Y-r^j E_j=\sum_{l\le j}r^{l-1}uN_l\). The triangular map from the prefix to
\[
 O_j=N_j/r+uL_{j-1}/r^j=(u/r^j)Y+Z_j
\]
is invertible. The sum of the squared signal coefficients up to level \(i\) is \(t_i\). Thus the prefix information is \(\tfrac12\log(1+Vt_i)\). Its increment is increasing and concave in \(V\), with values \(0,J\) at \(0,1\). Thus the saving is at least \(J\min(V,1)\). This gives \(D_i\ge J\) at \(z=0,V=1\), and proves \eqref{lowwin:channel:bounds} for the ideal Gaussian channel with zero error. The coefficients of \(z^2+V-1\) above are exactly \(\kappa_i,\kappa_0\).

\paragraph{One truncation for all prefixes and the terminal loss.}
Let \(\Gamma\) be the standard normal product law. Given \(Y=y\), recover the noise vector \(Z(y,M)\) by inverting the triangular recursion. The conditional density relative to \(\Gamma\) has logarithm
\[
 \log g_y(M)=\tfrac12\big(\|M\|^2-\|Z(y,M)\|^2\big)+p_0\log(\sigma/r).
\]
For \(R,H\ge1\), let \(\lambda_R(y)=\max(0,\min(1,R+1-|y|))\). For either reference law \(Q=\Gamma,Q_0\), set
\[
 h_y=\operatorname{clip}_{[H^{-1},H]}\!\big(1+\lambda_R(y)(g_y-1)\big),
 \qquad W_y^Q=h_y/\E_Q h_y .
\]
The required sign channel is \(W_y=W_y^{Q_0}\). In particular \(H^{-2}\le W_y^Q\le H^2\). We first bound the error independently of both truncations, then fix \(R,H\) on the Gaussian rectangle and finally pass to signs.

\paragraph{A global bound independent of \(R,H\).}
Put \(U=\|M\|^2\). Because the linear map from \(Z\) to \(M\) at \(y=0\) is invertible, there are constants \(C\) and \(0\le b<1/2\) depending only on the ideal channel such that
\[
 -C(1+y^2+U)\le\log g_y(M)\le C(1+y^2)+bU .
\]
Indeed \(\|Z(y,M)\|^2\) is at least \(cU-Cy^2\) for some \(c>0\), and at most \(C(U+y^2)\). Both bounds on the logarithm survive tapering and clipping since these move the density towards one. Jensen's inequality and \(\E_{Q_0}U=p_0\) now give \(\log W_y^{Q_0}\le 2C(1+y^2+p_0)+bU\).

For every \(0<t<1/2\), \(\log\E_{Q_0} e^{tU}\le p_0 t/(1-2t)\), uniformly in the list sizes. For one level of \(k\) signs, start at exponent \(t/k\) and remove signs one at a time using
\[
 \E_{\varepsilon=\pm1} e^{h(x+\varepsilon)^2}
 =e^{h(x^2+1)}\cosh(2hx)\le e^{h+hx^2/(1-2h)} .
\]
After \(j\) steps the exponent coefficient is \(t/(k-2jt)\). Summing the constants and multiplying over levels gives the bound. With \(P_y=W_y^{Q_0}Q_0\), take \(b<t<1/2\). Jensen's inequality under \(P_y\) gives
\[
 t\E_{P_y}U-\log\E_{Q_0}e^{tU}
 \le\KL(P_y\|Q_0)\le 2C(1+y^2+p_0)+b\E_{P_y}U .
\]
Both the output energy and the relative entropy are therefore \(O(1+y^2)\), with no dependence on \(R,H\). Each mixed increment \(d_i\) is bounded by the full mixed relative entropy, hence by \(\E_Y\KL(P_Y\|Q_0)\) by convexity. The same energy bound controls the squared loss by Cauchy--Schwarz. Average over \(Y\) and use \(\E Y^2=z^2+V\). The right sides without \(e(z,V)\) are bounded below by \(-\kappa_i\) and \(-\kappa_0\), respectively. This gives \eqref{lowwin:channel:bounds} outside the rectangle with a constant \(C_0\) fixed before \(B_{\rm in},\delta_0,R,H\).

\paragraph{Inside the rectangle, first remove the Gaussian truncations.}
Take \(R=1,2,\ldots\) and choose \(H\ge R\) large enough that
\[
 \sup_y|\E_\Gamma h_y-1|\le1/(2R).
\]
Before clipping the integral is one. For \(|y|\le R+1\) the change is bounded by
\(H^{-1}+\E_\Gamma(1+\exp(C(1+(R+1)^2)+bU)-H)_+\).
This tends to zero for fixed \(R\) since \(b<1/2\). Elsewhere \(h_y=1\). Thus the choice is possible, and \(W_y^\Gamma\le 2(1+g_y)\).

Along any sequence in \([-B_{\rm in},B_{\rm in}]\times[0,2]\) with \((z,V)\) converging, use one standard normal \(Z_0\) to write \(Y=z+\sqrt V Z_0\). The joint Lebesgue densities of \((Z_0,M)\) converge pointwise to the ideal density at the limiting parameters. The preceding bound dominates them by twice the sum of two Gaussian densities. Their means are bounded and their covariance matrices and inverses are uniformly bounded, since the triangular map has fixed nonzero diagonal even at \(V=0\). Thus the densities are bounded by
\(C'\exp(-c'(Z_0^2+\|M\|^2))\) for some \(c'>0\).
Multiplying by the quadratic loss preserves integrability. Integrating out \(Z_0\) and the suffix gives the same type of bound for every prefix density \(f\), hence integrable domination for \(f\log(f/\phi)\) with \(\phi\) the standard normal prefix density (use \(|f\log f|\le C''\sqrt f\) for bounded \(f\)). Consequently both \(K_i\) and \(K_{i-1}\) converge, so their difference converges. By compactness and finiteness of the levels, one pair \(R,H\) makes all increments and the loss differ from their ideal values by at most \(\delta_0/2\) throughout the rectangle.

\paragraph{Inside the rectangle, now pass to signs.}
Keep that pair fixed. Along any sequence with \(A_0,\min_i k_i'\to\infty\) and \((z,V)\) converging in the rectangle, the input converges in law to the corresponding normal. In fact, for \(|t|\le\sqrt{A_0}\),
\[
 \left|\E e^{\mathrm i t(Y-z)}-e^{-Vt^2/2}\right|
       \le 2|t|^3 V/\sqrt{A_0}.
\]
Expand each centered factor to second order and telescope the product, using \(\E|X_j-\pi_j|^3\le\pi_j(1-\pi_j)\). This covers \(V\to0\). The independent reference sums converge jointly to \(\Gamma\).

For a prefix \(m\) the mixed density relative to its reference law is
\[
 f_i(m)=\E_{Y,M_{>i}}\frac{h_Y(m,M_{>i})}{\E_{M'}h_Y(M')},
\]
where \(M_{>i}\) and \(M'\) are independent reference draws of the suffix and the full vector, both independent of \(Y\). The denominator converges locally uniformly in \(Y\) and stays above \(1/H\). The same argument gives local uniform convergence of \(f_i\) in \(m\). In each step, tightness lets us restrict the integrated coordinates to a compact set up to arbitrarily small error, and joint continuity gives uniformity on that set. As \(H^{-2}\le f_i\le H^2\), the reference integral of \(f_i\log f_i\) converges. This is \(K_i\) for the original signs, since the density depends only on their sums. For the squared loss use uniform integrability under the bounded density, from \(\E(Y-z)^4\le3V^2+V/A_0\) and \(\E_{Q_0}M_i^4\le3\).

Compactness now gives one lower threshold for \(A_0,\min_i k_i'\) at which the additional error is at most \(\delta_0/2\) for all increments and the loss. Together with the global bound this proves \eqref{lowwin:channel:bounds}.

The same argument also allows arbitrary independent centered summands bounded by \(\nu\) in absolute value. In the last two estimates for the input, replace \(A_0^{-1/2}\) by \(\nu\) and \(A_0^{-1}\) by \(\nu^2\). Only the Bernoulli form is needed here.

\subsection{Splitting the reading budget between two directions}\label{lowwin:tuning}
Fix a nonempty finite family of triples $(q,\lambda,z)$ with $0<q<2\beta$, $\lambda>0$ and $z>\lambda^2R(q)$. We will use one pair of laws for this whole family. Choose $D_*>1$ larger than all the $\lambda$'s. For each triple fix $\lambda^2R(q)<z'<z$. The difference $z-z'$ will pay for the number of possible changes within a table.

\paragraph{Two thresholds with a fixed sum.}
For $F(a)=2\sqrt a/(1+a)$, the rate satisfies $R(q)=\beta^2F(a(q))^2a(q)/(1-a(q))$. By continuity and Section~\ref{lowwin:channel} we may choose $a(q)<a<1/2$ and a finite channel with price curve $\mathcal K_0$ such that
\[
 \lambda^2\beta^2\mathcal K_0(a)^2\,\frac{a}{1-a}<z'.
\]
Define the largest affordable shift at reading fraction $\alpha$ by
\[
 X(\alpha)=\frac{\sqrt{z'}}{2\beta\mathcal K_0(\alpha)}
               \sqrt{\frac{1-\alpha}{\alpha}},\qquad 0<\alpha\le 2a .
\]
For $\alpha'=2a-\alpha>0$, concavity and the arithmetic-geometric mean inequality give
$\mathcal K_0(\alpha)\mathcal K_0(\alpha')\le\mathcal K_0(a)^2$. Also
\[
 \frac{(1-\alpha)(1-\alpha')}{\alpha\alpha'}
  =1+\frac{1-2a}{\alpha\alpha'}\ge \frac{(1-a)^2}{a^2}.
\]
Thus $X(\alpha)+X(\alpha')\ge2X(a)>\lambda$.

\paragraph{Choosing shifts before seeing the output.}
Partition $[0,\lambda]$ into finitely many intervals, assigning endpoints to one interval each. For each interval choose $\alpha_+,\alpha_->0$ with $\alpha_++\alpha_-=2a$ and $0<b_\pm<2\lambda$ so that throughout it
\begin{equation}\label{lowwin:split}
 y+\delta_*<b_+<X(\alpha_+),\qquad
 \lambda-y+\delta_*<b_-<X(\alpha_-).
\end{equation}
Here $\delta_*>0$ is common to the whole family. Indeed, $X$ decreases continuously from infinity. If $y>X(2a)$, take $\alpha_+$ just below the solution of $X(\alpha)=y$. Otherwise take $\alpha_+$ just below $2a$. The sum bound leaves room for both shifts. Each choice works on a neighborhood with a positive margin. A finite subcover, followed by subdivision, gives the intervals and a common margin.

For an estimate $\widehat v$ put $y_0=(\widehat v-v)/s+\lambda/2$ and project it to $y\in[0,\lambda]$. Retain the estimate if $s|y_0-y|\le G^{-2}$. Baseline success implies retention. Since $G^{-2}\le\delta_*s/2$ eventually, every retained estimate fails on each corresponding alternative satisfying
\[
 \theta(\val(A)-v)\ge b_\theta s-\delta_*s/2,\qquad \theta\in\{+1,-1\}.
\]
For example, in the positive direction $\val(A)-\widehat v\ge (b_+-\delta_*/2-y_0+\lambda/2)s>\lambda s/2$. The negative direction uses $\lambda-y$.

\paragraph{One choice of list sizes.}
Pool the cutoffs from all triples and both directions. For each $(\alpha,b)=(\alpha_\theta,b_\theta)$, the initial curve satisfies $\mathcal K_0(\alpha)>F(\alpha)$. By~\eqref{lowwin:channel:common} we can therefore use common level prices with $\mathcal K(\alpha)<\mathcal K_0(\alpha)$ at every requested cutoff. From now on $\mathcal K,A,w_i,S,\epsilon$ refer to these channels. In particular,
\begin{equation}\label{lowwin:slack}
 4\beta^2 b^2\mathcal K(\alpha)^2\frac{\alpha}{1-\alpha}<z'<z .
\end{equation}
The same block count $L$ and even class count $k$ will work for the family. Section~\ref{lowwin:count} collects the order of choices.

\subsection{Sparse fixed-weight fibers under adaptive queries}\label{lowwin:fibers}
One observation can reduce the uncertainty of several classes, since the number of ones in each fiber is fixed. We need two estimates on the \emph{same} observed bits. First, the total discrepancy between variance loss and the fraction read, summed over classes, stays bounded along an adaptive path with high probability. Second, any class retaining enough variance can absorb a prescribed change in its total at a controlled likelihood cost.

\paragraph{Choosing the slack before the dimensions.}
For each oriented test \((\alpha,b)\) choose \(c_0,\chi\) using~\eqref{lowwin:slack}, so that
\[
 4\beta^2 b^2\mathcal K(\alpha)^2<c_0<\chi,\qquad
 \chi\,\alpha/(1-\alpha)<z'.
\]
By the strict lower bound on \(c_0\), a single sufficiently small \(0<x<1/12\) satisfies
\[
 2\beta b/\sqrt{c_0}<\frac{(1-x)(1-10x)}{\mathcal K(\alpha)+x}
\]
for all these tests. Take the block count \(L\ge2\) large enough that \(1/(2L)\le x\), and write \(f=1-1/(2L)\). This factor accounts for the intersection of two active blocks in Section~\ref{lowwin:game}.

\paragraph{The local tables.}
For any fixed even \(k\ge2\) let
\[
 \begin{gathered}
 D=\lceil G^{1/4}\rceil,\qquad p=h/D,\qquad
 r_0=\left\lceil\beta G^{3/2}/(LD)\right\rceil,\qquad
 M=2r_0D,\\
 m=LM\sim 2\beta G^{3/2},\qquad
 K_0=k^{L-1},\qquad K=K_0D,\qquad N=KM .
 \end{gathered}
\]
In each direction, partition the candidate actions into supergroups of \(kK\) actions, indexed by
\((i_1,\ldots,i_L,d)\in[k]^L\times[D]\).
An action has \(m\) logical bits in \(L\) blocks of \(M\) positions. A supergroup restricted to one block is a \emph{local table}.
At each position of block \(\ell\), varying \(i_\ell,d\) with all other coordinates fixed gives a \emph{fiber} of \(kD\) bits.
Class \(c\) for this block comprises the \(K\) actions with \(i_\ell=c\). It occupies \(D\) slots in every fiber of block \(\ell\) and consists of whole fibers in every other block.

Take \(\theta=+1\) to raise the value and \(\theta=-1\) to lower it. Fix public polarities shared by all supergroups of a direction.
Group the positions of a block into \(2r_0\) batches of size \(D\). Set \(d_0=D\lceil4r_0/\sqrt G\rceil\). Give \(M/2-\theta d_0\) positions in whole batches density \(p_j=1-p\), and the rest density \(p_j=p\). Then
\[
 \frac1M\sum_j p_j=v+\bar B,\qquad
 \bar B=-\theta b_G,\qquad b_G=(1-2p)d_0/M,\qquad s\le b_G\le8s
\]
for large \(n\), since \(4h\le D\) and \(r_0\ge\sqrt G\).
Under the raw law \(P\), independently for each fiber at every position, choose a uniform string with exactly \(kDp_j\) ones. The local baseline law \(P_{\rm base}\) conditions \(P\) on every action average in this block lying within \(b_G/4\) of \(v+\bar B\). Each action has independent bits across positions. Its centered sum has variance at most \(M\), so Chebyshev's inequality and a union bound give discarded mass at most
\[
 16kK/(Mb_G^2)=O_{k,L}(G^{-1/4})=o(1).
\]
In particular \(P_{\rm base}(E)\le2P(E)\) for every event \(E\) and all sufficiently large \(n\). Conditioning each local table separately preserves independence across tables and ensures \(\theta(\bar x-v)\le-3b_G/4\) for every candidate's block average \(\bar x\).
Each fiber has \(\binom{kD}{kh}\le(e/p)^{kh}\) possible strings. Both directions together use at most \(2nm/(kD)\) fibers, giving log support at most \(2nm\,p\log(e/p)\) even if we allow every fixed-weight string.

\paragraph{What a prefix reveals.}
In a local table let \(X_{cj}\) count the ones in class \(c\) at position \(j\). Write
\[
 A_0=Kp(1-p)\frac{kD-D}{kD-1}\asymp_{k,L} h,\qquad
 Y_{cj}=\frac{X_{cj}-Kp_j}{\sqrt{A_0}} .
\]
Under \(P\), the variables \(Y_{cj}\) for fixed \(c\) are independent over \(j\) with mean zero and variance one by the hypergeometric variance formula.
Fix the exterior and the random tape. A feasible exact prefix restricts only the bits it reads, since these determine all the choices along the path. Given this projection \(E\), each fiber under \(P\) independently completes its remaining count uniformly.
Let \(z_{cj},V_{cj}\) denote the conditional mean and variance of \(Y_{cj}\) under \(P\).
Write \(H_{cj}\) for the number of distinct bits read at \((c,j)\), and put
\[
 h_c=\sum_j H_{cj},\qquad F_c=1-\frac1M\sum_j V_{cj},\qquad
 E_c=\frac1M\sum_j\left|V_{cj}-\left(1-\frac{H_{cj}}K\right)\right| .
\]
Then \(|F_c-h_c/N|\le E_c\) and \(M^{-1}\sum_j(V_{cj}-1)_+\le E_c\).
For any fixed \(\tau>0\) and sufficiently large fixed \(B\), call a projection typical if the following bounds hold for all classes.
\begin{equation}\label{lowwin:fibers:typ}
 \begin{aligned}
 \sum_{c=1}^k E_c&\le 8,&
 \left|\sum_j z_{cj}\right|&<\sqrt M\,G^{1/8},\\
 \left|\frac1M\sum_j(z_{cj}^2+V_{cj}-1)\right|&<\tau,&
 \frac1M\sum_j(1+z_{cj}^2)\ind_{\{|z_{cj}|>B\}}&<1/B .
 \end{aligned}
\end{equation}
These tests depend only on the local prefix and public data. Under the baseline, uniformly over adaptive query rules on this table, the probability of ever seeing an atypical prefix is \(o(1)\).
It suffices to prove this under \(P\) by the local conditioning bound.

\paragraph{The total variance error.}
Suppose a fiber at position \(j\) has \(r\) slots left, with \(u\) ones still to place, and class \(c\) has \(l_c\) of the slots.
For \(r\ge2\), the variance of its remaining count is
\(v_c=l_c(u/r)(1-u/r)(r-l_c)/(r-1)\). Set \(v_c=0\) for \(r\le1\).
We have
\[
 \sum_c |v_c-l_cp(1-p)|\le |u-rp_j|+Dp(1-p).
\]
Indeed, replacing \((u/r)(1-u/r)\) by \(p_j(1-p_j)=p(1-p)\) costs at most \(|u-rp_j|\) by the Lipschitz bound and \(\sum_c l_c=r\). For the finite population correction, use
\[
 \frac{\sum_c l_c(l_c-1)}{r-1}
 \le \frac{r(\min\{D,r\}-1)}{r-1}\le D\qquad(r\ge2).
\]
The middle expression equals \(r\) for \(r\le D\), and \(r(D-1)\le D(r-1)\) for \(r>D\). For \(r\le1\) the total error is \(rp(1-p)\le Dp(1-p)\).

\paragraph{An adaptive variance bound.}\phantomsection\label{lowwin:drift}
At a given fiber put $e=u-rp_j$. Assign it the nonnegative potential
\[
 \Phi=e^2+u(1-p_j)^2+(r-u)p_j^2.
\]
After revealing a new bit $X$, its change is $-2e(X-p_j)$. Given the public prefix, $X$ has mean $u/r$ under the raw law, even when the next slot is chosen adaptively. The expected change is $-2e^2/r$. A repeated read changes nothing. Thus the sum of $\Phi$ over all $K_0M$ fibers is a supermartingale starting at $K_0M kD p(1-p)\le K_0Mkh$. Stop when $\sum e^2>K_0Mh^2$ or when all slots have been read. Count only fresh slots, at most $kN$ steps. If a branch makes no further fresh query, freeze it or expose its remaining slots in a fixed order. Under the raw law the crossing probability is at most $k/h$. Conditioning on the local baseline multiplies this by at most two.

Outside this event the average of $|e|$ over the fibers is at most $h$ at every prefix. At position $j$ the $v_c$ sum over fibers to $A_0V_{cj}$ and the $l_c$ sum to $K-H_{cj}$. Since $p\le1/2$ eventually,
\[
 \sum_c E_c
 \le \frac{K_0}{A_0}\big(h+Dp(1-p)\big)
       +k\left(\frac{Kp(1-p)}{A_0}-1\right)
 \le 2(2+1)+2=8.
\]
Here $Kp(1-p)/A_0\le 2$ and the last correction is $k(D-1)/(kD-D)\le2$. Only the observable discrepancy $\sum_c E_c$ is tested. In particular the probability of its ever exceeding eight is at most $2k/h=o(1)$, since $k$ is fixed before $h$ tends to infinity.

\paragraph{A representation of conditional counts.}
The count in any \(l\) of the \(r\) remaining slots has probability generating polynomial proportional to
\[
 \sum_b\binom lb\binom{r-l}{u-b}z^b
   =[x^{r-u}](x+z)^l(x+1)^{r-l}.
\]
When \(\operatorname{Im}z>0\), all the roots in \(x\) lie on the segment joining \(-z\) and \(-1\), which avoids zero. By the Gauss--Lucas theorem each nonconstant derivative has the same property. The derivative of order \(r-u\) at \(x=0\) is therefore nonzero, so the displayed coefficient has no root in the upper half-plane. Real coefficients exclude the lower half-plane too, and nonnegative coefficients exclude positive real roots.
Factoring and normalizing at \(z=1\) represents this count in distribution as a sum of independent Bernoulli variables, allowing deterministic terms. This representation concerns a single count. It asserts no independence among the slots of a fiber.

Under \(P\), independence of fibers thus gives \(\E Y_{cj}^4\le3+1/A_0\) by expanding the fourth moment of the centered sum.
Consider the conditional expectations along the query process of
\[
 \sum_j Y_{cj},\qquad \sum_j Y_{cj}^2,\qquad
 \sum_j (Y_{cj}^2-B^2/16)_+ .
\]
Take \(A_0\ge1\), \(B\ge256\), \(u_1=\sqrt M\,G^{1/8}\) and \(u_2=\tau M\).
The initial values are zero, \(M\), and at most \(64M/B^2\le M/(4B)\), since
\((y^2-B^2/16)_+\le16y^4/B^2\). By independence across positions the final variances are at most \(M,4M,4M\). At the first crossing of a deviation threshold \(u\), conditional Jensen bounds the squared deviation by the conditional second moment of the centered terminal variable. Integrating on this event gives crossing probability at most the final variance divided by \(u^2\).

Use thresholds \(u_1,u_2,M/(4B)\). For the last test apply conditional Jensen again with
\((1+z^2)\ind_{\{|z|>B\}}\le2(z^2-B^2/16)_+\).
Taking a union over classes, including the variance error and conditioning on the local baseline, the probability that any prefix fails \eqref{lowwin:fibers:typ} is at most
\begin{equation}\label{lowwin:four}
 2k\left(\frac1h+\frac M{u_1^2}+\frac{4M}{u_2^2}+\frac{64B^2}M\right)=o(1).
\end{equation}
Here \(k,B,\tau\) are fixed before \(n\) grows. The first-crossing argument uses no union bound over query times.

\paragraph{Fixing an integer shift before its strategy weight.}
Fix an oriented test \((\alpha,b)\) and a class \(c\) in the active block \(\ell\). Put \(R_j=X_{cj}/K\), so \(R_j=p_j\) outside this block by the whole-fiber property. We change only this local table. Write
\[
 T_c=\sum_{j=1}^M(X_{cj}-Kp_j),\quad V_0=MA_0,\quad
 u=\left\lfloor\sqrt{2\chi G V_0}\right\rfloor,\quad
 \Delta=\theta u/N,\quad t=b s L N/u .
\]
Each \(Kp_j\) is an integer. For large \(n\), \(2c_0 G V_0\le u^2\le 2\chi G V_0\). Thus \(t=\Theta_{k,L}(h^{-1/2})\), \(t b_G=o(s)\), and \(t\Delta/L=\theta bs\) exactly. In particular, for \(\omega=\sqrt{G/(2M)}\), the coefficient needed for compensation satisfies
\[
 \frac{t\sqrt{A_0}}{K\omega}
 =\frac{bLM\sqrt{2V_0}}{Gu}
 \longrightarrow \frac{2\beta b}{\sqrt\chi}.
\]

\paragraph{The likelihood cost.}
Write \(P_\Delta=P(\,\cdot\mid T_c=N\Delta)\). On this event \(R_j-p_j\) averages to \(\Delta\) across the active block. We prove feasibility and the following bound for every projection \(E\) of positive raw probability with \(|\sum_j z_{cj}|\le\sqrt M\,G^{1/8}\) and \(F_c\le\alpha\).
\begin{equation}\label{lowwin:fibers:lr}
 \log\frac{P(E)}{P_\Delta(E)}
 \le\left(\chi\frac{\alpha}{1-\alpha}+o(1)\right)G .
\end{equation}
The bound is uniform over these projections, including observations outside class \(c\). The two tests suffice here. The remaining typicality tests will control the dictionary cost.

Under \(P(\cdot\mid E)\), \(T_c\) is an integer translate of a sum of at most \(N_E\le N\) independent Bernoulli variables, where \(N_E\) counts unread class slots. This follows by factoring the generating polynomials above, whose total degree is at most \(N_E\). Its mean \(\mu\) and variance \(\sigma^2\) satisfy
\[
 |\mu|=\sqrt{A_0}\left|\sum_j z_{cj}\right|\le\sqrt{V_0}\,G^{1/8}=o(u),
 \qquad \sigma^2=(1-F_c)V_0\ge(1-\alpha)V_0 .
\]

\paragraph{A finite estimate for a single atom.}
Set \(d_E=|N\Delta-\mu|\), \(\rho_E=2d_E/\sigma^2\) and assume \(\sigma^2>0\). If \(4N_Ed_E\le(\sigma^2)^2\), then
\begin{equation}\label{lowwin:price}
 \frac{\exp\!\left(-d_E^2/(2\sigma^2)-N_E\rho_E^3\right)}{(N_E+1)^2}
 \le P(T_c=N\Delta\mid E)
 \le \exp\!\left(-\frac{d_E^2}{2\sigma^2}+N_E(\rho_E/2)^3\right).
\end{equation}
Indeed, let \(\psi(y)=\log\E_P[e^{yT_c}\mid E]\). Under exponential tilting the Bernoulli factors remain independent and their third cumulants have absolute value at most one, so \(|\psi'''|\le N_E\). The upper bound follows by bounding the contribution of the target atom to the exponential moment at \(y=(N\Delta-\mu)/\sigma^2\) and expanding at zero.

For the lower bound, \(\psi'\) changes by at least \(\sigma^2\rho_E-N_E\rho_E^2\ge d_E\) in each direction at distance \(\rho_E\). Choose \(|\xi|\le\rho_E\) with \(\psi'(\xi)=N\Delta\). Under the tilt \(\widetilde P_E\) with density \(\exp(\xi T_c-\psi(\xi))\) relative to \(P(\cdot\mid E)\), the target is the integer mean. Its probability satisfies
\[
 a_E:=\widetilde P_E(T_c=N\Delta)\ \ge\ (N_E+1)^{-2}\ge M^{-3}
\]
for large \(n\), since \(N=KM\) and \(K=O_{k,L}(G^{1/4})\).

To verify the first inequality, translate the sum to \([0,N_E]\) with mean \(m_0\). Its mass function is unimodal. Adding a Bernoulli variable replaces each mass by a convex combination of itself and its left neighbor, preserving monotonicity up to the old mode and from the next index onward. If a mode lies at or to the left of \(m_0\), each mass at or above \(m_0\) is at most \(a_E\). The probability strictly below \(m_0\) is at most the expected negative deviation, equal to the expected positive deviation and hence at most \(N_E(N_E+1)a_E/2\). This gives \(1\le(N_E+1)^2a_E\). Reflect for the other case. Finally
\(\xi N\Delta-\psi(\xi)\le d_E^2/(2\sigma^2)+N_E\rho_E^3\)
by completing the square in the Taylor expansion. Undoing the tilt proves~\eqref{lowwin:price}.

\paragraph{Comparing the two atoms.}
We have \(N_E\le N=O_{k,L}(G^{7/4})\), \(V_0\asymp_{k,L} hG^{3/2}\), and \(d_E=O(\sqrt{GV_0})\). Thus \(N_E d_E/(\sigma^2)^2=O_{k,L}(h^{-3/2})=o(1)\) and \(N_E\rho_E^3=O_{k,L}(Gh^{-3/2})=o(G)\). The lower bound in~\eqref{lowwin:price} ensures feasibility even after the projection. For the empty projection, \(\mu=0\) and \(\sigma^2=V_0\). Use its upper bound in the numerator and the observed lower bound in the denominator. Bayes' rule gives
\[
 \log\frac{P(E)}{P_\Delta(E)}
 =\log\frac{P(T_c=N\Delta)}{P(T_c=N\Delta\mid E)}
 \le \frac{(u+|\mu|)^2}{2(1-\alpha)V_0}-\frac{u^2}{2V_0}+o(G).
\]
This proves~\eqref{lowwin:fibers:lr}. Local baseline conditioning costs at most \(\log 2\), so \(P_{\rm base}(E)\le n^{z'}P_\Delta(E)\) for large \(n\).

\paragraph{Inputs to the channel.}
The tilted law factors across positions and coincides with \(P_\Delta(\cdot\mid E)\) after conditioning on the exact total. Let \(z'_j,V'_j\) be the tilted mean and variance of \(Y_{cj}\). Each position has at most \(K\) Bernoulli factors and \(|\xi|=O(\sqrt{G/V_0})\). The derivative of each factor's mean and variance with respect to the tilt is bounded by one, so uniformly in \(j,E\),
\[
 |z'_j-z_{cj}|\le K|\xi|/\sqrt{A_0}=o(1),\qquad
 |V'_j-V_{cj}|\le K|\xi|/A_0=o(1).
\]
Thus \(K\Delta/\sqrt{A_0}-Y_{cj}\) is the sum of its mean and independent terms \((q_i-X_i)/\sqrt{A_0}\), with \(X_i\sim\Bern(q_i)\) under the tilt. Its fourth centered moment is at most \(3(V'_j)^2+V'_j/A_0\). Also \(|Y_{cj}|=O_{k,L}(\sqrt h)\) pointwise, since each fiber contains only \(kh\) minority bits.

\subsection{A common dictionary for all query histories}\label{lowwin:codes}

The shift in Section~\ref{lowwin:fibers} controls an average. A strategy must realize it against \emph{every} position. We build a dictionary of actions and a fixed list of uniform alternatives. Every table in every alternative admits a compensating strategy. For each admissible query history, at least one alternative also preserves the probability of that history up to a polynomial factor in \(G\). Only the index of the alternative may depend on the history.

\paragraph{A finite coverage lemma.}
A codebook contains \(b_l\ge1\) independent entries of law \(\nu_l\) in each list \(l\in\mathcal J\), independently across the finite set of lists. A tuple selects one entry per list. Write \(X\sim\bigotimes_l\nu_l\) for the law of a fresh tuple. We first isolate the two uses of independence, within a codebook and across codebooks.

\begin{corelemma}[Simultaneous coverage by a finite dictionary]\label{lem:core-dictionary}
Let \(\mathcal T\) be finite and nonempty, and \(w_z(X)\ge0\) for \(z\in\mathcal T\), with \(\sum_z\E w_z\le|\mathcal T|\). Let \(\mathcal E\) consist of fewer than \(2^{a_*}\) nonempty subsets of \(\mathcal T\), including \(\mathcal T\), for an integer \(a_*\ge1\). Suppose \(F_*>0\) and each \(E\in\mathcal E\) has a test \(Z_E\) satisfying
\[
\begin{gathered}
 0\le Z_E(X)\le |E|^{-1}\sum_{z\in E}w_z(X),\qquad
 \E Z_E\ge 2/F_*,\\
 \sum_{\varnothing\ne I\subseteq\mathcal J}
 \frac{\E[(\E[Z_E\mid X_I])^2]}{\prod_{l\in I}b_l}\le\frac1{4F_*^2}.
\end{gathered}
\]
For a positive integer \(h_*\) with \(2^{h_*}>32F_*|\mathcal T|\), one can fix \(4a_*\) codebooks and \(h_*\) nonempty subsets of \(\mathcal T\) with uniform laws \(Q_i\) such that
\[
 \forall E\in\mathcal E\quad\exists i\le h_*\qquad
 \frac{|E|}{|\mathcal T|}\le64F_*\,Q_i(E).
\]
Every \(z\) in these subsets has positive weight on some tuple in the fixed codebooks.
\end{corelemma}

\begin{proof}
The variance of the average of \(Z_E\) over all index tuples of one codebook is the average covariance over two independent uniform index tuples. Disjoint selections have zero covariance. If the selections coincide exactly on \(I\ne\varnothing\), conditioning on the shared entries makes the two tests independent with the same conditional mean. Their product moment is the numerator above. This coincidence has probability at most \(1/\prod_{l\in I}b_l\), so Chebyshev bounds the probability of an average below \(1/F_*\) by \(1/4\).

Take \(4a_*\) independent codebooks. For each \(E\), the probability that fewer than \(a_*\) codebooks pass is at most \(2^{4a_*}4^{-3a_*}=2^{-2a_*}\), by a union bound over sets of failing codebooks. Let \(v_z\) sum the \(4a_*\) codebook averages of \(w_z\). Since \(\E\sum_z v_z\le4a_*|\mathcal T|\), Markov and a union bound fix the codebooks with
\[
 \sum_{z\in\mathcal T}v_z\le16a_*|\mathcal T|,\qquad
 \sum_{z\in E}v_z\ge a_*|E|/F_*\quad(E\in\mathcal E).
\]
Discard \(v_z<a_* /(2F_*)\). At least half the guaranteed mass survives on \emph{each} \(E\), even a singleton. The test on \(\mathcal T\) ensures positive retained mass. Normalize it. Every \(E\) now has probability at least \(|E|/(32F_*|\mathcal T|)\). Bin the retained points by their original weights in dyadic intervals starting at \(a_* /(2F_*)\). The total mass bound gives at most \(h_*\) bins. Some bin has conditional probability of \(E\) at least the overall probability. Within that bin the uniform law loses at most a factor two. Fill empty bins by repeating any nonempty one.
\end{proof}

\paragraph{The table and its lists.}
Fix a direction, block \(\ell\) with position set \(\mathcal A\), class \(c\) and parameters \((\alpha,b)\). Let \(\mathcal T\) be the raw tables with \(T_c=N\Delta\), so \(P_\Delta\) is uniform on \(\mathcal T\). A projection \(E\) is admissible if \(P(E)>0\), \eqref{lowwin:fibers:typ} holds and \(E_c\le\tau,\ F_c\le\alpha\). In particular the empty observation is admissible. Use its completion set and those of all admissible projections in the lemma, identifying \(E\) with \(E\cap\mathcal T\) there. Each set is nonempty by Section~\ref{lowwin:fibers}. A mask and its observed values suffice, even for repeated or complemented physical entries. Thus we can take
\[
 a_*=2kN+2,\qquad F_*=8(N+1)^2,\qquad h_*=3kN+9,
\]
since there are at most \(2^{2kN}\) mask-value pairs, \(|\mathcal T|\le2^{kN}\) and \(N+1\le2^{kN}\).

Write \(\langle\cdot\rangle\) for the block average. Feed the channel the signed discrepancy
\[
 Y_j=\eta_\Delta-Y_{cj},\qquad
 \eta_\Delta=K\Delta/\sqrt{A_0}=O(\sqrt{G/M}).
\]
Its block average vanishes on \(\mathcal T\). Put \(d_i^*=D_i-(1-\alpha)J\), common across cutoffs by \eqref{lowwin:channel:common}. For \(w=3\epsilon\), \(\nu_0=1-2w^2\), take
\[
 k_i'=\left\lceil\frac{(d_i^*+2w)M}{\nu_0G}\right\rceil+1,\qquad
 S_0^2=S^2+(\kappa_0+1)w^2,\qquad R_0=S_0+x/2 .
\]
Here \(x>0\) is the fixed slack of Section~\ref{lowwin:fibers}. For the finite menu take \(\epsilon\) small enough that \(S_0\le S+\epsilon\) and eventually
\[
 k_i'G/M\le(d_i^*+3w)/\nu_0\le c_i(\alpha)
\]
by \(G/M=o(1)\) and \eqref{lowwin:channel:price}. Fix \(0<\rho\le x/48\) so small that \(5\rho\le2w^2\) and \(S_0^2+\rho x^2\le(1-6\rho)R_0^2\) throughout the menu.

At level \(i\) use \(k_i'\) lists, each with \(B_*=\lceil e^{(1-3\rho)G}\rceil\) independent fair sign strings of length \(M\). There are \(|\mathcal J|=O(\sqrt G)\) lists in all. Write \(X_l\) for the selected string of list \(l\), \(M_{ij}\) for the level-\(i\) sum at \(j\) divided by \(\sqrt{k_i'}\), and \(M_{\cdot j}\) for their vector. Define
\[
 V_j^*=Y_j-\sum_i w_i M_{ij},\qquad
 \omega=\sqrt{G/(2M)},\qquad C=\rho x/(4\omega).
\]
For a table \(z\) give the tuple weight \(w_z(X)=\ind_{\mathcal U}\prod_j W_{Y_j}(M_{\cdot j})\), where
\[
 \mathcal U=\left\{\max_l|\langle X_l/2\rangle|\le\rho,\quad
 \max_j|V_j^*|\le C,\quad \langle(V^*)^2\rangle\le S_0^2+\rho x^2\right\}.
\]
Channel normalization gives \(\E_X w_z(X)\le1\). Neither the weights nor the lists use the projection.

\paragraph{Uniform entropy and reconstruction bounds.}
For a fixed admissible \(E\), take the tilted law \(\widetilde P_E\) \emph{before} imposing the exact total. Given the input at each position draw signs from the channel, independently across positions. Under the resulting law \(\mathcal P\) positions are independent. Let \(d_{ij}\) be the level-\(i\) increment of marginal relative entropy at \(j\), integrating out \(Y_j\). We claim
\begin{equation}\label{lowwin:codes:budget}
 \langle d_i\rangle\le d_i^*+2w,\qquad
 \E_{\mathcal P}\langle(V^*)^2\rangle\le S_0^2 .
\end{equation}

The tilted mean and variance of \(Y_j\) are \(\widetilde z_j=\eta_\Delta-z'_j\) and \(V'_j\). Since \(\langle z'\rangle=\eta_\Delta\), we have \(\langle\widetilde z^2\rangle=\langle(z')^2\rangle-\eta_\Delta^2\). Section~\ref{lowwin:fibers} gives
\[
 \big|\langle\widetilde z^2+V'-1\rangle\big|\le\tau+o(1),\quad
 \langle V'\rangle\ge1-\alpha-o(1),\quad
 \langle(V'-1)_+\rangle\le\tau+o(1).
\]
Apply \eqref{lowwin:channel:bounds} with mean cutoff \(2B\). The average contribution of \(1+\widetilde z^2\) on \(|\widetilde z|>2B\) is \(O(1/B)+o(1)\), since \(\max_j|\widetilde z_j+z_{cj}|=o(1)\). On \(V'>2\), use \(V'\le2(V'-1)_+\) and charge at most \(1+4B^2\) per remaining mean term. Thus each error above the ideal budget is at most
\[
 \delta_0+O\big(B^{-1}+(1+B^2)\tau\big)+o(1).
\]
The implied constant depends only on the ideal channel. Choose \(B\) large, then \(\tau,\delta_0\) small, then \(n\) large for fixed \(k,L\). Each error can be made at most \(w^2\), proving \eqref{lowwin:codes:budget}.

\paragraph{One entropy bound pays for every overlap.}
For nonempty \(I\subseteq\mathcal J\) let \(\ell_{I,j}\) be the marginal density under \(\mathcal P\) of the signs from \(I\) at \(j\) relative to fair signs. If \(r_i\) of the lists in \(I\) belong to level \(i\), \eqref{lowwin:channel:subset} gives
\[
 \sum_j\E_{\mathcal P}\log\ell_{I,j}
 \le M\sum_i(r_i/k_i')(d_i^*+2w)
 \le(1-5\rho)G|I|.
\]
This also bounds the bias of each selected string. For a singleton, Pinsker's inequality and Cauchy--Schwarz give
\(\big|\E_{\mathcal P}\langle X_l/2\rangle\big|\le\sqrt{G/(2M)}\le\rho/2\) eventually. Hoeffding bounds the failure probability of the first test in \(\mathcal U\) by \(2|\mathcal J|e^{-\Omega(M)}\).
Since \(|Y_j|=O_{k,L}(\sqrt h)=o(C)\) and \(\sum_i w_i^2\) is fixed, the fair sign tail bound and the bounded channel density give
\(\Pr_{\mathcal P}(\max_j|V_j^*|>C)\le O(M)e^{-\Omega(C^2)}\).
Apply Hoeffding to the independent variables \((V_j^*)^2\ind_{\{|V_j^*|\le C\}}\) using \eqref{lowwin:codes:budget}. The extra failure probability is at most \(e^{-\Omega(M/C^4)}\).
Both \(C^2\) and \(M/C^4\) have order \(\sqrt G\).

Impose all overlap tests
\begin{equation}\label{lowwin:codes:trim}
 \log L_I=\sum_j\log\ell_{I,j}\le H_I,\qquad
 H_I=(1-4\rho)G|I|.
\end{equation}
The logarithms are uniformly bounded since both density bounds survive marginalization. The slack is at least \(\rho G|I|\). The probability of any violation is at most
\[
 \sum_{d=1}^{|\mathcal J|}|\mathcal J|^d
          \exp\big(-\Omega(d^2G^2/M)\big)=o(M^{-6}).
\]
Together with \(\mathcal U\) the total failure probability is still \(o(M^{-6})\).

\paragraph{Returning to the exact total.}
For fixed strings define \(Z_E(X)\) by averaging \(w_z(X)\) under \(\widetilde P_E\), inserting the indicators of \(T_c=N\Delta\) and all tests \eqref{lowwin:codes:trim}. The point probability \(a_E=\widetilde P_E(T_c=N\Delta)\) is at least \((N+1)^{-2}\). The conditional law at this point is uniform on \(\mathcal T\cap E\). Thus \(Z_E\) is at most the average weight on this set, and under fair strings
\[
 \E Z_E\ge a_E-o(M^{-6})\ge 2/F_*.
\]
For the conditional mean given \(X_I\), drop every restriction except the test for \(I\), then integrate out the unshared signs. Independence across positions before conditioning on the total gives
\[
 \E[Z_E\mid X_I]\le L_I\ind_{\{L_I\le e^{H_I}\}},\qquad \E L_I=1.
\]
The second moment is at most \(e^{H_I}\). Dividing by \(B_*^{|I|}\) and summing over nonempty \(I\) gives at most
\((1+e^{-\rho G})^{|\mathcal J|}-1=o(F_*^{-2})\).
Lemma~\ref{lem:core-dictionary} now fixes the codebooks and uniform laws \(Q_i\) before any queries. For every admissible \(E\) there is a bin \(i\) with \(P_\Delta(E)\le64F_* Q_i(E)\). By \eqref{lowwin:fibers:lr} and \(P_{\rm base}(E)\le 2P(E)\),
\begin{equation}\label{lowwin:codes:lr}
 \log\frac{P_{\rm base}(E)}{Q_i(E)}
 \le\left(\chi\frac{\alpha}{1-\alpha}+o(1)\right)G\le z'G .
\end{equation}
We take \(\log 0=-\infty\). The dictionary costs at most \(\log(64F_*)=O_{k,L}(\log G)\) here. The cost of mixing over bins enters separately in Section~\ref{lowwin:count}.

\paragraph{From a positive tuple to a strategy.}
Set \(e=t+4\theta D_*s,\ r=1-t-e,\ \zeta=1-6x\). The masses \(t,e,r\) are positive for large \(n\) and \(r\to1\). For every table in any bin, the required target on the active block is
\begin{equation}\label{lowwin:codes:target}
 B'_j=-\frac{t}{r\zeta f}(R_j-p_j-\Delta)\quad(j\in\mathcal A),\qquad
 B'_j=0\quad(j\notin\mathcal A).
\end{equation}
It has mean zero. Write \(\mathcal C\) for centering on this block and extending by zero. For each string store \(\mathcal C(X_l/2)\) if \(|\langle X_l/2\rangle|\le\rho\), and zero otherwise. The total per dictionary is \(4a_*|\mathcal J|B_*\). A positive tuple passes \(\mathcal U\), so equal mixing within level \(i\) gives \(D^{(i)}=\mathcal C M_i/(2\sqrt{k_i'})\). Use the actual integer list counts to set
\[
 A_n=\frac{t\sqrt{A_0}}{Kfr\zeta\omega},\qquad
 \lambda_i=2A_n\omega w_i\sqrt{k_i'}\ (i\ge1),\qquad
 \lambda_0=1-\sum_{i\ge1}\lambda_i .
\]
Section~\ref{lowwin:fibers} gives \(A_n(\mathcal K(\alpha)+x)\le1\) eventually, since \(fr\zeta\ge1-10x\). Consequently
\[
 \lambda_0/A_n=A_n^{-1}-\sum_i w_i\sqrt{2k_i'G/M}
 \ge S+10\epsilon+x\ge R_0.
\]
In particular all weights are positive. Since \(B'=A_n\omega\,\mathcal C Y\), the residual \(D^{(0)}=(B'-\sum_{i\ge1}\lambda_iD^{(i)})/\lambda_0\) satisfies the exact identity
\begin{equation}\label{lowwin:codes:res}
 \frac{D^{(0)}}{\omega}=\frac{\mathcal C(V^*)}{\lambda_0/A_n}.
\end{equation}
Centering at most doubles the maximum and never increases the mean square. Since \(\omega C=\rho x/4\) and \(2M\omega^2=G\), the other two tests in \(\mathcal U\) give
\[
 \|D^{(0)}\|_\infty\le\rho,\qquad
 2\|D^{(0)}\|_2^2\le(1-6\rho)G .
\]

\paragraph{One residual dictionary.}
Fix such a residual \(D^{(0)}\). Tilt the uniform law on \(\{\pm1/2\}^M\) to the product law with these coordinate means. Its log density \(\mathcal L\) has expectation at most
\[
 \frac{2\|D^{(0)}\|_2^2}{1-2\rho}\le(1-4\rho)G,
\]
by integrating the second derivative \(4/(1-4u^2)\) of the one-coordinate divergence for \(|u|\le\rho\). Discard vectors with \(\mathcal L>(1-3\rho)G\) or absolute average above \(\rho\). The log density is a sum of independent bounded terms and the vector has expected average zero. Hoeffding bounds the discarded mass by \(e^{-\Omega(G^2/M)}+2e^{-\Omega(M)}\le1/G\).

Normalize the remaining density to \(W\le 2e^{(1-3\rho)G}\). Map each sign vector to its centered version if its absolute average is at most \(\rho\), and to zero otherwise. This map agrees with centering wherever \(W>0\). Under \(W\) each coordinate mean of the map differs from the target by at most \(2/G\), since full centering preserves the target mean. Draw a batch of
\(\lceil4(M+1)G^2 e^{(1-3\rho)G}\rceil+1\) independent uniform vectors. Estimate the mass and the \(M\) coordinate means by sample averages weighted by \(W\). Each summand has second moment at most \(\|W\|_\infty\). By Chebyshev and a union bound all errors are at most \(1/G\) with probability at least \(1/2\). After division by the estimated mass the sampling error is at most \(4/G\).

There are at most \(2^{O(kN+M|\mathcal J|)}\) targets, by specifying the table, the selected sign strings and the finite parameter choices. With \(O(kN+M|\mathcal J|)\) independent batches, a union bound gives each target a successful batch. Fix their union. Adding the zero vector and the earlier lists over all directions, classes, blocks and tests gives at most \(e^{(1-2\rho)G}\) codewords for large \(n\), reused across supergroups. Each is centered on its block, zero outside, and bounded by \(1/2+\rho\) in absolute value. Mixing with the \(\lambda_i\) approximates \eqref{lowwin:codes:target} within \(6/G=o(s)\) at every position.

\subsection{Realizing both value shifts in one binary game}\label{lowwin:game}

Fix the finite family of tests. We build one layout with two properties. Replacing a single local table by \emph{any} of its matching dictionary bins moves the value in the prescribed direction. Each physical query reveals at most one logical bit, with its address fixed by the layout. Thus the bin used to compare a transcript in \S\ref{lowwin:codes} also certifies a value shift on its entire support.

\paragraph{A public offset.}
Fix a test, a direction \(\theta\), a supergroup, an active block \(\mathcal A\) and a class. Write \(R_j\) for the class mean at position \(j\), extending it to all \(m\) positions. Outside \(\mathcal A\) the class consists of whole fibers, so \(R_j=p_j\) exactly. Pair the target \(B'_j\) of \eqref{lowwin:codes:target} with
\[
 F_j=-\frac tr\left[p_j-v-\bar B+
             \Delta\left(\ind_{\{j\in\mathcal A\}}-\frac1L\right)\right].
\]
Since \(p_j\) has mean \(v+\bar B\) in each block, \(\sum_j F_j=0\). The offset is independent of the bits and of the supergroup. On the active block the terms in \(p_j\) cancel, and off it \(B'_j=0\). Hence
\begin{equation}\label{lowwin:game:offset}
 F_j+\zeta f B'_j=-\frac tr\big(R_j-v-\bar B-\Delta/L\big)
 \qquad (1\le j\le m).
\end{equation}

\paragraph{A shared set of actions.}
Each player has candidates, ordinary actions and one special action. An ordinary action specifies a position and a label. The default label uses the first block with zero offset and zero codeword. Every other label chooses a block, an offset for that block and a centered codeword supported there. Both players may use the full collections from both directions and all tests. Write \((i,\mathcal A,F,d)\) and \((j,\mathcal B,F',w)\) for two ordinary actions, and \(\sigma_R,\sigma_C\) for their nondefault indicators. Their payoff is
\[
 C_{ij}=v+F_j+F'_i+\zeta\left[
       \left(1-\tfrac12\ind_{\{i\in\mathcal B\}}\right)d_j+
       \left(1-\tfrac12\ind_{\{j\in\mathcal A\}}\right)w_i\right].
\]
Where both codewords can contribute, each has half weight. Elsewhere at most one contributes. With the slack \(x\) of \S\ref{lowwin:fibers}, every offset satisfies
\(\|F\|_\infty\le (t/r)(1+|\Delta|)\le x\) for large \(n\).
Since \(\rho\le x\) and \(\zeta=1-6x\), we get
\(\lvert C_{ij}-v\rvert\le2x+\zeta(1/2+\rho)\le1/2\).

Let \(x^+_j,x^-_i\) be the indicated bits of the candidate row and column. With special actions \(U_*,V_*\), the real payoff matrix is
\[
\begin{array}{c|ccc}
 &\text{candidate column}&\text{ordinary column}&V_*\\ \hline
 \text{candidate row}&0&x^+_j&1\\
 \text{ordinary row}&x^-_i&C_{ij}&v+10D_*s\,\sigma_R\\
 U_*&1&v-10D_*s\,\sigma_C&0
\end{array}.
\]
Here \(10D_*s\le1/2\) eventually. For fixed labels the key identities are
\[
 \frac1m\sum_i C_{ij}=v+F_j+\zeta f d_j,\qquad
 \frac1m\sum_j C_{ij}=v+F'_i+\zeta f w_i .
\]
Indeed, the opposing offset and codeword average to zero, and the opposing block occupies \(1/L\) of the positions. This gives \(f=1-1/(2L)\) regardless of the opposing label. On the baseline, uniform play over positions with the default label secures \(v\) for either player. It gives \(v\) against all ordinary and special actions and a favorable margin of at least \(3b_G/4\) against every candidate by \S\ref{lowwin:fibers}.

\paragraph{One certificate for each direction.}
Take the row player for \(\theta=+1\) and the column player for \(\theta=-1\). On a table in the chosen bin, spread mass \(t\) uniformly over the selected class, put \(e=t+4\theta D_*s\) on the special action, and use \(r=1-t-e\) on ordinary actions. For large \(n\), \(0\le e\le2t\) and \(r\ge2/5\), since \(s=o(t)\) and \(t=o(1)\). In the ordinary part fix the active block and its offset, choose the position uniformly and independently mix codewords with nondefault labels as in \S\ref{lowwin:codes}. Their mean \(\bar d\) satisfies \(\eta_{\rm fit}:=r\zeta f\|\bar d-B'\|_\infty=o(s)\).

Write the signed advantage as \(\theta(\E[\text{payoff}]-v)\). Against an ordinary response at \(j\), with the positions interchanged for the column player, \eqref{lowwin:game:offset} gives the lower bound
\[
 \theta\big[t(R_j-v)+r(F_j+\zeta f\bar d_j)\big]-10eD_*s
 \ \ge\ b_\theta s-t b_G-\eta_{\rm fit}-10eD_*s .
\]
Here \(\bar B=-\theta b_G\) and \(t\Delta/L=\theta b_\theta s\) exactly, since the integer shift is chosen before \(t\). Against a candidate the opposite tables still obey the baseline condition. The advantage is at least \(\theta(rv+e-v)=2D_*s\). Against the special action it is \(\theta(t+r(v+10\theta D_*s)-v)=(10r-2)D_*s\). Both bounds cover \(b_\theta s\) because \(b_\theta<2D_*\).

\paragraph{Binary rounding and query accounting.}
Make \(J_0=2\lceil G^2\rceil\) copies of each ordinary and special action. Replace a payoff \(u\) between such actions by
\[
 \ind_{\{(a_1+a_2)\bmod J_0<\lfloor J_0u\rfloor\}},
 \qquad 0\le a_1,a_2<J_0 .
\]
Each row and column of this block has exactly \(\lfloor J_0u\rfloor\) ones. Entries incident to candidates are already binary and are copied unchanged. Uniform mixing over the copies therefore loses at most \(1/J_0\) against each pure response. For every baseline matrix \(|\val(A)-v|\le1/J_0\). For every alternative matrix with its replaced table in the matching bin,
\[
 \theta(\val(A)-v)\ge b_\theta s-
 \big(t b_G+\eta_{\rm fit}+10eD_*s+1/J_0\big).
\]
The loss in parentheses is \(o(s)\) uniformly over the finite menu, since \(b_G\le8s\) and \(e\le2t=o(1)\). In particular, we can make \(t b_G+10eD_*s\le\delta_*s/4\) and both \(\eta_{\rm fit},1/J_0\le\delta_*s/8\), meeting the \(\delta_*s/2\) allowance of \S\ref{lowwin:tuning}.

For some fixed \(\eta_{\rm pack}>0\), at most \(R_*=\lfloor\exp((1-\eta_{\rm pack})G)\rfloor\) labels suffice by \S\ref{lowwin:codes}. Blocks and offsets cost only a fixed factor, and all supergroups reuse the labels. Before sampling any dictionary, reserve \(N_*=(1+mR_*)J_0=o(n)\) slots per player. Allocate
\[
 P_0=\left\lfloor\frac{n-N_*}{kK}\right\rfloor
          =(1-o(1))\frac n{kK}
\]
complete candidate supergroups per player. Fill unused slots with duplicates of a special copy. This preserves the value. Each logical bit appears against a default action at its position. Every physical entry is a public constant or a copy of a specified bit, so all local tables together incur at most \(T\) distinct logical reads.

\subsection{Counting alternatives along a single adaptive path}\label{lowwin:count}
Except on a rare event, a successful cheap transcript admits changes in a positive fraction of the local tables. This multiplicity pays for the unknown location of the change. We first fix all distributions, then prove the claim for each transcript separately.

\paragraph{One pair of laws for a finite family.}
Keep the triples of Section~\ref{lowwin:tuning}. Fix a common $\kappa>0$ so small that $3\kappa<a$ and $q<(1-\kappa)4\beta(a-3\kappa)$ for every triple. Fix the channel and dictionary tolerances, including $x,B,\tau$, before choosing $L$ with $1/(2L)\le x$, then even $k$ with $8+8/\tau\le k\kappa$. The averaged error bounds in~\eqref{lowwin:codes:budget} allow this order. All these choices precede $n$. The baseline law $B_n$ has $U=2P_0L$ independent tables, half in each direction. With $kN$ bits per table,
\[
 U=n^{1-o(1)},\qquad UkN=(4\beta+o(1))H_n,\qquad
 qH_n\le (a-3\kappa)UkN .
\]

Let $I$ count the output intervals over \emph{all} triples, with each interval tagged by its triple. A label $\ell\in\mathcal H$ specifies one tagged interval, a direction, a class and a bin from Section~\ref{lowwin:codes}. Thus
\[
 |\mathcal H|=2I k h_*,\qquad h_*=3kN+9,\qquad
 |\mathcal H|/\kappa\le n^{z-z'}
\]
eventually for each triple, since $kN=O_{k,L}(G^{7/4})$. Under $Q_{g,\ell}$ replace table $g$ by the uniform law in this bin if the direction matches, retaining its baseline law otherwise. All other tables keep their independent baseline laws. Take $L_n$ uniform over the $U|\mathcal H|$ choices of $(g,\ell)$, counting repetitions. Only the test used in the proof will depend on the observed answers.

\paragraph{Interleaving the reads.}
Fix the private coins and expose the reads of each batch in the order of the queries. By~\eqref{lowwin:four}, under the baseline any local policy violates~\eqref{lowwin:fibers:typ} at some prefix with probability at most $p_n=o(1)$. Let $u_g$ equal one after such a violation and otherwise the largest conditional probability of a future violation over local policies. This maximum is given by backward induction on the number of unread bits. Given an exact global prefix, its constraints on the tables form a product event. A new bit therefore has exactly its local conditional law, so the conditional expectation of the next $u_g$ is at most its current value. Repeated reads and public entries leave all $u_g$ unchanged.

At most one factor changes at each step, so $\prod_g(1+u_g)$ is a nonnegative supermartingale. If $J$ tables have ever violated a condition, the product is at least $2^J$. Its initial value is at most $(1+p_n)^U$. Stopping at the first crossing gives a bound uniform in the coins, for every fixed $\eta>0$ and large $n$,
\begin{equation}\label{lowwin:bad}
 \Pr_{B_n}\{\text{more than }\kappa U\text{ tables ever violate a condition}\}
 \le 2^{-\kappa U}(1+p_n)^U
 \le e^{-\kappa U/4}\le \exp(-n^{1-\eta}).
\end{equation}
We used $4p_n\le\kappa$ and $\kappa U\ge4n^{1-\eta}$. Only fresh bits can cause a crossing, so at most $UkN$ updates are needed.

\paragraph{How many changes fit a transcript?}
Assign every physical address to one table, using the table supplying its bit and assigning public entries arbitrarily in advance. Let $T_g$ count distinct addresses assigned to $g$. Then $\sum_g T_g=T$, and $T_g$ dominates the number of distinct bits observed in that table, even when several addresses reveal the same bit.

Fix a triple and a retained output. In its interval call table $g$ in direction $\theta$ deficient if $T_g<(\alpha_\theta-\kappa)kN$. Since $\alpha_++\alpha_-=2a$, the thresholds sum to $(a-\kappa)UkN$. Each deficient table accounts for at most $kN$ of the shortfall. Thus $T\le qH_n$ forces at least $2\kappa U$ deficient tables. Outside the event in~\eqref{lowwin:bad}, at least $\kappa U$ of them are typical.

Every such table has a class with $E_c\le\tau$ and $F_c\le\alpha_\theta$. Otherwise, omit the at most $8/\tau$ classes with $E_c>\tau$. Using $h_c/N\ge F_c-E_c$ on the rest gives
\[
 T_g/N\ \ge\ \sum_c h_c/N
 \ \ge\ k\alpha_\theta-8/\tau-8\ \ge\ k(\alpha_\theta-\kappa),
\]
a contradiction. Summing the actual discrepancies $\sum_c E_c\le8$ avoids a loss proportional to $k\tau$.

\begin{corelemma}[Counting overlapping tests]\label{lem:core-count}
Let $D,E,Z$ be events under $P$ and let $\Lambda\ge0$. Suppose every point of $D\setminus(E\cup Z)$ belongs to at least $r>0$ of $m_*$ events $A_j$, and $P(A_j)\le\Lambda Q_j(F_j)$ for each $j$. Then
\[
 P(D)\le P(E\cap D)+P(Z)+\frac{\Lambda m_*}{r}
                \left(\frac1{m_*}\sum_j Q_j(F_j)\right).
\]
\end{corelemma}
\begin{proof}
Integrate $r\ind_{D\setminus(E\cup Z)}\le\sum_j\ind_{A_j}$ under $P$ and apply the comparisons. The $Q_j$ may live on different spaces.
\end{proof}

\paragraph{Comparison at a stopping transcript.}
Let $\mathcal D$ be a measurable event determined by the transcript and private coins implying $T\le qH_n$. Denote the probability of error on $\mathcal D$ by $e_P(\lambda,\mathcal D)$. Work first at fixed coins. For each terminating transcript $w$ of positive baseline mass in $\mathcal D$ with a retained estimate, take every typical deficient table $g$. Choose its first eligible class and the first bin satisfying~\eqref{lowwin:codes:lr} for the observed projection. Together with the output interval and direction these determine $\ell$.

For a fixed $w$, the local projections specify exactly the event of observing $w$. Indeed, agreeing on the queried entries reproduces each query and the stopping decision. Only the factor for $g$ changes under $Q_{g,\ell}$, and the comparison includes the observations in every class of $g$. Equations~\eqref{lowwin:codes:lr} and~\eqref{lowwin:slack} give
\[
 B_n(w)\le n^{z'} Q_{g,\ell}(w)
        =n^{z'} Q_{g,\ell}(w\cap\{\text{error}\}).
\]
The equality follows from~\eqref{lowwin:split} and Section~\ref{lowwin:game} on the entire alternative support. In particular the selection uses no information about baseline success beyond the observable retention test.

On the baseline support, for each $(g,\ell)$ let $A_{g,\ell}$ collect the transcripts selecting it. These transcripts are disjoint for that fixed pair. Summing their bounds and applying Lemma~\ref{lem:core-count} with $m_*=U|\mathcal H|$, $r=\kappa U$, $\Lambda=n^{z'}$ gives, at fixed coins,
\begin{equation}\label{lowwin:many}
 \Pr_{B_n}(\mathcal D)\le
 \exp(-n^{1-\eta})+e_{B_n}(\lambda,\mathcal D)
 +\underbrace{\frac{|\mathcal H|}{\kappa}\,n^{z'}}_{\le n^z}
 e_{L_n}(\lambda,\mathcal D).
\end{equation}
The $U$ possible locations cancel. Finding just one such test would have cost a factor $n^{1-o(1)}$.

\paragraph{Nontermination.}
On $\mathcal D$ charge nonterminating baseline paths directly to $e_{B_n}(\lambda,\mathcal D)$. All selections above involve only terminating paths. For the unrestricted tail there is also a finite reduction. Fix the coins and force a stop one step after the longest terminating run in the finite union of the supports, using zero for the empty maximum. This preserves every original success and can only enlarge the low-cost event. Apply the finite comparison and integrate the resulting inequality on the original events. This requires no measurable choice of the truncation.

\paragraph{One pair for all fixed parameters.}
The polarities are public and every replacement preserves fiber weights. There are at most $2nm/(kD)$ fibers, each with at most $\binom{kD}{kh}\le(\mathrm e/p)^{kh}$ possible strings. The remaining data are fixed. Thus
\[
 \log|\operatorname{supp} B_n\cup\operatorname{supp} L_n|
 \le 2nm\,p\log(\mathrm e/p)\le 30nG^{5/4}h\log G.
\]
Indeed, $m\le3\beta G^{3/2}$, $\beta\le2$ and $G^{1/4}\le D\le2G^{1/4}$ give $m/D\le6G^{5/4}$ and $\log(\mathrm e/p)\le1+\log 2+\tfrac14\log G\le\tfrac52\log G$ for $h\ge1$ and $\log G\ge1$. The constant is independent of the finite family.

Enumerate the rational pairs $(q_i,\lambda_i)$ in the open range of the theorem. At stage $j\ge1$ take the first $j$ pairs with $\eta=1/j$ and $z_i=\lambda_i^2R(q_i)+1/j$. Choose increasing dimension thresholds so that the construction and~\eqref{lowwin:many} hold for the entire stage, with $kN\le G^2$ and $m\le3\beta G^{3/2}$. The stage tends to infinity. For any fixed real pair $(q,\lambda)$, among the available pairs with $q_i\ge q$ and $\lambda_i\ge\lambda$ choose one minimizing $z_i$. Such pairs are eventually available and the minimum tends to $\lambda^2R(q)$ by continuity and monotonicity. The event $\mathcal D$ still implies $T\le q_iH_n$, and error at $\lambda_i$ implies error at $\lambda$. Do the comparison and both monotone replacements at fixed coins. The exceptional bound is uniform in these coins. Integrate only the final inequality at $(q,\lambda)$, which requires measurability of the stated events alone. This proves~\eqref{lowwin:pair}, even with all three probabilities restricted to $\mathcal D$. The vanishing terms depend only on the parameters, uniformly over algorithms. This completes the proof of Theorem~\ref{thm:window-lower}.

\subsection{An independent lower bound from exact balance}\label{lowwin:dense}

The constant $q_*$ does not require sparse fibers. We give a second construction to isolate the role of sparsity. With one fair bit per class in each fiber, conditioning the raw law on a history cannot increase the class variance. This removes the need to control the sum of the errors $E_c$, at the cost of a larger support bound. The two laws below give~\eqref{lowwin:pair} and~\eqref{lowwin:single} for every fixed $0<q<2\beta$ and $\lambda>0$ with log support at most $18H_n$. The independent Lean proof of the constant in \texttt{WindowTwelve.lower} uses this balanced design. The proof of Theorem~\ref{thm:window-lower} is complete in Section~\ref{lowwin:count}.

\paragraph{What changes in the tables.}
For the finite family of triples $(q,\lambda,z)$ in Section~\ref{lowwin:tuning}, we seek a common baseline $B'$ and alternative law $L'$ such that, simultaneously for every triple,
\begin{equation}\label{lowwin:dense:pair}
 \Pr_{B'}\{T\le qH_n\}\le
 \exp(-n^{1-o(1)})+e_{B'}(\lambda)+n^z e_{L'}(\lambda).
\end{equation}
Retain the intervals, the common $D_*$ and the level prices in~\eqref{lowwin:channel:common}. For each oriented test choose
\[
 4\beta^2b^2\mathcal K(\alpha)^2\frac{\alpha}{1-\alpha}<\chi_*<z'
\]
using~\eqref{lowwin:slack}. Replace the dimensions and polarities in Section~\ref{lowwin:fibers} by
\[
 D=1,\quad K=k^{L-1},\quad M=2(\lceil\beta G^{3/2}/L\rceil+1),\quad
 N=KM,\quad p_j=1/2,\quad \bar B=0,\quad A_0=K/4 .
\]
Each raw fiber has $k/2$ ones in $k$ slots. Condition each local table separately on every one of its $kK$ actions having exactly $M/2$ ones. This multiplies probabilities by at most $(M/2+1)^{kK}$. Indeed, take the vector of action totals in the first half and the vector of zero counts in the second half. They are independent with the same law on at most $(M/2+1)^{kK}$ points. Their collision probability is at least the reciprocal by Cauchy--Schwarz.

\paragraph{Which histories to exclude.}
Under the raw law, each class has one bit in each fiber. Given an exact history these bits are independent Bernoulli variables with their respective conditional parameters. Thus $V_{cj}\le1$. If a fiber has $r$ unread bits containing $u$ ones, write $W=(2u-r)^2/r$, taking $W=0$ at exhaustion. Each read sign has squared conditional mean one and each unread sign has mean $(2u-r)/r$. Summing gives
\[
 N\sum_c F_c=\#\{\text{distinct logical reads}\}+\sum_{\rm fibers} W .
\]
In one fiber, $W+\sum_{i=1}^{r-1}1/i$ is a supermartingale. For $r\ge2$ the conditional mean increment in $W$ is $(1-W)/(r-1)$, and the last read reduces $W$ to zero. The increments are bounded by an absolute constant since $|2u-r|\le r$. There are $N$ fibers and at most $kN$ fresh reads. Azuma's inequality and a union over prefixes give $\sum W\le N(3+\log k)$ throughout, except with probability $\exp(-\Omega_k(N))$. With this bound, fewer than $kN(\alpha-(3+\log k)/k)$ reads force $F_c\le\alpha$ for some class.

For fixed cutoffs, the last three tests in~\eqref{lowwin:fibers:typ} fail at some prefix with probability at most $\exp(-\Omega_{k,L}(G^{1/4}))$ under the raw law. Indeed, each terminal sum in that argument has $M$ independent summands bounded in terms of $K$. Its centered exponential moment bounds the corresponding moment at the first crossing by conditional Jensen. Hoeffding's bound at deviations $\sqrt M\,G^{1/8}$, $\tau M$ and $M/(4B)$ gives the claim, with the same fourth moment bound for the initial tail. These exponential estimates absorb the polynomial cost of conditioning on balance. Thus the exceptional probability per table is $o(1)$. Use these tests and the bound on $\sum W$ as the definition of typicality here. An admissible projection is typical, has positive raw probability and satisfies $F_c\le\alpha$.

\paragraph{An integer shift and a common dictionary.}
For the chosen class put
\[
 u_*=\left\lfloor\sqrt{\frac{\chi_*(1-\alpha)NG}{2\alpha}}\right\rfloor,\qquad
 \Delta=\theta u_*/N,\qquad t=b s L N/u_* .
\]
The event $T_c=N\Delta$ sets the total to $N/2+\theta u_*$. We have $t=\Theta_{k,L}(G^{-1/4})$ and $t\Delta/L=\theta bs$ exactly. In the tilt of Section~\ref{lowwin:fibers}, $\sigma^2=(1-F_c)N/4$, $|\mu|\le\sqrt N\,G^{1/8}/2$ and the tilt parameter is $O_{k,L}(\sqrt{G/N})$. Comparing the two atoms as in~\eqref{lowwin:price} and including the cost of balancing gives
\[
 \log\frac{P_{\rm base}(E)}{P_\Delta(E)}
 \le\frac{2u_*^2}{N}\frac{\alpha}{1-\alpha}+o(G)
 \le\chi_* G+o(G).
\]
The exact total still has tilted probability at least $(N+1)^{-2}$.

Here $Y_j=-2\sqrt K(R_j-1/2-\Delta)$ and the normalized Bernoulli steps have size $2/\sqrt K$. Choose $k$ large after fixing the channel and the moment tolerances. For fixed $k,L$ the tilt changes normalized means and variances by $o(1)$ and the variances stay at most one. Thus~\eqref{lowwin:codes:budget} applies, with no excess variance term. In the balanced Lean proof, \texttt{TiltTwelveFees} instead bounds the weighted error in a one-dimensional exponential integral directly for finite Bernoulli sums. This allows the density cutoff to be chosen after $k$. The sparse proof uses the common cutoffs of Section~\ref{lowwin:channel}.

Use $k_i'=\lceil(d_i^*+2w)M/(\nu_0 G)\rceil+1$ lists at level $i$. As in Lemma~\ref{lem:core-dictionary}, take $4(2kN+2)$ books and $3kN+9=O_{k,L}(M)$ dyadic bins. This fixes uniform alternatives $Q_i$ before the history is known. For each admissible $E$, some bin satisfies $P_\Delta(E)\le512(N+1)^2Q_i(E)$. The polynomial factor costs $o(G)$ in log likelihood. Hence $P_{\rm base}(E)\le n^{z'}Q_i(E)$.

\paragraph{Checking the payoff slack.}
Use Section~\ref{lowwin:game} with $\zeta=(1/2-2d_0)/(1/2+d_0)$ for a small fixed $0<d_0<1/4$. By~\eqref{lowwin:codes:res} the relevant coefficient is
\[
 \lim A_n=\frac{2\beta b}{f\zeta}\sqrt{\frac{\alpha}{(1-\alpha)\chi_*}}
 <\frac{1}{\mathcal K(\alpha)+x} .
\]
Indeed the inequality is strict at $f=\zeta=1$, $x=0$ by the choice of $\chi_*$. Take $d_0$ and $x$ small and $L$ large enough for the finite family before choosing $k$. Require also $\rho\le d_0$ in Section~\ref{lowwin:codes}. The residual argument then gives the same $o(s)$ uniform approximation. Every offset has size $o(1)\le d_0$ and the centered codewords have norm at most $1/2+d_0$. Thus $2d_0+\zeta(1/2+d_0)=1/2$ covers both offsets and the codewords.

The candidate guarantees on the baseline now hold with equality. In the signed advantage against ordinary responses the term $t b_G$ vanishes. The arguments for opposing candidates and special actions are unchanged. For binary rounding choose $0<\delta_0<\delta_*$ and $J_0=(\lceil4/(\delta_0s)\rceil+1)(\lceil G^2\rceil+1)$. Rounding costs at most $1/J_0\le G^{-2}$ on either side. This preserves the baseline band and the strict output separation in Section~\ref{lowwin:tuning} for large $n$.

\paragraph{Counting and support.}
Use a common $L,k,d_0,\delta_0$ and pool the labels over the finite family. Cancellation in Section~\ref{lowwin:game} uses only centering and common block sizes, so it holds across triples. The ordinary and special actions still occupy $o(n)$ slots. With $\kappa$ as in Section~\ref{lowwin:count}, take $k$ large enough that $(3+\log k)/k\le\kappa$. Since $UkN=(4\beta+o(1))H_n$, every typical deficient table now has an eligible class. Apply~\eqref{lowwin:bad} and Lemma~\ref{lem:core-count} with the same mixture over tables and labels. The multiplicity cancels the $U$ choices of a table and the remaining factor $n^{o(1)}$ fits into $n^{z-z'}$. This proves~\eqref{lowwin:dense:pair}.

Repeat the stages of Section~\ref{lowwin:count} on the first $j$ rational pairs with $z_i=\lambda_i^2R(q_i)+1/j$. Require $LM\le\lceil4\beta G^{3/2}\rceil$ at each stage, possible since $LM\sim2\beta G^{3/2}$ for each fixed family. At most $UkN\le2nLM$ bits determine the game. Thus
\[
 \log|\operatorname{supp}B'\cup\operatorname{supp}L'|
 \le2n\lceil4\beta G^{3/2}\rceil\log 2\le18H_n
\]
for $G\ge1$, using $\beta\le2$. Approximation from above gives~\eqref{lowwin:pair}, and mixing gives~\eqref{lowwin:single}. Taking $\lambda=d=1$ and letting $q\uparrow q_*$ after the lower limit in $n$ gives the same constant as~\eqref{lowwin:closed}.

\subsection{Equal weights on distinct binary games}\label{lowwin:uniform}

The sparse construction in Section~\ref{lowwin:count} mixes uniform laws on local tables. Different labels can produce the same game, so mixing those laws need not give equal weights to distinct games. Here we remove this multiplicity. This extension uses the transcript-restricted version of~\eqref{lowwin:pair} proved in that section.

Fix $h$ as in Theorem~\ref{thm:window-lower} and any $0<\eta_n\le1/2$ with $\log(1/\eta_n)=o(G^2)$. There is a uniform law $U_n$ on a set of distinct binary games with the same log support bound as in that theorem such that for each fixed $0<q<2\beta$ and $\lambda>0$,
\begin{equation}\label{lowwin:unif}
 \Pr_{U_n}\{T\le qH_n\}
 \le \eta_n+\exp(-\Omega(G^2))
 +\eta_n^{-1}n^{\lambda^2 R(q)+o(1)} e_{U_n}(\lambda).
\end{equation}
Thus $\eta_n=1/G$ preserves the lower bound $q_*$ on the normalized limit inferior at $\lambda=1$ and average error probability at most $1/n$.

\paragraph{Rounding the weights.}
Use the sparse construction at $m_0=n-\lfloor n/G\rfloor$, with $G'=\log m_0=G-o(1)$. Use $h^-(m)=\inf_{u\ge m}h(u)$ in place of $h$. It tends to infinity, is eventually at most $\log\log m$, and satisfies $h^-(m_0)\le h(n)$. Put
\[
 P=(1-\eta_n)B_{m_0}+\eta_n L_{m_0},\qquad
 N_0=|\operatorname{supp} B_{m_0}|.
\]
The baseline is uniform on its $N_0$ games. Its tables are independent and uniform on their allowed configurations, and entries against default actions determine all bits. An alternative changes at most one of at most $n^2$ tables, each having at most $2^{G^2}$ possible configurations by the stage thresholds in Section~\ref{lowwin:count}. The remaining tables have between $N_0/2^{G^2}$ and $N_0$ equiprobable configurations. Thus, even after mixing,
\[
 |\operatorname{supp} P|\le N_0 e^{2G^2},\qquad
 P(A)\le e^{G^2}/N_0
\]
for large $n$. Assign $m_A=\lceil N_0 e^{G^3}P(A)\rceil\le e^{2G^3}$ copies to each support point. The law proportional to $m_A$ differs from $P$ by at most $e^{2G^2-G^3}$ in total variation, by summing the rounding errors.

\paragraph{Distinguishing the copies.}
Put zeros in the new rows against old columns and ones in the new columns against old rows. Both old optimal strategies keep their guarantees for any filling of the new square. Partition that square into $d_0'\ell'$ disjoint sets of $b'$ cells each, leaving unused cells zero, where
\[
 d_0'=\lceil3G^2\rceil,\qquad \ell'=\lceil G\rceil,\qquad
 b'=\left\lfloor\frac{(n-m_0)^2}{d_0'\ell'}\right\rfloor=n^{2-o(1)} .
\]
Put one $1$ per set, indexing its position by $\mathbb Z/b'\mathbb Z$. Write the copy number $0\le t<m_A$ in $d_0'$ base-$b'$ digits, padding with zeros. This is possible because $(b')^{d_0'}>e^{2G^3}$. For each digit use $\ell'$ sets and require their positions to sum to the digit modulo $b'$. For every $A,t$ use all $(b')^{d_0'(\ell'-1)}$ fillings. The resulting games are distinct and their uniform law induces weights proportional to $m_A$. The extra log support is $O(G^4)$, including the copy counts. The difference between the allowed bounds at $n$ and $m_0$ is at least $30(n-m_0)G^{5/4}h(n)\log G$, which absorbs this cost.

\paragraph{What a short transcript reveals.}
A simulator on $A$ generates all positions independently and uniformly, without knowing $t$ or $m_A$. It answers every query in the new cells itself. Fix $A,t$ and the private tape of the simulated algorithm. Compare transcripts through $Q_0'=\lfloor qH_n\rfloor$ distinct queries, counting both old and new cells. After the last such query allow computations and repeated queries until an output or a request for a new entry. Mark an infinite continuation using only known answers as failure. The transcript now determines the low-cost event and its intersection with failure for fixed $A$.

Call a set hit when its $1$ has been read. Conditional on an exact simulated transcript, the positions in unhit sets remain independent uniform variables on their allowed subsets, each of size at least $b'-Q_0'$. Hit positions are fixed. If a digit has at least $\lfloor\ell'/2\rfloor$ unhit sets, the probability of each possible sum differs from $1/b'$ by at most
\[
 (2Q_0'/b')^{\lfloor\ell'/2\rfloor}.
\]
Indeed, each unhit law is the uniform measure plus a signed measure of mass zero and $\ell_1$ norm at most $2Q_0'/b'$. In the convolution every mixed term vanishes and the product of these norms bounds the last term.

The real law conditions the simulated law on the specified sums. If every digit has at most $\lceil\ell'/2\rceil$ hits, the ratio of real to simulated transcript probabilities is $1+O(\exp(-\Omega(G^2)))$. Multiply the conditional probability of each required sum by $b'$ and take the product over digits, using $Q_0'/b'=n^{-1+o(1)}$. In the simulation each fresh query has conditional probability at most $1/(b'-Q_0')$ of a new hit. The probability of reaching $r'=\lceil\ell'/2\rceil$ hits in total is at most
\[
 \binom{Q_0'}{r'}(b'-Q_0')^{-r'}\le\exp(-\Omega(G^2)).
\]
The ratio bound still applies at the first transcript reaching this threshold, so the real probability is also exponentially small. Thus the two truncated laws differ by $\exp(-\Omega(G^2))$ in total variation uniformly in $A,t$ and the tape.

\paragraph{Transferring the error bound.}
Let $\mathcal D$ mean that at most $qH_n$ distinct queries were made, including those answered by the simulator. For any fixed $q<q'<2\beta$ this event eventually implies at most $q'H_{m_0}$ queries on $A$, since $H_n/H_{m_0}\to1$. An error at tolerance $\lambda/(2\sqrt{G'})$ implies one at $\lambda/(2\sqrt G)$. Apply the restricted version of~\eqref{lowwin:pair} to the simulator, multiply by $1-\eta_n$ and bound the contribution of all alternatives on the left by $\eta_n$. Taking $q'\downarrow q$ in the exponent gives
\[
 \Pr_P(\mathcal D)\le
 \eta_n+\exp(-n^{1-o(1)})+
 \eta_n^{-1}n^{\lambda^2 R(q)+o(1)}e_P(\lambda,\mathcal D),
\]
where the error uses the $n$-dimensional tolerance. Both probabilities transfer to $U_n$ up to $\exp(-\Omega(G^2))$ by rounding and transcript comparison. The restriction to $\mathcal D$ is essential here, since a longer run could decode the copy number. As $\log(1/\eta_n)=o(G^2)$, the error remains exponentially small after multiplication. Dropping the restriction on failure proves~\eqref{lowwin:unif}.

\clearpage
\section{The critical upper bound on one adaptive query tree}\label{sec:critical-window}

Sections~\ref{crit:I}--\ref{crit:VII} prove Lemma~\ref{lem:core-test}. Together with Section~\ref{sec:window-proof} they imply the estimation rate of Theorem~\ref{thm:window}. Section~\ref{crit:blocks} gives the block reduction used in Theorem~\ref{thm:interpolation} and in Lean. Section~\ref{crit:cover-proof} independently proves the covering bound of Lemma~\ref{lem:core-cover}. The stronger prior of Appendix~\ref{sec:critical-lower} is unnecessary for these arguments.

\paragraph{What the tree can see.}
Fix a bin of counterexamples and a public training record. The only input-dependent information available at execution is in that record and the public history $H$ of validation. The tree chooses the pattern of a partial read using $\pi(H)$ in~\eqref{crit:I:2}. For analysis we introduce extra fields. The distinctions below matter when changing the law of a draw.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lp{.84\linewidth}@{}}
\toprule
Object & Meaning at a validation step\\
\midrule
$X,q$ & Hidden law and its fixed sparse witness proxy.\\
$W_j,R_j$ & Private prefix of witness information and its refinement by reports on the current sample. Neither enters $\pi(H)$.\\
$P$ & Tilted visits, with fresh sample and pattern redrawn from their original law given $H,X$. Its mass $M$ is the expected number of active steps.\\
$F,T_\ell$ & Actual tilted full reads and partial reads ending at $\ell$, respectively, each scaled by the reciprocal of its original probability.\\
$S$ & Shared mass of $F,T_\ell$ on $(H,X,Z)$, with the conditional pattern law of $T_\ell$. It depends on $\ell$.\\
$K,K_\ell$ & Mean of $Z$ given the public prefix and auxiliary index under $S$, and the coordinatewise predictor under $T_\ell$ from \S\ref{crit:I-s5}.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The only prediction bound needed in the last comparison.}
Put $Y=Ma+P\gamma$, $A_*=Y+nG$. First read \S\ref{crit:I} and \S\ref{crit:VII} with~\eqref{crit:I:5} as a hypothesis. If the public leaves overlap with Bayes error at least $n^{-b-6}$, then
\[
 P(q^\top K_\ell)^2\lesssim\rho_\ell^{-1/2}A_*
 \quad\Longrightarrow\quad
 AnG/4\le Y,\qquad 0.99Y\le C\sqrt{nG A_*}+o(nG).
\]
The first inequality follows from~\eqref{crit:I:3} and the bin. The second uses the change of measure and the posterior bound of Lemma~\ref{lem:core-drift}. The constants are independent of the step multiplier $A$. Taking $A$ large and then $n$ large gives the contradiction.

\paragraph{Where to check the hypothesis.}
Section~\ref{crit:VI-s5} transfers the estimate from $S$ to $P$. The single-position calculation it cites from \S\ref{crit:VII-s1} uses only~\eqref{crit:I:4} and boundedness. Thus it does not presuppose~\eqref{crit:I:5}. For the estimate on $S$, the following three steps all concern one tree.
\begin{enumerate}
\item The fit obtained using~\eqref{crit:II:6} controls the first hit and later reports. Iterating the fit keeps every positive address it uncovers. Equation~\eqref{crit:IV:4} bounds the entropy of one record for the entire path.
\item Lemma~\ref{lem:core-chain} bounds the information after a hit relative to the prefix at that hit. Summing over levels gives~\eqref{crit:V:9} without a separate cost for the hit index at every later level.
\item Lemma~\ref{lem:core-stop} combines all corrections from that hit in~\eqref{crit:VI:2}. Section~\ref{crit:VI-s3} merges repeated endpoints before squaring. Adding the resulting four costs gives~\eqref{crit:VI:9}.
\end{enumerate}

\clearpage
\subsection{A one-sided test and its query tree}\label{crit:I}

\subsubsection{The testing problem}\label{crit:I-s1}
We work with the finite family of Lemma~\ref{lem:core-test}. Write $G=\log n$, take $a\asymp G^{-1/2}$ and fix $b\ge3$. A negative law is a \emph{counterexample}, with witness $p$. Constants may depend on $b$ and the fixed bounds on $a\sqrt G$, uniformly in the family. We choose the step multiplier $A$ last. Unless marked by a subscript or a little-$o$ term, all estimates are uniform in $A$.

\subsubsection{Grouping counterexamples and training in public}\label{crit:I-s2}
Fix a witness \(p\) for each counterexample and put \(\gamma=-\mathbb E p^\top Z\in[0,1]\). Group counterexamples by \(\gamma\), first in \([0,a]\), then in \((2^{r-1}a,2^ra]\) for \(r\ge1\) until the bins cover \(1\). Write \(a'=2^ra\) for the right endpoint, using \(r=0\) for the first bin. Each bin tests all positive inputs against the counterexamples in that bin. Accept only if every bin accepts. A budget of \(O_b(nG/a')\) reads per bin suffices for the total cost bound since \(\sum_{a'}1/a'\le2/a\).

Before training, \S\ref{crit:II-s1} lets us fix for each counterexample a probability vector \(q\) of denominator \(D=2^{\lceil\log_2(200/a)\rceil}\) such that
\[
 |q^\top\mathbb E Z+\gamma|\le a/100,\qquad
 \mathbb E(q^\top Z)^2\le\gamma+1/D. \tag{I.1}\label{crit:I:1}
\]
Use two independent public batches in each bin. The fit below uses the second batch. The first can be reserved for a preliminary screen or ignored. The public training in Sections~\ref{crit:II} and~\ref{crit:III} uses a total of \(O_b(G/a')\) full samples per bin. For each fixed training record, the validation tree retains all positive inputs and those counterexamples in the bin that satisfy the training conditions of \S\ref{crit:III}. We bound the probability of an exceptional record separately for each fixed counterexample under its original law. The designer has the finite input list and the witnesses. At execution time the tree needs only the public record. It need not know the true input, its bin or which conditions it satisfies. If one class is empty, we may immediately select the other.

\subsubsection{Public actions and a posterior fixed point}\label{crit:I-s3}
Fix a bin, a public training record and any prior on the two retained classes of inputs. Validation runs for at most \(J_*=\lceil A nG/a'\rceil\) steps. Give each path a budget of \(\lceil A_1 J_*\rceil\) reads and stop before a step if fewer than \(n\) remain. Set
\[
 \begin{gathered}
 k=\lceil2\log_2G\rceil-1,\\
 \rho_\ell=2^{-\ell-1},\qquad s_\ell=\lceil n\rho_\ell\rceil,\qquad
 R_\ell=32n\rho_\ell^{15/16}\qquad(0\le\ell\le k).
 \end{gathered}
\]
Each step takes a fresh sample. The menu consists of a full read with probability \(1/(4n)\), a partial read ending at stage \(\ell\) with probability \(1/R_\ell\) for each \(\ell\), and a null action with the remaining probability. The nonnull probabilities sum to \(O(G^2/n)\).

Write \(H\) for the public history before the step, including the step number. Each node specifies a probability vector \(\pi=\pi(H)\). A partial read runs through stages \(k,k-1,\ldots,\ell\) on the same sample. At stage \(u\) it performs two operations.
\begin{enumerate}
\item Independently select each coordinate \(i\) with probability \(\min\{1,(2n\rho_u\pi_i-1)_+\}\) and read all selected coordinates. This always reads the mandatory set \(H_u=\{i:\pi_i\ge1/(n\rho_u)\}\).
\item Draw two successive independent groups of \(s_u\) positions each, uniformly with replacement from \([n]\), and read the coordinates at these positions.
\end{enumerate}
Let \(\mathcal D_0\) denote the selection flags and positions for all stages. Under the original kernel, conditional on the history and input, the pattern \(\mathcal D_0\), action type and fresh sample are independent. A public edge records the action type, including the null type, the executed portion of the pattern and the observed values. Caching within a step limits the cost to \(n\) reads. At most \(2n\rho_u\) coordinates have positive selection probability at stage \(u\). Since \(s_u\le2n\rho_u\) for large \(n\), a partial read ending at \(\ell\) costs at most \(C n\rho_\ell\) by geometric summation. Thus the conditional expected cost per step under the original kernel is at most an absolute constant \(C_0'\), using \(\sum_\ell\rho_\ell^{1/16}=O(1)\).

\paragraph{A common law on public histories.}
Write \(p_v^+,p_v^-\) for the joint masses of leaf \(v\) and the respective input classes, including their prior weights. Choosing the larger mass gives Bayes error
\[
                         \Omega=\sum_v\min(p_v^+,p_v^-).
\]
When \(\Omega>0\), define a tilted law on each side. First draw a leaf with probability \(\min(p_v^+,p_v^-)/\Omega\), then draw the hidden input \(X\), full samples and remaining hidden variables from the original conditional law on that side given the leaf. The tilted laws agree on the entire public trajectory. We require every node with positive tilted visit mass to satisfy
\[
                   \pi(H)=\mathbb E_-[q\mid H], \tag{I.2}\label{crit:I:2}
\]
where the subscript refers to the tilted counterexample law. The conditioning includes no auxiliary labels introduced in the analysis.

\paragraph{Backward construction.}
List every possible record in advance, including patterns that have probability zero under some trial choice of \(\pi\). For each input, the likelihood of a history factors into common probabilities of action types and patterns, and input-dependent probabilities of the observed values. The latter are coordinate marginals on the recorded sets for the successive fresh samples. They do not involve the common action probabilities. The record and the budget determine stopping. Omitting the past common factors thus gives relative input masses, and tells us whether both classes have positive mass, independently of the rules eventually chosen at ancestors.

Fix the rules in reverse order of depth. At a node with positive relative mass on both sides, keep all descendant rules fixed and vary the current \(\pi\). From the relative input masses compute the resulting masses \(p_v^\pm(\pi)\) at descendant leaves. For each leaf let \(\bar q_v\) be the posterior mean of \(q\) on the counterexample side computed with all common factors omitted. Take it arbitrarily if that side has zero relative mass. The map
\[
 \pi\ \longmapsto\quad
 \frac{\sum_v\min\{p_v^+(\pi),p_v^-(\pi)\}\,\bar q_v}
      {\sum_v\min\{p_v^+(\pi),p_v^-(\pi)\}}
\]
acts continuously on the probability simplex. Indeed, each leaf mass varies continuously with the current pattern probabilities, while \(\bar q_v\) is fixed and receives weight zero whenever the counterexample mass vanishes. The continuation taking only null actions until stopping keeps the denominator positive. Choose a fixed point by Brouwer's theorem and use arbitrary rules at the other nodes. Restoring past common factors scales the numerator and denominator equally. Hence \eqref{crit:I:2} holds at every node of positive tilted mass. The construction uses only public information during execution.

\subsubsection{Visit tables and the divergence budget}\label{crit:I-s4}
Suppose for a contradiction that \(\Omega\ge n^{-b-6}\), and let \(B=\log(1/\Omega)\le(b+6)G\). Sum the tilted probabilities of visiting public histories over all active steps, and denote the resulting mass by \(M\). A visit table is a finite nonnegative measure. We write \(PZ\) for integration against \(P\), with powers inside the integral, so \(Pf^2=\int f^2\,dP\). Use \(H^2(\mu,\nu)=\sum(\sqrt\mu-\sqrt\nu)^2\) and define \(\mathcal D(\mu\Vert\nu)\) by summing \(u\log(u/v)-u+v\) over pairs of atom masses. For probability laws we also write \(\mathrm{KL}\) for relative entropy.

\begin{itemize}
\item At each visited history, draw \(X\) from the tilted posterior on the given side. Conditional on \(H,X\), redraw an independent sample \(Z\) and pattern from the original kernel. Summing with the visit weights gives the reference tables \(P\) on counterexamples and \(P^+\) on positive inputs. Neither includes a factor for the action type.
\item From the actual tilted visits on the counterexample side, keep only full reads and multiply their masses by \(4n\) to form \(F\). Keep only partial reads ending at \(\ell\) and multiply by \(R_\ell\) to form \(T_\ell\). Complete the unused pattern independently according to the original kernel, retaining the full sample under the actual tilted joint law. Define the positive tables analogously.
\end{itemize}
All tables may be augmented afterwards by independent uniform auxiliary indices for the stages.

On either side the tilted joint law has density at most \(1/\Omega\) relative to the original joint law with the prior, so its relative entropy is at most \(B\). Reveal the hidden input first and then, step by step, the action type, full sample and pattern. Pad with deterministic fields after stopping. The entropy chain rule bounds the sum of the conditional divergences over steps by \(B\). The reference kernel at each step depends on the past only through \(H,X\). By convexity we can average over the remaining hidden past given \(H,X\). Thus the actual visit table has divergence at most \(B\) from the reference table redrawn with the action type included. This retains the cost of changing the masses of the action types.

Restricting to any one type keeps a nonnegative summand of this divergence. Scaling both measures by the same factor scales the divergence by that factor. Applying \((\sqrt u-\sqrt v)^2\le u\log(u/v)-u+v\) pointwise gives
\[
 \begin{aligned}
 H^2(F,P)&\le\mathcal D(F\Vert P)\le 4nB,\\
 H^2(T_\ell,P)&\le\mathcal D(T_\ell\Vert P)\le R_\ell B,\\
 P1&=M,\qquad J_*/2\le M\le J_* .
 \end{aligned}\tag{I.3}\label{crit:I:3}
\]
The same bounds hold on the positive side. To see the lower bound on \(M\), apply \(u\le2v+2(\sqrt u-\sqrt v)^2\) to the unscaled tables with the action type included. The step cost is at most \(n\), so the tilted expected cost is at most \(2C_0'J_*+2nB\). Early stopping requires at least \(A_1J_*-n\) reads. Since \(A\ge1\) and \(a'\le2\), a sufficiently large \(A_1\) depending only on \(b\) and the menu constants makes the early stopping probability at most \(1/2\). The expected number of steps is therefore at least \(J_*/2\). In particular \(M=O_A(nG^{3/2})\).

Put
\[
 D_*=P\gamma,\qquad Y=Ma+D_*,\qquad A_*=Y+nG .
\]
In every bin \(Y\ge Ma'/2\), using the \(Ma\) term for the first bin and \(\gamma>a'/2\) in the others. Also \(P(q^\top Z)^2\le D_*+M/D\) by \eqref{crit:I:1}. The same pointwise inequality for \(u,v\) transfers bounded second moments between the tables using \eqref{crit:I:3}. In particular \(T_\ell1\le2M+2R_\ell B\).

\subsubsection{Predicting at a random position}\label{crit:I-s5}
Fix \(\ell\) and abbreviate \(T=T_\ell,\ \rho=\rho_\ell,\ x=nG\rho^{-1/16}\). Select an independent uniform index in the second group at this stage. Let \(O\) consist of the index and the public record from \(H\) up to, but excluding, the draw at this index. Write \(I\) for the position drawn there. Define
\[
             (K_\ell)_i=\mathbb E_{T_\ell}[Z_i\mid O,I=i] .
\]
Use the true value for every coordinate already observed, even on null records. For unobserved coordinates use zero on conditioning events of zero mass. Whenever we evaluate \(K_\ell\) on another table, we form the record of a partial read ending at \(\ell\). Keep only the pattern and answers needed for that action and set its type accordingly. This convention also applies when a full read or a denser partial read simulates a sparser one.

Under the reference kernel each successive position is uniform given \(H,X,Z\) and previous draws. Expand the pattern divergence in \eqref{crit:I:3} in draw order. Retaining only the second group at stage \(\ell\) and averaging its \(s_\ell\) terms gives
\[
 T\,\mathrm{KL}\!\left(\mathcal L_T(I\mid O,X,Z)\,\Vert\,
                   \mathrm{Unif}([n])\right)\le R_\ell B/s_\ell
                           \lesssim x/n. \tag{I.4}\label{crit:I:4}
\]
One may add to the conditioning any analysis labels determined by \(H,X\) and the fixed training record. The auxiliary index plays no role in the query decisions.

For the comparison in \S\ref{crit:VII}, the only properties of \(K_\ell\) needed are its definition, its visibility from the public record and auxiliary index, and the bound
\[
                P(q^\top K_\ell)^2\lesssim \rho_\ell^{-1/2}A_* . \tag{I.5}\label{crit:I:5}
\]
The constant in \eqref{crit:I:5} must be independent of \(A\). Sections~\ref{crit:II}--\ref{crit:VI} establish this estimate. We reserve \(K\) without a subscript for a conditional mean on a shared subtable.

\subsection{One fitted path for detection and reporting}\label{crit:II}

A predictor that first crosses its threshold can overshoot it by an arbitrary factor. We need its squared value at that instant and a different loss for the subsequent reports. One sequence of constrained fits controls both. The key is to retain the squared movement of consecutive fits in the empirical bound~\eqref{crit:II:6}. A large overshoot on a deleted sample forces a large movement on that same sample after reinsertion.

\subsubsection{Preserving the mean by stratified sampling}\label{crit:II-s1}

Fix a counterexample with sample law \(\mu\) on \([-1,1]^n\), write \(\bar z=\mathbb E_\mu Z\), and let \(p\) be its witness, so \(p^\top Z\le0\) almost surely and \(\gamma=-p^\top\bar z\). For \(G=\log n\) and \(a\asymp G^{-1/2}\), put
\[
 m=\lceil\log_2(200/a)\rceil,\qquad D=2^m=O(\sqrt G),\qquad
 \varepsilon=G^{-10}.
\]
We can fix a probability vector \(q\) of denominator \(D\) with
\[
 |q^\top\bar z+\gamma|\le 2/D\le a/100,\qquad
 \mathbb E_\mu(q^\top Z)^2\le\gamma+1/D. \tag{II.1}\label{crit:II:1}
\]
Order the coordinates by increasing \(\bar z_x\) and partition \([0,1)\) into consecutive intervals of lengths \(p_x\) in this order. Independently sample one uniform point in each of the \(D\) equal strata of \([0,1)\), and let \(q\) be the empirical distribution of the resulting addresses. The sum of the essential oscillations of \(\bar z_x\) within the strata is at most two by monotonicity. Hence the first bound holds for every draw avoiding endpoints. Conditional on \(Z\), the mean of \(q^\top Z\) over these draws is \(p^\top Z\) and its variance is at most \(1/D\). Since \((p^\top Z)^2\le-p^\top Z\), the second bound holds in expectation over the draws. Fix a realization satisfying both bounds before training.

Keep the \(D\) sample slots, including repeats. The multiplicity record (or histogram) \(W_*\) gives the multiplicity of the address in each slot, omitting the address itself. For \(0\le j\le m+1\) write
\[
 q^{[j]}_x=q_x\mathbf1_{\{q_x>2^{-j}\}},\qquad
 W_j^0=(W_*,q^{[j]}),\qquad E_j=\sum_{x:q_x\le2^{-j}}q_x^2 .
\]
Thus \(q^{[0]}=0\) and \(q^{[m+1]}=q\), including atoms of mass exactly \(1/D\). The multiplicities determine all \(E_j\), since an address of multiplicity \(u\) occurs in \(u\) slots. Let \(\mathcal C_j\) consist of the probability vectors \(v\) agreeing with \(q\) where \(q^{[j]}\) is positive and satisfying
\[
                  \sum_{x:q_x\le2^{-t}}v_x^2\le E_t\qquad(0\le t\le j).
\]
These compact convex sets are nested, contain \(q\), and are determined by the respective \(W_j^0\).

\clearpage
\subsubsection{A uniform guarantee for each interval}\label{crit:II-s2}

In a bin with right endpoint \(a'\), \eqref{crit:II:1} gives \(\mathbb E_\mu(q^\top Z)^2\le 2a'\). All fits use the second batch of \(N=\lceil4G/a'\rceil\) independent full training samples \(Z_1,\ldots,Z_N\). At each stage take the thresholds \(b_j\) of Section~\ref{crit:III-s1}. We need only \(b_j>0\) and \(b_{j+1}=b_j/\sqrt2\) here. Fix an interval \((b,e]\subseteq(0,m+1]\) with integer endpoints, where \(b\) denotes the local left endpoint. Supply sets
\[
 S_{b+1}\subseteq\cdots\subseteq S_e\subseteq\operatorname{supp}q
\]
with their masses. A replay can enlarge the sets by inspecting the fixed witness as described in Section~\ref{crit:II-s5}. Call the sets stable if this replay adds no address.

\begin{lemma}[One prefix for two losses]\label{lem:crit-first-hit}
For each fixed counterexample and \(c>0\), except on a training event of probability \(O_c(n^{-c})\), the following holds simultaneously for all stages, intervals and supplied sets. For each such choice one index \(d_*\in[N]\) with \(d_*>N/2\) selects fits \(v_j\in\mathcal C_j\) trained on the first \(d_*-1\) samples. They agree with \(q\) on \(S_j\). For stable sets they can be recovered through level \(j\) from the training record, stage, interval, \(d_*\), \(W_j^0\) and the supplied sets with masses through that level, and satisfy
\[
 (v_j)_x=q_x\quad(x\in S_j),\qquad
 (v_j)_x\le\varepsilon\quad(x\notin S_j). \tag{II.2}\label{crit:II:2}
\]
For all supplied sets, on a fresh sample \(Z\sim\mu\), write \(y_j=v_j^\top Z\) and \(\tau=\min\{j\in(b,e]:|y_j|\ge b_j\}\), with \(\min\varnothing=\infty\). Then
\[
 \mathbb E_\mu\left[
   \sum_{j=b+1}^e \mathbf1_{\{\tau=j\}}y_j^2
   +\sum_{j=b+1}^e b_j|y_j|\mathbf1_{\{|y_j|\ge b_j\}}\right]
      \lesssim_c a'. \tag{II.3}\label{crit:II:3}
\]
The choice of sets can use the public history after training whenever the conditional law of the fresh sample remains \(\mu\).
\end{lemma}

\subsubsection{An empirical bound that retains the jumps}\label{crit:II-s3}

Fix the stage, interval and sets before training. Impose all zero-coordinate caps from the outset, even though they are hidden during replay. For \(b<j\le e\) set
\[
 \mathcal F_j=\{v\in\mathcal C_j:v_x=q_x\ (x\in S_j),\
                         v_x\le\varepsilon\ (q_x=0)\}.
\]
These sets are nested and contain \(q\). For a multiset \(\mathcal M\) of samples define
\[
 \begin{aligned}
 \phi_j(x)&=\tfrac12x^2+\frac{|x|^3}{2(b_j+|x|)},&
 \psi_j&=\phi_j-\phi_{j-1},\qquad \phi_b=0,\\
 f_j(v;\mathcal M)&=8D_{\rm KL}(v\Vert\mathbf1/n)+
              \sum_{z\in \mathcal M}\phi_j(v^\top z),&
 v_j(\mathcal M)&=\arg\min_{v\in\mathcal F_j} f_j(v;\mathcal M).
 \end{aligned}\tag{II.4}\label{crit:II:4}
\]
Here and below multiset sums count occurrences. Strict convexity gives uniqueness. We have \(\phi_j''(x)=2-(b_j/(b_j+|x|))^3\), so \(\phi_j\) is \(1\)-strongly convex, \(|\phi_j'(x)|\le2|x|\), and each \(\psi_j\) is even, nonnegative and convex. For \(j>b+1\),
\[
 \psi_j(x)=\frac{(b_{j-1}-b_j)|x|^3}{2(b_j+|x|)(b_{j-1}+|x|)} .
\]
Using \(b_{j-1}=\sqrt2\,b_j\), and \(x^2/2\le\psi_{b+1}(x)\le x^2\) at the first level, gives
\[
 b_j|x|\mathbf1_{\{|x|\ge b_j\}}\le128\psi_j(x),\qquad
 \psi_j(y)\le125\psi_j(x)\quad (|y|\le5|x|).
 \tag{II.5}\label{crit:II:5}
\]

For a scalar path \(x=(x_{b+1},\ldots,x_e)\) put
\[
 S(x)=\sum_{j=b+1}^e\psi_j(x_j),\qquad
 U(x)=\sum_{j=b+2}^e(x_j-x_{j-1})^2 .
\]
Write \(x_j(z)=v_j(\mathcal M)^\top z\). The same empirical objective pays for both terms in
\[
 \sum_{z\in \mathcal M}\left[S(x(z))+\tfrac14 U(x(z))\right]
      \le 8G+\sum_{z\in \mathcal M}(q^\top z)^2 .
 \tag{II.6}\label{crit:II:6}
\]
Indeed, let \(V_j=f_j(v_j(\mathcal M);\mathcal M)\) and \(V_b=0\). At \(j=b+1\), the smooth loss is covered by \(V_j\). For \(j>b+1\), the new minimizer is feasible at \(j-1\). Evaluate \(f_{j-1}\) at the midpoint of the two minimizers. Optimality at \(j-1\), convexity of entropy and strong convexity of \(\phi_{j-1}\) give
\[
 V_j-V_{j-1}\ge
 \sum_{z\in \mathcal M}\left[\psi_j(x_j(z))+\tfrac14(x_j(z)-x_{j-1}(z))^2\right].
\]
Sum over \(j\) and compare \(V_e\) with \(f_e(q;\mathcal M)\), using \(\phi_e(x)\le x^2\).

\subsubsection{Deleting one occurrence and testing a fresh sample}\label{crit:II-s4}

Delete an occurrence \(z\) from \(\mathcal M\). Compare \(y_j=v_j(\mathcal M\setminus\{z\})^\top z\) with \(x_j=v_j(\mathcal M)^\top z\), using the same constraints in both fits. We claim
\[
                         |x_j|\le |y_j|\le5|x_j|.
\]
Adding the two optimality inequalities gives \(\phi_j(x_j)\le\phi_j(y_j)\), proving the first bound. For the other, write \(v,v'\) for the full and deleted minimizers, \(\Delta=\|v-v'\|_1\), and \(f\) for the deleted objective. Pinsker's inequality applied to the two endpoints relative to their mixture makes \(f\) \(8\)-strongly convex in \(\ell_1\). Hence \(f(v)-f(v')\ge4\Delta^2\) by applying the chord bound at \(v'\) and taking the one-sided limit. For \(v_t=(1-t)v+tv'\) and \(0<t<1\), the chord bound and optimality at \(v\) now give
\[
 4t(2-t)\Delta^2\le f(v)-f(v_t)
               \le \phi_j(x_j+t(y_j-x_j))-\phi_j(x_j).
\]
Divide by \(t\) and let \(t\downarrow0\). Since \(\|z\|_\infty\le1\), \(8\Delta^2\le2|x_j|\Delta\), which suffices.

\paragraph{The first hit after deletion.}
Let \(F(y)\) and \(I(y)\) denote the first and second sums in~\eqref{crit:II:3}. At a first hit \(j\), if \(j=b+1\), then \(y_j^2\le50\psi_j(x_j)\). If \(|y_j|\le30 b_j\), then \(y_j^2\le30b_j|y_j|\lesssim\psi_j(x_j)\) by~\eqref{crit:II:5}. In the remaining case
\[
 |x_{j-1}|\le |y_{j-1}|<b_{j-1}\le3b_j,\qquad
 |x_j|\ge |y_j|/5>6b_j .
\]
It follows that \(y_j^2\le100(x_j-x_{j-1})^2\). Only one jump is charged per deleted occurrence, even when its first hit changes on reinsertion. Thus
\[
              S(y)+F(y)\lesssim S(x)+U(x)/4 .
\]
The estimate also covers no hit, when \(F(y)=0\). For any path with \(|y_j|\le1\), \(S(y)\le\sum_j\psi_j(1)=\phi_e(1)\le1\) and \(F(y)\le1\).

\paragraph{Two orders of revelation.}
Let \(\mathcal M_r\) be the multiset of the first \(r\) samples and \(r_0=\lfloor N/2\rfloor\). Fix \(\kappa=2^{16}\) (any fixed \(\kappa\ge2\) suffices). For \(r_0<r\le N\) set
\[
 Y_r=\frac{S(y)+F(y)}{\kappa},\quad
 y_j=v_j(\mathcal M_{r-1})^\top Z_r,\qquad
 A_r=\mathbb E[Y_r\mid Z_1,\ldots,Z_{r-1}].
\]
In forward order \(A_r\) is the expected score on an independent sample. For the reverse order put
\[
                      \mathcal G_r=\sigma(\mathcal M_r,Z_{r+1},\ldots,Z_N).
\]
Given \(\mathcal G_r\), \(Z_r\) is uniform among the \(r\) occurrences of \(\mathcal M_r\). The deleted fit is determined by the remaining multiset. Thus \(Y_r\) is \(\mathcal G_{r-1}\)-measurable and by~\eqref{crit:II:6}
\[
 \mathbb E[Y_r\mid\mathcal G_r]\le
 \frac{C}{r}\left(8G+\sum_{d=1}^r(q^\top Z_d)^2\right).
\]

For \(0\le X\le1\) with conditional mean \(p\) given the past, the chord bounds for \(\exp(\pm X)\) give conditional expectations at most one for both \(\exp(X-2p)\) and \(\exp(p/2-X)\). Iterate and apply Markov's inequality with \(u=(c+4)G\). Applied to the witness squares, then to \(Y_r\) in reverse and forward order, this gives, except with probability \(3e^{-u}\),
\[
 \begin{aligned}
 \sum_{d=1}^N(q^\top Z_d)^2&\le4Na'+u,\\
 \sum_{r>r_0}Y_r&\le2\sum_{r>r_0}\mathbb E[Y_r\mid\mathcal G_r]+u,\\
 \sum_{r>r_0} A_r&\le2\sum_{r>r_0}Y_r+2u .
 \end{aligned}
\]
Since \(Na'\le4G+2\) and \(\sum_{r>r_0}1/r\le1\), the last sum is \(O_c(G)\).

\paragraph{A single prefix.}
For a path \(y\) with first hit \(\tau\), let \(B(y)=\sum_{\tau\le j\le e} b_j^2(2+\lfloor |y_j|/b_j\rfloor)\), the weighted word length used in Section~\ref{crit:III}. The geometric series beginning at the first hit gives \(B(y)\le4F(y)+I(y)\), and~\eqref{crit:II:5} gives \(I(y)\le128 S(y)\). Select \(d_*\) minimizing the fresh expectation of \(F+I+B\) for the path fitted on \(\mathcal M_{r-1}\), over \(r_0<r\le N\), using a fixed rule for ties. Its expected cost is bounded by a constant times the average of \(A_r\), hence by \(O_c(G/N)=O_c(a')\). This choice uses the true law only in the analysis. Set \(v_j=v_j(\mathcal M_{d_*-1})\).

Each positive address is specified in the nested sets by its first level of inclusion or by absence. There are at most \((m+2)^D\) choices per interval. Including all stages and intervals still leaves \(\exp(o(G))\) choices. The union bound gives~\eqref{crit:II:3} for this fixed counterexample, without conditioning on the sets selected by the replay.

\subsubsection{Recovering the fit and enlarging the sets}\label{crit:II-s5}

Knowing every zero address would reveal the support of \(q\). We instead recover the exact fit at level \(j\) by checking small sets of addresses. Fix \(d_*\) and the current supplied sets. Retain \(\mathcal C_j\) and the constraints on \(S_j\). Begin with no zero caps, compute the minimizer of~\eqref{crit:II:4}, and inspect every coordinate above \(\varepsilon/2\). Impose \(v_x\le\varepsilon\) on each inspected zero address. Keep these caps when recomputing the minimizer and repeat. Inspections refer to the witness in the analysis and cost no matrix queries.

Put \(T_0=\lceil(8G+N)/(\varepsilon/2)^2\rceil+1\). After \(T_0\) passes the minimizer equals the fully capped fit. Indeed, once it satisfies every cap it stays fixed by uniqueness. If it still violates a cap after a pass, that coordinate was at most \(\varepsilon/2\) before the pass. The two minimizers differ by more than \(\varepsilon/2\) there. Strong convexity on the earlier feasible set increases the minimum by at least \((\varepsilon/2)^2\). The minimum starts nonnegative and is bounded by \(8G+N\) by comparison with \(q\). One extra pass inspects all large coordinates of the final fit. The number inspected through these passes is at most \(2(T_0+1)/\varepsilon\) per level, polynomial in \(G\).

In one inner round run these inspections at all levels of the interval with the same tag \(d_*\). Record every pair of level and witness slot whose address was inspected at that level. Add its positive address to the supplied sets at that and all later levels of the interval. Recompute the tag and the fits and repeat, retaining all recorded pairs. There are at most \(D(e-b)\) strict increases of this set of pairs. At stability every inspected positive address at level \(j\) belongs to \(S_j\), proving~\eqref{crit:II:2}. Given the final tag, every inspection outside \(S_j\) can then be answered zero. The decoder needs no later truncation or set. This completes the proof of Lemma~\ref{lem:crit-first-hit}. \hfill\(\square\)

Section~\ref{crit:IV} reconstructs the sets and tags across visits to the tree. The union bound already covers the resulting choices. On the reference table \(P\), conditioning on \(H,X\) leaves \(Z\) with law \(\mu\). Each segment therefore incurs its fresh-sample cost once. When transferring this estimate to a tilted table we use a bounded function of the entire segment.

\subsection{Dyadic segments and integer reports}\label{crit:III}

The same scalar prediction triggers a report and supplies its digits. We reset the reporting rule at each segment boundary. The lengths of the segments depend only on the witness multiplicities and the stage.

\subsubsection{Weights and the partition into segments}\label{crit:III-s1}

At a stage of density \(\rho=\rho_\ell\), put
\[
 \eta=\sqrt\rho,\qquad \theta_j=2^{-j},\qquad b_j^2=\theta_j/\eta .
\]
The weight of the step from \(j\) to \(j+1\) in the partition is \(\alpha_j=2^{j+1}E_j\). We have
\[
 \sum_{j=0}^m\alpha_j\le4,\qquad
 \sum_{j=b+1}^e E_{j-1}/\theta_j=\sum_{j=b}^{e-1}\alpha_j .
 \tag{III.1}\label{crit:III:1}
\]
Indeed, each mass \(u>0\) contributes \(u^2\sum_{j:2^ju\le1}2^{j+1}\le4u\). The second identity explains the choice of weights. If two consecutive vectors belong to \(\mathcal C_{j-1}\) and \(\mathcal C_j\), they agree on the old truncation and each has remaining squared norm at most \(E_{j-1}\).

Let \(h\) be the first integer \(j\ge1\) with \(2^j\eta\ge1\), capped at \(m+1\). Then \(2^h\le2/\eta\) and \(2^{-h}\le\eta\) whenever \(h<m+1\). We partition \((h,m+1]\) into single steps and \emph{light segments} \((b,e]\) of length at least two with \(\sum_{j=b}^{e-1}\alpha_j\le\eta\). This needs only \(O(1/\eta)\) slots indexed the same way for every histogram.

For an explicit partition take \(N_0=\lceil4/\eta\rceil\), set \(p_0=h\), and put
\[
 p_r=\max\left\{t\in[h,m+1]\cap\mathbb Z:
                \sum_{j=h}^{t-1}\alpha_j\le r\eta\right\}
                      \qquad(1\le r\le N_0).
\]
Then \(p_{N_0}=m+1\). Split each \((p_r,p_{r+1}]\) at \(\min(p_r+1,p_{r+1})\), reserving one slot for each piece. If the second piece is nonempty, its mass is at most \(\eta\). Indeed the cumulative mass through the first step is at least \(r\eta\), by maximality for \(r>0\) and nonnegativity for \(r=0\). Classify every piece of length one as a single step. An additional terminal slot \((m+1,m+1]\) is empty. The total number of slots is \(2N_0+1\le11/\eta\), including repeats. An empty slot entails no report and no change of depth. If \((m+1)\eta\le100\), one may simply use single steps throughout, padding to a common \(L_0=O(1/\eta)\). When \(h=m+1\) the entire range is empty.

\subsubsection{A common predictor for both losses}\label{crit:III-s2}

Call training good for this counterexample if Lemma~\ref{lem:crit-first-hit} holds simultaneously for the stated choices. Its failure probability is \(O_c(n^{-c})\). Take the stable supplied sets at the current history, constructed in Section~\ref{crit:IV}. In each nonempty segment use the fit of Section~\ref{crit:II} with the loss increments starting anew at its first level. Keep all earlier tail constraints in \(\mathcal C_j\). For depths outside the segments use the corresponding fit on \((0,m+1]\) with its own tag. These choices include every depth used in the address search.

For \(y_j=v_j^\top Z\), the same selected prefix that bounds the first hit gives
\[
      \mathbb E_\mu\sum_{b<j\le e}
          b_j|y_j|\mathbf1_{\{|y_j|\ge b_j\}}\lesssim_c a'.
      \tag{III.2}\label{crit:III:2}
\]
This is the second term in~\eqref{crit:II:3}. Thus if we denote the predictor used for a report by \(w_j\), the choice \(w_j=v_j\) works throughout. The tag and fitted path are fixed before observing the new sample and are common to every sampled position of the action.

\subsubsection{Restarting the reports at segment boundaries}\label{crit:III-s3}

Fix \(H\) before an action and take the nested labels \(W_j\) of Section~\ref{crit:IV}. The following fields are private to the analysis. In a light segment \((b,e]\), let \(\tau\) be the first hit of~\eqref{crit:II:3}. Set \(R_b=W_b\), and for \(b<j\le e\) let \(C_j=\tau\) if \(\tau\le j\), and \(C_j=*\) otherwise. At each \(j\ge\tau\) append the sign bit \(\mathbf1_{\{y_j<0\}}\), then \(\lfloor|y_j|/b_j\rfloor\) ones and a zero. Write \(L_j\) for this signed integer, retaining the sign bit even at magnitude zero. Earlier slots stay blank. Put
\[
                R_j=(W_j,C_j,L_{b+1},\ldots,L_j) .
\]
Within the segment these labels are nested and determined by \(H,W_j,Z\). Given \(H,R_j\), the scalar \(v_j^\top Z\) is known to within \(b_j\), using zero before the first hit and \(b_jL_j\) thereafter. A single step uses only \(R_j=W_j\) and makes no report. At each boundary discard the previous reports and start with the ordinary prefix again.

Given the first-hit information, each occupied slot is self-delimiting. Let \(\ell_j=2+\lfloor|y_j|/b_j\rfloor\) on such a slot and zero elsewhere. In each light segment,
\[
 \sum_{b<j\le e}\theta_j\ell_j\lesssim\eta
 \quad\text{for every sample},\qquad
 \mathbb E_\mu\sum_{b<j\le e}\theta_j\ell_j\lesssim_c\eta a'.
 \tag{III.3}\label{crit:III:3}
\]
Indeed the sum equals \(\eta B(y)\) from Section~\ref{crit:II-s4}. At a hit the two fixed bits per report together cost at most \(4\eta b_\tau^2\le4\eta y_\tau^2\), and they cost zero without a hit. Each magnitude costs at most \(\eta b_j|y_j|\mathbf1_{\{|y_j|\ge b_j\}}\). Summing and using~\eqref{crit:II:3} gives the expectation bound. Pointwise, only \(b_j\le1\) contribute to the magnitudes, and these thresholds sum to an absolute constant. The bound charges the actual reporting path and requires no estimate of its maximum squared prediction.

\subsection{Dynamic lists and recovery of permanent addresses}\label{crit:IV}

A full read can raise the posterior mass of a previously unlikely address. It can also change a fit, which may then expose a different positive address. We retain both discoveries. We show that a single short record suffices to recover every resulting prefix on a path. The posterior at a full read uses only the parent fields and that read.

\subsubsection{What a prefix reveals}\label{crit:IV-s1}

Fix the public training record, the validation tree and the tilted law on counterexamples. The following fields are private to the analysis. Write \(H\) for the public history before an outer action, \(X\) for the hidden input and \(Z\) for the complete sample for this action. Use the \(D=2^m=O(\sqrt G)\) sample slots of \S\ref{crit:II-s1}, with addresses \(z_1,\ldots,z_D\) and empirical distribution \(q=q(X)\). Recall that \(W_*\) gives the multiplicity \(Dq_{z_i}\) of each slot \(i\). Dividing the number of slots of multiplicity \(u\) by \(u\) recovers the number of addresses of that multiplicity. Thus \(W_*\) specifies the segmentation in every stage and has entropy \(O(D\log(D+1))=o(G)\).

For \(0\le j\le m+1\), the initial field \(W_j^0=(W_*,q^{[j]})\) reveals the masses strictly above \(2^{-j}\) and their addresses. Let \(k_j=|\operatorname{supp}q^{[j]}|\). Before action \(t\) we also have nested sets \(B_{t,j}\) of permanently fixed positive addresses, with their true masses. Write \(B_j^{\rm fix}=B_{t,j}\) at the current node. The ordinary prefix \(W_{j,t}\), abbreviated \(W_j\), contains \(W_j^0\) and the record of these sets, their masses and the selected predictors in all stages through level \(j\) at all times up to \(t\). Set \(W_{0,t}=W_*\). The prefixes are frozen throughout an action. In particular \(W_j\) depends only on \(H,X\), as the recursion below will show.

For the table bounds fix one stage. Let \(F^0\) retain only \(H,X,Z\) from the full read table, including its factor \(4n\). Use the shared subtable \(S\) of \S\ref{crit:V-s1}, with marginal \(S^0\le F^0\) on \(H,X,Z\). Write \(\mathcal P\) for the pattern and \(\xi\) for the independent uniform step in the second group. Given \(H,X,Z\), the table \(S\) uses the tilted pattern kernel \(\kappa\). Complete \(F^0\) to \(\widehat F\) with the original kernel \(\kappa_0\) and the same independent step law. Given \(H,Z\), this original kernel is independent of \(X\). The table bounds of \S\ref{crit:V-s1}, which use only the visit estimates of \S\ref{crit:I-s4}, give
\[
 \begin{aligned}
 \mathcal D(S\Vert\widehat F)
 &=\mathcal D(S^0\Vert F^0)+S^0\KL(\kappa\Vert\kappa_0)
   \lesssim nG,\\
 F^0 1+S1&\lesssim nG^2 .
 \end{aligned}                                                     \tag{IV.1}\label{crit:IV:1}
\]
For the mass bound use \(H^2(F,P)\lesssim nG\) and \(M\le nG^2\). The constants are independent of the fixed multiplier in the step limit for all sufficiently large \(n\). Conditional expectations normalize a nonzero table first. We integrate them against its original mass.

\begin{lemma}[Dynamic lists and pathwise recovery]\label{lem:crit-lists}
The prefixes can be chosen so that a single finite record \(\mathcal C\) on the complete path has \(\mathrm H(\mathcal C\mid U)=o(G)\) for every additional observation \(U\). At every time and level, \(H,W_j^0,\mathcal C\) determine \(W_j\). In each stage, for any fields
\[
 \sigma(H,W_j)\subseteq\mathcal R_j
       \subseteq\sigma(H,W_j,Z,\mathcal P,\xi),
 \qquad u_j=\E_S[q\mid\mathcal R_j],
\]
we have
\[
 S\sum_{j=1}^{m+1} b_j^{\rm bad}\lesssim nG,\qquad
 b_j^{\rm bad}=\sum_{x\notin B_j^{\rm fix}}
             u_{j,x}\ind_{\{u_{j,x}\ge G^{-5}\}} .
                                                                    \tag{IV.2}\label{crit:IV:2}
\]
In particular the field may include observations before the selected position and the first-hit and integer reports determined by \(H,W_j,Z\).
\end{lemma}

\subsubsection{One simultaneous update at each full read}\label{crit:IV-s2}

Number nodes by the number \(t\) of completed actions. Let \(A_t=(A_{t,j})_j\) be the input to retraining and \(B_t=\operatorname{cl}(A_t)\) its output. Start with \(A_0=\varnothing\) at all levels. The closure of \S\ref{crit:IV-s3} contains its input and is idempotent. It uses the same training data throughout the path.

At the root draw an auxiliary address \(A^\circ\sim q\) conditionally on \(X\), independently of the remaining randomness. No rule sees this draw. At a full read, including the last one, form every list from the \emph{parent's} fields before updating any level. For \(1\le j\le m+1\) put
\[
 p'_{j,x}=\Pr(A^\circ=x\mid H,W_j,\text{full read},Z),\qquad
 \mathcal L_j=\{x\notin B_{t,j}:p'_{j,x}\ge G^{-8}\}.
\]
Order each list by address. Its length is at most \(G^8\). Use zero scores on null conditioning atoms and empty lists on other action types. Set
\[
 A_{t+1,j}=B_{t,j}\cup
   \bigcup_{1\le i\le j}(\mathcal L_i\cap\operatorname{supp}q),
 \qquad B_{t+1}=\operatorname{cl}(A_{t+1}).
\]
This defines all parent fields by induction on \(t\), simultaneously over paths. We have \(A_t\subseteq B_t\subseteq A_{t+1}\) level by level. When there is no addition the output is unchanged. For each fixed \(j\),
\[
 F^0\sum_{x\in\mathcal L_j}p'_{j,x}
 =4n\,\E\sum_{\text{actual full reads}}\sum_{x\in\mathcal L_j}q_x
 \le4n .                                                         \tag{IV.3}\label{crit:IV:3}
\]
The equality is conditional expectation at the full read. The inequality holds because a positive address on the list enters \(B_{t+1,j}\) and never returns to a list at this level.

\clearpage
\subsubsection{Retraining and a single record for the path}\label{crit:IV-s3}

\paragraph{Closure.}
In one outer pass, start all stages and all their segments from the same nested input. Include the interval \((0,m+1]\) in each stage as a fallback for uncovered levels. Within a segment, take the current sets as the \(S_j\) of \S\ref{crit:II}. Choose its common training index \(d_*\) with fixed tie breaking. Run the half-threshold inspections of \S\ref{crit:II-s5} at every level. Add every positive address inspected to the set at its level and to all deeper sets of the segment. Repeat these inner rounds, reselecting the index, until stable. A zero answer affects the current fit but adds no permanent address. Merge the segment outputs by union, propagating additions to all deeper levels, and repeat the outer pass until stable. Use a final stable pass for the predictors. For a repeated endpoint we also allow the one-level fit immediately after it. At the extra level \(m+2\), the truncation is already \(q\), so the fit is \(q\). This level contributes no list or position charge.

Call \((j,i)\) occupied in a chain \(V\) if \(z_i\in V_j\). Each strict enlargement occupies a new pair. Thus at most \(P_0=D(m+2)\) strict rounds are possible in any inner loop or in the outer loop. Reapplying the procedure to its stable output changes nothing. At stability every positive address inspected is already fixed, so \eqref{crit:II:2} holds with \(S_j=B_{t,j}\). The training guarantee applies simultaneously to these data-dependent sets. We need no monotonicity of the fit as a function of an arbitrary input chain.

\paragraph{The clock and the lists.}
The record \(\mathcal C\) includes \(W_*\). For each level and slot store the ordinal of the full read on whose list the slot's address occurs and its rank in that list, or an absence symbol. By permanence there is at most one such occurrence. For both \(A_t\) and \(B_t\) store the first occupation time of each pair and the rank of its address in the corresponding set at that time, in address order. The clock for \(B_t\) counts the root and the children reached by full reads. The clock for \(A_t\) counts these times and their immediate successors. Indeed, an address first found during retraining at time \(t\) can enter the input at \(t+1\) even after a null action. The tick times are public. The indices of first occupation stay private. With \(N_F\) full reads they have at most \(2(N_F+1)\) ticks each.

\paragraph{One training table.}
At a retraining, the two occupation arrays specify which pairs enter during closure. For each such pair record the first outer round in which it enters and the rank of its address in that round's output set. This uses one entry per pair over the entire path, since \(B_t\subseteq A_{t+1}\).

For each stage, segment start and width, keep the following two arrays.
\begin{itemize}
\item For a pair entering in an outer round, record whether this segment acquires it in that round. If so, give its first inner round of occupation and, if inspected at its own level, the first inspection there. Specify the latter by inner round, sweep step and rank among the addresses inspected at that step. Occupation by propagation alone is allowed.
\item Store the training index of an inner round under the \emph{number} of occupied pairs in its segment input. Include the stable fit. This index is well defined along a path. For a fixed segment, its successive inner inputs are nested within one outer pass. The result of that pass lies in every later pass's input, even at another node. Hence equal counts give identical occupied pairs and identical sets, since all permanent addresses are positive. The fixed witness, training data and tie breaking then give the same index.
\end{itemize}
Repeated segments of the same shape use the same arrays. We also tabulate the final selected indices by stage, level and total occupation count of \(B_t\), by the same argument.

\paragraph{Decoding in chronological order.}
Fix \(j\). Given \(H,W_j^0,\mathcal C\), we reconstruct the private history through level \(j\) by induction on time. For the root the input is empty. For time \(t+1\), only closures through time \(t\) are used to recover the parent fields. The child history and these fields determine the same posterior lists through \(j\) as in the original construction. Their marked ranks give exactly the positive additions, hence the next input through \(j\). A first-occupation rank identifies the slot's address once its set is known. Thereafter we keep this identification. The multiplicities give the true masses.

It remains to decode the current closure. The clocks and outer round numbers give the occupation arrays at every outer round, including levels deeper than \(j\), without disclosing their addresses. Likewise the inner round numbers give the occupation counts for looking up \(d_*\). At levels through \(j\), replay each sweep step from the public training data, truncation, current sets and previously decoded answers. Sort each inspected set by address. Read only the marks of pairs entering in this outer round. Their ranks identify all newly inspected positive slots. A previously identified slot keeps its address. Any positive inspection at a level not already containing that address forces occupation in this outer pass, so no other positive answer is possible. This determines the next inner sets through \(j\). Merge the segments and use the recorded outer ranks to identify the new slots in the merged sets. Induction on the rounds now gives \(B_t\) through \(j\) and the selected predictors. No deeper address is needed, even if a deeper inspection changes the training index. This proves recovery on every path, including null paths with the specified conventions.

\paragraph{Entropy.}
All ranks, pass numbers, inspection steps and training indices have size polynomial in \(G\) by \S\ref{crit:II} and the list bound. Each segment table has \(O(P_0+1)\) entries. There are \(O((\log G)^3)\) triples of stage, start and width. For the clocks, given \(N_F\), each time costs \(O(\log(2+N_F))\) bits. By \eqref{crit:IV:1}, \(\E N_F=F^0 1/(4n)=O(G^2)\). Comparison with a geometric law of the same mean gives \(\mathrm H(N_F)\le 1+\log(1+\E N_F)\). Thus for every \(U\), the chain rule and Jensen's inequality give
\[
 \mathrm H(\mathcal C\mid U)
 \le\mathrm H(N_F)+\mathrm H(\mathcal C\mid N_F)
 \lesssim D(\log G)^5=o(G).                                    \tag{IV.4}\label{crit:IV:4}
\]
Neither the number of nodes nor the number of restarts multiplies the size of the training table.

\subsubsection{Information along a path with changing prefixes}\label{crit:IV-s4}

Pad the tree to fixed depth with deterministic edges. Let \(H_t\) be the public history before action \(t\) and \(e_t\) its visible edge. Recovery and the chain rule give
\[
 \begin{aligned}
 \sum_t I(e_t;W_{j,t}\mid H_t,W_*)
 &\le\sum_t I(e_t;W_j^0,\mathcal C\mid H_t,W_*)\\
 &\le\mathrm H(W_j^0\mid W_*)+\mathrm H(\mathcal C\mid W_*).
 \end{aligned}                                                     \tag{IV.5}\label{crit:IV:5}
\]
Only the upper bound uses the complete path record. Conditioning the actual lists on this record could reveal future answers.

At each histogram the first term is \(O(k_jG)\), by listing the \(k_j\) actual addresses and counts. Its weighted sum is \(O(G)\) since
\[
 \sum_{j=1}^{m+1}2^{-j}k_j
 =\sum_x\sum_{j:\,2^{-j}<q_x}2^{-j}\le 2\sum_x q_x=2.
\]
The second term is common to every level and integrates to \(o(G)\) by \eqref{crit:IV:4}. This argument uses only the unconditional bound on \(\E N_F\), even for rare histograms.

For \(r\) determined by \(W_*\), the fields \(H_t,W_{r,t}\) are cumulative. Telescoping the entropy of the auxiliary address gives
\[
 \sum_t I(e_t;A^\circ\mid H_t,W_{r,t})\le\mathrm H(A^\circ)\le G .            \tag{IV.6}\label{crit:IV:6}
\]
Each update can only decrease the average conditional entropy of \(A^\circ\). In \eqref{crit:IV:5} and \eqref{crit:IV:6} we may expose the action type first and retain only selected nonnegative terms of the information chain. Keeping the full read responses and multiplying by \(4n\) gives
\[
 I_{\widehat F}(A^\circ;Z,\mathcal P,\xi\mid H,W_r)\le4nG .
\]
Here and below table information is integrated against the table mass. The original pattern and independent step add no information given \(H,W_r,Z\).

For clarity, let \(Q\) keep the \(H,W_r\) marginal of \(F^0\) and resample \(A^\circ,Z\) independently from their two conditional marginals. On these projected variables, the comparison of \S\ref{crit:V-s1} gives
\[
 I_{S^0}(A^\circ;Z\mid H,W_r)
 \le\mathcal D(S^0\Vert Q)
 \lesssim I_{F^0}(A^\circ;Z\mid H,W_r)+\mathcal D(S^0\Vert F^0)
 \lesssim nG .
\]
The extra conditional information of the tilted pattern is bounded by \(S^0\KL(\kappa\Vert\kappa_0)\) by comparison with the original kernel. As \(O\) includes \(H\) and is determined by \(H,Z,\mathcal P,\xi\), the chain rule gives \(I_S(A^\circ;Z\mid O,W_r)\lesssim nG\). If \(R_r\) appends to \(W_r\) any reports determined by \(H,W_r,Z\), conditional Pinsker and the law of \(A^\circ\) yield
\[
 S\bigl\|\E_S[q\mid O,R_r]-\E_S[q\mid O,W_r]\bigr\|_1^2
 \le 2I_S(A^\circ;R_r\mid O,W_r)\lesssim nG .                          \tag{IV.7}\label{crit:IV:7}
\]
In particular \(r\) may be an endpoint of a segment selected by the histogram.

\subsubsection{From actual full reads to fields inside an action}\label{crit:IV-s5}

To finish Lemma~\ref{lem:crit-lists}, fix \(j\) and let \(\mathcal G_j=\sigma(H,W_j,Z,\mathcal P,\xi)\). The conditional law of \(A^\circ\) given \(\mathcal G_j\) is \(v\) under \(S\) and exactly \(p'_j\) under \(\widehat F\). Appending the same draw from \(q(X)\) to both tables preserves divergence. Data processing and the conditional divergence chain in \eqref{crit:IV:1} imply
\[
 S\KL(v\Vert p'_j)\lesssim nG .
\]
On every coordinate with \(v_x\ge G^{-6}\) and \(p'_{j,x}<G^{-8}\),
\[
 v_x\log(v_x/p'_{j,x})-v_x+p'_{j,x}\ge(2\log G-1)v_x .
\]
The same convex remainder is nonnegative elsewhere. For the listed coordinates, \(\mathcal L_j\) is independent of the added fields given \(H,W_j,Z\), so \(S^0\le F^0\) and \eqref{crit:IV:3} give
\[
 S\sum_{x\in\mathcal L_j}v_x=S^0\sum_{x\in\mathcal L_j}q_x
 \le F^0\sum_{x\in\mathcal L_j}p'_{j,x}\le4n .
\]
Thus
\[
 S\sum_{x\notin B_j^{\rm fix}} v_x\ind_{\{v_x\ge G^{-6}\}}
 \lesssim n+nG/\log G .
\]
Now \(u_{j,x}=\E_S[v_x\mid\mathcal R_j]\). Where \(u_{j,x}\ge G^{-5}\), the part with \(v_x<G^{-6}\) contributes at most \(u_{j,x}/G\). Since \(B_j^{\rm fix}\) is known under \(\mathcal R_j\), the last bound controls \(Sb_j^{\rm bad}\) up to a factor of two. Summing over \(m+1=O(\log G)\) levels proves \eqref{crit:IV:2} without any disjointness assumption across levels.\hfill\(\square\)

For later use, let \(w\) be any probability vector agreeing with \(q\) on \(B_j^{\rm fix}\) and bounded by \(G^{-10}\) elsewhere. Write \(d_x=u_{j,x}\ind_{\{x\notin B_j^{\rm fix},\,u_{j,x}\ge G^{-5}\}}\). Then
\[
 \|d\|_1^2\le\|d\|_1=b_j^{\rm bad},\qquad
 \|u_j-w-d\|_2^2\le4G^{-5}.
\]
Indeed, \(u_j=w\) on the fixed set, and off it the residual has \(\ell_1\) norm at most two and \(\ell_\infty\) norm at most \(2G^{-5}\). These are the bounds needed for bounded payoffs and squared position estimates.

\subsection{A shared subtable and conditional means at a random position}\label{crit:V}

To compare full and partial reads, we construct a shared subtable. A uniformly selected step converts changes in the conditional mean of the entire sample into information about one position. The key application, \eqref{crit:V:9}, compares every prefix after a first hit with the prefix at the hit.

\clearpage
\subsubsection{Budgets at a fixed stage}\label{crit:V-s1}

Use the tables of \S\ref{crit:I} and the cumulative prefixes of \S\ref{crit:IV}. The notation \(I_S\) integrates conditional mutual information against the unnormalized mass of \(S\). Fix \(\ell\). Write \(T=T_\ell\), \(\rho=\rho_\ell\), \(\eta=\sqrt\rho\) and \(\theta_j=2^{-j}\) at absolute depth \(0\le j\le m+1\). Call the multiplicity record \(W_*\) the histogram. Recall
\[
 Y=Ma+D_*,\qquad A_*=Y+nG,\qquad x=nG\rho^{-1/16},
 \qquad Ma'\lesssim Y .
\]
Let \(\mathcal P\) be the random pattern of the current action, including the positions. A superscript \(0\) retains only \(H,X,Z\). Set
\[
 S^0=\min(F^0,T^0),\qquad
 S=S^0 T(\mathcal P\mid H,X,Z),\qquad
 K=\mathbb E_S[Z\mid O].
\]
Append to each table an independent uniform step index \(\xi\) in the second group of stage \(\ell\). Here \(O\) consists of the public history \(H\), that index and the visible record up to, but excluding, the draw at that step. Denote the position by \(I\) and the observation by \(Y_I=(I,Z_I)\). We have
\[
 \begin{aligned}
 H^2(S,P)+\mathcal D(S\Vert T)+\mathcal D(S^0\Vert F^0)&\lesssim nG,\\
 S(q^\top Z)^2&\lesssim A_* .
 \end{aligned}\tag{V.1}\label{crit:V:1}
\]
Indeed, \(H^2(S,T)=H^2(S^0,T^0)\le H^2(F^0,T^0)\le H^2(F,T)\), and the same marginal bound holds for \(H^2(S^0,F^0)\). For \(0\le u\le v\), the integrand \(u\log(u/v)-u+v\) is at most a constant times \((\sqrt u-\sqrt v)^2\). Apply \eqref{crit:I:3} and the triangle inequality for the square-root distance. For the second bound, use \eqref{crit:II:1} and the fact that for any \(0\le f\le 1\), \(Sf\le 2Pf+2H^2(S,P)\). The reverse triangle inequality gives $\sqrt{S1}\ge\sqrt M-O(\sqrt{nG})>0$ for a sufficiently large fixed multiplier $A$.

Since \(S^0\le T^0\) and \(S\) keeps the conditional pattern law of \(T\), the integrated conditional divergence \(S^0\KL(\kappa\Vert\kappa_0)\) from the original pattern kernel is at most \(R_\ell B=O(nG\rho^{15/16})\). The chain rule along the positions, as in \eqref{crit:I:4}, gives
\[
 \Delta=S\,\KL\!\left(\mathcal L_S(I\mid O,X,Z)
                 \,\Vert\,{\rm Unif}([n])\right)
        \le R_\ell B/s_\ell\lesssim x/n .
\]
Together with \(F^0 1\le 2M+2H^2(F,P)\) and \(S1\le F^0 1\), these estimates prove \eqref{crit:IV:1}.

For later use, if \(U\le V\) are finite tables and \(Q\) is any finite reference table, then
\[
 \mathcal D(U\Vert Q)\lesssim\mathcal D(V\Vert Q)+\mathcal D(U\Vert V).
\]
For densities \(u,v,q_0\), use monotonicity when \(u\ge q_0\). When \(u<q_0\), use the preceding square-root bound, the triangle inequality and \(H^2\le\mathcal D\). Choose \(Q\) to preserve the conditioning fields of \(V\) and resample the other two variables independently from their conditional marginals under \(V\). Then \(\mathcal D(V\Vert Q)\) is the conditional mutual information under \(V\), and \(\mathcal D(U\Vert Q)\) dominates its counterpart under \(U\) by the chain rule. This transfers the information bounds of \S\ref{crit:IV} to the shared subtable.

\subsubsection{Information from full and partial reads}\label{crit:V-s2}

Write \(\mathcal Y\) for the entire visible record of the partial read, including the executed pattern and answers. We claim
\[
 \begin{aligned}
 \sum_j\theta_j I_S(W_j;Z,\mathcal P\mid H,W_*)&\lesssim nG,\\
 \sum_{j>h}\theta_j I_S(W_j;\mathcal Y\mid H,W_*)&
 \lesssim R_\ell G+2^{-h}nG .
 \end{aligned}\tag{V.2}\label{crit:V:2}
\]
In \eqref{crit:IV:5}, reveal the action type first and retain the nonnegative contribution of the desired type. On each histogram the truncated supports have sizes \(k_j\) satisfying \(\sum_j\theta_j k_j\le2\). Indeed, a coordinate of mass \(u\) occurs only for \(2^{-j}<u\), so its total weight is at most \(2u\). The common record costs \(O(G)\) after averaging over histograms, and \(\sum_j\theta_j\le2\). Thus the weighted information over the tree is \(O(G)\).

Retain the full reads and multiply by \(4n\) to bound the information about \(Z\) on \(F^0\). Transfer to \(S^0\) using \eqref{crit:V:1}. Given \(H,Z\), the original pattern kernel is independent of the prefix, so the extra information about \(\mathcal P\) is at most \(S^0\KL(\kappa\Vert\kappa_0)\). For the second line retain partial reads ending at \(\ell\), multiply by \(R_\ell\) to pass to \(T\), and transfer to \(S\). The transfer error is multiplied by at most \(\sum_{j>h}\theta_j\le2^{-h}\).

For \(W_*\) alone the two unweighted information bounds given \(H\) are \(O(nG)\) by the entropy of the histogram. For any depth \(r=r(W_*)\) with \(k_r\le K_{\max}\), apply the same argument given the histogram and add its information by the chain rule. This gives \(I_S(W_r;Z,\mathcal P\mid H)\lesssim (1+K_{\max})nG\).

At any such level \(r\), augment \(W_r\) by fields determined by \(H,W_r,Z\) to obtain \(R\). Then
\[
 u=\mathbb E_S[q\mid O,R]\quad\Longrightarrow\quad
 S(u^\top Z)^2\lesssim A_* .
 \tag{V.3}\label{crit:V:3}
\]
Indeed, \(u\) and \(u'=\mathbb E_S[q\mid O,R,Z]\) are the conditional laws of the auxiliary address \(A^\circ\) before and after revealing \(Z\). By Pinsker's inequality, the chain rule and the estimate following \eqref{crit:IV:6},
\[
 S\|u-u'\|_1^2\le 2I_S(A^\circ;Z\mid O,R)
 \le 2I_S(A^\circ;Z\mid O,W_r)\lesssim nG .
\]
The middle inequality uses that \(H\) is in \(O\) and the extra fields are functions of \(O,W_r,Z\). Now \((u')^\top Z=\mathbb E_S[q^\top Z\mid O,R,Z]\), so the conditional Jensen inequality and \eqref{crit:V:1} finish the proof.

\subsubsection{Information at a single position}\label{crit:V-s3}

For nested fields \(D_0\subseteq D_1\) determined by \(H,X,Z\) and fixed throughout the action, write \(K(D)=\mathbb E_S[Z\mid O,D]\). Then
\[
 S\|K(D_1)-K(D_0)\|_2^2
 \lesssim n\,I_S(Y_I;D_1\mid O,D_0)+O(x).
 \tag{V.4}\label{crit:V:4}
\]
The error is at most \(Cn\Delta\). When both fields include \(W_*\), the same bound holds on each histogram with the corresponding restricted integral in \(\Delta\). Only the sum of these errors is needed.

To see this, replace the draw of \(I\) given \(O,X,Z\) by an independent uniform draw, obtaining a table \(S^\circ\) with \(H^2(S,S^\circ)\le\Delta\) on these fields and \(I\). Both conditional means remain unchanged. For \(U=S,S^\circ\), let \(J_U\) be the joint table of \(O,D_0,D_1,Y_I\), and let \(Q_U\) keep \(O,D_0,Y_I\) and resample \(D_1\) from its law given \(O,D_0\). This resampling kernel is common to both tables. Under \(S^\circ\), conditional on \(O,D_0,D_1,I=i\), the two answer laws in \(J_{S^\circ}\) and \(Q_{S^\circ}\) have means \(K(D_1)_i\) and \(K(D_0)_i\). Their squared difference is at most four times the squared distance \(H^2\) of the laws, by Cauchy--Schwarz and \(|Z_i|\le1\). Averaging over \(i\) gives
\[
 \frac1n S\|K(D_1)-K(D_0)\|_2^2
 \le 4H^2(J_{S^\circ},Q_{S^\circ})
 \lesssim H^2(J_S,Q_S)+\Delta .
\]
The second inequality follows by contraction under projection and resampling, then the triangle inequality. Finally \(H^2(J_S,Q_S)\le\mathcal D(J_S\Vert Q_S)=I_S(Y_I;D_1\mid O,D_0)\).

For an event \(E\) determined by \(H,X,Z\), put \(p=\Pr_S(E\mid O,D_0)\) and \(p'=\Pr_S(E\mid O,D_0,Y_I)\). There is a one-sided version
\[
 S[\mathbf1_E\|\mathbb E_S[Z\mid O,D_0,E]-K(D_0)\|_2^2]
 \lesssim nS(\sqrt{p'}-\sqrt p)^2+O(x).
 \tag{V.5}\label{crit:V:5}
\]
Take \(D_1=(D_0,\mathbf1_E)\) in the comparison above and keep only the slice where the event label equals one. The squared distance on that slice for \(J_S,Q_S\) is precisely \(S(\sqrt{p'}-\sqrt p)^2\).

To sum over the second group, condition on \(D_0\) and the record at its start. Let \(p_t\) be the posterior probability of \(E\) before draw \(t\), with \(p_{s_\ell+1}\) the final posterior. This is a martingale. For \(\phi(p)=p\log p\), its convexity remainder from \(p_t\) to \(p_{t+1}\) dominates \((\sqrt{p_{t+1}}-\sqrt{p_t})^2\). The linear terms have zero conditional mean, and a zero posterior stays zero. Thus under this conditioning
\[
 \mathbb E\sum_{t=1}^{s_\ell}(\sqrt{p_{t+1}}-\sqrt{p_t})^2
 \le \mathbb E\phi(p_{s_\ell+1})-\phi(p_1)
 \le -p_1\log p_1\le 1-p_1 .
\]
Consequently, when \(E\) is a no-hit event, the first term in \eqref{crit:V:5} costs at most \(n/s_\ell\) times the hit mass.

\subsubsection{Ordinary prefixes, no-hit events and integer reports}\label{crit:V-s4}

For the fixed fields in \eqref{crit:V:4}, the chain rule along the second group gives
\[
 s_\ell I_S(Y_I;D_1\mid O,D_0)
 \le I_S(\mathcal Y;D_1\mid H,D_0)
 \le I_S(Z,\mathcal P;D_1\mid H,D_0).
\]
Indeed, the independent step index averages the information increments, and the visible record is a function of \(H,Z,\mathcal P\). Write \(K_j^0=K(W_j)\). Combining the first inequality with \eqref{crit:V:2} and \eqref{crit:V:4} yields
\[
 S\sum_{j>h}\theta_j\|K_j^0-K\|_2^2
 \lesssim x+\ind_{\{h<m+1\}}2^{-h}nG/\rho\lesssim A_*/\eta .
 \tag{V.6}\label{crit:V:6}
\]
The sum is zero if \(h=m+1\), so use the displayed comparisons only when \(h<m+1\). First compare \(K\) with \(K(W_*)\), paying the histogram information times \(\sum_{j>h}\theta_j\). Next compare \(K(W_*)\) with \(K_j^0\) on each histogram. The same weight sum controls the position errors. We used \(nR_\ell G/s_\ell\lesssim x\) and \(2^{-h}\le\eta\).

\paragraph{Survival before and after a test.}
Number segments in order and pad with empty segments up to a common bound \(L_0=O(1/\eta)\) as in \S\ref{crit:III-s1}. At a fixed number the endpoints can depend on \(W_*\). Terms for a light segment are set to zero on other segment types. In each light segment \((b,e]\) take \(E_j'=\{\tau\ge j\}\) throughout or \(E_j'=\{\tau>j\}\) throughout, and set \(K_j^{E_j'}=\mathbb E_S[Z\mid O,W_j,E_j']\). For either choice,
\[
 S\sum_{\rm light}\sum_{b<j\le e}\eta\theta_j
       \mathbf1_{E_j'}\|K_j^{E_j'}-K\|_2^2
 \lesssim A_*/\eta .
 \tag{V.7}\label{crit:V:7}
\]
For a fixed segment number the first-hit loss \(\mathbf1_{\{\tau<\infty\}}(v_\tau^\top Z)^2\) is at most one. By \eqref{crit:II:3} its \(P\)-integral is \(O(Ma')\), and by \eqref{crit:V:1} its \(S\)-integral is \(O(A_*)\). On each realization,
\[
 \sum_{b<j\le e}\eta\theta_j\mathbf1_{(E_j')^c}
 \le 2\eta\,\mathbf1_{\{\tau<\infty\}}\theta_\tau
 \le 2\eta^2\,\mathbf1_{\{\tau<\infty\}}(v_\tau^\top Z)^2 ,
\]
with both right sides zero on a miss. Apply \eqref{crit:V:5} with \(D_0=W_j\) on each histogram. The hit mass therefore costs \(O(A_*)\) per segment since \(n/s_\ell\le1/\rho=\eta^{-2}\). Sum over segment numbers. Every real level belongs to just one segment on its histogram, so the position errors total \(O(\eta x)\). Use \eqref{crit:V:6} once for the ordinary prefixes.

\paragraph{The integer string.}
Set \(K_j^R=K(R_j)\), \(K_j^c=K(W_j,C_j)\) on a light segment and \(K_j^R=K_j^c=K_j^0\) on a single step. We have
\[
 S\sum_{\rm light}\sum_{b<j\le e}\eta\theta_j
                \|K_j^R-K_j^c\|_2^2\lesssim A_*/\eta .
 \tag{V.8}\label{crit:V:8}
\]
The same \(H,W_j,Z\) determine all the reports through \(j\) at every sampled position of this action. This uses the single fitted sequence of \S\ref{crit:III-s3}. Given \(H,W_j,C_j\), the occupied slots are known. Thus we can apply the group chain rule to the same string at every position and pay its conditional entropy by the integrated code length. Pointwise,
\[
 \sum_{b<j\le e}\eta\theta_j\sum_{b<i\le j}\ell_i
 =\eta\sum_{b<i\le e}\ell_i\sum_{j=i}^e\theta_j
 \le 2\eta\sum_{b<i\le e}\theta_i\ell_i .
\]
For one segment number \eqref{crit:III:3} bounds the last expression by \(O(\eta^2)\) pointwise and its \(P\)-integral by \(O(\eta^2Ma')\). Thus \eqref{crit:V:1} bounds its \(S\)-integral by \(O(\eta^2 A_*)\). Apply \eqref{crit:V:4} with the group chain rule. Multiplying by \(n/s_\ell\) costs at most \(\eta^{-2}\), and again the position errors sum to \(O(\eta x)\).

\subsubsection{Returning to the prefix at the first hit}\label{crit:V-s5}

The hit label \(C_j\) can depend on the sample. Conditioning on an arbitrary label could increase the information in every subsequent prefix. Here the history, the sample and the prefix at level \(r\) already determine all first-hit events through \(r\).

\begin{corelemma}[Conditional information after a first hit]\label{lem:core-chain}
Let \(H,V,W_b,\ldots,W_j\) be finite-valued random variables with nested prefixes \(W_r\), so \(W_{r+1}\) determines \(W_r\). Let \(\tau\) take values in \(\{b+1,\ldots,j\}\cup\{\infty\}\). Put \(C_r=\tau\) if \(\tau\le r\) and \(C_r=\star\) otherwise. Suppose \(C_r\) is determined by \(H,W_r,V\) for each \(r\). Set
\[
 D_0=(W_{\min(\tau,j)},C_j),\qquad D_1=(W_j,C_j).
\]
Then \(D_1\) determines \(D_0\), and
\[
 I(D_1;V\mid H,D_0)\le I(W_j;V\mid H,W_b).
\]
\end{corelemma}
\begin{proof}
Nesting gives the first assertion. The branch \(C_j=\star\) contributes zero since there \(D_0=D_1\). On \(C_j=i\), the chain rule starts at \(W_i\). Interchange the sums over \(i\) and the increment \(r\to r+1\), using \(\{C_j=i\}=\{C_r=i\}\) for \(i\le r\le j\). This gives
\[
 I(D_1;V\mid H,D_0)=
 \sum_{r=b}^{j-1}\sum_{i=b+1}^{r}
 \Pr(C_r=i)\, I(W_{r+1};V\mid H,W_r,C_r=i),
\]
where the mutual information in each summand is evaluated under the law conditional on \(C_r=i\). Null branches are omitted. Adding the nonnegative contribution of \(C_r=\star\) bounds the inner sum by
\[
 \begin{aligned}
 I(W_{r+1};V\mid H,W_r,C_r)
 &= I(W_{r+1};V\mid H,W_r)-I(W_{r+1};C_r\mid H,W_r)\\
 &\le I(W_{r+1};V\mid H,W_r).
 \end{aligned}
\]
The equality follows by expanding \(I(W_{r+1};V,C_r\mid H,W_r)\) in both orders and using that \(H,W_r,V\) determine \(C_r\). Summing the last bound telescopes by nesting.
\end{proof}

\paragraph{Application to the position estimates.}
Within a light segment define \(M_i=\mathbb E_S[Z\mid O,W_i,\tau=i]-K\). Terms indexed by \(\tau\) are taken to be zero on a miss. We prove
\[
 S\sum_{\rm light}\sum_{b<j\le e}\theta_j\mathbf1_{\{\tau\le j\}}
       \|K_j^c-K-M_\tau\|_2^2\lesssim nG/\rho .
 \tag{V.9}\label{crit:V:9}
\]
Fix a histogram and a level \(j\) in a light segment. Apply Lemma~\ref{lem:core-chain} on this histogram with \(V=(Z,\mathcal P)\), treating hits later than \(j\) as misses. Indeed, \(H,W_r\) recover every fitted predictor through \(r\), so \(H,W_r,Z\) determine \(C_r\). In particular, both fields depend only on \(H,X,Z\) and stay fixed throughout the action. We have \(K(D_1)=K_j^c\). On \(C_j=i\), \(D_0\) reveals \(W_i\) and the event \(\{\tau=i\}\), giving \(K(D_0)=K+M_i\). On a miss the two means coincide.

Apply \eqref{crit:V:4} once to these fields for all \(i\) together. The group chain rule in \S\ref{crit:V-s4} and the lemma give, with information integrated on the fixed histogram,
\[
 \begin{aligned}
 s_\ell I_S(Y_I;D_1\mid O,D_0)
 &\le I_S(D_1;V\mid H,D_0)\\
 &\le I_S(W_j;V\mid H,W_b)
 \le I_S(W_j;V\mid H,W_*).
 \end{aligned}
\]
Multiply by \(n\theta_j/s_\ell\), sum over histograms and levels, and use \eqref{crit:V:2} and \(n/s_\ell\le1/\rho\). Each \(j\) belongs to at most one light segment on each histogram. Thus the position errors sum to \(O(n\Delta\sum_j\theta_j)=O(x)\). This proves \eqref{crit:V:9} without a separate entropy charge for the first-hit index at later levels.

For the hit itself we also need a coarser, unweighted bound. Set \(C_i\) constant outside light segments. Compare the empty field with \((W_i,C_i)\) by \eqref{crit:V:4}. The unweighted full-read bound following \eqref{crit:V:2} controls \(W_i\) since \(k_i\le 2^i\), and the extra label takes at most \(m+2\) values. Restrict the squared differences to the first-hit branches to obtain
\[
 \begin{aligned}
 S\sum_{\rm light}\mathbf1_{\{\tau<\infty\}}\|M_\tau\|_2^2
 &\lesssim \rho^{-1}\sum_{i=0}^{m+1}(2^i nG+S1\log(m+2))+(m+2)x\\
 &\lesssim nG^5 .
 \end{aligned}\tag{V.10}\label{crit:V:10}
\]
Here \(S1\lesssim nG^2\), \(\sum_{i=0}^{m+1}2^i<4D=O(\sqrt G)\), \(m=O(\log G)\) and \(\rho\gtrsim G^{-2}\).

\subsection{Prediction energy at the first hit}\label{crit:VI}

To prove \eqref{crit:I:5} we use ordinary prefixes across segments and the finer reports within one segment. A single vector at the first hit accounts for the part of every later conditional mean that would be expensive to bound repeatedly. The coefficients of this vector telescope before we square anything.

\subsubsection{Orthogonality across segments}\label{crit:VI-s1}
On the shared subtable \(S\) of \S\ref{crit:V} put
\[
 f=q^\top K,\qquad U=S f^2,\qquad F_j=\E_S[f\mid O,W_j].
\]
For a segment \((b,e]\) put \(g=F_e-F_b\), including \(g=0\) for an empty segment. Every \(W_j\) contains the histogram, so conditioning on it fixes all segment boundaries. The ordinary projection increments are then orthogonal, and \(W_{m+1}\) determines \(q\). Integrating gives
\[
 U=S F_h^2+\sum_{\mathrm{segments}} Sg^2,\qquad S[gf]=Sg^2.
 \tag{VI.1}\label{crit:VI:1}
\]
Let \(u=\E_S[q\mid O,W_h]\), so \(F_h=u^\top K\). Conditional Pinsker and the unweighted estimate after \eqref{crit:V:2} give
\[
 S\big(u^\top(K-K_h^0)\big)^2
 \le 2 I_S(Z;W_h\mid O)\lesssim (1+2^h)nG .
\]
Indeed \(O\) contains \(H\) and its other fields are determined by \(H,Z,\mathcal P\) and an independent step index. By Jensen and \eqref{crit:V:3}, \(S(u^\top K_h^0)^2\le S(u^\top Z)^2\lesssim A_*\). As \(2^h\lesssim1/\eta\), this gives \(S F_h^2\lesssim A_*/\eta\), even if \(h=m+1\).

\begin{corelemma}[Signed cancellation at a first hit]\label{lem:core-stop}
Let \((\mathcal F_j)_{j=b}^e\) be a filtration with \(\mathcal F_b\subseteq\mathcal E\subseteq\mathcal F_e\). For bounded random vectors \(q,Z\) and a bounded \(\mathcal F_b\)-measurable vector \(K\), set
\[
 g=\E[q^\top K\mid\mathcal E]-\E[q^\top K\mid\mathcal F_b],
 \qquad Y_j^*=\E[Z\mid\mathcal F_j].
\]
Let \(\widehat q_j\) be bounded adapted vectors with \(\widehat q_e=\E[q\mid\mathcal F_e]\). Let \(\tau\) be a stopping time valued in \(\{b+1,\ldots,e,\infty\}\) and \(M_\tau\) a bounded \(\mathcal F_e\)-measurable vector, zero on a miss. Define
\[
 \begin{aligned}
 B_j&=\widehat q_{j-1}^\top(Y_j^*-Y_{j-1}^*),&
 D_j^*&=Y_j^*-K-\ind_{\{\tau\le j\}}M_\tau,\\
 L&=\sum_{b<j\le e}(\widehat q_j-\widehat q_{j-1})^\top D_j^*,&
 J_\tau&=(q-\widehat q_{\tau-1})^\top M_\tau ,
 \end{aligned}
\]
where \(J_\tau=0\) on a miss. Then
\[
 \E g^2=\E\!\left[g\left(\widehat q_e^\top Z-\sum_{b<j\le e}B_j-L-J_\tau\right)\right].
 \tag{VI.2}\label{crit:VI:2}
\]
In particular,
\[
 \E g^2\le4\left(\E(\widehat q_e^\top Z)^2+
           \sum_{b<j\le e}\E B_j^2+\E L^2+\E J_\tau^2\right).
 \tag{VI.3}\label{crit:VI:3}
\]
\end{corelemma}
\begin{proof}
Expand the increments of \(\widehat q_j^\top(Y_j^*-K)\). Their sum is \(\sum_j B_j+L\) plus the following term on a hit,
\[
 \sum_{\tau\le j\le e}(\widehat q_j-\widehat q_{j-1})^\top M_\tau
    =(\widehat q_e-\widehat q_{\tau-1})^\top M_\tau .
\]
Multiply by \(g\) and integrate. The initial term vanishes since \(\E[g\mid\mathcal F_b]=0\). In the terminal pairings we can replace \(Y_e^*\) by \(Z\) against \(g\widehat q_e\), and \(\widehat q_e\) by \(q\) against \(gK\) and \(gM_\tau\). All three factors are \(\mathcal F_e\)-measurable. The projection identity \(\E[gq^\top K]=\E g^2\) gives \eqref{crit:VI:2}. Cauchy--Schwarz and the orthogonality of the martingale differences \(B_j\) give \eqref{crit:VI:3}.
\end{proof}

\subsubsection{One fitted sequence and the cost of changing the mean}\label{crit:VI-s2}

Work on each histogram under \(S\). Use \(\mathcal F_j=\sigma(O,R_j)\), \(\mathcal E=\sigma(O,W_e)\), and \(u_j=\E_S[q\mid O,R_j]\). Begin and end at \(\widehat q_b=u_b\), \(\widehat q_e=u_e\). At every interior level put \(\widehat q_j=v_j\), even after a hit. A single step has no interior levels and uses \(\tau=\infty\). On light segments \(\tau\) is the first hit from \S\ref{crit:III-s3}, with \(M_\tau\) from \S\ref{crit:V-s5}. The last report contains the hit index and the ordinary prefix there, so this vector is measurable. Since \(R_b=W_b\) and \(R_e\) contains \(W_e\), the lemma applies to the same \(g\) as in \eqref{crit:VI:1}. The next segment begins again with the ordinary prefix alone.

By \eqref{crit:V:3} the endpoint term costs \(O(A_*)\) per segment. So does \(S B_{b+1}^2\) for a nonempty segment, by orthogonal projection of \(u_b^\top Z\). For \(j>b+1\), \(B_j\) is the change in the conditional mean of \(v_{j-1}^\top Z\), known at the parent to lie in an interval of length \(2b_{j-1}\). Reveal \(W_j\), then the hit indicator, then the new integer if due. The three increments are orthogonal.

\paragraph{Ordinary prefix.}
Conditional Pinsker bounds the integrated squared increment by \(2b_{j-1}^2 I_S(Z;W_j\mid O,R_{j-1})\) on each histogram. There,
\[
 I_S(Z;W_j\mid O,R_{j-1})
 \le I_S(Z;W_j\mid O,W_{j-1})
 \le I_S(Z,\mathcal P;W_j\mid H,W_*).
\]
The first inequality holds because the old reports are functions of \(H,W_{j-1},Z\). The second follows by nesting and the definition of \(O\). Each \(j\) occurs once, so \(b_{j-1}^2=2\theta_j/\eta\) and \eqref{crit:V:2} give \(O(nG/\eta)\) in total.

\paragraph{First hit.}
Given the current fields after revealing \(W_j\), write \(p\) for the probability of \(\tau=j\). The two means differ by at most \(2b_{j-1}\), so their variance is at most \(4b_{j-1}^2 p(1-p)\). Since \(b_{j-1}^2=2b_j^2\) and \(b_j^2\le(v_j^\top Z)^2\) on a hit, the first-hit estimate in the proof of \eqref{crit:V:7} gives \(O(A_*)\) per segment.

\paragraph{Integer report.}
The preceding fields determine whether an integer is due. Conditional Pinsker charges at most a constant times \(b_{j-1}^2\) times its conditional entropy. Pay this entropy by the expected code length. The proof of \eqref{crit:V:8} gives \(S\sum_j\theta_j\ell_j\lesssim\eta A_*\) per segment. Since \(L_0=O(1/\eta)\), the three increments and endpoints together satisfy
\[
 \sum_{\mathrm{segments}}\left(S(\widehat q_e^\top Z)^2+\sum_{b<j\le e} S B_j^2\right)
 \lesssim A_*/\eta .
 \tag{VI.4}\label{crit:VI:4}
\]

\clearpage
\subsubsection{Compressing repeated endpoints before squaring}\label{crit:VI-s3}

The cost of \(L\) in \eqref{crit:VI:3} uses only steps that advance the depth. To see why, represent all segments by the same number \(N'=m+1\) of steps and let \(t=e-b\) be the actual length on the current histogram. Local step \(r\) ends at depth \(b+\min(r,t)\). After reaching \(e\), keep the prefix and the truncated first-hit index fixed. Any extra integer fields repeat known entries or are blank. Thus every padded report determines the same conditional atom as the report at \(e\), in both directions. For \(t>0\), \(D_{b+r}^*\) is constant from \(r=t\) onward in this representation.

Write \(a_r\) for the padded sequence of predictors, starting at \(u_b\), using \(v_{b+r}\) for \(0<r<t\), and ending at \(a_{N'}=u_e\). Its intermediate values from \(t\) on do not matter. The last real change and all later ones combine exactly,
\[
 \sum_{r=t}^{N'}(a_r-a_{r-1})^\top D_e^*
        =(u_e-a_{t-1})^\top D_e^* .
\]
When \(t=0\) the endpoints agree and the sum over \(r=1,\ldots,N'\) vanishes. Hence on every positive-mass atom we can work with \(L\) as written in the lemma, ending directly at \(u_e\).

For each real step, \(\widehat q_j,\widehat q_{j-1}\in\mathcal C_{j-1}\). For the endpoint means this follows by conditioning in the convex set specified by the prefix, since the set contains \(q\). Thus \(\|\widehat q_j-\widehat q_{j-1}\|_2^2\le4E_{j-1}\), including the combined last step. Put \(\zeta=\eta\) on light segments and \(\zeta=1\) on single steps. Weighted Cauchy--Schwarz and \eqref{crit:III:1} give
\[
 L^2\le 4\left(\sum_{j=b+1}^e E_{j-1}/\theta_j\right)
           \sum_{j=b+1}^e\theta_j\|D_j^*\|_2^2
 \le16\sum_{j=b+1}^e\zeta\theta_j\|D_j^*\|_2^2 .
\]
For a single step the difference is \(K_j^0-K\). On a light segment split it as
\[
 D_j^*=(K_j^R-K_j^c)+
 \begin{cases}
 K_j^{\{\tau>j\}}-K,&\tau>j,\\
 K_j^c-K-M_\tau,&\tau\le j .
 \end{cases}
\]
Use \eqref{crit:V:6} for single steps, \eqref{crit:V:8} for the integers and \eqref{crit:V:7} for survival through the test. For the last branch use \eqref{crit:V:9} with the factor \(\eta\) from the light segment. All estimates refer to the same sampled position and observation. We obtain
\[
 \sum_{\mathrm{segments}} S L^2
   \lesssim A_*/\eta+\eta nG/\rho\lesssim A_*/\eta .
 \tag{VI.5}\label{crit:VI:5}
\]

\subsubsection{Two estimates at the first hit}\label{crit:VI-s4}

On \(\{\tau=i\}\), split \(q-\widehat q_{i-1}=(q-v_i)+(v_i-\widehat q_{i-1})\) in \(J_\tau\). This also applies when \(i=e\). The fitted predictor \(v_e\) tests the hit while \(\widehat q_e=u_e\) closes the sum. The test \(g\) can see levels beyond \(i\), so we keep the actual \(q\) in the first term.

\paragraph{From the witness to the fit.}
Let \(B_i^{\mathrm{fix}}\) be the positive coordinates fixed at level \(i\) in \S\ref{crit:IV}. Put
\[
 D_i=\{x\notin B_i^{\mathrm{fix}}:u_{i,x}\ge G^{-5}\},
 \qquad N_i=[n]\setminus (B_i^{\mathrm{fix}}\cup D_i).
\]
Both sets and the hit indicator are known given \(O,R_i\). For each \(i>h\), the histogram selects the unique segment containing that level. Take its report on a light segment and \(W_i\) otherwise. This gives a single admissible field per level in \eqref{crit:IV:2}, so
\[
 \sum_{\mathrm{light}} S\sum_{b<i\le e}\ind_{\{\tau=i\}}q(D_i)
 =\sum_{\mathrm{light}} S\sum_{b<i\le e}\ind_{\{\tau=i\}}u_i(D_i)
 \lesssim nG.
\]
On \(B_i^{\mathrm{fix}}\) we have \(q=v_i\) by \eqref{crit:II:2}. On \(D_i\), the contribution of \(q\) to the inner product has square at most \(4q(D_i)\) since \(\|M_i\|_\infty\le 2\). On the hit event \(M_i\) is known given \(O,R_i\). Applying Cauchy--Schwarz with weights \(q_x\) before conditioning gives
\[
 \E_S\left[\left(\sum_{x\in N_i}q_xM_{i,x}\right)^2
                 \,\middle|\,O,R_i\right]
 \le \sum_{x\in N_i}u_{i,x}M_{i,x}^2
 \le G^{-5}\|M_i\|_2^2
 \qquad(\tau=i).
\]
For \(v_i\) the same argument on all unfixed coordinates gives \(G^{-10}\|M_i\|_2^2\) by \eqref{crit:II:2}. The rough estimate \eqref{crit:V:10} now suffices, since \(G^{-5}\cdot nG^5=n\). We obtain
\[
 \sum_{\mathrm{light}} S\big[\ind_{\{\tau<\infty\}}
                 ((q-v_\tau)^\top M_\tau)^2\big]\lesssim nG.
 \tag{VI.6}\label{crit:VI:6}
\]
\paragraph{From the fit to its predecessor.}
On \(\{\tau\ge i\}\) let \(e_i=v_i^\top Z\) and \(a_i=v_i-\widehat q_{i-1}\), using \(v_{i-1}\) for the preceding vector if \(i>b+1\) and \(u_b\) otherwise. Thus \(a_i\) is determined by \(O,W_i\) and
\[
 \|a_i\|_2^2\le4E_{i-1}=4\theta_i\alpha_{i-1}\le4\eta\theta_i .
\]
First separate \(a_i^\top(K_i^{\{\tau\ge i\}}-K)\) from \(a_i^\top M_i\). The event \(\{\tau=i\}\) is contained in \(\{\tau\ge i\}\), so \eqref{crit:V:7} bounds the integrated squares of these parent contributions, summed over all hits, by \(O(A_*/\eta)\).

Condition on \(O,W_i,\tau\ge i\). Let \(p\) be the probability of a hit at \(i\), and write \(\E_1,\E_0\) for the further conditional expectations on a hit and on continuation. Put \(X_i=a_i^\top Z\) and \(x_d=\E_d X_i\). On a hit, the remaining inner product is \(x_1-(p x_1+(1-p)x_0)\). By Jensen's inequality,
\[
 p(1-p)^2(x_1-x_0)^2
 \le 2p\,\E_1[X_i^2]+2p(1-p)\,\E_0[X_i^2].
 \tag{VI.7}\label{crit:VI:7}
\]
Ignore zero-probability branches. For \(i>b+1\), survival gives \(|v_{i-1}^\top Z|<b_{i-1}\). Thus \(|X_i|\le |e_i|+b_{i-1}\) on a hit and \(|X_i|\le b_i+b_{i-1}\) on continuation. Since \(b_{i-1}^2=2b_i^2\) and \(e_i^2\ge b_i^2\) on a hit, the right side of \eqref{crit:VI:7} is \(O(p\,\E_1[e_i^2])\). At \(i=b+1\) the same estimate holds for the \(e_i\) part. The other part, with \(V=(u_b^\top Z)^2\), costs at most a constant times
\[
 p\,\E_1[V]+p(1-p)\,\E_0[V]\le \E_S[V\mid O,W_i,\tau\ge i].
\]
After integration, \eqref{crit:V:3} bounds this extra term by \(O(A_*)\) per segment. The sum of the \(p\,\E_1[e_i^2]\) terms, integrated on the surviving branches, is precisely the first-hit risk, bounded per segment by \eqref{crit:II:3} and \eqref{crit:V:1}. Together these estimates give
\[
 \sum_{\mathrm{light}} S\big[\ind_{\{\tau<\infty\}}
       ((v_\tau-\widehat q_{\tau-1})^\top M_\tau)^2\big]
       \lesssim A_*/\eta .
 \tag{VI.8}\label{crit:VI:8}
\]

\subsubsection{Adding the four costs and returning to the original table}\label{crit:VI-s5}

The endpoint and drift terms are bounded in \eqref{crit:VI:4}, the signed position term in \eqref{crit:VI:5} and the single hit term by \eqref{crit:VI:6} and \eqref{crit:VI:8}. Sum \eqref{crit:VI:3} over segments and use \eqref{crit:VI:1}. This gives
\[
 U\lesssim A_*/\eta=\rho^{-1/2}A_* .
 \tag{VI.9}\label{crit:VI:9}
\]
The payment \(O(A_*)\) per segment is made \(O(1/\eta)\) times. Returning all later prefixes to the first hit costs \(O(\eta nG/\rho)\) once across the entire stage. The choice \(\eta=\sqrt\rho\) balances these bounds.

To express \eqref{crit:VI:9} as a budget for all positions, let \(S_t\) be the same subtable with \(\xi=t\) fixed, including the full mass \(S1\). Put \(K^{(t)}=\E_{S_t}[Z\mid O]\). As \(\xi\) is independent and is included in \(O\),
\[
 \frac1n\sum_{t=1}^{s_\ell}S_t\big(q^\top K^{(t)}\big)^2
    =\frac{s_\ell}{n}U\lesssim\eta A_* ,
\]
using \(s_\ell\le2n\rho\). This is the stage budget with a sum over the actual draws. The tree and all private prefixes were fixed before the choice of \(t\).

Let \(\bar Z=\E_T[Z\mid O]\). The single-position comparison in \S\ref{crit:VII-s1}, which uses only boundedness and \eqref{crit:I:4}, gives \(T\|K_\ell-\bar Z\|_2^2\lesssim x\). For the other comparison, let \(T_O\) denote the \(O\)-marginal of \(T\), and let \(\Lambda\) have marginal \(T_O\) and conditional law \(S(Z\mid O)\), using any law on \([-1,1]^n\) at null parents. By boundedness, the triangle inequality and marginal contraction,
\[
 T\|\bar Z-K\|_\infty^2
 \lesssim H^2(T_{O,Z},\Lambda)
 \lesssim H^2(T_{O,Z},S_{O,Z})+H^2(S_O,T_O)
 \lesssim H^2(T,S).
\]
Since \(\|q\|_1=1\) and the predictions are bounded, transferring the squared payoffs between \(P,T,S\) by \eqref{crit:I:3} and \eqref{crit:V:1} gives
\[
 P(q^\top K_\ell)^2
 \lesssim T(q^\top K_\ell)^2+nG
 \lesssim U+nG+x
 \lesssim \rho^{-1/2} A_* .
\]
This proves \eqref{crit:I:5}.

\subsubsection{A stopping-time consequence}\label{crit:VI-s6}

The energy estimate also controls the full prediction at a stopping time and every subsequent update. On the same subtable \(S\), let \((\mathcal F_j)_{j=0}^{m+1}\) be any filtration containing \(O\), possibly including additional nested reports. Let \(\sigma\) be a stopping time with values in \(\{0,\ldots,m+1,\infty\}\). It may run across the entire sequence of levels. Put \(z_{-1}=0\) and
\[
 z_j=\E_S[f\mid\mathcal F_j],\qquad
 Y_j=\ind_{\{\sigma=j\}}z_j+
         \ind_{\{\sigma<j\}}(z_j-z_{j-1}).
\]
Fix \(1\le J'\le m+2\). On \(\{\sigma=i\}\) expand \(z_{J'-1}\) starting at \(z_i\). The event is in \(\mathcal F_i\), so all cross terms vanish upon integration. Hence
\[
 \begin{aligned}
 S\sum_{j<J'}Y_j^2
 &=\sum_{i<J'} S\left[\ind_{\{\sigma=i\}}
       \left(z_i^2+\sum_{i<j<J'}(z_j-z_{j-1})^2\right)\right]\\
 &= S\big[\ind_{\{\sigma<J'\}}z_{J'-1}^2\big]\le S f^2=U.
 \end{aligned}
\]
The same argument applies on each value of \(J'\) if it is known at time zero, in particular if \(W_*\) is known then and specifies \(J'\). Dropping nonnegative terms gives, for arbitrary events \(\mathcal E_j\),
\[
 S\sum_{\sigma\le j<J'}\ind_{\mathcal E_j}Y_j^2
 \le U\lesssim\rho^{-1/2}A_* .
 \tag{VI.10}\label{crit:VI:10}
\]
No measurability with respect to \(\mathcal F_j\) is needed for the filters. Taking them all to be the whole space includes the full \(z_i^2\) on \(\{\sigma=i\}\), with no further posterior weight.

The energy estimate concerns the witness on the shared subtable of this verification tree. The records in \S\ref{crit:IV} leave the public history unchanged. On a fresh sample the same fitted sequence controls the square at the first hit and the weighted cost of all subsequent reports by \eqref{crit:II:3} and \eqref{crit:III:3}. These two bounds leave open whether the expected maximum squared prediction on a fresh sample is \(O(a')\) for general nested prefixes.

\subsection{Comparing adjacent sampling densities to prove the test}\label{crit:VII}

The analysis of a full read can use the realized payoff $q^\top Z$. Even the sparsest partial read lets us estimate the payoff of the current posterior strategy. We connect these endpoints by changing one sampling density at a time. The prediction bound controls the cost of changing the law of the observations. A separate bound on posterior movement controls the cost of changing the predictor.

\clearpage
\subsubsection{Prediction at a sampled position and the corrected payoff}\label{crit:VII-s1}

\paragraph{Single-position comparison.}
First we prove the comparison used in \S\ref{crit:VI}. It uses only boundedness and \eqref{crit:I:4}. Fix $\ell$ and write $T=T_\ell$, $\rho=\rho_\ell$ and $x=nG\rho^{-1/16}$. Put $\bar Z=\E_T[Z\mid O]$. We claim that
\[
 T\|K_\ell-\bar Z\|_2^2\le16nR_\ell B/s_\ell\lesssim x .
\]
Given $O$ under $T$, let $\mu$ be the law of $Z$, $\tau_i$ the probability of $I=i$, and $\mu_i$ the law of $Z$ given $I=i$. If $\tau_i=0$, take $\mu_i$ to be the point mass at $K_\ell$. This agrees with the coordinates of the current sample already observed. By boundedness and Cauchy--Schwarz applied to the difference of square roots,
\[
 \frac1n\sum_i((K_\ell)_i-\bar Z_i)^2
 \le 4\sum_i H^2(n^{-1}\mu_i,n^{-1}\mu)
 \le 16\sum_i\mathcal D(\tau_i\mu_i\Vert n^{-1}\mu).
\]
For the second inequality, insert $\tau_i\mu_i$ between the two measures. The first squared distance is $(\sqrt{\tau_i}-1/\sqrt n)^2$. Its sum is at most the sum of the second squared distances by marginalization. Now use $H^2\le\mathcal D$. The sum of divergences is the conditional divergence of $I$ from uniform given $(O,Z)$, averaged over $Z$ given $O$. Dropping $X$ by convexity in \eqref{crit:I:4} bounds its $T$-integral by $R_\ell B/s_\ell$, proving the claim.

\paragraph{Correcting the posterior payoff.}
Resume the contradiction argument of \S\ref{crit:I}. At a visited node, $\pi$ is the mean of $q$ under the tilted counterexample law given only the public history, as in \eqref{crit:I:2}. Put
\[
 r_\ell=\pi^\top Z+(q-\pi)^\top K_\ell,\qquad
 K_{-1}=Z,\quad T_{-1}=F,\quad R_{-1}=4n .
\]
We now show that for $0\le\ell\le k$,
\[
                     P r_\ell^2\lesssim\rho_\ell^{-1/2}A_* .
                                                     \tag{VII.1}\label{crit:VII:1}
\]

Using the mandatory set $H_\ell$ and the first group of positions $I'_u$, clip
\[
  \sum_{i\in H_\ell}\pi_i Z_i+
  \frac n{s_\ell}\sum_{u=1}^{s_\ell}
         \ind_{\{I'_u\notin H_\ell\}}\pi_{I'_u}Z_{I'_u}
\]
to $[-1,1]$ to obtain $\widehat c_\ell$. The public record determines this estimate before the second group starts, so it is measurable given $O$. Under the original kernel conditional on $H,X,Z$, the unclipped estimate has mean $\pi^\top Z$ and variance at most
\[
 \frac n{s_\ell}\sum_{i\notin H_\ell}\pi_i^2
 \le \frac{1}{s_\ell\rho}\le\frac{1}{n\rho^2}.
\]
Clipping cannot increase the squared error. Its integral under either $P$ or $P^+$ is at most $M/(n\rho^2)$. Under $T$ it is at most $C(M/(n\rho^2)+R_\ell B)$ by \eqref{crit:I:3}.

Since $\pi$ is known given $O$, conditional least squares gives the same upper bound for $T(\pi^\top(Z-\bar Z))^2$. The single-position comparison controls the remaining difference. On $H_\ell$ both predictors give the observed values. Outside $H_\ell$ we have $\pi_i<1/(n\rho)$. Weighted Cauchy--Schwarz therefore bounds $(\pi^\top(K_\ell-\bar Z))^2$ by $\|K_\ell-\bar Z\|_2^2/(n\rho)$. Transferring the bounded scalar error back to $P$ by \eqref{crit:I:3} gives
\[
 P(\pi^\top(Z-K_\ell))^2
 \lesssim M/(n\rho^2)+R_\ell B+x/(n\rho)\lesssim x .
\]
For fixed $A$, the first term is $O_A(G^{11/2})=o(nG)$ uniformly since $M=O_A(nG^{3/2})$ and $\rho\gtrsim G^{-2}$. As $x\le\rho^{-1/2}A_*$, adding the bound on $P(q^\top K_\ell)^2$ in \eqref{crit:I:5} proves \eqref{crit:VII:1}.

\subsubsection{The sparsest read and the telescoping identity}\label{crit:VII-s2}

On the positive side $P^+(\pi^\top Z)\ge aM$. Replace $\pi^\top Z$ by $\widehat c_k$ under $P^+$, then pass to the actual tilted table $T_k^+$. The two tilted laws agree on every public edge, so $T_k^+\widehat c_k=T_k\widehat c_k$. Finally replace $\widehat c_k$ by $\pi^\top Z$ under $T_k$. By \S\ref{crit:VII-s1}, Cauchy--Schwarz and \eqref{crit:I:3}, the total error is at most
\[
 O\!\left(M/(\sqrt n\,\rho_k)+\sqrt{MR_kB}+R_kB\right)=o(nG),
\]
where $\rho_k\asymp G^{-2}$. In particular, the change from $P^+$ to $T_k^+$ costs at most $2\sqrt{MR_kB}+R_kB$ since $|\widehat c_k|\le1$.

\paragraph{Two auxiliary indices.}
Under the tilted counterexample law, draw a hidden coordinate $A^\circ$ once at the root according to $q$, independently of the rest given $X$. Its posterior distributions before and after a public edge are $\pi$ and $\pi'$. The chain rule bounds the expected sum of $\KL(\pi'\Vert\pi)$ along the path by the entropy of $A^\circ$, at most $G$. Each edge records its action type. Retaining only partial reads ending at $k$ and rescaling gives $T_k\KL(\pi'\Vert\pi)\le R_k G$.

Separately, let $J_{\rm pos}$ be the independent uniform index in the second group used to define $K_k$. Given the public edge and $J_{\rm pos}$, the predictor $K_k$ is known and $q$ has conditional mean $\pi'$. The coordinate $A^\circ$ stays hidden throughout this conditioning. Pinsker's inequality and Cauchy--Schwarz give
\[
       |T_k[(q-\pi)^\top K_k]|
                    \le\sqrt{2(T_k1)R_kG}=o(nG).
\]
Indeed $R_k=O(nG^{-15/8})$ and $T_k1\le2M+2R_kB=O_A(nG^{3/2})$. It follows that $aM\le T_k r_k+o(nG)$.

For comparisons, put the tables on the same variables $(H,X,Z,\mathcal D_0)$ augmented by independent uniform indices for all stages. The current type selects a table and is then dropped. To evaluate $K_\ell$ on any table, restore the type of a partial read ending at $\ell$ as in \S\ref{crit:I-s5}. Since $r_{-1}=q^\top Z$, telescoping $T_\ell r_\ell$ yields
\[
 \begin{aligned}
 aM\le {}&o(nG)+F(q^\top Z)+\sum_{\ell=0}^k(T_\ell-T_{\ell-1})r_\ell\\
         &+\sum_{\ell=0}^k
      T_{\ell-1}\big[(q-\pi)^\top(K_\ell-K_{\ell-1})\big].
 \end{aligned}                                         \tag{VII.2}\label{crit:VII:2}
\]

\subsubsection{Posterior movement outside the mandatory set}\label{crit:VII-s3}

\begin{corelemma}[Movement of small coordinates of a martingale]\label{lem:core-drift}
Let $(p^t)_{t=0}^N$ be a martingale taking values in the probability simplex $\Delta_n$. For every $c\ge1/n$,
\[
 \E\sum_{t=0}^{N-1}\sum_{i:\,p_i^t<c/2}
    \big(\sqrt{p_i^{t+1}}-\sqrt{p_i^t}\big)^2
       \le 2\big(1+\log(nc)\big).
\]
\end{corelemma}

\begin{proof}
Use the convex potential $\Phi(p)=\sum_i\phi(p_i)$ with
\[
 \phi(z)=
 \begin{cases}
   z\log(z/c)-z,&0\le z\le c,\\
   -c,&z>c .
 \end{cases}
\]
Set $0\log 0=0$. For $0<u<c/2$ and $v\ge0$,
\[
 \phi(v)-\phi(u)-\phi'(u)(v-u)
                     \ge\tfrac12(\sqrt v-\sqrt u)^2 .
\]
For $v\le c$ the left side is $v\log(v/u)-v+u$, which dominates $(\sqrt v-\sqrt u)^2$. For $v\ge c$ its slope is at least $\log 2$ and the right side has slope at most $1/2$.

Apply this inequality with $u=p_i^t$ and $v=p_i^{t+1}$. When $u\ge c/2$, convexity still gives a nonnegative remainder. When $u=0$, nonnegativity and the martingale property give $v=0$ almost surely. For $u>0$ the linear term has conditional mean zero. It is integrable since its conditional absolute first moment is at most $2u|\phi'(u)|$, bounded even as $u$ tends to zero. Taking expectations and summing over coordinates and times bounds the claimed sum by twice the expected increase of $\Phi$. Since $\Phi\le0$, Jensen's inequality gives
\[
 \E[\Phi(p^N)-\Phi(p^0)]
 \le -n\phi(1/n)=1+\log(nc).\qedhere
\]
\end{proof}

\paragraph{Application to adjacent reads.}
For each $\ell$ apply Lemma~\ref{lem:core-drift} with $c=2/(n\rho_\ell)$ to the posterior of $A^\circ$ under the tilted counterexample law. Freeze the posterior after stopping, up to time $J_*$. We apply the bound on the whole tree before restricting to edges of any one type. Keeping only reads ending at $\ell-1$ (full reads if $\ell=0$) and rescaling gives
\[
 T_{\ell-1}\sum_{i\notin H_\ell}
        \big(\sqrt{\pi'_i}-\sqrt{\pi_i}\big)^2
 \le 2R_{\ell-1}(1+\log(nc)).
\]

On $T_{\ell-1}$ the denser read can reproduce every public prefix needed by the sparser read, with the type field set as in \S\ref{crit:I-s5}. For a full read, generate the missing pattern independently given the history. Conditional on the denser edge, neither this extra pattern nor the independent position indices change the posterior of the input. We may thus replace $q$ in the last line of \eqref{crit:VII:2} by $\pi'$. Both predictors equal the true values on $H_\ell$, so only coordinates with small parent probability contribute.

Factor $\pi'_i-\pi_i$ as the difference of the square roots times their sum. The squared sums add to at most four, and the predictors differ by at most two in each coordinate. Applying Cauchy--Schwarz over coordinates and then over the table, using $T_{\ell-1}1\lesssim M+nG$, bounds the absolute value of the last line of \eqref{crit:VII:2} by
\[
 C\sum_{\ell=0}^k\sqrt{(M+nG)R_{\ell-1}(1+\ell)}
         =O(\sqrt{(M+nG)n})=o(nG).
\]
Here $1+\log(nc)=O(1+\ell)$ and $R_{\ell-1}/n$ decays geometrically.

\subsubsection{Ruling out overlap and obtaining a single test}\label{crit:VII-s4}

For $j\in\{\ell-1,\ell\}$, \eqref{crit:I:3} gives $H^2(T_j,P)\lesssim nG\rho_\ell^{15/16}$, including the full read at $\ell=0$. Expanding the difference of the masses in square roots and using $|r_\ell|\le3$ gives
\[
 |(T_j-P)r_\ell|
 \le 2 H(T_j,P)\sqrt{P r_\ell^2}+3H^2(T_j,P).
\]
By \eqref{crit:VII:1}, the first term has a factor $\rho_\ell^{15/32-1/4}=\rho_\ell^{7/32}$. Both terms are summable geometric bounds. Inserting $P$ between adjacent tables thus bounds the first sum in \eqref{crit:VII:2} in absolute value by $C\sqrt{nG A_*}$. The same expansion for $F$ uses $P(q^\top Z)\le-D_*+aM/100$ and $P(q^\top Z)^2\le D_*+M/D$ from \eqref{crit:I:1}. Hence
\[
 F(q^\top Z)\le-D_*+aM/100+O(\sqrt{nG\,Y}+nG),\qquad Y=Ma+D_* .
\]
Substituting in \eqref{crit:VII:2}, with $A_*=Y+nG$, gives
\[
 0.99Y\le C\sqrt{nG(Y+nG)}+o(nG),\qquad
                Y\ge Ma'/2\ge A nG/4 .
\]
Here $C$ denotes a bound independent of $A$. Divide by $Y$ to bound the right side by $C\sqrt{(4/A)(1+4/A)}+o(1)$. Choosing $A$ sufficiently large and then $n$ sufficiently large gives a contradiction. Thus every prior admits a tree of Bayes error less than $n^{-b-6}$.

\paragraph{A tree independent of the prior.}
Fix a bin and training record. Use all deterministic trees on the finite sets of possible records and replies subject to the same step and read caps. This finite set is independent of the prior. Fixing the random tape of any of the preceding strategies selects one such tree. Finite minimax therefore yields a mixture with error at most $n^{-b-6}$ on every retained input. For fair bits, round its weights down on a sufficiently fine dyadic grid and give the residual mass to a fixed zero-query decision. This adds at most $n^{-b-6}$ to the error. Stop immediately with a fixed answer on any unlisted reply.

A counterexample need only be rejected in its own bin. Charge the training exception there once under its original law, using failure exponent $b+12$. A positive input is retained after every training record, so a union bound over the $O(\log G)$ bins suffices. The per-input error in either class is at most $n^{-b}$. Since $\sum_{a'}1/a'\le2/a$, the total cost of training and validation on every path is $O_{b,c,C}(nG/a)$, including paths outside the promise. The bounds and the threshold on $n$ are independent of the family. This proves Lemma~\ref{lem:core-test}.

\clearpage
\subsection{From one matrix test to all fixed parameters}\label{crit:blocks}

The verifier in Section~\ref{sec:window-proof} can afford to reject a good candidate occasionally. Accepting a bad one is much more expensive. This asymmetry lets us obtain every fixed $\lambda,d>0$ from a single choice of the margin and error in the finite test.

\paragraph{The one test we need.}
Fix a public finite family of $N\times N$ arrays with entries in $[-1,1]$ and a public row law. An array is positive if every column mean is at least $1/(16\sqrt{\log N})$. It is negative if one column mixture has nonpositive payoff on every row. For large $N$, every prior on this family admits a deterministic tree satisfying
\[
 \#\text{reads}\le T=C N(\log N)^{3/2},\qquad
 \Pr\{\text{error on a promised array}\}\le 1/(8N).
\]
The absolute cap includes unpromised arrays and counts repeated reads. This is the finite matrix statement used in the formal proof. It also follows from Lemma~\ref{lem:core-test} with $b=3$ for large $N$. Draw row indices independently, reusing an index within a sample, and fix the indices and tape by averaging over the prior.

\paragraph{Embedding the unknown block.}
Fix any prior on the small arrays $Y$ of Section~\ref{sec:window-proof} for one candidate and side. Use row law $\mu$ and margin $s/16$ to define positivity. Negativity still requires one witness on all rows. Put $\varepsilon=\delta/4$. Choose an integer $k>\max\{\lambda^{-2},d\}$ and set $m=n^k$, $N=nm$. Then
\[
 1/(16\sqrt{\log N})\le s/16,\qquad 1/(8N)\le\varepsilon/128
\]
for all large $n$. If there is no positive array, always reject. Otherwise fix a positive member $Y_*$, take independent prior draws $Y_1,\ldots,Y_m$ and choose a uniform independent index $J$. Let $Z_b=Y_b$ if $Y_b$ is positive and $Z_b=Y_*$ otherwise. Use $Y_J$ at block $J$ and $Z_b$ elsewhere, denoting these blocks by $D_b$. The large array has entry $D_b(i,j)$ at $((i,r),(j,b))$ for every row copy $r$. Place $\mu$ on the first copy. A positive $Y_J$ makes the whole array positive. A negative $Y_J$ supplies a witness supported on block $J$.

\paragraph{Charging only one block.}
Use the full family of these arrays, including all $(Z_1,\ldots,Z_m)$ even when their prior mass is zero. Choose one large tree for this prior. Simulate all other blocks for free and reject just before exceeding $128T/m$ reads in block $J$. This cannot increase false acceptance. For a positive target the untruncated run agrees with that on $(Z_1,\ldots,Z_m)$. On this latter array the counts $C_b$ satisfy $\sum_b C_b\le T$ and are independent of $J$. Thus
\[
 \Pr\{Y_J\text{ positive and truncated}\}\le\Pr\{C_J>128T/m\}\le1/128 .
\]
This comparison uses the unconditional all-positive run. Conditioning on positivity of the target can make the index dependent on the blocks. Weight a false rejection by $\varepsilon$ and a false acceptance by one. The expected loss is at most $1/(8N)+\varepsilon/128\le\varepsilon/64$. Fix the index and all other blocks by averaging. The unknown target retains its original law. The resulting deterministic small tree always costs at most $128T/m=128C(k+1)^{3/2}nG^{3/2}$.

\paragraph{A common tape.}
On the finite set $I$ of grid matrices, keep one capped tree per attainable decision pattern. Finite minimax gives a mixture with loss at most $\varepsilon/64$ on every input. Round weights down to multiples of $2^{-h}$ and assign the remainder to one tree, choosing $2^h\varepsilon/64\ge2^{|I|}$. The loss increases by at most $\varepsilon/64$. Hence false rejection is at most $1/32\le1/24$ and false acceptance at most $\varepsilon$. The same tape length works for every candidate and side. With a finite candidate tape and rational replies, only countably many candidates occur, so these choices are measurable.

\clearpage
\subsection{A randomized cover for estimation and testing}\label{crit:cover-proof}

The block construction used only one property of the sets $S$. A row with too few reads misses some $S$ entirely. We can increase the product of the required reading fraction and the width $w$ by letting the sets range across all of $B$.

\begin{proof}[Proof of Lemma~\ref{lem:core-cover}]
Fix a reading fraction $0<\alpha<1$ and slack $\varepsilon>0$. Put $\beta=-\log(1-\alpha)$ and choose $c,\gamma$ with $0<c\beta<\gamma<\min\{1,d\}$. Set
\[
 h=\lfloor cG\rfloor,\qquad
 k=\left\lfloor\frac{1}{4(1+\varepsilon)s}\right\rfloor,\qquad
 w=kh,\qquad R=\lceil n^\gamma\rceil .
\]
Draw $R$ independent uniform $h$-subsets of a set $B$ of $w$ columns. For any fixed $T\subseteq B$ of size at most $\alpha w$, the chance that one draw avoids $T$ is at least
\[
 \prod_{j=0}^{h-1}\left(1-\frac{\alpha w}{w-j}\right)
 =\exp\bigl(h\log(1-\alpha)+o(h)\bigr)=n^{-c\beta+o(1)},
\]
since $h/w=1/k\to0$. The chance that \emph{some} such $T$ meets all the draws is at most $2^w\exp(-n^{\gamma-c\beta+o(1)})=o(1)$, as $w=O(G^{3/2})$. Fix a family in which every such $T$ misses a member.

Build the matrix of Section~\ref{sec:window-proof} with this family. It has $1+R(k+1)=o(n)$ auxiliary rows. Each change raises the value by at least $1/(4k+2)>s$ once $2s<\varepsilon/(1+\varepsilon)$. In any other row, reading at most $\alpha w$ entries in $B$ leaves an undetectable change. Since $(R+1)\delta=o(1)$, the common-tape argument gives
\[
 \QV^\delta\ge(1-o(1))n\alpha w,\qquad
 \liminf_n\frac{\QV^\delta}{nG^{3/2}}\ge
 \frac{\alpha c}{4(1+\varepsilon)\lambda}.
\]
Let $c\uparrow\min\{1,d\}/\beta$, allowing $\gamma$ to vary, then $\varepsilon\downarrow0$ and $\alpha\downarrow0$. The conclusion follows from $\alpha/\beta\to1$.
\end{proof}

\paragraph{Optimality of the test.}
Let $T_n(a,b)$ be the supremum over finite families of the minimum pathwise cap in Lemma~\ref{lem:core-test}. For fixed $b\ge3$ and $a\sqrt G$ in a fixed compact subinterval of $(0,\infty)$,
\[
 \liminf_n\frac{aT_n(a,b)}{nG}\ge\frac14 .
\]
Use these matrices with $s=a$ and $d=1$ in the uniform-column experiment of Section~\ref{sec:window-proof}. Reuse $J$ within a sample. The verdicts must be opposite and $n^{-b}\le1/n$, so the row count bounds even the expected reads on the positive law, uniformly on the given interval.

\clearpage
\section{External regret from reward bits to full history}\label{app:public}
\subsection{What changes when we add one arm?}\label{pub:probe-law}

To prove the lower bounds in Theorem~\ref{thm:probe}, we use one kind of offer to give a surviving arm a large payoff and a rarer kind to decide which arms to retire. We must compare two sets of offers without revealing which kind produced a payment.

Write $n=K-2$, $\mathcal V_K=\mathcal V_{K,1}$ and $N_i(t)=\sum_{s\le t}\mathbf1_{\{I_s=i\}}$, with $N_i=N_i(T)$. Fix the learner's tape. The record used for analysis contains the reward bits and may also contain information hidden from the learner. The next pull is determined by the previous record.

\begin{lemma}[Comparison on a rarely pulled arm]\label{lem:probe-law}
Let $P,Q$ be two laws of a finite record. At each common prefix their next observations have the same law except possibly on a pull of $j$. On such a pull suppose the observation is a bit, with probabilities of one equal to $1/2$ under $P$ and $1/2+v$ under $Q$, where $|v|\le u<1/2$ and $v$ may depend on the prefix. For any record event $E\subseteq\{N_j<C\}$,
\[
 P(E)^2\le (1-4u^2)^{-C} Q(E).
\]
\end{lemma}
\begin{proof}
The two laws have the same support by induction. For the prefix likelihood ratio $L_t=P/Q$, the conditional second moment of $L_t/L_{t-1}$ under $Q$ is one off $j$ and otherwise
\[
 \frac{1/4}{1/2+v}+\frac{1/4}{1/2-v}
 =\frac{1}{1-4v^2}\le D,\qquad D=(1-4u^2)^{-1}.
\]
Thus $L_t^2 D^{-N_j(t)}$ is a nonnegative supermartingale starting at one. Cauchy--Schwarz gives $P(E)^2\le Q(E)\E_Q[\mathbf1_E L_T^2]\le D^C Q(E)$.
\end{proof}

\subsection{Paying often and observing rarely}\label{pub:probe}
Assume $T\ge K$ and take
\begin{equation}\label{eq:probe-choice}
 m=\lfloor D_{r,M}^{1/4}\rfloor\ge256,\qquad
 h=\varepsilon T=B(\log m)/64,\qquad
 a=256m/T,\qquad C=\lceil8T/K\rceil .
\end{equation}
Choose a uniform $m$-set $S\subseteq[n]$. For a comparison we will also run the experiment on $S$ enlarged by one arm, using the same parameters. Denote either set by $A$. If $m\le r$, put all of $A$ in one group. If $m>r$, put each member in its own group. All members start active. Draw a tag independently for each round before play.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Tag & Probability & Reward vector\\
\midrule
Common & $1/2$ & $\mathbf1$\\
Group & $\varepsilon$ per group & Indicator of the active members of that group\\
Probe & $a$ per member $i$ & $e_i$ if active, $\mathbf0$ otherwise\\
Null & Remaining mass & $\mathbf0$\\
\bottomrule
\end{tabular}
\end{center}
Only a probe reads the reward bit. A one on a probe of $i$ retires $i$ permanently from all noncommon payments. Even when two tags produce the same vector, the seed specifies which tag applies. The set $J$ of probe times is fixed on every history, including probes of retired arms. Replaying earlier probe bits defines the rule on any history. For $A=S$ all rows lie in $\mathcal V_{K,r}$. The enlarged experiment is used only for comparison and can exceed the row budget when $m=r$. We impose the cap on $|J|$ when fixing the seed.

To check the tag probabilities use $m^4\le K$, $h\ge K/64$ and $\varepsilon\le1/64$ to obtain
\[
 a/\varepsilon=256m/h\le2^{-10},\qquad
 (m+1)a\le256(m+1)/m^3<1/128.
\]
In the only case with several groups, $m>r$ implies $T/K\ge m^4/r>m^3$, so the total probability of a group tag is at most $(m+1)\sqrt{\log m}/(64m^{3/2})<1/32$. Thus both experiments are well defined.

\begin{lemma}[One arm receives few pulls]\label{lem:probe-low}
Let $F_S=\{N_i\ge C\text{ for every }i\in S\}$. For each fixed learner tape, over $S$ and the tags,
\[
 \Pr(F_S)\le\frac{T}{C(n-m)}+\sqrt{\frac{(1-16\varepsilon^2)^{-C}}{m+1}}
 \le\frac38 .
\]
\end{lemma}
\begin{proof}
Draw $j$ uniformly from $[n]\setminus S$. Compare the experiments $P$ on $S$ and $Q$ on $A=S\cup\{j\}$. In both, record $(Y_t,H_t)$ where $H_t$ indicates a successful probe of a member of $S$. Hide all other tag information, including probe successes on $j$. From a common prefix one reconstructs the actions and hence the active members of $S$.

On pulling an active member of $S$, the probabilities of $(1,1),(1,0),(0,0)$ in both experiments are
\[
 a,\qquad 1/2+\varepsilon,\qquad 1/2-\varepsilon-a .
\]
Indeed, each member belongs to exactly one group, regardless of its size. Every other pull outside $j$ also has identical observation laws. On $j$ we have $H_t=0$. The probability of one changes from $1/2$ to
\[
 \frac12+(\varepsilon+a)Q(j\text{ active before }t\mid\text{record through }t-1).
\]
The hidden activity of $j$ thus changes the success probability by at most $2\varepsilon$. For $E_j=F_S\cap\{N_j<C\}$, Lemma~\ref{lem:probe-law} gives $P(E_j)^2\le (1-16\varepsilon^2)^{-C} Q(E_j)$.

We use the counting argument of~\cite[Appendix~E.2.1]{BCC} and~\cite[p.~18]{Dewa}. Given $A$, the deleted index $j$ is uniform on $A$. The analysis record depends on $j$, but the action law under $Q$ depends only on $A$. The events that $j$ alone among its members has fewer than $C$ pulls are disjoint. Hence $\E_{S,j}Q(E_j)\le1/(m+1)$. Under $P$ the index $j$ is unused, and on every path at most $T/C$ arms receive at least $C$ pulls. Splitting $F_S$ at $N_j=C$ and using Jensen's inequality gives the first bound. For the second use $n-m\ge K/2$, $C\le9T/K$ and
\[
 (1-16\varepsilon^2)^{-C}\le\exp(32C\varepsilon^2)\le m^{9/128},
 \qquad m^{-119/128}\le1/64 .
\]
\end{proof}

\begin{lemma}[One seed for the budget, mean and tail]\label{lem:probe-gain}
Under~\eqref{eq:probe-choice}, for every learner a deterministic rule on $\mathcal V_{K,r}$ with $|J|\le M$ forces
\[
 \E R_T\ge h/16,\qquad \Pr(R_T\ge3h/16)>1/6.
\]
\end{lemma}
\begin{proof}
Return to $S$ and fix the tape. Write $U$ for the learner's total noncommon reward. Given $S$ and all previous tags, the next arm is known. On an active member the conditional expected reward beyond common payments is $\varepsilon+a$ and the retirement probability is $a$. Both vanish on other arms. At most $m$ members retire, so
\[
 \frac{\E U}h\le\frac{m(\varepsilon+a)}{ah}
 =\frac1{256}+\frac mh<\frac1{192}.
\]

For $i\in S$ let $V_i$ count occurrences of its group tag, including those after retirement. Let $G$ be the event that some member $i$ remains active at the end and has $V_i\ge h/2$. For a fixed $i$ the probability of retirement with $N_i<C$ is at most $aC$. Indeed, the indicator that $i$ has retired and $N_i(t)<C$, plus $a(C-N_i(t))_+$, is a supermartingale. Only a pull of $i$ below the cap can increase the indicator, with probability at most $a$, and on every such pull the second term drops by $a$ regardless of the tag.

Given $S$, $V_i$ is binomial with mean $h$ and variance at most $h$. Chebyshev's inequality gives $\Pr(V_i<h/2\mid S)\le4/h$. Apply these bounds without conditioning on survival. Outside $F_S$ a member has fewer than $C$ pulls, so Lemma~\ref{lem:probe-low} and a union bound give
\[
 \Pr(G^c)\le3/8+maC+4m/h\le3/8+9/256+1/256,
\]
since $maC\le2304m^2/K$ and $h\ge m^4/64$.

To preserve independence of the tags in the preceding estimates we charge for the schedule only now. Its expected size is $Tma=256m^2$, whereas $M\ge m^4-1\ge32768m^2$. Hence for every tape,
\[
 \Psi=\mathbf1_G-12U/h-|J|/M,\qquad
 \E_{\rm seed}\Psi\ge1-\frac38-\frac{10}{256}-\frac{12}{192}-\frac1{128}>\frac12 .
\]
Common payments cancel. On $G$ the surviving member earns every one of its group payments, so on all paths $R_T\ge(h/2)\mathbf1_G-U$, even when regret is negative. In particular,
\[
 \Psi\le2R_T/h,\qquad \Psi\le\mathbf1_{\{R_T\ge3h/16\}},
\]
where the second inequality uses that $\Psi>0$ requires $G$ and $U<h/12$.

Integrate over the private tape and interchange this integral with the finite seed average. All events are measurable by the finite tree and measurability at each history. Some seed has tape average greater than $1/2$. An overbudget seed has nonpositive score on every path. The selected seed therefore satisfies the cap and both regret bounds.
\end{proof}

\subsection{The confidence term from one fixed sequence}\label{pub:fixed}
\begin{lemma}[One arm at a prescribed confidence]\label{lem:pub-conf}
For sufficiently large $K$, every $1\le d_0\le T/K$ and every learner, some fixed sequence in $\mathcal V_K$ gives $R_T\ge0$ on all paths and
\[
 \Pr\!\left(R_T\ge\frac{\sqrt{KTd_0}}{96}\right)>e^{-d_0}.
\]
\end{lemma}
\begin{proof}
Fix the tape. Put $\varepsilon=\sqrt{Kd_0/T}/32$ and $C=\lceil8T/K\rceil$. Under $P$, pay $\mathbf1$ or $\mathbf0$ with equal probabilities each round, independently. Under $Q_j$, pay $\mathbf1,e_j,\mathbf0$ with probabilities $1/2,\varepsilon,1/2-\varepsilon$, again independently. No feedback is used. For a uniform $j\in[n]$ and $E_j=\{N_j<C\}$, $\E_j P(E_j)\ge1-T/(nC)\ge5/6$. Apply Lemma~\ref{lem:probe-law} to the bits alone and use Jensen's inequality to obtain
\[
 \E_j Q_j(E_j)\ge (1-4\varepsilon^2)^C(5/6)^2
 \ge(25/36)e^{-9d_0/128},
\]
since $\varepsilon\le1/32$, $C\le9T/K$ and $-\log(1-4\varepsilon^2)\le8\varepsilon^2$.

Let $W$ count the singleton rows and $U$ count those collected by the learner. Under $Q_j$, $R_T=W-U\ge0$. For fixed $j$ and tape, write $I_t(y_{<t})$ for the action reconstructed from earlier bits. The event $Y_{1:T}=y$ is the intersection of the separate row conditions $g_t(I_t(y_{<t}))=y_t$. By independence, conditioning a row on the full string amounts to conditioning on just its own constraint. A successful pull of $j$ thus collects a singleton with conditional probability $\varepsilon/(1/2+\varepsilon)\le2\varepsilon$. No other pull collects one. On strings in $E_j$ the conditional mean of $U$ is at most $2\varepsilon C$. Markov's inequality bounds the conditional probability of $U>\varepsilon T/6$ by $12C/T\le108/K$. Also $Q_j(W<\varepsilon T/2)\le e^{-\varepsilon T/8}$ by the binomial lower tail bound. Since $\varepsilon T\ge Kd_0/32$,
\[
 \E_j Q_j(R_T\ge\varepsilon T/3)
 \ge (1-108/K)(25/36)e^{-9d_0/128}-e^{-Kd_0/256}>e^{-d_0}.
\]
For instance $K\ge2^{15}$ and $d_0\ge1$ suffice. Integrating over the learner's tape fixes a choice of $j$ and a sequence with this strict tail.
\end{proof}

\begin{proof}[Completing the lower bounds in Theorems~\ref{thm:probe} and~\ref{thm:bandit}]
Set $L=L_{r,M}$ and $z=B(L)/4096$. We seek one rule with $\E R_T\ge z$ and $\Pr(R_T\ge3z)>1/6$.

For $T\le K$, repeat $e_j$ throughout for a uniform $j\in[n]$. For any tape the first $\lceil T/2\rceil$ actions on the all-zero feedback path miss $j$ with probability at least $1-\lceil T/2\rceil/n>1/3$. On a miss this prefix is unchanged and $R_T\ge T/2$. As $R_T$ is always nonnegative, averaging fixes a $j$ with this tail and $\E R_T\ge T/6$. Here $B(L)=T$.

For $T\ge K$, put $m=\lfloor D_{r,M}^{1/4}\rfloor$. If $m<256$, then $L<25$. Lemma~\ref{lem:pub-conf} at $d_0=1$ gives a fixed sequence with $\Pr(R_T\ge\sqrt{KT}/96)>1/3$ and $\E R_T\ge\sqrt{KT}/288$, sufficient for both claims. Otherwise
\[
 L\le1+4\log(m+1)\le9\log m,\qquad
 z\le3B(\log m)/4096\le h/16 .
\]
Apply Lemma~\ref{lem:probe-gain}.

Let $d=\log(1/\delta)$, $0<\delta\le1/6$. For $T\ge K$ apply Lemma~\ref{lem:pub-conf} with $d_0=\min\{d,T/K\}$, so $\sqrt{KTd_0}=B(d)$ and $e^{-d_0}\ge\delta$. For $T\le K$ the prefix argument suffices. Choosing the stronger of this fixed sequence and the preceding joint witness gives a rule with
\[
 \Pr(R_T\ge b)>\delta,\qquad
 b=\max\{3z,B(d)/96\}\ge B(L+d)/8192 ,
\]
using $B(L+d)\le B(L)+B(d)$. Every threshold below $b$ has upper tail greater than $\delta$, so $q_\delta(R_T)\ge b$ even at an atom. This last choice may depend on $\delta$.

At $M=0$ we obtain the fixed-sequence lower bounds. At $M=T$, $L=L_r$ for $T\ge K$, and for $T\le K$ both scales equal $T$. Restricting any real-feedback learner to binary histories preserves its tape law and play against our rules. Thus these bounds transfer to every intermediate class of Theorem~\ref{thm:bandit}.
\end{proof}

\subsection{A mirror step with bounded cost}\label{pub:mirror}
The same update must compete cheaply from a uniform start and admit comparisons begun midway through play. We use implicit exploration~\cite{KNVM,Neu} and a shifted form of the mixed curvature in~\cite[Sections~5 and~7.2]{DewaSwitch}.

Take $0<K\beta\le1$, $\eta=\sqrt K\,\beta$ and $F(p)=\sum_i f(p_i)$, where on $[0,1]$
\[
 f''(s)=\frac1{(s+\beta)(\sqrt{s+\beta}+1/\sqrt K)},\qquad
 D_F(u,p)=F(u)-F(p)-\langle\nabla F(p),u-p\rangle.
\]
Integrate the continuous curvature twice. The affine terms cancel. From uniform $p_1$, draw $I_t\sim p_t$. For losses $\ell_t=\mathbf1-g_t$, set
\begin{equation}\label{eq:pub-update}
 \widehat\ell_{t,i}=\frac{(1-Y_t)\mathbf1_{\{I_t=i\}}}{p_{t,i}+\beta},
 \qquad p_{t+1}=\arg\min_{q\in\Delta_K}
 \{\eta\langle q,\widehat\ell_t\rangle+D_F(q,p_t)\}.
\end{equation}
Compactness and strict convexity give a unique update even on the boundary. The policy needs only observed pairs. On any finite reward alphabet, sample an independent action for every possible observed history in advance. At finite $T$ this gives a distribution on finite policy tables with the same play law against every rule, by induction. Probabilities need not be rational.

Let $\E_t$ condition on the full past including reward vectors, with $g_t$ fixed before the fresh draw. No unused entries of the policy table are revealed in this conditioning. Write
\[
 S_t=\frac{\eta\widehat\ell_{t,I_t}^2}{2f''(p_{t,I_t})},\qquad
 A_t=\ell_{t,I_t}-\langle p_t,\widehat\ell_t\rangle
 =\beta\widehat\ell_{t,I_t},\qquad X_t=S_t+A_t.
\]
\begin{lemma}[Price of one round]\label{lem:pub-step}
For every arm $i$,
\begin{align*}
 \ell_{t,I_t}-\ell_{t,i}&\le
 \frac{D_F(e_i,p_t)-D_F(e_i,p_{t+1})}{\eta}
 +X_t+\widehat\ell_{t,i}-\ell_{t,i},\\
 0\le X_t&\le2,\qquad \E_t X_t\le2K\beta,\qquad
 \E_t e^{\beta(\widehat\ell_{t,i}-\ell_{t,i})}\le1 .
\end{align*}
\end{lemma}
\begin{proof}
Take the directional derivative at the minimizer in~\eqref{eq:pub-update} toward $e_i$. Expanding the three divergences, $\langle p_t-e_i,\widehat\ell_t\rangle$ is bounded by the displayed difference quotient plus
\[
 \langle p_t-p_{t+1},\widehat\ell_t\rangle-D_F(p_{t+1},p_t)/\eta .
\]
If the sampled coordinate increases this remainder is nonpositive. For a decrease $v$, monotonicity of $f''$ gives divergence at least $f''(p_{t,I_t})v^2/2$. Completing the square bounds the remainder by $S_t$. Adding $A_t+\widehat\ell_{t,i}-\ell_{t,i}$ proves the first inequality.

Clearly $0\le A_t\le1$ and $\E_t A_t\le K\beta$. Writing $p=p_t$,
\[
 S_t\le\frac{1+\sqrt{K\beta}}2\le1,\qquad
 \E_t S_t\le\frac\eta2\sum_i\left(\sqrt{p_i}+\frac1{\sqrt K}\right)\le K\beta .
\]
If $p_i=0$ the estimate vanishes almost surely. Otherwise $z=\beta\ell_{t,i}/(p_i+\beta)<1$. From $e^z\le1/(1-z)$ we get $\E_t e^{\beta\widehat\ell_{t,i}}\le1+p_i z/(1-z)\le1+\beta\ell_{t,i}\le e^{\beta\ell_{t,i}}$.
\end{proof}
\begin{lemma}[Starting a comparison]\label{lem:pub-price}
We have $D_F(e_i,p_1)\le4\sqrt K$. For any $p,u\in\Delta_K$ and $L\ge1$ with $\log(1/(K\beta))\le L$, we have $D_F(u,p)\le8\sqrt K\,L$.
\end{lemma}
\begin{proof}
For $h(s)=-4\sqrt{s+\beta}$, $h-f$ is convex. Bound the initial divergence by that for $h$. The gradient term vanishes by uniformity, and $\sqrt{\beta+1/K}-\sqrt\beta\le1/\sqrt K$. For the second bound, integrate $f''$ up to $1/K$ using $\sqrt K/(s+\beta)$, then above $1/K$ using $s^{-3/2}$. Hence
\[
 f'(1)-f'(0)\le\sqrt K\log(1+1/(K\beta))+2\sqrt K\le4\sqrt K\,L .
\]
Multiply by $\|u-p\|_1\le2$.
\end{proof}

\subsection{Paying only for comparisons that start}\label{pub:suffix}
The next lemma allows a different set of comparisons on every path. An arm may start at a stopping time $\sigma_i\in\{0,\dots,T,\infty\}$ for the full history through the end of a round. The learner need not observe this time. Write $J=\{i:\sigma_i\le T\}$.

\begin{lemma}[Counting suffixes]\label{lem:pub-suffix}
Suppose $P,M,D_*\ge0$ and on every path $|J|\le M$, $D_F(e_i,p_{\sigma_i+1})\le D_*$ for $i\in J$, and
\[
 R_T\le P+\max\left(\{0\}\cup
 \left\{\sum_{t>\sigma_i}(\ell_{t,I_t}-\ell_{t,i}):i\in J\right\}\right).
\]
Then, with $H=P+D_*/\eta$,
\begin{align}
 \E R_T&\le H+2K\beta T+\beta^{-1}\log(1+M),\label{eq:pub-mean}\\
 q_\delta(R_T)&\le H+4K\beta T+2\log(2/\delta)
 +\beta^{-1}\log(2(1+M)/\delta).\label{eq:pub-tail}
\end{align}
\end{lemma}
\begin{proof}
Set $Z_i=\sum_{t>\sigma_i}(\widehat\ell_{t,i}-\ell_{t,i})$, zero for an empty suffix, and $G_*=\max(0,\max_i Z_i)$. Sum Lemma~\ref{lem:pub-step} on each suffix. The divergences telescope and the nonnegative $X_t$ can be charged once, after taking the maximum. Thus
\[
 (R_T)_+\le H+\sum_{t=1}^T X_t+G_* .
\]

For each fixed $i$, $\mathbf1_{\{\sigma_i<t\}}$ is known before drawing $I_t$. Iteration of the exponential estimate in Lemma~\ref{lem:pub-step} gives $\E e^{\beta Z_i}\le1$. The key cancellation is pathwise,
\[
 e^{\beta G_*}\le 1+\sum_{i\in J}e^{\beta Z_i}
 =1+|J|+\sum_{i=1}^K(e^{\beta Z_i}-1).
\]
An unstarted comparison contributes zero to the last sum. Taking expectations gives $1+M$ as an upper bound, without conditioning on the winner. Jensen's inequality proves~\eqref{eq:pub-mean}.

For $0\le x\le2$, convexity gives $e^{x/2}\le1+x$. Thus $\E_t e^{X_t/2}\le e^{2K\beta}$ and $\E\exp(\sum_t X_t/2)\le e^{2K\beta T}$. Apply Markov's inequality to this exponential and to $e^{\beta G_*}$, allocating $\delta/2$ to each. This proves~\eqref{eq:pub-tail}.
\end{proof}
\subsection{One learner for all rules with the same budget}\label{pub:finish}
\begin{lemma}[Transferring a finite policy to real rewards]\label{lem:grid-bit}
An upper bound against all full-history rules on the grid $\{0,1/D,\ldots,1\}$ with budget $2r$, where $D=T+K+1$, transfers to $\mathcal H_r$ at additive cost at most one. The same holds for fixed sequences, and with both budgets removed.
\end{lemma}
\begin{proof}
The learner rounds every received reward down by $q(x)=\lfloor Dx\rfloor/D$ and runs the grid policy. A deterministic opponent can reconstruct its own past rows and the true rewards recursively from past actions alone. For every action history $h$, take the row $g(h)$ in this reconstruction and use $q(g(h))$ in the grid game. This defines a single rule on the entire tree, preserving fixed sequences. Under the same private tape, induction gives the same actions in both games. Feeding the opponent only the rounded rewards would not justify this induction.

Each deviation from the minimum increases by at most $1/D$, so the rounded total is at most $r+K/D\le2r$. For every fixed arm the true cumulative gain over the learner exceeds its grid counterpart by at most $T/D$. Taking the maximum preserves the bound.
\end{proof}
\begin{proof}[Upper bounds in Theorem~\ref{thm:bandit}]
Work on the grid. Use $L=1$ for fixed sequences and $L=L_r$ otherwise. Take $\Lambda=L$ for the mean and $\Lambda=L+d$ for the quantile. If $\Lambda>T/K$, use $R_T\le T=B(\Lambda)$. Otherwise $T\ge K$ and we use~\eqref{eq:pub-update} with
\[
 Q=\sqrt{KT},\qquad W=\sqrt{KT\Lambda},\qquad
 \beta=\Lambda/W,\qquad K\beta=\sqrt{K\Lambda/T}\le1 .
\]
Only the analysis chooses the start times in Lemma~\ref{lem:pub-suffix}.
\begin{center}
\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Case & Comparisons & $P$ & $M$\\
\midrule
Fixed & One best arm from time zero & $0$ & $1$\\
Adaptive, $r=K-2$ or $rT\ge K^2$ & All arms from time zero & $0$ & $K$\\
Remaining cases & Each arm after reaching $Q$ & $Q+1$ & $2rT/Q$\\
\bottomrule
\end{tabular*}
\end{center}
In the last row let $b_t=g_t-(\min_j g_t(j))\mathbf1$ for grid rewards. Start comparing with $i$ on the round \emph{after} its cumulative $b_t(i)$ reaches $Q$. Up to and including that crossing the gain is at most $Q+1$, since $b_t(I_t)\ge0$. An arm that never crosses gains less than $Q$. On every path $Q|J|\le\sum_t\|b_t\|_1\le2rT$. In this case $x=rT/K<K$, so $M\le2x$, and
\[
 \log(1+M)\le\log(3x)\le3L,\qquad
 \log(1/(K\beta))\le\tfrac12\log(T/K)\le L.
\]
The first inequality $\log(1+M)\le3L$ holds throughout the table since the all-arms row has $L\ge 1+\log(K-2)$. Only the last row needs the second inequality. Lemma~\ref{lem:pub-price} allows $D_*=16\sqrt K\,\Lambda$ in all cases. Hence
\[
 P\le2W,\qquad D_*/\eta=16W,\qquad K\beta T=W,\qquad \Lambda\le W.
\]
For the quantile, $\log(2/\delta)\le\Lambda$ and $\log(2(1+M)/\delta)\le4\Lambda$. Equations~\eqref{eq:pub-mean} and~\eqref{eq:pub-tail} give respectively $23W$ and $28W$ on the grid. At $r=1$ on the binary table no rounding is needed, $M=T/Q$ suffices in the last row, and $\log(1+M)\le2L$ gives $22W$ and $27W$. For the general case we retain the looser common grid multiplier $1000$ in the formal statement. Lemma~\ref{lem:grid-bit} raises this to $1001$ since $B(\Lambda)\ge1$.
\end{proof}

\paragraph{Why a small set of possible winners is unnecessary.}
Play $e_1$ for $b=\lceil\log_2(K-2)\rceil$ rounds. Decode the resulting bit string by any surjection onto $[K-2]$, then play the decoded arm's vector forever. With full support all strings are possible. For $T>2b$ every candidate is a unique winner somewhere in this one tree. Yet at $T=\lceil K\log K\rceil$ only $O(\sqrt{\log K})$ arms per path can cross the threshold.

\subsection{An upper bound from the number of possible sequences}
\label{sec:leaf-upper}

Write $\ell_t(i)=1-g_t(i)$, $\ell_t^\circ=\ell_t(I_t)$ and
$R_T=\sum_t\ell_t^\circ-\min_i\sum_t\ell_t(i)$ in this subsection.
Suppose a nonanticipating rule has at most $N$ possible complete loss
sequences, each in $([0,1]^K)^T$. The learner knows an upper bound $N$,
but need not know the sequences or when the rule can branch.
A rule reading at most $M$ predetermined reward bits satisfies this
hypothesis with $N=2^M$.

\begin{lemma}[Few possible sequences]\label{lem:leaf-upper}
Let $m=2+\lceil\log N\rceil$, $d\ge0$, $u=1+\log m+d$ and
$h=\sqrt{KTu}$. There is one bandit policy, depending only on $K,T,N,d$,
such that every such rule satisfies
\[
 \mathbb E R_T\le C\min(T,h),\qquad
 \Pr\{R_T>C\min(T,h)\}\le e^{-d}
\]
for an absolute constant $C$.
\end{lemma}

The proof separates arms according to how far their estimated losses
have fallen behind the learner. An arm that falls far behind gets a
fresh comparison starting on the next round. Its earlier deficit pays
for a union bound over all possible sequences. Every other arm retains
enough sampling probability for a short interval comparison.
At a grid point, the mean loss of the best $m$ arms admits an
exponential comparison with rate $m$ times that for one arm.
Once an arm enters this list, only $m$ suffix comparisons need to be
started at that point.

Our use of inactive experts follows the specialist reduction~\cite[\S3.1]{AKCV} and its bandit variants~\cite[Remark~11]{NM}. Grouping with Tsallis and conditional Shannon terms appears in~\cite[\S3.2]{EK}. Here the conditional penalty has weight $x_g$, and the static copy of each arm controls its sampling probability. The subset estimate~\eqref{eq:leaf-ix} is a case of~\cite[Lemma~1]{Neu}. The point of the grid is to use that estimate twice with different lists.

\begin{proof}
It suffices to consider $T\ge Ku$, since $R_T\le T$. Set
\[
 \gamma=\sqrt{u/(KT)},\qquad \eta=\sqrt K\,\gamma,\qquad
 h=KT\gamma=u/\gamma,\qquad G=m^8,\qquad
 \mathcal D=\{\lfloor jT/G\rfloor:0\le j\le G\}.
\]
Keep distinct grid points for comparisons. Duplicate experts at repeated dates are harmless. Call $m<K$ and $u\le m$
the main case. Outside this case retain only the static experts below.
All constants denoted by $c$ are absolute and may vary between displays.

\paragraph{Policy.}
Write $L_t=\sum_{v\le t}\ell_v^\circ$ and
$\widehat L_{ti}=\sum_{v\le t}\widehat\ell_v(i)$.
Each arm has a singleton group consisting of a static expert
active throughout. In the main case it also has a second group.
For each $s\in\mathcal D$ this group contains an expert active on
$[1,s]$ and one active on $(s,T]$. It contains one further expert
active on $(\tau_i,T]$, where
\[
 \tau_i=\min\bigl(\{t:\widehat L_{ti}-L_t\ge8m/\gamma\}\cup\{T\}\bigr).
\]
Intervals denote sets of integer rounds. The active status of every
expert is known before the draw.

Index groups by $g$, their arms by $i(g)$, and experts within a group by
$j$. Write an expert distribution as $q_{gj}=x_g r_{gj}$, with group
masses $x_g$ and conditional distributions $r_g$. Let $U_g$ be uniform
on group $g$. Use the regularizer and update
\[
 {\cal R}(q)=-\sum_g\sqrt{x_g}
       +\sqrt K\sum_g x_g\,{\rm KL}(r_g\|U_g),\qquad
 q_t=\arg\min_q\left\{{\cal R}(q)+\eta
       \left\langle q,\sum_{v<t}Z_v\right\rangle\right\},
\]
where the minimum is over the simplex and a zero group contributes
zero. Conditional minimization gives strictly positive exponential
weights within each group. The remaining problem on group masses is
strictly convex with an infinite inward slope in magnitude at zero.
Thus the minimizer is unique and interior.

Let $w_{ti}$ be the total active mass of experts for arm $i$ and
$A_t=\sum_i w_{ti}$. Draw $I_t$ from $p_{ti}=w_{ti}/A_t$ with fresh
randomness, observe $\ell_t^\circ$, and set
\[
 \widehat\ell_t(i)=\frac{\ell_t^\circ\mathbf1_{\{I_t=i\}}}{p_{ti}+\gamma},\qquad
 Z_{tgj}=\begin{cases}
       \widehat\ell_t(i(g)) & \text{if active},\\
       \ell_t^\circ & \text{otherwise}.
 \end{cases}
\]
Static experts ensure $p_{ti}>0$. In the analysis, conditional
expectations $\mathbb E_{t-1}$ use the full past with the rule fixed,
so $\ell_t$ is determined before the draw.

\paragraph{Two pathwise consequences of the update.}
Let $F_t$ be the minimized objective defining $q_{t+1}$. Write
\[
 C_t=\ell_t^\circ-\langle q_t,Z_t\rangle
      =A_t\ell_t^\circ\frac{\gamma}{p_{tI_t}+\gamma},\qquad
 S_t=\langle q_t,Z_t\rangle-\frac{F_t-F_{t-1}}{\eta},\qquad
 V_t=\sum_{v\le t}(C_v+S_v).
\]
Both $C_t$ and $S_t$ lie in $[0,1]$, by optimality and $Z_t\ge0$.
If $n\le2K$ is the number of groups, then $F_0=-\sqrt n$ and
$\eta L_t=F_t-F_0+\eta V_t$.
For a set $D$ of rounds write $L(D)$, $L_i(D)$ and $\widehat L_i(D)$
for the sums of learner losses, true arm losses and estimated arm
losses over $D$. Testing $F_T$ at any pure expert and cancelling
its inactive rounds gives, for its active set $D$ and arm $i$,
\begin{equation}\label{eq:leaf-expert}
 L(D)-\widehat L_i(D)
 \le P:= V_T+\frac{\sqrt n+\sqrt K\log(2G+3)}{\eta}
 \le V_T+c h.
\end{equation}

For the second consequence take the weights in $q_{t+1}$ and let
$\lambda$ be the multiplier for total mass one. The static group
mass $x_{i,*}$ satisfies
\[
 \frac1{2\sqrt{x_{i,*}}}=\eta\widehat L_{ti}+\lambda,\qquad
 \lambda=-F_t-\frac12\sum_g\sqrt{x_g}.
\]
Indeed, multiply the stationarity equations by their respective
weights and sum. The conditional entropy term is homogeneous of
degree one, and the square-root term has degree one half. It follows
that
\[
 \frac1{2\sqrt{x_{i,*}}}
 \le\eta(\widehat L_{ti}-L_t)+\sqrt n+\eta V_t .
\]
Consequently, on any path with $V_T\le m/\gamma$, if arm $i$ never
reaches its threshold, the right side is at most
$9m\sqrt K+\sqrt{2K}\le11m\sqrt K$. Since the draw gives each
static expert's arm at least its mass, on these paths
\begin{equation}\label{eq:leaf-floor}
 p_{ti}\ge\rho:=1/(512Km^2)\qquad(1\le t\le T).
\end{equation}

\paragraph{Cost of the update.}
We have $\mathbb E_{t-1}C_t\le K\gamma$.
Suppress the time index and let $v_{gj}=y_g b_{gj}$ be a candidate
distribution. The Bregman divergence is
\[
 D_{\cal R}(v,q)=\sum_g\left[
 \frac{(\sqrt{y_g}-\sqrt{x_g})^2}{2\sqrt{x_g}}
       +\sqrt K\,y_g{\rm KL}(b_g\|r_g)\right].
\]
By optimality, $\eta S_t$ is the maximum of
$\eta\langle q-v,Z\rangle-D_{\cal R}(v,q)$ over $v$.
Optimizing first over $b_g$ replaces its conditional loss by
\[
 c_g=-\frac{\sqrt K}{\eta}\log
    \mathbb E_{r_g}\exp(-\eta Z_g/\sqrt K)
 \in[0,\bar Z_g],\qquad \bar Z_g=\mathbb E_{r_g}Z_g .
\]
Here $Z_g$ denotes the within-group loss as a function of the expert.
Using $e^{-z}\le1-z+z^2/2$ for $z\ge0$ and $\log z\le z-1$ gives
$\eta x_g(\bar Z_g-c_g)\le
 \eta^2x_g\mathbb E_{r_g}Z_g^2/(2\sqrt K)$.
Completing the square in $\sqrt y$ gives, for $x>0$ and $c\ge0$,
\[
 \sup_{y\ge0}
 \left\{\eta(x-y)c-\frac{(\sqrt y-\sqrt x)^2}{2\sqrt x}\right\}
 \le2\eta^2x^{3/2}c^2.
\]
Dropping the total mass constraint in this last maximization bounds
$S_t$ by
\[
 \frac{\eta}{2\sqrt K}\sum_g x_g\mathbb E_{r_g} Z_g^2+
       2\eta\sum_g x_g^{3/2}\bar Z_g^2 .
\]
Let $a_g$ be the conditional active mass in group $g$. Since
$\mathbb E_{t-1}\widehat\ell_t(i)^2\le1/p_{ti}$ and
$p_{t,i(g)}\ge x_g a_g$, the two sums have conditional means
bounded respectively by
\[
 1+\sum_i w_{ti}/p_{ti}\le1+K,\qquad
 2+2\sum_g x_g^{3/2}a_g^2/p_{t,i(g)}\le2+2\sqrt n .
\]
Thus $\mathbb E_{t-1}S_t\le c\eta\sqrt K$.
Summation and the conditional Hoeffding bound for $C_t+S_t\in[0,2]$
give, after enlarging $c$,
\begin{equation}\label{eq:leaf-cost}
 \mathbb E V_T\le c h,\qquad \Pr(V_T>c h)\le e^{-d}/8 .
\end{equation}

\paragraph{Comparing losses.}
Write $\Delta_i(D)=\widehat L_i(D)-L_i(D)$. For every predictable
set of arms $B$,
\begin{equation}\label{eq:leaf-ix}
 \mathbb E_{t-1}\exp\left(\gamma\sum_{i\in B}
        (\widehat\ell_t(i)-\ell_t(i))\right)\le1 .
\end{equation}
Only one estimate can be nonzero. Before subtracting the true losses,
the expectation equals
\[
 1+\sum_{i\in B}p_{ti}\bigl(\exp(\gamma\ell_t(i)/(p_{ti}+\gamma))-1\bigr)
 \le1+\gamma\sum_{i\in B}\ell_t(i),
\]
by $e^x\le(1-x)^{-1}$ for $0\le x<1$.
We may iterate \eqref{eq:leaf-ix} over any predictable set of rounds,
including $[1,\tau_i]$ and $(\tau_i,T]$ for a singleton.

Fix tie breaking by index and let $H$ consist of the final best arm
on each possible sequence. Thus $|H|\le\min(K,N)$.
Let $X$ be the maximum of zero and $\gamma\Delta_i(D)$ for $i\in H$
and $D=[1,T],[1,\tau_i],(\tau_i,T]$. In the static case use only
$[1,T]$. For $z\ge0$,
\[
 \Pr(X>z)\le3\min(K,N)e^{-z}.
\]
Outside the main case $\log\min(K,N)\le u$, since either $K\le m$
or $\log N\le m<u$. Then $R_T\le P+X/\gamma$ by
\eqref{eq:leaf-expert}. Integrating the tail and applying
\eqref{eq:leaf-cost} proves both assertions in this case.

For the main case let $B_s$ be the $m$ arms of smallest cumulative
true loss up to $s\in\mathcal D$ on the realized path. Define
\[
 X_P=\max\left(0,\max_{s\in\mathcal D}
       \gamma\sum_{i\in B_s}\Delta_i([1,s])\right),\qquad
 X_S=\max\left(0,\max_{s\in\mathcal D,\,i\in B_s}
       \gamma\Delta_i((s,T])\right).
\]
Then
\begin{equation}\label{eq:leaf-grid}
 \Pr(X_P>z)\le N(G+1)e^{-z},\qquad
 \Pr(X_S>z)\le m(G+1)e^{-z}.
\end{equation}
For the prefix, enumerate in advance all possible lists for each
grid point, one per sequence. Apply \eqref{eq:leaf-ix} to each fixed
list on the actual process. This does not condition on which sequence
is realized. For the suffix, condition at $s$. The realized list is
already determined, so only its $m$ members enter the union bound.
Averaging \eqref{eq:leaf-expert} for the prefix experts in $B_s$ gives
\begin{equation}\label{eq:leaf-mean}
 L([1,s])-\frac1m\sum_{i\in B_s} L_i([1,s])
 \le P+\frac{X_P}{m\gamma}.
\end{equation}

\paragraph{One grid interval.}
For $T<KG$ set $X_D=0$. For $T\ge KG$ take $X_D$ to be the maximum
of zero and
\[
 \sum_{s<t\le e}\mathbf1_{\{p_{ti}\ge\rho\}}
                   (\widehat\ell_t(i)-\ell_t(i))
\]
over $i\in H$ and consecutive grid points $s,e$.
The cutoff is predictable. We do not condition on the event in~\eqref{eq:leaf-floor}.
Write $W_t$ for a summand and put $\beta=m/(1024h)$. We have
$\mathbb E_{t-1}W_t\le0$, $\mathbb E_{t-1}W_t^2\le 2/\rho$ and $|\beta W_t|\le\beta/\rho\le1/(2\sqrt m)$, since $T\ge Km^8$ and $u\le m$.
Apply $e^x\le1+x+x^2$ for $|x|\le1$ and iterate over at most $2T/G$ rounds to get
\[
 \mathbb E\exp\left(\beta\sum_{s<t\le e} W_t\right)
 \le\exp(4T\beta^2/(G\rho))=\exp(1/(512um^4))\le \mathrm e .
\]
Hence $\Pr(\beta X_D>z)\le \mathrm e NG\exp(-z)$ for $z\ge0$.
Integrate this tail capped at one, or take $z=1+\log(NG)+d+\log 8=O(m)$.
Since $m/\beta=1024h$, we have
\begin{equation}\label{eq:leaf-block}
 \mathbb E X_D\le c h,\qquad \Pr(X_D>c h)\le e^{-d}/8 .
\end{equation}

\paragraph{Finishing the comparison.}
Let $i\in H$ be the realized best arm. If its threshold was reached,
then
\[
 L_{\tau_i}-L_i([1,\tau_i])\le(X-8m)/\gamma .
\]
Use the expert activated after $\tau_i$ for the rest of the horizon.
This gives $R_T\le P+(2X-8m)/\gamma$, including when the first
crossing is at $T$. If $V_T>m/\gamma$, the static expert gives
$R_T\le P+X/\gamma\le P+4V_T+(X-4m)_+/\gamma$.

In the remaining case \eqref{eq:leaf-floor} holds throughout.
Let $s$ be the last grid point with $i\notin B_s$, taking $s=0$
if there is none. The prefix regret is bounded by~\eqref{eq:leaf-mean}:
either it is zero or the loss of $i$ is at least the mean loss in $B_s$.
If $s=T$ this suffices. Otherwise at the next grid point $e$ we have
$i\in B_e$. The split is used only in the analysis, after taking the
simultaneous bounds~\eqref{eq:leaf-grid}.
If $T<KG$, discard $(s,e]$ at true regret cost at most
$\lceil T/G\rceil\le K\le h$, and use the suffix expert starting
after $e$ at cost at most $P+X_S/\gamma$. If $T\ge KG$, use the
suffix expert starting after $s$ instead. Its comparison error obeys
\[
 \Delta_i((s,T])=\Delta_i((s,e])+\Delta_i((e,T])
 \le X_D+X_S/\gamma .
\]
Consequently, on every path,
\[
 R_T\le 2P+4V_T+h+\frac{2(X-4m)_+}{\gamma}
          +\frac{X_P}{m\gamma}+\frac{X_S}{\gamma}+X_D .
\]
The tail of $(X-4m)_+$ is bounded by $e^{-z}$ at $z\ge0$.
The logarithms of the prefactors in \eqref{eq:leaf-grid} are
$O(m)$ and $O(\log m)$, respectively.
Integrating these bounds and using \eqref{eq:leaf-cost} and
\eqref{eq:leaf-block} gives the mean claim.
Applying each of the five bounds with failure probability $e^{-d}/8$
and using $u\le m$ and $h=u/\gamma$ gives the tail claim.
\end{proof}

\subsection{Hidden and announced observation dates}\label{pub:calendar}

\begin{proof}[Completing Theorem~\ref{thm:probe}]
A rule with at most $M$ binary observations determines at most $2^M$ sequences, even when each next observation date is determined by the earlier bits. Indeed, pad a stopped string with zeros. Replaying it determines the whole sequence and every observation date. The small class uses legal rows, since each indicator has at most $r$ ones and the all-one row has zero excess. The lower bounds therefore follow from Section~\ref{pub:fixed}.

On $\mathcal H_r(2^M)$ use whichever gives the smaller guarantee, the learner in Section~\ref{pub:finish} or Lemma~\ref{lem:leaf-upper} with $N=2^M$. Use $d=0$ in the latter for the mean. Since
\[
 1+\log(2+\lceil M\log 2\rceil)\asymp 1+\log(1+M),
 \qquad L_{r,M}=\min\{L_r,1+\log(1+M)\},
\]
the upper bounds follow, including $M=0$. Taking a minimum here selects a policy using only public parameters. Sampling from an independent uniform variable at each round implements the policy measurably in its private tape at every fixed history.
\end{proof}

\paragraph{Two thresholds.}
Suppose $r=r(K)$ and $M=M(K)$ are fixed independently of $T$. The bit rule matches the unrestricted adaptive mean order uniformly in $T$ if and only if
\[
 \log r=\Omega(\log K),\qquad \log(1+M)=\Omega(\log K).
\]
The same criterion holds for quantiles uniformly in $T,\delta$. Sufficiency follows from $L_{r,M}$. For necessity take $d=0$ for the mean and $d=\log6$ for a single quantile. At $T=\lceil K(1+\log K+d)\rceil$, matching the unrestricted order $\Theta(T)$ forces $L_{r,M}=\Omega(\log K)$. This requires both logarithmic bounds since $\log(T/K)=O(\log\log K)$.
In particular, both budgets can be sublinear in $K$.

\begin{proposition}[Announced dates]\label{prop:dates}
Fix a public set of $m\le T$ dates. A bit opponent on $\mathcal V_{K,r}$ may use only the payments on these dates. Write $B_t,L_r(t)$ for the scales of Theorem~\ref{thm:bandit} at horizon $t$, with $B_0=0$. The minimax orders for the mean ($d=0$) and quantile ($d=\log(1/\delta)$) are
\[
 \Theta\!\left(\max\{B_T(1+d),B_m(L_r(m)+d)\}\right).
\]
\end{proposition}
\begin{proof}
Use two independent learners. On the public dates, run the adaptive guarantee for $m$ rounds. On the other dates run the fixed-sequence guarantee for $T-m$ rounds. Skip empty subsequences. The first learner and the opponent together determine the entire sequence independently of the second tape. Thus the second guarantee applies conditionally on the first tape. Regret is at most the sum of the two regrets since the same comparator must serve both subsequences. For the quantile use $\delta/2$ on each and take a union bound.

Fixed rules on all $T$ rounds give the first term. For the second, place any $m$-round bit rule on the public dates and pay zero elsewhere. The $m$-round learner can simulate all omitted rounds on its own tape, feeding itself zeros. Both the regret and the bits seen by the rule are preserved. Theorem~\ref{thm:bandit} gives the result.
\end{proof}
The upper proof still works if $m$ is known and each date is announced just before that round's action, provided the set is fixed before play. If $m\le K\le T$, the second term never exceeds the first. At $T=\lceil K\log K\rceil$ the separation in Section~\ref{sec:bandit-related} thus holds for the mean and for fixed confidence. At $\delta=1/K$ the fixed-sequence guarantee already costs order $T$.

\subsection{What can be obtained with visible arm indices?}\label{pub:prior}

Suppose the rule sees past arm choices and can generate at most $N\ge1$ complete reward sequences. Even on the public table $\mathcal V_{K,r}$, the mean lower bound of Theorem~\ref{thm:probe} for $\mathcal H_r(N)$ follows from the checkpoint construction of Dewasurendra~\cite[Theorem~11, pp.~17--18]{Dewa}. We give the deduction because the earlier theorem bounds a fixed set of exceptional arms across histories. The additional observation is that each such arm can retire only once.

\paragraph{Choosing the number of exceptions.}
For $T<K$ use the fixed sequences of Section~\ref{pub:fixed}. For $T\ge K$ put $x=T/K$, $y=\log N$ and
\[
 R=\min\{K,rx,1+y\},\qquad D_0=\max\{r,\min(K,\lfloor x^{1/4}\rfloor)\},\qquad
 D=\min\{D_0,\max(1,\lfloor\sqrt y\rfloor)\}.
\]
Then $D\le R\le(D+1)^5$. Indeed, if $D=D_0<K$ then $rx\le D(D+1)^4$, and if $D<D_0$ then $1+y<1+(D+1)^2$. Hence $1+\log D\asymp1+\log R$. Without the sequence cap, take $R=\min(K,rx)$ and $D=D_0$, so $1+\log R=L_r$. For $\log D<100$, fixed sequences again suffice.

Otherwise, specialize the experiment on p.~18 of~\cite{Dewa} to one play. Write its rewards as
\[
 g_t(i)=1-U_t+\alpha B_i A_{ti}U_t(1-U_t),\qquad
 \alpha=c\min\{1,\sqrt{\log D/x}\}.
\]
The $U_t$ are fresh uniforms, the $B_i$ independent marks of probability $\sqrt D/(1024K)$, and $A_{ti}$ indicates activity. Split play into $b=\lceil\sqrt D\rceil$ blocks of nearly equal length. At each block start retire arms pulled at least $\lceil8T/K\rceil$ times. For $W=\sum_i B_i$, that calculation gives
\[
 \E[R_T(g)\mathbf1_{\{W\le D\}}]\ge\alpha T/10,\qquad R_T(g)\le\alpha T/4 .
\]
Here $c>0$ is a sufficiently small absolute constant and $\alpha T\asymp B(1+\log R)$. Even for $D>r$, the valid seeds meet the budget since $x\ge D^4$ and $\alpha D\le c\sqrt{\log D}/D\le1$.

\paragraph{Coupling the payments.}
Let $E=\{W\le D,\ B_{K-1}=B_K=0\}$. On $E$ generate a binary row $Z_t$ with conditional mean $g_t$ using fresh randomness.
\begin{itemize}
\item If $D\le r$, threshold all coordinates at the same uniform random number.
\item If $D>r$, pay everyone with probability $1-U_t$. Otherwise choose at most one active marked arm, giving each such arm conditional probability $\alpha(1-U_t)$. Pay only that arm, or zero if none is chosen. The total conditional mass is at most $\alpha D$.
\end{itemize}
Both rules use only $\mathcal V_{K,r}$ on $E$. Off $E$, use common thresholding for the analysis. Any binary learner can be run in the real experiment by converting its observed scalar into a Bernoulli draw with that mean. Conditional on the marks and the $U_t$, the two runs have the same law of actions by induction. In particular the checkpoint counts agree in law, although the learner never sees the row.

\paragraph{Counting complete sequences.}
Use the same random numbers at a given date on every history, assigning disjoint intervals to the active marked arms in increasing index order in the singleton case. Fix all random numbers and marks in $E$. Record the retirement block of every marked arm, with one extra symbol for no retirement. These records determine both the real and the rounded sequences. Decisions on unmarked arms have no effect on the rows. For the capped construction, the number of sequences is at most
\[
 (b+1)^W\le\exp\{D\log(b+1)\}\le\exp(D^2)\le N .
\]
Here $b\le D$ and $D\le\sqrt y$ in the case $\log D\ge100$. The count holds across all action paths for each fixed seed.

\paragraph{One seed for the mean and the tail.}
In the random experiment expose each rounding coin after the current action and real row have been fixed. Applying Azuma's inequality to each arm and to the chosen payments, then integrating a union bound, gives
\[
 \E|R_T(Z)-R_T(g)|=O(\sqrt{T\log K})=o(\alpha T).
\]
The probability that either of the last two arms is marked is at most $2\sqrt D/(1024K)$. Since $R_T(g)\le\alpha T/4$, we obtain
\[
 \E\big[\mathbf1_E\min\{R_T(Z),\alpha T/4\}\big]\ge(1/10-o(1))\alpha T .
\]
Fix a seed in $E$, including all rounding coins, with mean capped regret above $\alpha T/12$ over the learner's tape. The mean regret is at least as large. The same seed gives $\Pr(R_T(Z)\ge\alpha T/32)>5/24$ by bounding the capped variable by $\alpha T/32$ plus $\alpha T/4$ times the event indicator. This argument permits negative regret.

Thus for visible arms even the double logarithm in the sequence budget can be extracted on the lower side. The checkpoint rule still needs the actual pull counts. Section~\ref{pub:probe} achieves the lower bound using only payments at a few preassigned dates. On the upper side, the winner range of~\cite[Theorem~7]{Dewa} can be as large as $\min(K,N)$, so counting winners alone gives a single logarithm. Lemma~\ref{lem:leaf-upper} uses the complete sequences to obtain the double logarithm.

\paragraph{Related information models.}
Kwon and Perchet~\cite{KP} distinguish sparse gains and sparse losses. Subtracting the row minimum preserves regret but can change the feedback here. The public class governs learnability in the noisy model of Hanneke and Wang~\cite[Theorem~1]{HW}. In~\cite{DewaSignal} the opponent may specify an action channel separately from the loss. Here its signal is the actual payment on the dates it observes. Our benchmark is one fixed arm chosen in hindsight, with the maximum inside expectation. The $\log(2+T/K)$ term in~\cite[Theorems~1 and~4]{DewaSwitch} arises for one switch with the maximum outside expectation.

\paragraph{Earlier rates and proof ingredients.}
Audibert and Bubeck~\cite[Theorem~13 and Remark~14]{AB} give the fixed-sequence mean bound and discuss single-arm rewards. The confidence term has precedents even with a pointwise best arm~\cite[Theorem~1]{GL}, \cite[Appendix~F]{Dewa}. Baliga~\cite[Theorem~1 and Corollary~2]{Baliga} obtains sharp general tails and expectation. For large $K$ and $T\ge64K\log(\mathrm e K)$ the action-observing proof in~\cite[v2, Proposition~2]{BCC} already yields the general adaptive mean order for one play. Combine (59), the mean estimate before (67) and the scale after (68) in v2. Our count of a unique survivor uses~\cite[v3, (85), (89)--(93)]{BCC}.

\subsection{What self-play alone implies}\label{pub:self}
Bandit self-play can yield instance-dependent regret guarantees~\cite{ILTW}. Here we use the reduction in reverse, from a worst-case query lower bound to regret. Allow a hidden table of at most $K$ binary vectors and separate witnesses for the mean and probability. For fixed $0<\eta<1/2$ and $K^{1+\eta}\le T\le K^{2-\eta}$, separate rules force $\E R_T\ge z$ and $\Pr(R_T\ge z)>1/6$ where $z=c_\eta\sqrt{KT\log K}$ for some $c_\eta>0$.

Run two independent copies of the learner against each other on a binary $K\times K$ matrix $A$. One query per round supplies the rewards $A_{I_tJ_t}$ and $1-A_{I_tJ_t}$. For empirical mixtures $\hat x,\hat y$, the usual self-play identity~\cite[Eq.~(2)]{Tsu} holds on each path,
\[
 R_T^{\rm row}+R_T^{\rm col}
 =\max_i\sum_t A_{iJ_t}-\min_j\sum_t A_{I_tj}=T\gap_A(\hat x,\hat y).
\]
Take $s=\alpha\sqrt{K\log K/T}$. For fixed $\alpha>0$ both $Ks^2$ and $s^{-2}\log K$ exceed $K^{\eta/2}$ eventually. Eventually $s\le1/200$. A gap at most $s$ gives $u_A(\hat y)\le\val(A)+s$, so Theorem~\ref{thm:edge} requires at least a constant times $\eta T/\alpha^2$ queries. Choose $\alpha$ small enough that this exceeds $T$. On some $A$ the gap exceeds $s$ with probability greater than $1/3$.

The gap is always nonnegative, so one copy has expected regret at least $Ts/6$. Separately, on the large-gap event one copy has regret at least $Ts/2$, hence one such event has probability greater than $1/6$. For each conclusion fix the other copy's tape by averaging. Given the learner's past bits, the fixed copy knows its own complementary bits and reconstructs its own arms recursively. Its next arm selects a column of $A$ or a complemented row. This gives the specified rule even on unreachable histories, with $c_\eta=\alpha/6$.

\ifdefined\submission\Needspace{12\baselineskip}\else\clearpage\fi\markboth{\refname}{}\phantomsection\label{sec:refs}\pdfbookmark[1]{\refname}{bibliography}

\Needspace{4\baselineskip}
\paragraph{Prior circulation.}
Unpublished drafts of this project circulated publicly with the fixed-accuracy separation, the uniform search bound and the public-strategy promise. We include their proofs here.

\Needspace{8\baselineskip}
\paragraph{AI disclosure and verification methods.}
The human researcher posed the questions and directed the investigation. OpenAI ChatGPT and Codex contributed substantially to the mathematical arguments, counterexample searches, proof checking, literature review, implementation, Lean formalization and bilingual drafting throughout the paper and appendices. Separate verification logs record axiom dependencies and kernel replays. The Lean development and verification logs are separate from this deposit. These checks apply to the encoded statements. Their correspondence to the model and the attribution of earlier results require separate review.

\end{document}